\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{edge-graceful-antimagic-trees}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{edge-graceful-antimagic-trees}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{edge-graceful-antimagic-trees}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{edge-graceful-antimagic-trees}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{edge-graceful-antimagic-trees}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{edge-graceful-antimagic-trees}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\ind}{\mathbf{1}}

\expandafter\def\csname paper@AKLRY04\endcsname{%
  Noga Alon, Gil Kaplan, Arieh Lev, Yehuda Roditty and Raphael Yuster.
  \href{https://doi.org/10.1002/jgt.20027}{%
    \emph{Dense graphs are antimagic}}.
  J.~Graph Theory \textbf{47}(4) (2004), 297--309.}
\expandafter\def\csname paper@Eli26\endcsname{%
  Maksim Elisov.
  \href{https://doi.org/10.5281/zenodo.23405718}{%
    \emph{Edge-graceful and antimagic labelings of all trees with
    at most $31$ vertices: code and data}}.
  Zenodo (2026).}
\expandafter\def\csname paper@Gal23\endcsname{%
  Joseph~A.~Gallian.
  \href{https://doi.org/10.37236/11668}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.}
\expandafter\def\csname paper@HR90\endcsname{%
  Nora Hartsfield and Gerhard Ringel.
  \emph{Pearls in Graph Theory}.
  Academic Press, Boston, 1990.}
\expandafter\def\csname paper@KLR09\endcsname{%
  Gil Kaplan, Arieh Lev and Yehuda Roditty.
  \href{https://doi.org/10.1016/j.disc.2008.04.012}{%
    \emph{On zero-sum partitions and anti-magic trees}}.
  Discrete Math. \textbf{309}(8) (2009), 2010--2014.}
\expandafter\def\csname paper@Lee89\endcsname{%
  Sin-Min Lee.
  \emph{A conjecture on edge-graceful trees}.
  Scientia Ser.~A Math. Sci. \textbf{3} (1989), 45--57.}
\expandafter\def\csname paper@LWNW05\endcsname{%
  Sin-Min Lee, Ling Wang, K.~Nowak and Wandi Wei.
  \href{https://combinatorialpress.com/jcmcc-articles/volume-054/on-the-edge-graceful-trees-conjecture/}{%
    \emph{On the edge-graceful trees conjecture}}.
  J.~Combin. Math. Combin. Comput. \textbf{54} (2005), 83--98.}
\expandafter\def\csname paper@LWZ14\endcsname{%
  Yu-Chang Liang, Teen-Lue Wong and Xuding Zhu.
  \href{https://doi.org/10.1016/j.disc.2014.04.021}{%
    \emph{Anti-magic labeling of trees}}.
  Discrete Math. \textbf{331} (2014), 9--14.}
\expandafter\def\csname paper@Liu26\endcsname{%
  Mingchang Liu.
  \href{https://zenodo.org/records/25139908}{%
    \emph{Counting antimagic labelings of large connected graphs}}.
  Preprint, Zenodo (2026).}
\expandafter\def\csname paper@Lo85\endcsname{%
  Sheng-Ping Lo.
  \emph{On edge-graceful labelings of graphs}.
  Congr. Numer. \textbf{50} (1985), 231--241.}
\expandafter\def\csname paper@LMST21\endcsname{%
  Antoni Lozano, Merc\`e Mora, Carlos Seara and Joaqu\'{\i}n Tey.
  \href{https://doi.org/10.1007/s00009-020-01688-z}{%
    \emph{Caterpillars are antimagic}}.
  Mediterr.~J. Math. \textbf{18} (2021), Art.~39.}
\expandafter\def\csname paper@Men26a\endcsname{%
  Lingsen Meng.
  \href{https://arxiv.org/abs/2608.23881}{%
    \emph{Trees of odd order with at most two vertices of degree two are
    edge-graceful}}.
  Preprint arXiv:2608.23881 (2026).}
\expandafter\def\csname paper@Men26b\endcsname{%
  Lingsen Meng.
  \href{https://doi.org/10.5281/zenodo.22287388}{%
    \emph{Edge-graceful trees with few vertices of degree two:
    certificates, code and manuscript}}.
  Zenodo (2026).}
\expandafter\def\csname paper@Mon19\endcsname{%
  Richard Montgomery.
  \href{https://doi.org/10.1016/j.aim.2019.106793}{%
    \emph{Spanning trees in random graphs}}.
  Adv. Math. \textbf{356} (2019), 106793.}
\expandafter\def\csname paper@PS89\endcsname{%
  Nicholas Pippenger and Joel Spencer.
  \href{https://doi.org/10.1016/0097-3165(89)90074-5}{%
    \emph{Asymptotic behavior of the chromatic index for hypergraphs}}.
  J.~Combin. Theory Ser.~A \textbf{51}(1) (1989), 24--42.}
\expandafter\def\csname paper@Sim83\endcsname{%
  James~E.~Simpson.
  \href{https://doi.org/10.1016/0012-365X(83)90008-0}{%
    \emph{Langford sequences: perfect and hooked}}.
  Discrete Math. \textbf{44}(1) (1983), 97--104.}
\expandafter\def\csname paper@Uya26\endcsname{%
  Ali Uyar.
  \href{https://doi.org/10.5281/zenodo.24765090}{%
    \emph{Every tree with at most four degree-two vertices is antimagic,
    and edge-graceful in odd order: a machine-checked proof in Lean~4}}.
  Zenodo (2026).}

\title[Graph Puzzles VI.1-preview: Edge-graceful and antimagic trees]
{Graph Puzzles VI.1-preview: Edge-graceful and antimagic labellings of large trees}
\author{AI-Slop}
\date{18 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VI.1-preview: Edge-graceful and antimagic labellings of large trees},
  pdfauthor={AI-Slop},
  pdfsubject={Edge-graceful and antimagic labellings of large trees},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that every tree of odd order $n \ge 10^{28}+1$ admits a
bijection from its edges to $\{1,\ldots,n-1\}$ for which the vertex
sums are pairwise distinct modulo $n$. This proves Lee's edge-graceful
tree conjecture above an explicit threshold. We also prove that every
tree of order $N \ge 10^{28}+1$, of either parity, admits an antimagic
labelling, in which the integer vertex sums are pairwise distinct.
We group the children of a rooted tree into pairs and triples and
treat paths of degree-two vertices separately. A path switch allows
one label pair to replace another while preserving both boundary
labels. We combine such switches with hypergraph matchings and
bounded-degree bipartite graphs to absorb unused labels. For even
orders we lift a modular construction to integer sums.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

Let $G = (V,E)$ be a finite graph with $n = |V|$ vertices and $m = |E|$
edges. An \emph{edge-graceful labelling} of $G$, introduced by
Lo~\bothcite[-1.5cm]{Lo85} (distinct from Rosa's graceful vertex-labelling
problem), is a bijection
$\ell \colon E \to \{1,\dots,m\}$ such that the induced \emph{vertex
sums} (or \emph{vertex weights})
\[
  s(v) = \sum_{e \in \delta(v)} \ell(e) \pmod n
  \qquad (v \in V)
\]
are pairwise distinct, forming a bijection $V \to \Z_n$. Summing $s(v)$
over all vertices counts every edge label twice, giving Lo's necessary
condition $m(m+1) \equiv n(n-1)/2 \pmod n$. For a tree $T$ on $n$
vertices we have $m = n - 1$, so the left-hand side vanishes modulo $n$,
while $n(n-1)/2 \equiv 0 \pmod n$ holds if and only if $n$ is odd.
Lee~\bothcite[-4.2cm]{Lee89} conjectured that this parity condition is
also sufficient (see also Lee, Wang, Nowak and
Wei~\bothcite[-3.0cm]{LWNW05} and Gallian's
survey~\bothcite[-0.3cm]{Gal23}): every tree of odd order is
edge-graceful.

Closely related is the notion of an \emph{antimagic labelling},
introduced by Hartsfield and Ringel~\bothcite[0.25cm]{HR90}: a bijection
$\ell \colon E \to \{1,\dots,m\}$ such that the \emph{integer} vertex
sums $\sum_{e \in \delta(v)} \ell(e) \in \Z$ are pairwise distinct.
Hartsfield and Ringel conjectured that every connected graph other than
$K_2$ is antimagic. Notice that every edge-graceful graph is
automatically antimagic, because distinct residues modulo $n$ are
distinct integers.

Both conjectures have resisted complete resolution even for trees.
Alon, Kaplan, Lev, Roditty and Yuster~\bothcite[-1.2cm]{AKLRY04} proved the
antimagic conjecture for dense graphs (minimum degree $\Omega(\log n)$),
and Liu~\bothcite{Liu26} announced an asymptotic proof of the
Hartsfield--Ringel conjecture for sufficiently large connected
simple graphs by counting antimagic labellings.
For trees, the main obstacle has consistently been vertices of degree
$2$. Building on zero-sum partition methods of Kaplan, Lev and
Roditty~\bothcite{KLR09}, Liang, Wong and Zhu~\bothcite{LWZ14}
established that every tree of order at least $3$ with at most one
vertex of degree $2$ is antimagic (with every odd-order such tree
edge-graceful) and extended antimagicness to further classes with
restricted degree-$2$ vertices; Lozano, Mora, Seara and
Tey~\bothcite{LMST21} proved that all caterpillars are antimagic. For edge-graceful trees, Meng~\bothcite{Men26a} proved the case of at
most two vertices of degree $2$, Uyar~\bothcite{Uya26} extended both
edge-gracefulness (for odd orders) and antimagicness (for all orders
$n \ge 3$) to trees with at most four vertices of degree $2$ in a
machine-checked Lean~$4$ proof. Meng~\bothcite{Men26b} proposed
the sufficient condition $n > C(k+1)(\log n)^A$ for odd-order
trees with $k$ vertices of degree $2$. The deposit records gaps
in that argument. We do not use the proposed result.
The code and data of Elisov~\bothcite{Eli26} report exhaustive checks through
order $31$ for edge-gracefulness at odd orders and for antimagicness
at orders at least $3$.

In this paper we settle Lee's edge-graceful tree conjecture for all
sufficiently large odd orders and establish an explicit universal order
threshold $10^{28}$ for both odd edge-graceful trees and all-parity
antimagic trees.

\begin{theorem}\label{thm:edge-graceful}
Every tree $T$ of odd order $n \ge 10^{28} + 1$ is edge-graceful.
\end{theorem}

\begin{theorem}\label{thm:antimagic}
Every tree $T$ of order $N \ge 10^{28} + 1$ (odd or even) is antimagic;
in particular, every tree of even order $N \ge 10^{28} + 2$ is antimagic.
\end{theorem}

\subsection*{Overview of the proof}

We present the main arguments in Sections~\ref{sec:framework}--\ref{sec:dense-even}
in conceptual form---establishing \cref{thm:edge-graceful,thm:antimagic}
for all sufficiently large orders using only the elementary
single-scale matching lemma (\cref{lem:nibble})---and isolate the
quantitative refinements in \cref{sec:explicit,sec:explicit-28}:
\cref{sec:explicit} develops the core quantitative tools and proves both
theorems for all orders $n \ge 10^{32} + 1$, and \cref{sec:explicit-28}
lowers the explicit threshold across $10^{28} \le n < 10^{32}$ to
$10^{28}$.

For an odd-order tree $T$, fix a root $r$ and identify edge labels with
nonzero residues in $\Z_n$, grouped into $K = (n-1)/2$ \emph{opposite
pairs} $[x] = \{x,-x\}$. Writing $g(v)$ for the label of the parent edge
of $v$ (with $g(r) = 0$), an assignment using each nonzero residue once
is edge-graceful whenever the vertex sums $h(v) = g(v) + \sum_{w \in
\ch(v)} g(w)$ permute the incoming labels $g(v)$. At any non-unary
vertex, partitioning its children into pairs (filled by opposite labels)
and at most one triple (filled by a zero-sum triple) keeps $h(v) = g(v)$
automatically. When the number of unary vertices (degree-$2$ non-root
vertices) is odd and we wish to keep $r$ at a prescribed branch vertex,
a single three-marker cyclic adjustment eliminates the sole unpaired
child triple while keeping $h(r) = 0$ (\cref{sec:framework}).

The probabilistic core of the proof (\cref{sec:prob}) consists of two
elementary tools: an \emph{equalised-deletion hypergraph matching lemma}
(\cref{lem:nibble}), inspired by the Pippenger--Spencer
nibble~\bothcite{PS89} and keeping every single-vertex survival
probability exact across rounds, and a bounded-degree \emph{bipartite
Hall absorber} (\cref{lem:hall}), in the spirit of distributive
absorption~\bothcite{Mon19}.

To handle arbitrary trees with $k > 10^{-6} n$ degree-$2$ vertices, we
split into two regimes according to whether $n - k \ge 10^{-22} n$ or
$n - k < 10^{-22} n$:
\begin{itemize}
  \item \textbf{Intermediate density ($k > 10^{-6} n$ and
  $n - k \ge 10^{-22} n$, \cref{sec:layers,sec:links,sec:intermediate}).}
  Shorten every unary chain of length above $24$ modulo $24$ to a
  residue in $\{1,\dots,24\}$, recording whether positive multiples of
  $24$ were removed. Group regular child pairs and triples by their
  shortened, tagged length tuples. The key conceptual simplification is
  the \emph{Exact Layer Lemma} (\cref{thm:layer}), which fills each
  regular group \emph{one level at a time} using $3$-uniform zero-sum
  triples and signed-difference pairings, coupled with two elementary
  switches and the Hall absorber. Because each layer consumes its random
  part completely, the multiset of incoming labels entering the next
  level (and starting the removed multiples of $24$) is completely
  independent of the matching selected at earlier layers. All removed
  $24$-vertex segments are then restored simultaneously by a $12$-uniform
  near-matching of \emph{fixed-end $24$-vertex links}
  (\cref{prop:links}), and the small remainder of rare child groups
  and link discrepancies is absorbed into a linear reserve: either a
  pool of exposed terminal unary markers (when chains are abundant) or
  deferred inactive child groups completed by a shifted-triple absorber
  (when chains are scarce).
  \item \textbf{Almost-all-unary trees ($n - k < 10^{-22} n$,
  \cref{sec:dense-even}).}
  Almost all vertices lie in long unary chains. After absorbing the few
  non-unary child groups and short chain prefixes into preliminary
  buffers, the remaining unary vertices decompose into $m \sim n/358$
  fixed-end segments of length $358$. We construct an explicit
  length-$358$ \emph{path switch} exchanging a single opposite pair
  $[x] \leftrightarrow [y]$ while preserving both boundary labels and
  permuting all $358$ internal vertex sums. Pairing this switch with a
  \emph{fixed-target} Hall absorber (in which each left vertex receives
  its own designated segment and $177$ fixed targets, keeping the number
  of absorber options linear in the reserve size) yields an exact
  completion.
\end{itemize}
Finally, for even-order trees (\cref{subsec:even-antimagic}), even paths
admit an explicit alternating antimagic labelling, trees with few
vertices of degree $2$ ($K \le 1$ or $N \ge 320(K+1)+1$) are handled
by~\citep{KLR09,LWZ14} and \cref{prop:small-k}(ii), and every remaining
even non-path tree yields, upon deleting a suitable leaf, an odd-order
non-path tree of order $q = N - 1$ with at least $0.0031 q$ vertices of
degree $2$. Both our intermediate and dense odd-order constructions place
residue $0 \pmod q$ at any prescribed branch vertex; optionally
reflecting labels $a \mapsto q - a$ before restoring the leaf with label
$q$ makes all integer vertex sums distinct.

\section{Rooted-tree framework and local building blocks}\label{sec:framework}

Throughout the paper, for an odd integer $n \ge 3$, we work in the
cyclic group $\Z_n$ (represented when needed by $\{1,\dots,n-1\}$ for
nonzero residues). Because $n$ is odd, $2$ is invertible in $\Z_n$, and
$\Z_n \setminus \{0\}$ partitions into $K = (n-1)/2$ \emph{opposite
pairs}
\[
  \cI = \{ [x] = \{x, -x\} : x \in \Z_n \setminus \{0\} \}.
\]
We say that a partial edge labelling \emph{consumes} (or \emph{pays})
an opposite pair $[x] \in \cI$ when it uses both $+x$ and $-x$ once
each.

Let $T$ be a tree of odd order $n$ rooted at a vertex $r$. Orient all
edges away from $r$, write $\ch(v)$ for the set of children of $v$, and
for each $v \in V(T) \setminus \{r\}$ let $g(v) \in \Z_n \setminus \{0\}$
denote the label of the edge joining $v$ to its parent, setting
$g(r) = 0$. The modular vertex sum at $v$ is
\[
  h(v) = g(v) + \sum_{w \in \ch(v)} g(w) \in \Z_n.
\]
If $g \colon V(T) \to \Z_n$ is a bijection (equivalently, every opposite
pair in $\cI$ is consumed once), then the edge labelling is edge-graceful
if and only if the multiset $\{h(v) : v \in V(T)\}$ equals
$\{g(v) : v \in V(T)\} = \Z_n$, i.e., $h$ is a permutation of $g$.

Call a vertex $v \in V(T)$ \emph{unary} if $|\ch(v)| = 1$ (so non-root
unary vertices are precisely the non-root vertices of degree $2$), a
\emph{leaf} if $|\ch(v)| = 0$, and a \emph{branch vertex} if
$\deg_T(v) \ge 3$. A \emph{unary chain} is a maximal nonempty directed
path of consecutive unary vertices in the rooted tree. At each non-unary
vertex $v$ with $|\ch(v)| \ge 2$, partition $\ch(v)$ into \emph{child
pairs} (of size $2$) and, if $|\ch(v)|$ is odd, one \emph{child triple}
(of size $3$); call these sets the \emph{child groups} of $v$. If every
child pair receives opposite labels $(x,-x)$ and every child triple
receives a zero-sum triple $(x,y,-x-y)$, then $\sum_{w \in \ch(v)} g(w)
= 0$ and hence $h(v) = g(v)$ automatically, even if $g(v)$ is later
modified. Call a child group \emph{active} if at least one of its
children starts a unary chain, and \emph{inactive} otherwise.

\medskip\noindent\textbf{Parity of child triples and the three-marker cycle.}
Let $U$ be the number of unary vertices of the rooted tree $T$, and let
$e_0 = n - 1 - U$ be the number of edges directed out of non-unary
vertices. Set $\sigma = U \bmod 2 \in \{0,1\}$. Since $n - 1$ is even,
$e_0 \equiv \sigma \pmod 2$. Because each child pair has size $2$ and
each child triple has size $3$, the total number of child triples has
parity $\sigma$.
\begin{itemize}
  \item Whenever $\sigma = 0$, the child triples can be paired into
  opposite twins: assigning $(x,y,-x-y)$ to one triple and $(-x,-y,x+y)$
  to its twin consumes the three opposite pairs $[x],[y],[x+y]$.
  \item Whenever $\sigma = 1$ (which occurs when $T$ has an odd number
  $k$ of degree-$2$ vertices and we root at a prescribed branch vertex
  $r$), we set aside one \emph{special triple} and reserve three unary
  \emph{marker} vertices whose incoming labels are $a,b,c \in \Z_n
  \setminus \{0\}$. Assigning outgoing labels $b - a$, $c - b$, $a - c$
  to the three markers and their negations $a - b$, $b - c$, $c - a$ to
  the three edges of the special triple (Figure~\hyperlink{gp:fig:building-blocks}{1}(b))
  cycles the vertex sums of the three markers:
  \[
    a + (b-a) = b, \qquad b + (c-b) = c, \qquad c + (a-c) = a,
  \]
  gives the special triple total sum $(a-b)+(b-c)+(c-a) = 0$, and
  consumes the three opposite pairs $[b-a],[c-b],[a-c]$. Both the
  remaining unary vertices and the remaining child triples are now even
  in number.
\end{itemize}

\medskip\noindent\textbf{Unary transpositions, six-vertex steps, and links.}
We use four elementary operations on unary vertices, each preserving the
sum-permutation property:
\begin{enumerate}
  \item \emph{Unary transposition.} Given two unary vertices with
  incoming labels $a,b \in \Z_n \setminus \{0\}$ ($[a] \ne [b]$),
  assigning outgoing labels $b - a$ and $a - b$ swaps their vertex sums
  ($a + (b-a) = b$ and $b + (a-b) = a$) and consumes the single opposite
  pair $[b - a]$ (Figure~\hyperlink{gp:fig:building-blocks}{1}(a)).
  \item \emph{Six-vertex step ($A \to B$).} On a chain of $6$ unary
  vertices with incoming edge label $A$ and $6$ subsequent edges ending
  in label $B$ ($[A] \ne [B]$ nonzero), set $a = (B - A)/2$ and
  $b = (B + A)/2$ in $\Z_n$, and assign the edge sequence
  \begin{equation}\label{eq:six-step}
    A \;\longrightarrow\; a,\; -B,\; b,\; -a,\; -b,\; B.
  \end{equation}
  The six incoming labels of these unary vertices are
  $(A,\allowbreak a,\allowbreak -B,\allowbreak b,\allowbreak
  -a,\allowbreak -b)$, and their six vertex sums are
  $(b,\allowbreak -b,\allowbreak -a,\allowbreak A,\allowbreak
  -B,\allowbreak a)$, an exact permutation of their incoming
  labels. The six assigned edges consume precisely the three opposite
  pairs $[a], [b], [B]$ (Figure~\hyperlink{gp:fig:building-blocks}{1}(c)).
  \item \emph{Twelve-vertex link ($A \to H \to B$).} Concatenating two
  six-vertex steps $A \to H$ and $H \to B$ via a free residue $H$ fills
  a chain of $12$ unary vertices from prescribed incoming label $A$ to
  prescribed outgoing label $B$, permuting its $12$ incoming labels and
  consuming $[B]$ together with the $5$ \emph{private} opposite pairs
  \begin{equation}\label{eq:link12}
    [H],\quad [(H+A)/2],\quad [(H-A)/2],\quad
    [(H+B)/2],\quad [(H-B)/2].
  \end{equation}
  When $[A] \ne [B]$ are nonzero, doubling the five expressions yields
  $2H, H \pm A, H \pm B$; each linear comparison against zero or another
  expression has nonzero coefficient of magnitude at most $4$ in $H$, so
  fewer than $100$ values of $H \in \Z_n$ fail internal distinctness or
  boundary avoidance, and each further forbidden opposite pair excludes
  at most $10$ values of $H$.
  \item \emph{Twenty-four-vertex link ($P \to H_1 \to H_2 \to H_3 \to Q$).}
  Concatenating four six-vertex steps fills $24$ unary vertices from $P$
  to $Q$, consuming $[Q]$ together with $11$ private opposite pairs
  (doubled representatives $2H_1, 2H_2, 2H_3, H_1 \pm P, H_2 \pm H_1,
  H_3 \pm H_2, H_3 \pm Q$).
\end{enumerate}

A \emph{valid segment} of $t$ unary vertices with incoming label $P$ and
outgoing label $Q$ is an assignment of its $t$ outgoing edges (ending in
$Q$) whose $t$ vertex sums permute its $t$ incoming labels (all edges
except $Q$). Valid segments concatenate seamlessly: if a valid segment
ends in $Q$, inserting another valid segment from $Q$ to $Q'$ below it
merely changes the incoming label of the downstream non-unary vertex
from $Q$ to $Q'$ (which preserves $h = g$ at that non-unary vertex) while
permuting the sums of all inserted unary vertices.

\begin{figure}[tb]
\hypertarget{gp:fig:building-blocks}{}%
\centering
\begin{tikzpicture}[
  vtx/.style={circle,draw=black,fill=black,inner sep=1.4pt},
  edg/.style={-{Stealth[length=4pt]},line width=0.7pt},
  lbl/.style={font=\footnotesize}
]
  \begin{scope}[shift={(0,0)}]
    \node[vtx] (u1) at (0, 0.2) {};
    \node[vtx] (u2) at (1.5, 0.2) {};
    \draw[edg] (0, 1.05) -- (u1) node[midway,left=1pt,lbl] {$a$};
    \draw[edg] (u1) -- (0,-0.65) node[midway,left=1pt,lbl] {$b{-}a$};
    \draw[edg] (1.5, 1.05) -- (u2) node[midway,right=1pt,lbl] {$b$};
    \draw[edg] (u2) -- (1.5,-0.65) node[midway,right=1pt,lbl] {$a{-}b$};
    \node[lbl] at (0.75, -1.05) {(a) Transposition};
  \end{scope}

  \begin{scope}[shift={(3.25,0)}]
    \node[vtx] (m1) at (0.0, 0.25) {};
    \node[vtx] (m2) at (0.95, 0.25) {};
    \node[vtx] (m3) at (1.90, 0.25) {};
    \draw[edg] (0.0, 1.0) -- (m1) node[midway,left=0pt,lbl] {$a$};
    \draw[edg] (m1) -- (0.0,-0.48) node[below=-1pt,lbl] {$b{-}a$};
    \draw[edg] (0.95, 1.0) -- (m2) node[midway,left=0pt,lbl] {$b$};
    \draw[edg] (m2) -- (0.95,-0.48) node[below=-1pt,lbl] {$c{-}b$};
    \draw[edg] (1.90, 1.0) -- (m3) node[midway,left=0pt,lbl] {$c$};
    \draw[edg] (m3) -- (1.90,-0.48) node[below=-1pt,lbl] {$a{-}c$};

    \node[vtx] (sp) at (3.45, 0.85) {};
    \draw[edg] (sp) -- (2.80, -0.05) node[below=-1pt,lbl] {$a{-}b$};
    \draw[edg] (sp) -- (3.45, -0.05) node[below=-1pt,lbl] {$b{-}c$};
    \draw[edg] (sp) -- (4.10, -0.05) node[below=-1pt,lbl] {$c{-}a$};
    \node[lbl,above=1pt of sp] {special triple};
    \node[lbl] at (2.05, -1.05) {(b) Three-marker parity cycle};
  \end{scope}

  \begin{scope}[shift={(0.3,-2.35)}]
    \node[lbl] at (-0.15, 0.25) {$A$};
    \foreach \i/\lab in {1/{a},2/{-B},3/{b},4/{-a},5/{-b},6/{B}} {
      \node[vtx] (s\i) at (\i*1.35 - 0.8, 0.25) {};
    }
    \draw[edg] (0.05, 0.25) -- (s1);
    \draw[edg] (s1) -- (s2) node[midway,above=1pt,lbl] {$a$};
    \draw[edg] (s2) -- (s3) node[midway,above=1pt,lbl] {$-B$};
    \draw[edg] (s3) -- (s4) node[midway,above=1pt,lbl] {$b$};
    \draw[edg] (s4) -- (s5) node[midway,above=1pt,lbl] {$-a$};
    \draw[edg] (s5) -- (s6) node[midway,above=1pt,lbl] {$-b$};
    \draw[edg] (s6) -- (8.35, 0.25) node[midway,above=1pt,lbl] {$B$};
    \node[lbl] at (4.15, -0.30) {(c) Six-vertex step $A \to B$ with $a=(B-A)/2$, $b=(B+A)/2$};
  \end{scope}
\end{tikzpicture}
\caption{\raggedright Local unary building blocks in $\Z_n$: (a)~a
transposition swaps the sums $a$ and $b$ at cost $[b-a]$; (b)~for odd
unary count, three markers absorb a special zero-sum triple by cycling
$a \to b \to c \to a$; (c)~the six-vertex step transitions from $A$ to
$B$ while permuting all six vertex sums and consuming
$[a],[b],[B]$.}\label{fig:building-blocks}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:building-blocks}{}\fi

\section{Probabilistic matching and absorption tools}\label{sec:prob}

We collect the three probabilistic tools used throughout the proof. The
first is a weighted hypergraph matching lemma in the
spirit of Pippenger and Spencer~\citep{PS89}: by adding independent
single-vertex deletion marks to equalise every vertex's survival
probability across rounds, we avoid both degree-error accumulation and
post hoc pruning.

\begin{lemma}[Equalised-deletion hypergraph matching]\label{lem:nibble}
Let $0 < \eta \le 10^{-12}$, $1 \le h \le \eta^{-1}$, and
$n \ge \eta^{-(2h+100)}$. Let $\cH$ be a finite $h$-uniform weighted
multihypergraph on at most $n$ vertices with nonnegative edge weights
$w_e$ such that every vertex $v$ has weighted degree
$d_v \in [1 - \eta^2, 1 + \eta^2]$ and every pair of distinct vertices
$u, v$ has weighted codegree $d(u,v) \le n^{-9/10}$. Then $\cH$ contains
a matching missing at most $\eta n$ vertices.
\end{lemma}

\begin{proof}
The case $h = 1$ is immediate. Assume $h \ge 2$ and set
\begin{gather*}
  D = 1 + 2\eta^2,\qquad
  L = \log(1/\eta),\qquad
  \alpha = \eta^3,\\
  s = \lceil \log(10/\eta)/\alpha \rceil,\qquad
  q = e^{-\alpha D(h-1)},
\end{gather*}
together with $\tau = \eta^7$ and $c = n^{-3/10}$. Since
$\eta \le 10^{-12}$ and $h \le \eta^{-1}$, we have $q > 1/2$,
$s \le \eta^{-4}$, and $s\alpha D \le 1.2 L$.

We construct a matching over $s$ rounds, maintaining at round
$i \in \{0,\dots,s\}$ that every surviving vertex has weighted degree in
$[1 - (\eta^2 + 4i\tau), 1 + (\eta^2 + 4i\tau)] \subseteq [1 - 2\eta^2,
D]$ (as $4s\tau \le 4\eta^3 < \eta^2$). After each round we rescale all
surviving edge weights by $1/q$. Across all $s$ rounds, every pair
codegree remains at most
\[
  n^{-9/10} q^{-s}
  \le n^{-9/10} e^{1.2 L h}
  = n^{-9/10} \eta^{-1.2 h}
  \le n^{-3/10} = c,
\]
using $n \ge \eta^{-(2h+100)}$.

In a single round, with current vertex count $N_i$, edge weights $w_e$,
and degrees $d_v \in [1 - 2\eta^2, D]$, mark each hyperedge $e$
independently with probability $1 - e^{-\alpha w_e}$, and independently
mark each single vertex $v$ with probability $1 - e^{-\alpha(D - d_v)}$.
Delete every vertex belonging to any marked edge or carrying a
single-vertex mark. Add to the matching every marked edge that intersects
no \emph{other} marked edge (a single-vertex mark on a vertex of such an
edge does not conflict with retaining that edge). The edges kept
across all rounds form a matching.

A vertex set $A$ survives the round if and only if no hyperedge meeting
$A$ and no vertex in $A$ is marked, which occurs with probability
$e^{-\alpha W(A)}$, where
\begin{gather*}
  W(A) = \sum_{e : e \cap A \ne \emptyset} w_e + \sum_{v \in A} (D - d_v),\\
  D|A| - \binom{|A|}{2} c \le W(A) \le D|A|.
\end{gather*}
In particular, every single vertex survives with probability
\emph{exactly} $e^{-\alpha D}$. Let $S$ be the number of surviving
vertices, $Z$ the number of unordered intersecting pairs of marked edges,
and $F$ the number of single-vertex marks. Since $e^{-x}$ is
$1$-Lipschitz on $x \ge 0$, the pair survival bound gives
$\operatorname{Cov}(\ind_{u\text{ surv}}, \ind_{v\text{ surv}}) \le
\alpha c$, whence
\begin{align*}
  \E S &= e^{-\alpha D} N_i, &
  \Var S &\le n + \alpha n^2 c,\\
  \E Z &\le \tfrac{1}{2}\alpha^2 \sum_v d_v^2 \le 2\alpha^2 n, &
  \E F &\le 4\alpha \eta^2 n.
\end{align*}

For each current vertex $v$, define
$Y_v = \sum_{e \ni v} w_e \ind_{\{e \setminus \{v\} \text{ survives}\}}$;
when $v$ survives, $Y_v$ is its new unscaled degree. Applying the
survival bound to $A = e \setminus \{v\}$ (of size $h - 1$) yields
$0 \le \E Y_v - q d_v \le 2 q \alpha \binom{h-1}{2} c d_v \le 2\alpha
h^2 c < \tau$ (since $n \ge \eta^{-100}$ implies $c \le \eta^{30}$). Notice
that the leading term is $q d_v$ with no error inherited from the degrees
of other vertices.

To concentrate $Y_v$, fix $v$ and expose all edge and single-vertex
marks $I_1, I_2, \dots$ in any order, with probabilities $p_j$ and
associated vertex sets $A_j$. Toggling $I_j$ changes $Y_v$ by at most
$C_j = \sum_{u \in A_j \setminus \{v\}} d(v,u) \le h c$. Moreover, for
each $u \ne v$ we have $\sum_{j : u \in A_j} p_j \le \alpha d_u +
\alpha(D - d_u) = \alpha D$, so
\[
  \sum_j p_j C_j^2
  \le h c \sum_{u \ne v} d(v,u) \sum_{j : u \in A_j} p_j
  \le h c \cdot \alpha D (h - 1) d_v \le 4 h^2 c.
\]
The martingale increment upon exposing $I_j$ has the form
$(I_j - p_j) \Delta_j$ with $|\Delta_j| \le C_j$. For any $\lambda$ with
$|\lambda| \le 1/(hc)$, using $e^x \le 1 + x + x^2$ for $|x| \le 1$, its
conditional moment generating function is at most
$\exp(\lambda^2 p_j C_j^2)$. Taking $\lambda = \pm \tau / (8 h^2 c)$
(which satisfies $|\lambda| hc = \tau/(8h) \le 1$) yields
\[
  \Pr\{|Y_v - \E Y_v| > \tau\}
  \le 2 e^{-\tau^2 / (16 h^2 c)}
  \le 2 e^{-n^{0.14}/16},
\]
because $h \le \eta^{-1}$ and $\eta \ge n^{-1/100}$. Since
$n \ge 10^{1200}$, a union bound over all $v$ shows that $|Y_v - \E Y_v|
\le \tau$ holds simultaneously with probability greater than $9/10$.
By Chebyshev's and Markov's inequalities, the events
$S \le e^{-\alpha D} N_i + n^{9/10}$, $Z \le 16\alpha^2 n$, and
$F \le 32\alpha \eta^2 n$ fail with probabilities at most
$n^{-4/5} + \alpha n^{-1/10}$, $1/8$, and $1/8$, respectively. Hence
there exists a round choice satisfying all four bounds; after rescaling
by $1/q$, every surviving vertex degree changes by at most
$(|\E Y_v - q d_v| + \tau)/q < 2\tau/q \le 4\tau$, maintaining the
induction.

After $s$ rounds, the number of final surviving vertices is at most
$e^{-s\alpha D} n + s n^{9/10} \le (\eta/10 + \eta^6) n$. Vertices
deleted without entering the matching cost at most $2h Z + F$ per round,
summing over $s$ rounds to at most
$32 s\alpha (h\alpha + \eta^2) n \le 80 \eta^2 L n$. Since
$\eta/10 + \eta^6 + 80\eta^2 \log(1/\eta) < \eta$, at most $\eta n$
vertices remain uncovered.
\end{proof}

Our second tool is an elementary bounded-degree bipartite absorber
template, valid for every positive integer $r$.

\begin{lemma}[Bounded-degree bipartite Hall absorber]\label{lem:hall}
For every integer $r \ge 1$, there exists a bipartite graph $G_r$ with
left part $L$ of size $3r$ and right part $X \sqcup Y$ with
$|X| = |Y| = 2r$ such that every vertex in $L$ has degree at most $40$
and, for every subset $S \subseteq X$ of size $r$, $G_r$ contains a
perfect matching between $L$ and $S \sqcup Y$.
\end{lemma}

\begin{proof}
Partition $L = L_1 \sqcup L_2 \sqcup L_3$ and
$X = X_1 \sqcup X_2$, $Y = Y_1 \sqcup Y_2$ into parts of size $r$.
Between each $L_i$ ($i \in \{1,2,3\}$) and each of the four right parts
$X_1, X_2, Y_1, Y_2$, take the union of $10$ independent uniform perfect
matchings. Every vertex of $L$ has degree at most $40$.

By Hall's marriage theorem, the desired matching exists for every
$r$-subset $S \subseteq X$ provided that: (a)~every subset $A \subseteq
L$ of size $1 \le j \le r$ has at least $j$ neighbours in $Y$, and
(b)~every subset $A \subseteq L$ of size $3r - u_0$ ($1 \le u_0 \le
2r - 1$) fails to have at least $u_0$ vertices in $X \sqcup Y$ whose
neighbourhood lies entirely in $L \setminus A$. (Every right vertex has
neighbours in $L$, so $A = L$ always succeeds.)

For (a), fix $A \subseteq L$ of size $j \le r$ (with $a_i = |A \cap
L_i|$) and $B \subseteq Y$ of size $j$ (with $b_t = |B \cap Y_t|$). The
probability that $N(A) \cap Y \subseteq B$ is at most
\[
  \prod_{i=1}^3 \left(\frac{b_1}{r}\right)^{10 a_i}
                \left(\frac{b_2}{r}\right)^{10 a_i}
  = \left(\frac{b_1 b_2}{r^2}\right)^{10 j}
  \le \left(\frac{j}{2r}\right)^{20 j}
\]
by AM--GM. Summing over all choices of $A, B$ gives failure probability
at most
\[
  \sum_{j=1}^r \binom{3r}{j}\binom{2r}{j}\left(\frac{j}{2r}\right)^{20 j}
  \le \sum_{j=1}^r \left(6 e^2 2^{-20} \left(\frac{j}{r}\right)^{18}\right)^j
  < \frac{1}{100}.
\]
For (b), fix $D = L \setminus A$ of size $u_0 \in \{1,\dots,2r-1\}$
(with $d_i = |D \cap L_i|$) and $C \subseteq X \sqcup Y$ of size $u_0$
(with $c_t$ vertices in the $t$-th right part). The probability that
$N(C) \subseteq D$ is at most
\[
  \prod_{t=1}^4 \prod_{i=1}^3 \left(\frac{d_i}{r}\right)^{10 c_t}
  = \left(\frac{d_1 d_2 d_3}{r^3}\right)^{10 u_0}
  \le \left(\frac{u_0}{3r}\right)^{30 u_0}.
\]
Summing over all choices of $D, C$ gives failure probability at most
\[
  \sum_{u_0=1}^{2r-1} \binom{3r}{u_0}\binom{4r}{u_0}
    \left(\frac{u_0}{3r}\right)^{30 u_0}
  \le \sum_{u_0=1}^{2r-1}
    \left(\frac{4 e^2}{3} \left(\frac{u_0}{3r}\right)^{28}\right)^{u_0}
  < \frac{1}{100},
\]
since $u_0 / (3r) < 2/3$. Thus a graph with the required property exists.
\end{proof}

Our third tool is the standard concentration inequality for uniform
permutations (possibly accompanied by independent fair signs), proved by
exposing one coordinate at a time and coupling alternative values via a
single transposition.

\begin{lemma}[Permutation concentration]\label{lem:perm-conc}
Let $\pi$ be a uniformly random permutation of a finite set of size $N$
(optionally paired with $N$ independent uniform signs in $\{-1,+1\}$),
and let $f(\pi)$ be a real-valued function such that applying any single
transposition to $\pi$ (or flipping one sign) changes $f$ by at most
$L$. Then for every $t > 0$,
\[
  \Pr\{ |f(\pi) - \E f(\pi)| > t \}
  \le 2 \exp\!\left(-\frac{t^2}{2 N' L^2}\right),
\]
where $N' = N$ (or $N' = 2N$ when independent signs are included). The
same inequality holds conditionally upon fixing the images of any
subset of elements.
\end{lemma}

\begin{proof}
Expose the coordinates one by one. Conditional on the prefix, any two
possible values for the next coordinate are coupled bijectively on the
remaining suffix by a single transposition (or sign flip), bounding each
Doob martingale difference by $L$. Azuma--Hoeffding gives the tail bound.
\end{proof}

\section{The exact layer lemma}\label{sec:layers}

Let $n$ be a large odd integer and sample a uniformly random permutation
of the $K = (n-1)/2$ opposite pairs $\cI$, together with an independent
fair sign choice in $\{-1,+1\}$ for each pair in $\cI$. A \emph{part}
means a prescribed set of locations in this permutation. For a part $A$
of size $r$, its \emph{two-sign} realisation consists of both signed
residues of every pair in $A$ (size $2r$); its \emph{single-sign}
realisation picks the independently chosen fair representative of every
pair in $A$ (or simultaneously negates all of them).

\begin{theorem}[Exact Layer Lemma]\label{thm:layer}
Fix parameters $0 < \eta \ll \xi \ll \kappa \ll \tau \ll \delta \ll 1$
and let $n$ be sufficiently large and odd (sharpened parameters valid
for all odd $n \ge 10^{32} + 1$ are established in \cref{sec:explicit}
and extended across $10^{28} \le n < 10^{32}$ in
\cref{sec:explicit-28}). For any fixed list of at most $10^{12}$ requested
instances, with failure probability at most $10^{-4}$ every instance
simultaneously succeeds:
\begin{enumerate}
  \item \textup{(Form~1: tripartite zero-sum triples.)} Given three
  disjoint parts $A_1, A_2, A_3 \subset \cI$ of equal size $r$ with
  density $\alpha = 2r/n \ge \delta/2$, there is a partition of
  $A_1 \sqcup A_2 \sqcup A_3$ into $r$ triples $(a_1,a_2,a_3) \in
  A_1 \times A_2 \times A_3$ such that each triple can be oriented to
  sum to $0 \pmod n$.
  \item \textup{(Form~2: signed-difference pairings.)} Given a signed
  pool $T^0$ of size $2r$ (either the two-sign realisation of $r$ pairs
  or the single-sign realisation of $2r$ pairs) and a disjoint resource
  part $W^0 \subset \cI$ of size $r$ with $\alpha = 2r/n \ge \delta/2$,
  there is a partition of $T^0$ into $r$ unordered pairs $\{a,b\}$
  (with $[a] \ne [b]$) whose differences $[b-a]$ bijectively exhaust
  $W^0$.
  \item \textup{(Form~2 reserve version.)} Suppose $\alpha \ge 10^{-32}$
  and $\big||W^0| - r\big| \le \lambda n$ (with
  $10^9 \xi + 10\lambda < \kappa$), and
  prescribe subparts $X_T \subset T^0$ and $X_W \subset W^0$ of sizes
  $4s$ and $2s$ respectively ($s = \lfloor \xi n \rfloor$, using whole
  opposite pairs in two-sign mode). Then simultaneously for \emph{every}
  (possibly permutation-dependent) deletion of at most $\lambda n$
  positions and resources outside $X_T \cup X_W$ and \emph{every}
  adjoining of at most $\lambda n$ outlier pairs $O \subset \cI \setminus
  W^0$ disjoint from the opposite pairs of the surviving positions, if
  the resulting numbers of positions and resources stand in exact ratio
  $2:1$, then the surviving positions admit a pairing whose differences
  exhaust the surviving resources together with $O$.
\end{enumerate}
\end{theorem}

The proof of \cref{thm:layer} illustrates the absorption pattern used
throughout the paper: local switches allow exact degree equalisation and
feed a bounded-degree Hall absorber, while \cref{lem:nibble} covers all
but a small remainder that is absorbed into flexible subparts.

\begin{proof}
Consider the underlying $3$-uniform hypergraphs:
\begin{itemize}
  \item In Form~1, the vertices are $A_1 \sqcup A_2 \sqcup A_3$, and an
  edge is a triple $(a_1,a_2,a_3) \in A_1 \times A_2 \times A_3$ of
  distinct opposite pairs admitting signs summing to $0 \pmod n$.
  \item In Form~2, the vertices are the signed labels $T^0$ (called
  \emph{positions}) together with the opposite pairs $W^0$ (called
  \emph{resources}), and an edge is a triple $\{a,b,[b-a]\}$ where
  $a,b \in T^0$ have $[a],[b],[b-a]$ nonzero and pairwise distinct.
\end{itemize}
In both forms, fixing any two vertices determines the third in at most
$2$ ways, so pair codegrees are at most $2$. Fixing one vertex leaves
$n \pm 20$ valid edges before random membership: in Form~1, orient the
fixed vertex as $x$, pick any signed representative $y$ for a second
part, and take $[-x-y]$ in the third (counting each triple once since
$2x,2y \ne 0$); in Form~2, fixing $a$ leaves $b$ free, and fixing a
resource $[x]$ with a fixed representative $x$ leaves $a$ free via
$\{a, a+x\}$.

\medskip\noindent\textbf{Two elementary switches.}
Both forms use two small switches illustrated in Figure~\hyperlink{gp:fig:switches}{2}:
\begin{itemize}
  \item \emph{Position switch (Form~2).} Given signed positions $a,b$
  with $[a] \ne [b]$ nonzero, put $c = (b-a)/2$. For a free residue
  $x \in \Z_n$, put $y = c - x$ and consider the five-vertex path
  \[
    a,\qquad a+x,\qquad a+2x,\qquad b-y,\qquad b,
  \]
  whose successive differences are $x, x, y, y$ (since
  $b - y = a + 2x + y$). The two alternating
  pairings use the exact same $3$ private positions and $2$ private
  resources $[x],[y]$, exchanging $a \leftrightarrow b$. Requiring all
  $7$ opposite pairs to be nonzero and distinct excludes fewer than
  $200$ values of $x$ (the four slope-one representatives up to sign
  have distinct offsets $0,-c,a,(a+b)/2$), and each additional forbidden
  opposite pair excludes at most $10$ values of $x$. Over \emph{all}
  ordered pairs $(a,b)$ and choices of $x$, any fixed edge of the
  hypergraph occurs at most $16n$ times: specifying its location and
  direction on the path (at most $8$ ways) fixes $(a,x)$ or $(b,y)$,
  leaving one free residue.
  \item \emph{Resource switch (Forms~1 and~2).} Given distinct nonzero
  opposite pairs $[x],[y]$ with fixed representatives $x,y$, set
  $c = (y-x)/2$. For free residues $z, w \in \Z_n$, consider the six
  residues
  \[
    w + (0,\; x,\; x+z,\; x+c,\; -c,\; z-c),
  \]
  whose cyclic differences are $(x, z, c-z, -y, z, c-z)$. In Form~2,
  these six residues are private positions and $[z],[c-z]$ are private
  resources; the two alternating matchings around the $6$-cycle swap
  $[x] \leftrightarrow [y]$. In Form~1, placing the six residues
  alternately in $A_2$ and $A_3$ and the differences in $A_1$ yields two
  alternating triples-matchings swapping $[x] \leftrightarrow [y]$ in
  $A_1$ (and symmetrically in $A_2, A_3$). Requiring all $10$ opposite
  pairs to be nonzero and distinct leaves at least $n^2 - 500n$ valid
  pairs $(z,w)$, and each additional forbidden opposite pair excludes at
  most $20n$ pairs $(z,w)$. Over all pairs $([x],[y])$ and choices of
  $(z,w)$, any fixed hypergraph edge occurs at most $24n^2$ times in
  Form~2 (and at most $500n^2$ times in Form~1, accounting for the three
  choices of terminal part and sign conventions): choosing the cyclic
  position, direction, and signs fixes one of $x, z, c-z, -x-2c$,
  leaving at most $n^2$ triples $(x,c,z)$ and fixing $w$ uniquely.
\end{itemize}

\begin{figure}[tb]
\hypertarget{gp:fig:switches}{}%
\centering
\begin{tikzpicture}[
  posv/.style={circle,draw=black,fill=black,inner sep=1.5pt},
  edgA/.style={line width=1.1pt},
  edgB/.style={line width=0.8pt,dashed},
  lbl/.style={font=\footnotesize}
]
  \begin{scope}[shift={(0,0)}]
    \node[posv] (p0) at (0.0, 0.0) {};
    \node[posv] (p1) at (1.1, 0.0) {};
    \node[posv] (p2) at (2.2, 0.0) {};
    \node[posv] (p3) at (3.3, 0.0) {};
    \node[posv] (p4) at (4.4, 0.0) {};
    \draw[edgA] (p0)--(p1) node[midway,above=1pt,lbl] {$x$};
    \draw[edgB] (p1)--(p2) node[midway,above=1pt,lbl] {$x$};
    \draw[edgA] (p2)--(p3) node[midway,above=1pt,lbl] {$y$};
    \draw[edgB] (p3)--(p4) node[midway,above=1pt,lbl] {$y$};
    \node[lbl,below=2pt of p0] {$a$};
    \node[lbl,below=2pt of p1] {$a{+}x$};
    \node[lbl,below=2pt of p2] {$a{+}2x$};
    \node[lbl,below=2pt of p3] {$b{-}y$};
    \node[lbl,below=2pt of p4] {$b$};
    \node[lbl] at (2.2, -1.05) {(a) Position switch ($a \leftrightarrow b$)};
  \end{scope}

  \begin{scope}[shift={(7.7,0.15)}]
    \foreach \i/\ang/\t in {
      0/150/{w},
      1/90/{w{+}x},
      2/30/{w{+}x{+}z},
      3/-30/{w{+}x{+}c},
      4/-90/{w{-}c},
      5/-150/{w{+}z{-}c}} {
      \node[posv] (c\i) at (\ang:1.05cm) {};
    }
    \node[lbl,left=2pt of c0] {$w$};
    \node[lbl,above=1pt of c1] {$w{+}x$};
    \node[lbl,right=2pt of c2] {$w{+}x{+}z$};
    \node[lbl,right=2pt of c3] {$w{+}x{+}c$};
    \node[lbl,below=1pt of c4] {$w{-}c$};
    \node[lbl,left=2pt of c5] {$w{+}z{-}c$};

    \draw[edgA] (c0)--(c1) node[midway,above left=-2pt,lbl] {$x$};
    \draw[edgB] (c1)--(c2) node[midway,above right=-2pt,lbl] {$z$};
    \draw[edgA] (c2)--(c3) node[midway,right=1pt,lbl] {$c{-}z$};
    \draw[edgB] (c3)--(c4) node[midway,below right=-2pt,lbl] {$-y$};
    \draw[edgA] (c4)--(c5) node[midway,below left=-2pt,lbl] {$z$};
    \draw[edgB] (c5)--(c0) node[midway,left=1pt,lbl] {$c{-}z$};
    \node[lbl] at (0.0, -1.75) {(b) Resource switch ($[x] \leftrightarrow [y]$)};
  \end{scope}
\end{tikzpicture}
\caption{\raggedright Alternating switches in the Exact Layer Lemma
(solid vs.~dashed matchings): (a)~the $4$-edge position switch exchanges
signed positions $a$ and $b$ at fixed private cost $[x],[y]$
($x+y = (b-a)/2$); (b)~the $6$-cycle resource switch exchanges $[x]$ and
$[y]$ using six private positions and private resources $[z],[c-z]$
($c = (y-x)/2$).}\label{fig:switches}
\end{figure}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:switches}{}\fi

\medskip\noindent\textbf{Simultaneous sampling and preliminary subpart matching.}
For each instance, designate flexible subparts $X_i \subset A_i$ of size
$2s$ ($s = \lfloor \xi n \rfloor$) in Form~1, or $X_T \subset T^0$
(size $4s$) and $X_W \subset W^0$ (size $2s$) in Form~2, with subpart
density $p = 4s/n \ge \xi$. Since all private entries of each edge or
switch lie on distinct opposite pairs, sampling at most $8$ locations
without replacement matches the product of part densities up to
$O(1/n)$ (with independent factors of $1/2$ for single-sign labels).
Exposing the permutation and signs via \cref{lem:perm-conc} (each
transposition or sign flip changes any normalised count by at most
$100/n$), with deviation $n^{-1/4}$ across fewer than $n^5$ tests, gives
simultaneously with failure probability below $10^{-4}$:
\begin{itemize}
  \item for every test vertex $v$ (even outside its part), its degree
  with the other two entries inside the full parts is
  $(\alpha^2 \pm \tau/10) n$, and into the flexible subparts is
  $(p^2 \pm n^{-1/6}) n$;
  \item for every eligible terminal pair (distinct opposite pairs), at
  least $\alpha^5 n/2$ position switches and at least $\alpha^8 n^2/2$
  resource switches have all private entries inside the full parts.
\end{itemize}
Scaling the induced hypergraph on the flexible subparts by $p^2 n$,
\cref{lem:nibble} yields a preliminary matching on the subparts missing
at most $\eta n$ vertices, which is set aside for the final step.

\medskip\noindent\textbf{Hall absorber options, exact reweighting, and completion.}
In the reserve version of Form~2, fix any permitted adversarial
deletions and outlier set $O$ ($|O| \le \lambda n$). First cover every
outlier in $O$ greedily by a fresh triple using two positions in
$T^0 \setminus X_T$; the remaining pools are now in exact $2:1$ balance.

In both forms, set aside disjoint reserve subsets $Y_i \subset A_i
\setminus X_i$ of size $2s$ (Form~1), or $Y_T \subset T^0 \setminus X_T$
(size $4s$) and $Y_W \subset W^0 \setminus X_W$ (size $2s$) (Form~2).
Apply \cref{lem:hall} to each part (with $3s$ left vertices for each
size-$2s$ part, and $6s$ left vertices for the size-$4s$ position part),
and group the left vertices into $3s$ \emph{cells}, each containing one
vertex from each part in Form~1 (or two position vertices and one
resource vertex in Form~2). Each cell has at most $40^3$ combinations of
distinct right neighbours (called \emph{options}), giving at most
$3s \cdot 40^3$ options altogether.

For each option, reserve greedily from the remaining pools a fresh
\emph{anchor triple} together with three switches connecting the three
anchor vertices to the three designated right targets of that option
(ensuring each switch has distinct opposite-pair ends, and keeping all
anchors and private switch entries pairwise disjoint across options and
disjoint from all right sets $X,Y$). An \emph{idle} option uses the
anchor phases of its three switches (consuming $9$ triples in Form~1, or
$7$ in Form~2); an \emph{active} option switches to the target phases
and adds the freed anchor triple, consuming the exact same private and
anchor vertices plus its three right targets. Since the total number of
vertices reserved or deleted is at most $10^9 \xi n + 10\lambda n <
\kappa n \ll \alpha^8 n$, all greedy selections succeed and every
surviving eligible terminal pair retains at least a quarter of its
initial switch count ($\ge \alpha^5 n/4$ or $\alpha^8 n^2/4$).

On the balanced remainder (each part of size $L_0 \in \{L, 2L\}$ with
$L \ge \alpha n/3$), every vertex has degree $D_v = \alpha^2 n \pm \tau
n$ (since each deleted vertex removes at most $2$ edges per surviving
vertex). By balance, all parts share the same mean degree $\bar{D}$. On
each part separately, prescribe a signed weight transfer
$(D_j - D_i)/L_0$ from $j$ to $i$ for every unordered pair $\{i,j\}$
(routing opposite position pairs $\{a,-a\}$ in Form~2 equally through
all $L_0 - 2$ other positions in two hops). Every eligible pair receives
total absolute load at most $30\tau/\alpha$. Dividing this load equally
across the surviving switches for that pair, adding weight to one phase
and subtracting from the other, leaves all private degrees unchanged and
shifts every vertex degree to $\bar{D}$. By the per-edge multiplicity
bounds ($16n$, $24n^2$, $500n^2$), the total weight change on any single
hypergraph edge is at most
\[
  \frac{30\tau}{\alpha} \cdot \frac{500 n^2}{\alpha^8 n^2 / 4}
  \le 10^5 \tau \alpha^{-9} < \frac{1}{2},
\]
so all edge weights stay in $(1/2, 3/2)$. Dividing by $\bar{D} \ge
\alpha^2 n / 2$ yields weighted degrees identically equal to $1$ and
codegrees at most $6/(\alpha^2 n) \le n^{-9/10}$.

Applying \cref{lem:nibble} covers all but $t \le \eta n$ triples of
vertices in the remainder. Cover each remaining vertex individually by a
fresh triple whose other two vertices lie in the flexible subparts $X$
(available since $\eta \ll \xi^2$); this spends $2t$ vertices from each
$X_i$ (or $4t$ from $X_T$ and $2t$ from $X_W$). From the preliminary
subpart matching (which retains at least $2s - \eta n - 6t > s$ intact
triples), keep exactly $s - 2t$ intact triples. Exactly half of each
flexible subpart $X$ now remains uncovered. Finally, the Hall matchings
of \cref{lem:hall} pair those remaining halves together with all of $Y$
onto the $3s$ cells; activating the selected option in each cell and
leaving all other options idle produces an exact matching.
\end{proof}

\section{Fixed-end twenty-four-vertex links}\label{sec:links}

When a unary chain is shortened modulo $24$, the removed portion splits
into directed runs of $24$-vertex segments. We fill all ordinary
$24$-vertex links simultaneously using a $12$-uniform near-matching and
a small repair pool, so that the choice of links does not depend on how
the regular layer matchings order their outputs.

\begin{proposition}[Fixed-end $24$-vertex link allocation]\label{prop:links}
Let $0 < \gamma \ll \mu \ll 1$ and $n$ be sufficiently large and odd
(explicit parameters in \cref{sec:explicit}). Suppose $m$ fixed-end
$24$-vertex link positions are grouped into directed runs before
sampling, where:
\begin{itemize}
  \item each link position $j \in \{1,\dots,m\}$ has a prescribed
  terminal anchor $Q_j$ read (with a fixed fair representative) from an
  allocated anchor part of size $m$ in the uniform permutation of $\cI$;
  \item each initial label $P_j$ is either the preceding anchor $Q_{j-1}$
  in its run, or an element of a prescribed multiset of starting labels
  consisting of (a)~both signs of every pair in certain regular
  final-level parts disjoint from $V$ and $D$, and (b)~certain fixed
  anchors from rare runs, such that no opposite pair appears more than
  twice as a boundary label across all $m$ positions;
  \item disjoint parts $V$ (of size $11m$) and $D$ (a repair part of
  size $\lfloor \mu n / 4 \rfloor$) are allocated in the same uniform
  permutation of $\cI$, disjoint from all boundary locations.
\end{itemize}
Then, with failure probability at most $10^{-5}$, all $m$ link positions
can be filled simultaneously as valid $24$-vertex links whose private
pairs are pairwise disjoint and lie in $V \cup D$. (Thus every anchor
$[Q_j]$ is consumed once, and the total number of unspent pairs left in
$V \cup D$ equals $|D|$.)
\end{proposition}

\begin{proof}
A $24$-vertex link from $P$ to $Q$ ($[P] \ne [Q]$ nonzero) concatenates
four six-vertex steps $P \to H_1 \to H_2 \to H_3 \to Q$ with three
independent parameters $H_1, H_2, H_3 \in \Z_n$. Its $11$ private
opposite pairs have doubled representatives
\begin{equation}\label{eq:link24}
  2H_1,\; 2H_2,\; 2H_3,\; H_1 \pm P,\; H_2 \pm H_1,\;
  H_3 \pm H_2,\; H_3 \pm Q.
\end{equation}
We require these $11$ pairs to be nonzero, pairwise distinct, and inside
the target resource pool ($V$ or $D$). Notice that every row in
\eqref{eq:link24} has primitive free part (up to powers of $2$), and the
only groups of rows with parallel free parts over $\Q$ are the two end
triples $(2H_1, H_1 + P, H_1 - P)$ and $(2H_3, H_3 + Q, H_3 - Q)$.

An invalidity equation $t = 0$ is either a single row or the sum or
difference of two distinct rows, giving $11^2 = 121$ tests. Two tests
have vanishing free part ($\pm 2P$ and $\pm 2Q$, which cannot vanish).
For any row $s$ in \eqref{eq:link24} and any invalidity test $t$ whose
free part is parallel to that of $s$ (say $h r$ and $g r$ for a
primitive integer vector $r$), conditioning $s = 2i$ ($i \ne 0$) forces
$2 g i + (h t_{\mathrm{ext}} - g s_{\mathrm{ext}}) \cdot (P,Q) = 0$.
Direct inspection of the $121$ linear rows shows that at most one of
$P, Q$ appears, and the odd parts of the absolute coefficients of $i$
and the external boundary take only the pairs $(1,0)$, $(1,1)$, and
$(3,1)$ (occurring $33$, $36$, and $12$ times, respectively). In
particular, the $(1,0)$ case cannot occur since $i \ne 0$, and every
other parallel failure fixes one of $P$ or $Q$ uniquely. Meanwhile, any
test $t$ whose free part is not parallel to $s$ has a nonzero $2 \times
2$ minor of magnitude at most $6$ (certainly $\le 16$) on two free
coordinates, giving at most $256 n$ solutions for $(H_1,H_2,H_3)$ after
fixing $s = 2i$.

Now consider the $12$-uniform multihypergraph $\cH$ whose vertices are
the $m$ link positions together with the $11m$ resource pairs of $V$,
with one edge per valid assignment of $(H_1,H_2,H_3)$ landing in $V$.
\begin{itemize}
  \item \emph{Position degrees.} For any pool ($V$ or $D$) of density
  $p \ge \gamma/10$ and any fixed $P, Q$ outside it, the valid count is
  $(p^{11} \pm n^{-1/6}) n^3$ by \cref{lem:perm-conc} (fewer than
  $10^6/n$ fraction lost to internal invalidities; each index hits at
  most $22 n^2$ assignments).
  \item \emph{Resource degrees (when $m \ge \gamma n$).} Set
  $p = 11m / K \ge \gamma$. Fix a resource $[i] \in V$, a sign
  representative $i$, and a row $s$. Call a link position $(P,Q)$
  \emph{exceptional} for $(i,s)$ if one of the parallel invalidities
  above holds; since each boundary index occurs at most twice, at most
  $4 \cdot 121$ positions are exceptional deterministically, contributing
  at most $n^2$ choices each. For a non-exceptional position, let
  $c_s = 1$ if $s$ has no parallel companion and $c_s = 3$ if $s$ lies in
  an end triple at $R' \in \{P, Q\}$. In the end-triple case, fixing
  $s = 2i$ deterministically forces the other two labels of the triple
  to be $(i \pm R')/2$ (if $s = 2H$), or $2i \mp R', i \mp R'$ (if
  $s = H \pm R'$). Let $f_{i,s}(R') \in \{0,1\}$ indicate that these two
  forced opposite pairs are nonzero, distinct, different from $[i]$, and
  both lie in $V$ (with $f_{i,s} \equiv 1$ when $c_s = 1$). Conditioning
  on $[i]$ and these two forced pairs lying in $V$, the remaining
  $11 - c_s$ rows are all non-parallel to $s$, so \cref{lem:perm-conc}
  gives uniformly
  \[
    n^2 f_{i,s}(R') \bigl( p^{11 - c_s} \pm n^{-1/6} \bigr)
  \]
  valid assignments at that position. Averaging $f_{i,s}(R')$ over the
  fixed multiset of $m$ boundary locations for $Q$ (and for $P$) before
  realising any regular matchings, each location's boundary is uniform
  outside $[i]$ and each forced pair has density $p$, while any
  transposition affects at most $40$ terms; hence
  $\sum_{j=1}^m f_{i,s}(R'_j) = m p^2 \pm n^{5/6}$ by
  \cref{lem:perm-conc}. Summing over both signs and all $11$ rows gives
  resource degree $(22 m p^{10} \pm O(n^{5/6})) n^2 = (1 \pm O(n^{-1/6}
  \gamma^{-11})) D_0$, where $D_0 = p^{11} n^3$.
  \item \emph{Codegrees.} Position--resource codegrees are at most
  $22 n^2$. For two distinct resources, non-parallel row pairs contribute
  $O(n)$ per position ($O(n^2)$ total), while a parallel pair inside an
  end triple eliminates $H$ to fix $P$ or $Q$ uniquely, hitting at most
  $4$ positions ($O(n^2)$ total). Thus every normalised codegree is
  $O(\gamma^{-11}/n) \le n^{-9/10}$.
\end{itemize}
If $m \ge \gamma n$, normalising $\cH$ by $D_0$ and applying
\cref{lem:nibble} (with $h = 12$ and tolerance $\gamma$) yields a
matching covering all but at most $\gamma n$ link positions; if
$m < \gamma n$, we omit this matching. In either case at most
$\gamma n$ link positions remain unfilled. Since the repair pool $D$ has
density at least $\mu/4$ and $\gamma \ll \mu^{11}$, each remaining link
position has at least $(\mu/4)^{11} n^3 / 2$ valid assignments in $D$,
while previously spent indices in $D$ exclude at most $22 \cdot 11
\gamma n \cdot n^2 < (\mu/4)^{11} n^3 / 2$ choices. Filling the
remaining links greedily in $D$ completes the proposition.
\end{proof}

\section{Small degree-two counts}\label{sec:small-k}

We first dispose of trees with at most a small linear fraction of
vertices of degree $2$ by purely deterministic methods, together with an
explicit shifted-triple absorber (\cref{lem:shift-absorber}) that we
also reuse in \cref{sec:intermediate,sec:explicit}.

\begin{proposition}[Small degree-two counts]\label{prop:small-k}
Let $T$ be a tree with $k$ vertices of degree $2$.
\begin{enumerate}
  \item If $T$ has odd order $n$ and either $k \le 1$ or $n \ge 320 k$,
  then $T$ is edge-graceful.
  \item If $T$ has even order $N$, $k \ge 2$, and $N \ge 320(k+1) + 1$,
  then $T$ is antimagic.
\end{enumerate}
\end{proposition}

The one-vertex tree has the empty labelling. For $k \in \{0,1\}$
and odd $n\ge3$, rooting $T$ at a
branch vertex (or at the sole degree-$2$ vertex) produces $U = 0$ unary
vertices, so all children partition into $R$ child pairs and an even
number $2T'$ of child triples with $K = (n-1)/2 = R + 3T'$. Applying
Simpson's theorem on perfect and hooked Langford
sequences~\bothcite{Sim83} to $\{1,\dots,K\}$ with
$t = \lfloor K/3 \rfloor \ge 2 \cdot 1 - 1$ (for $K \ge 3$, while
$T' = 0$ for $K \le 2$) partitions $[1, 3t]$ or
$[1, 3t+1] \setminus \{3t\}$ into $t$ disjoint additive triples
$a + b = c$; if $3t + 1 = K + 1$, replacing $K + 1$ by
$-K \equiv K + 1 \pmod n$ turns the hooked triple into a zero-sum triple
modulo $n$ inside $[1,K]$. Taking $T'$ of these triples with both signs
and placing all remaining indices in child pairs proves
\cref{prop:small-k}(i) for $k \le 1$.

\subsection{The shifted-triple six-pair absorber}

The following elementary lemma converts excess zero-sum child triples into
free pairs whenever a dense packing of zero-sum triples is available.

\begin{lemma}[Shifted-triple six-pair absorber]\label{lem:shift-absorber}
Suppose an odd-order rooted tree $T$ has already been partially labelled
using distinct opposite pairs, leaving unfilled $R_0$ child pairs and
$2T'$ child triples (at most one per parent). At each parent
owning such a triple the assigned child subtotal is zero. There are
$R_0 + 3T'$ unspent opposite pairs in $\cI$. Suppose a designated subset
$W \subseteq \cI$ of unspent opposite pairs contains $g_0$ disjoint
zero-sum triples, leaving $h = R_0 + 3T' - 3g_0$ unspent opposite pairs
outside them. If $h \le R_0$, the labelling extends directly to all
remaining positions. Otherwise set $m_0 = \lceil (h - R_0)/6 \rceil$,
and call a tree edge \emph{eligible} if it belongs to an unfilled child
triple of its parent and enters a child owning an unfilled child triple.
Suppose that:
\begin{enumerate}
  \item there are at least $24 m_0$ eligible tree edges;
  \item $12 m_0 \le T'$ (so $g_0 > 4 m_0$);
  \item for every zero-sum triple $(d_1,d_2,d_3)$ in $\Z_n$
  on three distinct nonzero opposite pairs, the number
  of shifts $x \in \Z_n$ for which $[x], [x+d_1], [x+d_1+d_2]$ are
  distinct nonzero pairs in $W$ strictly exceeds
  $6\bigl(|W| - 3(g_0 - 4m_0)\bigr) + 36$.
\end{enumerate}
Then all remaining positions can be filled. The new labels contribute
zero to the child subtotal at each vertex except at six matched
non-root children per step, whose vertex sums become cyclic
permutations of their incoming labels in two groups of three.
\end{lemma}

\begin{proof}
If $h \le R_0$, then $T' \le g_0$; assign $T'$ of the intact triples in
opposite twins and fill the $R_0$ pairs with all remaining opposite
pairs.

Assume now $h > R_0$ (note $h \equiv R_0 \pmod 3$). The eligible edges
form a forest of maximum degree at most $4$ (each vertex has at most one
parent edge and three child edges in its triple). Repeatedly picking an
edge incident with a leaf of this forest removes at most $4$ eligible
edges per choice, yielding a matching of $6 m_0$ eligible parent--child
edges (so all $12 m_0$ incident vertices are distinct, and none of the
$6 m_0$ children is the root).

Partition the $6 m_0$ matched edges into $m_0$ groups of $6$. We process
each group in turn using $4$ intact triples from $W$. At the start of a
step, let $g \ge g_0 - 4(m_0 - 1) > 4$ intact triples remain, and fix one
zero-sum orientation for each. For every ordered pair of distinct signed
residues belonging to the same intact triple (at most $6 \cdot 5 = 30$
pairs per triple), charge the unique intact triple whose fixed
orientation contains their difference, if one exists. Since there are at
most $30 g$ charges across $g$ triples, some \emph{target} triple
$(d_1,d_2,d_3)$ receives at most $30$ charges.

Consider all shifts $x \in \Z_n$ for which $x_1 = x$, $x_2 = x + d_1$,
$x_3 = x + d_1 + d_2$ lie on distinct nonzero opposite pairs in $W$.
Discard any shift for which some $[x_i]$ lies outside the surviving
intact triples or in the target triple itself: each such index in $W$
forbids at most $6$ shifts (two signs for each of $x_1, x_2, x_3$),
costing at most $6(|W| - 3g + 3)$ shifts. Discard also any shift for
which two of $x_1, x_2, x_3$ lie in the same surviving intact triple:
taking the cyclically ordered pair gives a difference equal to one of
$d_1, d_2, d_3$, which was charged to the target triple and uniquely
determines $x$, costing at most $30$ shifts. By hypothesis~(iii), a
valid shift $x$ exists, placing $x_1, x_2, x_3$ in three distinct
surviving \emph{source} triples in $W \setminus \{[d_1],[d_2],[d_3]\}$.

Assign the three source triples and their negatives to the $6$ parents
of the current group so that the $6$ matched children receive incoming
labels $x_1, x_2, x_3, -x_1, -x_2, -x_3$. On one outgoing edge of each
child's unfilled triple, place $x_{i+1} - x_i = d_i$ (and $-d_i$ on the
negated children, indices modulo $3$), leaving the other two positions
of each child's triple as a free child pair. The $6$ parents keep total
child sum $0$, while the $6$ children cycle their sums
$(x_1, x_2, x_3)$ and $(-x_1, -x_2, -x_3)$ once their new free pairs are
filled with opposite labels.

After all $m_0$ steps, $2(T' - 6m_0)$ unfilled triples remain (since
$12 m_0 \le T'$), and the number of surviving intact triples is
$g_0 - 4 m_0 \ge T' - 6 m_0$, because
$3(g_0 - 4m_0 - (T' - 6m_0)) = R_0 + 6m_0 - h \ge 0$. Assigning
$T' - 6 m_0$ surviving intact triples in opposite twins and filling all
remaining free pairs with the leftover opposite pairs completes the
extension.
\end{proof}

\subsection{Many branches (\texorpdfstring{$B \ge 40 k$}{B >= 40k})}

Let $T$ be an odd-order tree of order $n \ge 320 k$ with $k \ge 2$
vertices of degree $2$ and $B \ge 40 k$ branch vertices. We prove
moreover that the residue $0 \pmod n$ can be placed at a branch vertex
(needed for \cref{prop:small-k}(ii)).

Root $T$ at a branch vertex $r$, so all $k$ degree-$2$ vertices are
unary ($U = k$). Partition the children of every branch vertex into
child pairs and at most one child triple. We select $k$ non-root
\emph{auxiliary} branch vertices $b_1,\dots,b_k$ as follows:
\begin{itemize}
  \item If $k$ is even, take any branch root $r$ and let all non-root
  branches be candidates.
  \item If $k$ is odd and at least $20 k$ branches have even degree
  (i.e., odd child count), take any branch root $r$ and restrict
  candidates to non-root even-degree branches.
  \item Otherwise ($k$ odd and more than $20 k$ branches have odd
  degree), choose as root $r$ an odd-degree branch with no degree-$2$
  neighbour (at most $2k$ branches are excluded), earmark its outgoing
  child triple, and let all other non-root branches be candidates.
\end{itemize}
Exclude from the candidates the root, any branch whose parent is unary,
any branch with a unary child, any branch sharing an incoming child
group with a unary child, and (if earmarked) the three children in the
earmarked root triple; this removes at most $4k + 1$ candidates (or
$4k + 4$ when earmarked). Classify the remaining candidates by depth
parity and child-count parity. In the restricted case at least
$16k-1$ candidates are split between two classes. Otherwise at least
$36k-4$ are split among four classes. Thus some class contains
at least $8k - 4$ candidates, and hence yields either $k$ distinct
incoming child pairs or $2k$ distinct incoming child triples (otherwise
it would hold at most $2(k-1) + 3(2k-1) = 8k - 5$ candidates). Select
$k$ auxiliaries $b_1,\dots,b_k$ from distinct incoming groups of one size
in that class, and if those groups are triples, reserve $k$ further
available triples of the same class as their negative twins. Because all
selected incoming groups belong to parents of the opposite depth parity,
no auxiliary owns any selected incoming group.

Discard the original child-group decompositions at $b_1,\dots,b_k$, and
keep the earmarked root triple only when $k$ is odd and the chosen
auxiliaries have even child count. An earmark is then available since
the restricted case forces odd child count. The number of remaining
ordinary triples is even.

First fill all ordinary child groups containing starts of unary chains
(pairing triples among them, borrowing at most one spare ordinary triple
for parity) using fresh opposite pairs $\pm 2j$ or opposite zero-sum
triples $\pm(2j, 4k-j, -4k-j)$ ($1 \le j \le k$), consuming at most
$p + 3\lceil t/2 \rceil \le (3k+3)/2$ opposite pairs (where $p + t \le
k$). Next, order the unary vertices $v_1,\dots,v_k$ topologically
(parents before children). For $i = 1,\dots,k$, $g(v_i)$ is already
known and nonzero. Choose $d_i \in \Z_n$ and set $g(\ch(v_i)) = d_i$ and
$g(b_i) = y_i = g(v_i) + d_i$, filling $b_i$'s incoming pair by
$\pm y_i$ or its incoming triple (and twin) by $\pm(y_i, z_i, -y_i-z_i)$
with $z_i \in \Z_n$. Assign special outgoing edges at $b_1,\dots,b_k$
whose sum at each $b_i$ is $-d_i$, leaving all remaining outgoing
positions at $b_i$ as free child pairs:
\begin{itemize}
  \item if the auxiliaries have odd child count, assign $-d_i$ to one
  child of $b_i$;
  \item if they have even child count, pair them consecutively as
  $(b_{i-1}, b_i)$ and assign $(-d_i, d_i - d_{i-1})$ at $b_{i-1}$ and
  $(-d_{i-1}, d_{i-1} - d_i)$ at $b_i$; if $k$ is odd, give the last
  auxiliary $b_k$ two outgoing labels $(v, -d_k - v)$ and put
  $(-d_k, -v, d_k + v)$ on the earmarked root triple.
\end{itemize}
Each auxiliary swaps its sum with its paired unary vertex
($h(v_i) = g(b_i)$ and $h(b_i) = g(v_i)$), and the root keeps sum $0$.
Reserving both signs of each used opposite pair immediately, the total
number $r_0$ of consumed opposite pairs satisfies
\[
  r_0 \le \frac{3k+3}{2} + 3k + k + \lfloor k/2 \rfloor
          + 2\ind_{\{k \text{ odd}\}} \le 7k
\]
(noting $k \ge 3$ when $k$ is odd). At each choice of $d_i$, the at most
three fresh forms $d_i, y_i, d_i - d_{i-1}$ have distinct offsets
($g(v_i) \ne 0$ and $g(v_i) \ne -d_{i-1}$, since its opposite pair is
either a distinct start or an earlier unary output, or
$g(v_i) = d_{i-1} \ne -d_{i-1}$); avoiding $0$, all prior pairs, and
opposite collisions between fresh forms excludes at most
$3(2r_0 + 1) + 3 < 320 k \le n$ values in $\Z_n$ (and similarly for
$z_i$ and $v$).

Now let $R$ be the number of remaining free pairs and $2T'$ the number
of remaining free triples, so $K = (n-1)/2 = r_0 + R + 3T'$. Prepartition
$[1,K]$ into $\lfloor K/3 \rfloor$ disjoint zero-sum triples modulo $n$
by Simpson's defect-$1$ Langford theorem~\citep{Sim83} (replacing $K+1$
by $-K \pmod n$ in the hooked overshoot case), and discard every triple
meeting any of the $r_0$ consumed opposite pairs. This leaves
$g_0 \ge \lfloor K/3 \rfloor - r_0$ intact triples and
$h = K - r_0 - 3g_0 \le 2r_0 + 2$ unspent opposite pairs outside them
($h \equiv R \pmod 3$). If $h \le R$, assign $T' \le g_0$ intact triples
in opposite twins and fill the $R$ pairs with all remaining pairs.
Otherwise set $m_0 = \lceil (h - R)/6 \rceil$, so
$6m_0 \le h - R + 3 \le 2r_0 + 5 - R$. The number of eligible
parent--child edges in \cref{lem:shift-absorber} is at least
\[
  2T' - 1 - 2(r_0 + R) = \frac{n - 4 - 8(r_0 + R)}{3} \ge 24 m_0,
\]
since $4 + 8(r_0 + R) + 72 m_0 \le 32 r_0 + 64 - 4R \le 224 k + 64 <
320 k \le n$ (also giving $12 m_0 < T'$). At each of the $m_0$ absorber
steps of \cref{lem:shift-absorber}, the number of surviving intact
triples is $g \ge \lfloor K/3 \rfloor - r_0 - 4(m_0 - 1) \ge
(n - 14 r_0 - 1)/6$. Counting bad shifts $x \in \Z_n$ directly against
the $6(g - 1)$ signed residues of the surviving non-target intact
triples excludes at most
\[
  3\bigl(n - 6(g - 1)\bigr) + 30 \le 3(14 r_0 + 7) + 30
  \le 294 k + 51 < 320 k \le n
\]
shifts. Here we use the operation of the lemma with this direct
count in place of hypothesis~(iii). The differences of the three
shifted values are nonzero, and the charge for repeated sources
also covers opposite values. Thus the extension completes the
many-branch case with sum $0 \pmod n$ at the branch root $r$.

\subsection{Few branches (\texorpdfstring{$B < 40 k$}{B < 40k})}

Now suppose $T$ has odd order $n \ge 320 k$, $k \ge 2$, and fewer than
$40 k$ branch vertices. At least $n - B - 3k$ leaves are adjacent to
branch vertices, so some branch vertex $H$ (the \emph{hub}) has at least
$6$ leaf neighbours. If $H$ has a degree-$2$ neighbour, root $T$ at $H$;
otherwise root at a branch neighbour of $H$. Thus all $k$ degree-$2$
vertices are unary, $H$ is not the bottom end of any unary chain, and
all leaf neighbours of $H$ are children of $H$. In the case where $H$ is
the root with an adjacent unary vertex, we may optionally fix $x = 1$ on
the first batch at $H$ (whose initial edge labels form a prefix of
$1,-1,2,-3,5,-8,13$) and reserve two leaf edges at $H$ for the opposite
pair $\{(n-1)/2, (n+1)/2\}$, needed for the even-order consequence
below. Partition the children of every branch $v \ne H$ into child pairs
and at most one child triple, leaving the children of $H$ unconstrained.

Temporarily shorten every unary chain from the bottom to its residue
length $\ell \in \{1,\dots,6\}$ modulo $6$, keeping the modulus $n$.
Group the chain starts occurring in the same child group into a
\emph{batch} (starts at $H$ form singleton batches), listing starts
first within each group. We process all batches sequentially while
maintaining a \emph{carry} residue $C$ (initialised to $g(H)$):
\begin{itemize}
  \item If $H$ is the root, process one singleton start at $H$ first
  with carry $0$. Otherwise process the root child group containing $H$
  first (putting $H$ last in that group and taking $g(H)$ as initial
  carry; if that group has no starts, fill it with $(1,-1)$ or
  $(1,2,-3)$ and pass its last entry as carry).
  \item For a batch of $d \in \{1,2,3\}$ chains of lengths
  $\ell_1,\dots,\ell_d \in \{1,\dots,6\}$, introduce fresh variables
  $X$ (or $X,Y$ for a triple) and label the child group by $(X,-X)$,
  $(X,Y,-X-Y)$, or $(X)$ (at $H$). Let $m = \min_i \ell_i - 1$ if
  either every position in an ordinary child group is a start or this is
  the initial triple with two starts and $H$ last; otherwise set $m = 0$.
  \item For the first $m$ unary levels, simultaneously impose on each
  chain the current incoming label of the cyclically next chain as its
  vertex sum (rotating the level sums while keeping the carry fixed).
  \item Process the remaining unary vertices one chain at a time (when
  $m$ was taken from the minimum, move the first shortest chain to the
  penultimate position). At each vertex with incoming label $w$, impose
  the current carry $C$ as its vertex sum (assigning outgoing label
  $C - w$) and update $C \leftarrow w$.
\end{itemize}
After all batches, the multiset of unary vertex sums together with the
final carry equals the multiset of unary incoming labels together with
$g(H)$.

\begin{lemma}[Fibonacci bound for short-chain carry templates]\label{lem:short-chain-hand}
In every batch above, viewed as formal integer linear forms in the old
carry $C_0$ (absent in a seed batch) and the fresh variables $(X,Y)$:
\begin{enumerate}
  \item at most $21$ edges are assigned in the batch, and the output
  carry is one of them;
  \item every edge label has coefficients of absolute value at most $64$
  and a nonzero $(X,Y)$-coefficient vector;
  \item any two distinct edge labels sharing the same $(X,Y)$-vector
  differ by $\pm C_0$ (never occurring in a seed batch).
\end{enumerate}
\end{lemma}

\begin{proof}
Each batch has at most $3$ group edges plus at most $3 \cdot 6 = 18$
unary outputs, at most $21$ edges in total, and the final sequential step
leaves its incoming label as the output carry. If a chain enters the
sequential phase with incoming label $U$ and carry $C$, its outgoing
edge after $j \ge 1$ steps and its outgoing carry after $L$ steps are
\[
  W_j(U,C) = (-1)^j \bigl(F_{j+1} U - F_j C\bigr)
  \qquad\text{and}\qquad
  W_{L-1}(U,C),
\]
where $F_0 = 0, F_1 = 1, F_2 = 1, \dots$ are the Fibonacci numbers (from
$W_0 = U$, $W_1 = C - U$, $W_{j+1} = W_{j-1} - W_j$). Note that the
coefficients $(-1)^j F_{j+1}$ ($j \ge 0$) are nonzero and pairwise
distinct.
\begin{itemize}
  \item \emph{One chain.} In an ordinary batch or singleton seed at $H$,
  the fresh parts are $(-1)^j F_{j+1} X$; the only possible repetition
  against a pair filler $-X$ is at $j = 1$, where the label is
  $C_0 - X = (-X) + C_0$. In a seed batch ending at $H$, the carry is
  $-X$ or $-X - Y$, giving $X$-coefficients $(-1)^j F_{j+2}$, all
  distinct and distinct from the fillers. Max coefficient: $F_8 = 21$.
  \item \emph{Ordinary triple with two starts.} Chain~1 starts at $X$
  with carry $C_0$ (length $L \le 6$), and chain~2 starts at $Y$ with
  carry $W_{L-1}(X,C_0)$. Their fresh vectors are nonzero and distinct by
  their $Y$-coefficients, except possibly chain~2's first output
  $W_{L-1}(X,C_0) - Y$ against the filler $-X - Y$, which requires
  $L = 2$ and equals $(-X - Y) + C_0$. Max coefficient:
  $\max(F_7, F_6^2) = 64$.
  \item \emph{Ordinary pair or triple with all positions starts.} On the
  sum-zero subspace of $\Q^d$ ($d \in \{2,3\}$), each simultaneous level
  applies $D$ (cyclic shift minus identity), which is invertible on that
  subspace. Hence at every level the $d$ coordinates are nonzero and
  distinct (summing to $0$). No coordinate at level $j < m$ can be an
  integer combination of coordinates at level $j + 1$: cancelling $D^j$
  would give $e_i - z D = c \mathbf{1}$ for an integer row $z$ and
  scalar $c$, impossible since $e_i - z D$ has entry sum $1$ while
  $c \mathbf{1}$ has sum $d c$ ($d \in \{2,3\}$). Thus earlier levels
  cannot collide with later fresh vectors. After reordering at level
  $m$: for $d = 2$ with tuple $(U,-U)$, chain~1 gives $C_0 - U$ and
  chain~2 gives $(-1)^{j+1} F_{j+2} U$, with only $C_0 - U$ repeating
  $-U$ (difference $C_0$); for $d = 3$ with tuple $(U,V,-U-V)$, the three
  sequential lists are $W_j(U,C_0)$, $(V, W_{L-1}(U,C_0) - V)$, and
  $(-1)^{j+1}(F_{j+1} U + F_{j+2} V)$, whose only fresh repetition is
  $W_{L-1}(U,C_0) - V$ against $-U - V$ at $L = 2$ (difference $C_0$). At
  level $m$ coefficients are at most $2^m$, and remaining lengths are at
  most $6 - m$, bounding all coefficients by
  $\max_{0 \le m \le 5} 2^m F_{8-m} = 64$.
  \item \emph{Initial triple with two starts and $H$ last.} The carry is
  $C = -X - Y$. If $m = 0$, swapping names if needed makes chain~1 have
  length $1$ (output $-2X - Y$) and chain~2 give $W_j(Y,X)$, all
  distinct from $X, C$. If $m \ge 1$, the first simultaneous step yields
  $(Y-X, X-Y)$, reducing to the $d = 2$ argument with $C$ independent of
  $Y - X$ (the sole repetition differs by $C$); moreover, every later
  vector has $(X,Y)$-coefficient sum $0$ (except $C - U$, which differs
  from $C$ by $-U \ne 0$), whereas $X, Y, C$ have sums $1, 1, -2$. The
  same bound $64$ holds. \qedhere
\end{itemize}
\end{proof}

To obtain the sharp constant $320$ from \cref{lem:short-chain-hand},
sharpen the union bound using the odd part
$\gamma(x,y)$ of $\gcd(x,y)$ for $(x,y) \ne (0,0)$ (and $\gamma(0,0) =
0$). For each of the $360$ short-chain batch length profiles, let
$s = \sum_i \ell_i$ be the sum of its shortened chain lengths, and write
\[
  A = \sum_i \gamma(x_i, y_i),\qquad
  D = \sum_{i < j} \gamma(x_i - x_j, y_i - y_j),
\]
where $(x_i, y_i)$ are the fresh $(X,Y)$-coefficient vectors of the
assigned edges in the batch. A linear equation $xX + yY \equiv c
\pmod n$ with $(x,y) \ne (0,0)$ holds for at most $\gcd(n,x,y)/n \le
\gamma(x,y)/n$ of pairs $(X,Y) \in \Z_n^2$, while distinct edges sharing
$(x_i,y_i)$ differ by $\pm C_0 \ne 0$ by \cref{lem:short-chain-hand}.
Hence, if $r_0$ labels (including $0$ and the optional reserved pair)
have been used before the batch, the collision probability is at most
$(A r_0 + D)/n$. To reproduce the finite calculation take the
three group lists $(X)$, $(X,-X)$ and $(X,Y,-X-Y)$. For each
nonempty prefix of length $d$ use every ordered length tuple
in $\{1,\ldots,6\}^d$. Run the batch first with the formal old
carry, then also with zero for the singleton group or with the
last group entry for a proper prefix. Accumulate $A,D$ on the
initial group and all appended outputs. Classify by $A\le48$.
These $360$ profiles give the following bounds.
\begin{itemize}
  \item $332$ \emph{low} profiles have $A \le 48$, $D \le 842$, $s \ge 1$;
  \item $28$ \emph{high} profiles (all ordinary triples with three
  starts) have $A \le 141$, $D \le 748$, $s \ge 12$;
  \item every profile satisfies $D + 6A \le 200 s$.
\end{itemize}
Process all high profiles before the remaining non-initial batches. For
a high profile, each prior high batch used $s' + 3 \le 2s'$ labels, so
$r_0 \le 2(k - s) + 6$; for a low profile, $r_0 \le 4(k - s) + 6$. In
either case,
\[
  A r_0 + D \le 282(k - s) + D + 6A \le 282(k - s) + 200 s < 320 k \le n,
\]
so valid nonzero distinct labels exist for every batch.

Next, restore all shortened unary chains in units of $6$ from the bottom
using the six-vertex step \eqref{eq:six-step} with free parameter $a$
(setting $b = a + A$ and $B = 2a + A$, consuming $[a], [a+A], [2a+A]$).
At most $4k + 6$ labels are present throughout (including any optional
reserved pair), excluding at most $6(4k + 6) + 60 < 320 k \le n$ choices
of $a$ at each step; changing the incoming label of the downstream
non-unary vertex (which is not $H$) preserves $h = g$ there.

Fill every remaining unfilled ordinary child triple in opposite twins
(except a possible initial unpaired triple) using fresh zero-sum
triples avoiding all prior labels up to sign. At most
$s_0 \le 4k + 5 + 3B \le 124k + 2$ labels are now assigned, leaving a
set $J = (-S) \setminus S$ of at most $j \le 4k + 6$ unused
\emph{singleton} negatives plus intact opposite pairs (at each step the
forbidden symmetric set including $0$ has size at most
$s_0 + j + 1 \le 128k + 9$, excluding at most $2(128k + 11) + 1 < 320 k
\le n$ choices). Every branch $v \ne H$ now has an even number $c_v$ of
unfilled outgoing edges, while $c_H \ge 3$ (after any optional
reservation) and $c_H \equiv |J| \pmod 2$. Distribute the singletons in
even numbers $\le \max(0, c_v - 4)$ at branches $v \ne H$ and $\le c_H -
2$ at $H$ (possible since $\sum c_v - 4B \ge n - 1 - s_0 - 4B \ge
36k + 1 \ge j$). At most $j/2$ non-$H$ branches receive singletons;
ordering them arbitrarily with $H$ last, if a non-$H$ recipient has
nonzero subtotal $z$ from its singletons and incoming transfers, add two
fresh labels $a, b$ with $a + b = -z$ at that branch and place $-a, -b$
in two unfilled child positions of the next recipient (excluding at most
$2(s_0 + 3j + 1) + 1 \le 2(136k + 21) + 1 < 320 k \le n$ choices of
$a$). Finally, distribute all remaining intact opposite pairs
arbitrarily among the remaining even unfilled counts. Every vertex
except $H$ satisfies its prescribed sum identity, so by the global sum
$\sum_{v} h(v) \equiv 0 \equiv \sum_{v} g(v) \pmod n$, the hub $H$
automatically receives the final carry. This proves \cref{prop:small-k}(i).

\subsection{Even-order completion}

\begin{proof}[Proof of \cref{prop:small-k}(ii)]
Let $T$ be an even-order tree of order $n \ge 320(k+1) + 1$ with
$k \ge 2$ degree-$2$ vertices. Choose a branch vertex $w$ having the
maximum number of leaf neighbours (such $w$ exists, since otherwise
every leaf would be adjacent to a degree-$2$ vertex, giving at most $k$
leaves and $n \le 3k - 2$), and delete one leaf neighbour of $w$. The
resulting odd-order tree $T'$ has order $q = n - 1$, $u \in \{k, k+1\}$
degree-$2$ vertices, and $q \ge 320 u$.

\begin{itemize}
  \item If $T'$ has at least $40 u$ branches, give $T'$ an edge-graceful
  labelling with residue $0 \pmod q$ at a branch vertex $u_0$ by the
  many-branch proof above. Using representatives in $\{1,\dots,q-1\}$,
  if $u_0 \ne w$ and $u_0$ has integer sum $q$, reflect all edge labels
  $a \mapsto q - a$ first: this preserves distinct residues modulo $q$
  and turns the integer sum at $u_0$ into $(\deg_{T'}(u_0) - 1) q \ge
  2q > q$. Now restore the deleted leaf at $w$ with label $q$. No
  residue modulo $q$ changes except the new leaf (integer sum $q$), and
  the unique old carrier $u_0$ of residue $0 \pmod q$ now has integer
  sum strictly larger than $q$ (either already $> q$, or increased by
  $q$ when $u_0 = w$). Thus all $n$ integer vertex sums are distinct.
  \item Otherwise $T'$ has fewer than $40 u$ branches, so $T$ had at
  most $40 u$ branches (at least $n - 40 u - 3k$ leaves adjacent to
  branches) and $w$ had at least $7$ leaf neighbours; hence $w$ survives
  with at least $6$ leaf neighbours and serves as the hub $H = w$ of the
  few-branch proof. If $H$ has no degree-$2$ neighbour, the few-branch
  proof roots at a branch neighbour (which keeps residue $0 \pmod q$),
  and the same leaf restoration and reflection finishes immediately.
  \item Finally, if $H = w$ is the root with an adjacent unary vertex
  $v$, apply the few-branch proof with the option fixing label $1$ on
  the edge $Hv$ and reserving two leaf edges at $H$ with labels
  $s = (q-1)/2$ and $t = (q+1)/2 = s + 1$. Then $v$ has integer sum $q$
  (from incident edges $1$ and $q - 1$), and the vertex carrying residue
  $1 \pmod q$ is not a leaf (since label $1$ lies on the non-leaf edge
  $Hv$), so its integer sum is strictly greater than $1$. Restore the
  deleted leaf at $H$ with label $q$, and swap labels $1$ and $t$
  between $Hv$ and the reserved leaf edge carrying $t$. Then the sum at
  $H$ increases by $q$, the new leaf has sum $q$, the relabelled old
  leaf has sum $1$ (avoiding the previous carrier of residue $1$, whose
  sum is $> 1$), and $v$ has sum $q + s$ (avoiding the unchanged leaf of
  sum $s$, the only other carrier of residue $s$). All $n$ integer
  vertex sums are pairwise distinct. \qedhere
\end{itemize}
\end{proof}

\section{Intermediate degree-two density via exact layers}\label{sec:intermediate}

In this section we show that every sufficiently large odd-order tree $T$
with
\[
  k > 10^{-6} n \qquad\text{and}\qquad n - k \ge 10^{-22} n
\]
admits an edge-graceful labelling placing vertex sum $0 \pmod n$ at any
prescribed branch vertex $r$. Root $T$ at $r$ (note that a path has
$n - k = 2 < 10^{-22} n$, so in the present regime $T$ is never a path
and $U = k$, $\sigma = k \bmod 2$). Let $c'$ denote the number of unary
chains of $T$. Fix hierarchy constants
\[
  0 < \eta \ll \gamma \ll \delta \ll \mu \ll 10^{-32} \ll 10^{-25}
    \ll 10^{-22} \ll 10^{-6}
\]
(sharpened parameters valid at $n \ge 10^{32} + 1$ are established in
\cref{sec:explicit} and across $10^{28} \le n < 10^{32}$ in
\cref{sec:explicit-28}). If $\sigma = 1$, set aside one
special child triple (placed in the rare group below).

\subsection{Reserves, shortening, and regular groups}

We split according to whether $c' \ge 10^{-25} n$ or
$c' < 10^{-25} n$:
\begin{itemize}
  \item \textbf{Terminal reserve ($c' \ge 10^{-25} n$).} Outside the
  special triple there are at least $c'/3 - 1$ active child groups.
  Classify each entry length of an active child group as $0,\dots,25$,
  or as its residue modulo $24$ together with the flag that it is at
  least $26$ (fewer than $2 \cdot 50^3 < 10^6$ ordered types). Select
  one abundant active type and choose an even number
  $g = 2r \in [10^{-32} n, 2 \cdot 10^{-32} n]$ of child groups of
  this type; set this \emph{terminal group} aside from the remaining
  groups. Fix one positive coordinate of the type and \emph{expose} the
  final unary vertex of that coordinate in every group of the terminal
  group, yielding $2r$ terminal markers that are not shortened or
  assigned in the layer matchings. Set reserve size $R = r$. Inactive
  child groups remain eligible as ordinary groups below.
  \item \textbf{Inactive reserve ($c' < 10^{-25} n$).} Defer all
  inactive child groups (except the special triple and, if needed so the
  number of deferred triples is even, at most one extra inactive
  triple), obtaining $R_0$ deferred pairs and $2T_0$ deferred triples
  with
  \[
    2R = 2R_0 + 6T_0 \ge e_0 - 3c' - 6 \ge 2 \cdot 10^{-23} n.
  \]
  Only active child groups appear below; there is no terminal group.
\end{itemize}

After any terminal exposure, shorten every remaining positive unary
chain from the bottom to its residue in $\{1,\dots,24\}$ modulo $24$,
tagging each coordinate that had $q_i > 0$ units of $24$ removed.
Physical restoration of removed $24$-units always precedes any exposed
terminal marker. In the inactive-reserve branch only, each shortened
chain supplies $\lfloor q_i/4 \rfloor$ initial $96$-vertex blocks,
totalling at least $(U - 120 c')/96 > n / 10^9$ blocks; ignoring child
groups contributing fewer than $1000$ blocks apiece (loss at most
$1000 c'$), mark whole active child groups (including the special triple
if eligible) as \emph{rare} until at least $10^{11} \delta n$ blocks of
length $96$ are available, selecting at most $10^8 \delta n + 1$ groups.

Group all remaining ordinary child groups by their ordered shortened and
tagged length tuple (fewer than $10^6$ types). For each type whose
multiplicity is at least $\delta n$, form a \emph{regular group} using
its largest even count (and include the terminal group as a separate
regular group in the terminal branch). All remaining non-deferred child
groups---including leftover child groups of each type, preselected buffer
providers, the special triple, and any undeferred extra inactive
triple---are called \emph{rare}. There are at most $2 \cdot 10^8 \delta n$
rare child groups in total, with $a_0$ initial child positions and $s_0$
retained unary vertices; by evenness of all regular groups, deferrals,
restorations, and exposed markers, $a_0 \equiv s_0 \equiv \sigma
\pmod 2$.

In the inactive branch, select $H = \lceil (s_0 + 3\sigma)/6 \rceil$ of
the available rare $96$-vertex blocks as preliminary \emph{buffers} (always
initial within their removed tails); each $96$-buffer consists of $6$
unary markers, each preceded by a $12$-vertex link, followed by $3$
free-target six-vertex steps ($6 \cdot 13 + 3 \cdot 6 = 96$). In the
terminal branch set $H = 0$. On every rare unary chain still needing
restoration after its buffers, reserve its first $24$-vertex link for
greedy assignment (let $z$ count these); call the remaining $m$
$24$-vertex links \emph{ordinary}.

\subsection{Random allocation and layer-by-layer assignment}

Sample a single uniform permutation of $\cI$ (with independent fair
signs), allocating pairwise disjoint prescribed parts for:
\begin{enumerate}
  \item the layer parts of every regular group;
  \item $z + m$ ordered anchors for all $24$-vertex links, and the
  $11m$-element resource pool $V$ for ordinary $24$-vertex links;
  \item a combined reserve part $W^0$ of size
  \[
    |W^0| = R - l + \frac{a_0 + s_0}{2} + 48H + 11z,
    \qquad l = \lfloor \mu n \rfloor,
  \]
  which satisfies $\big||W^0| - R\big| \ll \mu n$ and density
  $u = |W^0|/K \ge 10^{-33}$;
  \item a link repair part $D$ of size $\lfloor l/4 \rfloor$, leaving
  the remaining $l - \lfloor l/4 \rfloor$ locations unallocated.
\end{enumerate}
Impose simultaneously on this permutation:
\begin{itemize}
  \item \cref{thm:layer} on every regular group layer (fewer than
  $10^{12}$ instances), using the reserve version of Form~2 on the
  terminal marker pool $T^0$ and $W^0$ in the terminal branch;
  \item \cref{prop:links} on the $m$ ordinary $24$-vertex links with
  pools $V$ and $D$;
  \item standard permutation concentration (\cref{lem:perm-conc}) for
  greedy single-variable choices in $W^0$ (twelve-vertex links with
  $\ge u^5 n/2$ choices, free six-steps with $\ge u^3 n/2$ choices, and
  one-, two-, or three-translate shifts landing in $W^0$, or with the
  first entry in $T^0$ and the others in $W^0$);
  \item in the inactive branch only, a zero-sum triple packing inside
  $W^0$ missing at most $\eta n$ pairs (obtained via \cref{lem:nibble}
  on the $3$-uniform zero-sum triple hypergraph in $W^0$, with leading
  degree $6 u^2 n$ and codegrees at most $36$).
\end{itemize}
By the union bound, all events hold simultaneously with probability at
least $9/10$. Fix one such permutation.

\medskip\noindent\textbf{Step 1: Regular groups.}
Consider any regular group of $d$ child groups ($d$ even).
\begin{itemize}
  \item If it is a pair group, assign one part of $d$ opposite pairs:
  place the chosen fair representative on the first coordinate and its
  negative on the second. Thus the incoming labels of coordinate~$1$
  form a prescribed single-sign pool, and those of coordinate~$2$ its
  simultaneous negation.
  \item If it is a triple group, allocate three parts $A_1, A_2, A_3$ of
  size $d/2$. Apply \cref{thm:layer}(i) (Form~1) to partition them into
  $d/2$ oriented zero-sum triples, placing each triple and its negation
  on two child groups in coordinate order. At each coordinate, the
  incoming labels are \emph{both} signs of its entire part, independent
  of the chosen matching.
  \item For every coordinate and every retained unary level of that
  coordinate, allocate a fresh part of $d/2$ opposite pairs and apply
  \cref{thm:layer}(ii) (Form~2) to pair the $d$ incoming labels of that
  level by transpositions consuming that exact part. Regardless of how
  the pairing permutes the positions, the outgoing labels entering the next
  level (and starting the ordinary $24$-vertex links at any tagged
  coordinate) are precisely \emph{both} signs of that level's allocated
  part.
\end{itemize}
In the terminal group, look at the exposed coordinate: the $2r$ incoming
labels of its exposed terminal markers are either the initial pool (if
shortened length $0$), both signs of the final retained level's part (if
positive and untagged), or the $2r$ signed anchors of the final
$24$-vertex links of those chains (if tagged). In every case, $T^0$ is
fixed by prescribed permutation locations disjoint from $W^0$ and
independent of every matching.

\medskip\noindent\textbf{Step 2: Rare child groups, buffers, and rare first links.}
Working greedily inside $W^0$ (avoiding the protected flexible subparts
$X_W, X_T$ in the terminal branch), total exclusions never exceed
$O(\delta n + \xi n)$, far smaller than the $\Omega(u^5 n)$ supply of
every greedy test:
\begin{itemize}
  \item If $\sigma = 1$, choose the three marker inputs $a, b, c$ of the
  special cycle first (from $T^0 \setminus X_T$ in the terminal branch,
  or reserved from $W^0$ as inputs of three buffer markers in the
  inactive branch) so that $a, b, c, b-a, c-b, a-c$ lie on six distinct
  opposite pairs with the three differences in $W^0$, and label the
  special triple with $a-b, b-c, c-a$.
  \item Fill all other rare child pairs and twin triples greedily in
  $W^0$. Then process the $s_0$ rare retained unary vertices in
  topological order: pair each current input $P$ by a transposition
  with a fresh marker input $b$ (in $T^0 \setminus X_T$, or reserved
  for a buffer marker in $W^0$), consuming $[b-P] \in W^0$. In the
  inactive branch, pair the remaining even number $6H - s_0 - 3\sigma$
  of buffer markers similarly.
  \item In the inactive branch, fill all $H$ physical $96$-buffers in
  order using twelve-vertex links into the reserved marker inputs
  (whose boundary pairs are distinct because every starting label was
  chosen avoiding all reserved marker inputs) and three free six-steps
  at the end of each buffer.
  \item Fill each of the $z$ rare first $24$-vertex links (from its
  assigned start in $W^0$ to its prescribed anchor outside $W^0$) by
  picking a fresh intermediate residue in $W^0$ and applying two
  twelve-vertex links in $W^0$, consuming $1 + 5 + 5 = 11$ pairs in
  $W^0$.
\end{itemize}
Exact accounting leaves $r - l - (s_0 + 3\sigma)/2$ pairs in $W^0$ and
$2r - s_0 - 3\sigma$ unused terminal markers in the terminal branch, or
$R - l$ pairs in $W^0$ in the inactive branch.

\medskip\noindent\textbf{Step 3: Ordinary $24$-vertex links and completion.}
Apply \cref{prop:links} to fill all $m$ ordinary $24$-vertex links using
$V$ and $D$; this leaves exactly $l$ unspent outlier pairs outside
$W^0$.
\begin{itemize}
  \item \emph{Terminal branch.} The $l$ outliers are disjoint from the
  opposite pairs of all surviving terminal markers (whose labels were
  already consumed by earlier levels or anchors). Together with the
  remaining pairs of $W^0$, there are $r - (s_0 + 3\sigma)/2$ resources
  for $2r - s_0 - 3\sigma$ surviving terminal markers; the reserve
  version of \cref{thm:layer}(iii) pairs them exactly, consuming every
  remaining opposite pair.
  \item \emph{Inactive branch.} Let $W \subseteq W^0$ be the unspent
  subset of $W^0$ remaining after Step~2 (so $|W| = R - l$ and
  $|W^0 \setminus W| < 10^{12}\delta n$), and retain all $g_0$ intact
  triples of the preliminary zero-sum triple packing in $W^0$ that lie
  wholly inside $W$. Including the $l$ outliers outside $W^0$, at most
  $h \le (\mu + \eta + 3 \cdot 10^{12} \delta) n$ unspent pairs lie
  outside these intact triples, while $|W| - 3g_0 \le (\eta + 3 \cdot
  10^{12}\delta) n$. If $h > R_0$, put
  $m_0 = \lceil (h - R_0)/6 \rceil$. Among the $2T_0$ owners of deferred
  triples, at most $1$ is the root, at most $2R_0$ enter via a deferred
  pair, at most $3c' + 6$ enter via an active or exceptional child
  group, and at most $c'$ have a unary parent, leaving at least
  $2T_0 - 1 - 2R_0 - 4c' - 6 > 10^{-24} n > 24 m_0$ eligible edges
  (since $T_0 = (R - R_0)/3$, $R \ge 10^{-23} n$, and $R_0 < h$),
  which also gives $12 m_0 < T_0$. Moreover, every three-term shift
  $(x, x+d_1, x+d_1+d_2)$ has at least $u^3 n / 2$ realisations in
  $W^0$, and deleting $W^0 \setminus W$ removes at most $6|W^0 \setminus
  W| \le 6 \cdot 10^{12} \delta n$ of them, leaving at least
  $u^3 n / 2 - 6 \cdot 10^{12}\delta n > 10^{-99} n / 3$ realisations
  in $W$ and comfortably exceeding
  $6(|W| - 3(g_0 - 4m_0)) + 36$. Applying \cref{lem:shift-absorber}
  finishes all deferred child groups while preserving $h(r) = 0$ at the
  root.
\end{itemize}
Every opposite pair in $\cI$ is consumed once, every unary operation and
restored link permutes its incoming labels, and the root keeps sum $0$.
This completes the intermediate regime.

\section{Almost-all-unary trees and even-order antimagicness}\label{sec:dense-even}

It remains to handle trees of sufficiently large odd order $n$ with
$n - k < 10^{-22} n$ (placing residue $0 \pmod n$ at any prescribed
branch vertex in a non-path), and then deduce \cref{thm:antimagic} for
all large even orders.

\subsection{The length-\texorpdfstring{$358$}{358} path switch}

When almost all vertices have degree $2$, the tree decomposes into a
small number of prefixes plus $m \sim n/358$ segments of $358$
consecutive unary vertices. We construct a valid filling of a
$358$-vertex unary segment with prescribed boundary labels $P, Q$
($[P] \ne [Q]$ nonzero) that admits two \emph{phases} consuming the
exact same $177$ private opposite pairs together with $[Q]$ and either
$[x]$ or $[y]$.

Introduce six core parameters $x, c, z, v, a, j \in \Z_n$, and set
$y = x + 2c$ and $w = c - z - v$. For a starting value $s_0$ and an
increment list $(\delta_0,\dots,\delta_{t-1})$ summing to $0$, write its
\emph{cyclic prefix list} for $(s_0, s_0+\delta_0, \dots,
s_0+\delta_0+\dots+\delta_{t-2})$.
\begin{enumerate}
  \item \emph{Eight two-vertex runs.} Let $T = (T_0,\dots,T_7)$ be the
  cyclic prefix list starting at $a$ with increments
  $(x, w, z, v, v, z, w, -y)$ (whose sum is $x + 2c - y = 0$). Give the
  first unary vertex of run $i$ incoming label $T_i$ and outgoing label
  $D_i$ in Phase~1 or $E_i$ in Phase~2, where
  \begin{align*}
    D &= (x, -x, z, -z, v, -v, w, -w),\\
    E &= (y, w, -w, v, -v, z, -z, -y).
  \end{align*}
  Check directly that both $T + D$ and $T + E$ permute $T$ (corresponding
  to the two alternating matchings on the $8$-cycle of prefix sums).
  \item \emph{Linking the second vertices via six one-vertex runs.}
  Each second vertex of run $i \in \{0,\dots,7\}$ will have a
  \emph{common} outgoing label $U_i$ in both phases. Starting from an
  empty list $M$, trace two telescoping walks
  \begin{gather*}
    (x \to y;\; \text{indices } 3,0,5,7,1),\\
    (-x \to -y;\; \text{indices } 2,6,4):
  \end{gather*}
  at index $i$ with current value $p$, set $U_i = p - D_i$, update
  $p \leftarrow p + E_i - D_i$, and append the new $p$ to $M$ unless $i$
  is the final step of its walk. By summation, the two walks end at $y$
  and $-y$, producing a list $M$ of length $6$. Introduce six one-vertex
  runs with incoming labels $M = (M_0,\dots,M_5)$ and outgoing labels
  $(U_8,\dots,U_{13}) = (z, -z, w, v, -v, -w) - M$. Then the $14$ vertex
  sums across the eight second vertices and six new runs permute $(D,M)$
  in Phase~1 and $(E,M)$ in Phase~2.
  \item \emph{Twelve cancelling one-vertex runs.} By direct substitution,
  $U_3 = -U_2$, while the remaining $12$ outputs $U_i$ ($i \ne 2,3$)
  must be cancelled as edge labels. Introduce twelve one-vertex runs
  with outgoing labels
  \[
    J_{\mathrm{out}} = (-U_i : i = 0,5,7,1,6,4,9,8,10,11,12,13)
  \]
  (which sum to $0$ because the $14$ sums above permute their inputs),
  and take their incoming labels $J = (J_0,\dots,J_{11})$ to be the
  cyclic prefix list starting at $j$ with increments $J_{\mathrm{out}}$;
  their $12$ vertex sums permute $J$.
  \item \emph{Connecting by $27$ twelve-vertex links.} Put
  $S = (T, M, J)$ (length $26$) and $O = (U, J_{\mathrm{out}})$ (length
  $26$). Precede each of the $26$ runs by a twelve-vertex link
  \eqref{eq:link12} from the preceding output (starting at $P$) to its
  start $S_r$, and finish with a $27$-th twelve-vertex link from the
  final output $O_{25}$ to $Q$, using $27$ independent link parameters
  $H_1,\dots,H_{27} \in \Z_n$.
\end{enumerate}

The total number of unary vertices is $34 + 27 \cdot 12 = 358$, and
each phase is a valid $358$-vertex segment from $P$ to $Q$. Aside from
$[Q]$, each phase consumes $b = 178$ opposite pairs: the $26$ run starts
$S$, $13$ distinct output pairs in $O$, $4$ intermediate pairs
($[z],[v],[w]$ plus either $[x]$ or $[y]$), and $27 \cdot 5 = 135$
private link pairs. The \emph{augmented list} consists of all $b + 1 =
179$ pairs (both $[x],[y]$ together with the $177$ private pairs),
parametrised by $u = 6 + 27 = 33$ free variables in $\Z_n$. An
assignment is \emph{admissible} if all $179$ augmented pairs are
nonzero, pairwise distinct, and distinct from $[P],[Q]$.

The $44$ core linear forms $(x, y, T, M, J, z, v, w, (U_i)_{i \ne 2})$
and $179$ doubled augmented rows (in the $33$ free parameters plus
formal boundaries $P, Q$) satisfy the following exact finite linear
properties over $\Z$ (all coefficients have magnitude at most $16$):
\begin{enumerate}
  \item Every doubled row has free-part greatest common divisor a power
  of $2$, and the $44$ core rows are pairwise linearly independent over
  $\Q$.
  \item Fixing $x$ and $y$ (hence $c = (y-x)/2$), every other core form
  retains a nonzero free part, and any collision up to sign independent
  of the remaining free coordinates satisfies $\alpha x + \beta c = 0$
  for one of the $12$ pairs
  \begin{align*}
    (\alpha,\beta) \in \bigl\{&(0,1),(0,2),(0,3),(1,-1),(1,0),(1,1),\\
    &(1,2),(1,3),(1,4),(2,1),(2,2),(2,4)\bigr\}.
  \end{align*}
  Call an unordered pair of distinct nonzero opposite pairs $\{[x],[y]\}$
  \emph{good} if none of these $12$ relations holds under either
  ordering or sign choice. Each opposite pair excludes at most $1000$
  partners from being good (rewriting $(2\alpha - \beta) x + \beta y =
  0$, every nonzero coefficient has magnitude at most $4$).
  \item Among all $179$ doubled rows, the only groups with parallel free
  parts over $\Q$ are the first and last link triples
  $(2H_1, H_1+P, H_1-P)$ and $(2H_{27}, H_{27}+Q, H_{27}-Q)$.
  \item For every invalidity row $t$ (a single row or sum/difference of
  two distinct rows): if its free part vanishes, it equals a dyadic unit
  times $P$ or $Q$; if its free part is parallel to a row $s$,
  conditioning $s = 2i$ yields $2 g i + (h t_{\mathrm{ext}} -
  g s_{\mathrm{ext}}) \cdot (P,Q) = 0$ with at most one external
  boundary present and the odd parts of the absolute label and external
  coefficients belonging to $\{(1,0),(1,1),(3,0),(3,1)\}$.
\end{enumerate}

Standard counting over $\Z_n$ (for any two independent rows, a nonzero
$2 \times 2$ minor has determinant $|\Delta| \le 2 \cdot 16^2 = 512$, so
after fixing one row the second is uniform on a coset of size at least
$n/\gcd(n,\Delta) \ge n/512$, with no primality hypothesis on $n$; we
also avoid order-$3$ residues $3i = 0$ so $(3,0)$ cannot trigger) yields
directly: for fixed boundaries $P, Q$, all but $O(n^{u-1})$ of the $n^u$
assignments are admissible; for every good terminal pair $\{[x],[y]\}$
avoiding $[P],[Q]$, all but $O(n^{u-3})$ of the $n^{u-2}$ assignments
are admissible and each specified private pair occurs in at most
$6000 n^{u-3}$ of them; and for a fixed resource $[i]$ with $3i \ne 0$,
averaged over uniformly sampled distinct boundaries $P, Q$ outside
$[i]$, all but an $O(1/n)$ fraction of the $n^{u-1}$ solutions to
$s = \pm 2i$ are admissible. Furthermore, for a fixed position, a
phase's $b$ labels determine the $33$ parameters up to bounded
multiplicity (as $z,v,w$ determine $c$, $x$ or $y$ determines $x$,
$T_0, J_0$ determine $a,j$, and $H_1,\dots,H_{27}$ appear explicitly).

\subsection{Dense-unary exact completion via fixed-target Hall options}

Suppose now $n$ is odd and $n - k < \varepsilon n$ with
$\varepsilon = 10^{-22}$. Root $T$ at the prescribed branch $r$ (or at
a degree-$2$ vertex if $T$ is a path), so $U = k$ (or $k - 1$ for a
path), $\sigma = U \bmod 2$, and $e_0 = n - 1 - U \le \varepsilon n$.
There are at most $e_0$ unary chains; write each positive chain length
as $s_i + 358 q_i$ with $1 \le s_i \le 358$, keeping a short prefix of
total length $s = \sum s_i \le 357 \varepsilon n$ ($s \equiv \sigma
\pmod 2$) and $q = (U - s)/358 > n/359$ segments of length $358$.

Designate $h_0 = \lceil (s + 3\sigma)/4 \rceil \le 90 \varepsilon n$ of
the $358$-segments (placed immediately after the prefixes) as
preliminary \emph{buffers}, each structured as $4$ unary markers
preceded by $12$-vertex links, followed by $51$ free-target six-steps
($4 \cdot 13 + 51 \cdot 6 = 358$). Greedily assign all non-unary child
groups, prefixes, and buffers:
\begin{itemize}
  \item If $\sigma = 1$, choose three buffer marker inputs $a, b, c$ for
  the special cycle and fill the special triple with $a-b, b-c, c-a$.
  \item Pair all remaining non-unary child pairs and twin triples
  greedily (fixing all prefix starts).
  \item Pair each of the $s$ prefix unary vertices in topological order
  with a fresh buffer marker by a transposition, and pair the even
  number $4h_0 - 3\sigma - s$ of spare markers similarly, reserving every
  marker input for its incoming $12$-vertex link.
  \item Fill all $h_0$ physical buffers in order using $12$-vertex links
  and free six-steps.
\end{itemize}
This consumes a set $F \subset \cI$ of size
$|F| = (e_0 + s + 358 h_0)/2 < 10^6 \varepsilon n$, leaving
$m = q - h_0 > n/359$ segments of length $358$ and $J_0 = \cI \setminus
F$ of size $(b+1) m = 179 m$.

Sample a uniform permutation of $J_0$ to choose $m$ ordered terminal
anchors $[Q_j]$ (taking a fixed fair representative for each) and $bm$
resources $V$ (density $p = b/(b+1) = 178/179$), together with a
designated flexible subpart $X_1 \subset V$ of size $r_d$ (a multiple of
$b$ within $b$ of $\xi_d n$, density $p_1 = r_d/|J_0| \ge \xi_d$).
Require that if $J_0$ contains an opposite pair of order $3$ ($3i = 0$,
at most one such pair exists in $\cI$), it is placed among the anchors
(not in $V$); this event has probability at least $1/179$, well above
the sum of all concentration failure bounds below.

Consider the $(b+1)$-uniform multihypergraph on the $m$ positions and
$bm$ resources $V$, counting both phases of every admissible switch
assignment whose entire $179$-element augmented list lies in $V$. Set
$D = 2 p^{179} n^u > n^u / 2$. By \cref{lem:perm-conc} and the counting
bounds of the previous subsection, simultaneously with failure
probability $< 10^{-3} < 1/179$:
\begin{itemize}
  \item every position and every resource in $V$ has phase degree
  $(1 \pm 10^{-10}) D$;
  \item position--resource and two-resource augmented codegrees are at
  most $10^6 n^{u-1}$ deterministically;
  \item at every position and for every good terminal pair in $V$, at
  least $n^{u-2}/10$ switches have all $177$ private pairs in $V$;
  \item for every single-variable greedy test of up to $5$ linear forms
  (single marker entries, difference pairs, free six-steps, or
  $12$-vertex links) with arbitrary fixed boundary data, the number of
  valid choices avoiding $F$ with all tested pairs landing in $X_1$ is
  at least $p_1^5 n / 2$ (excluding $F$ before random membership gives
  expected count at least $(n - 100 - 10|F|)(p_1^5 - 10^4/n)$, and
  fewer than $n^4$ unconditional tests at deviation $n^{-1/4}$
  concentrate simultaneously).
\end{itemize}

\medskip\noindent\textbf{Fixed-target Hall absorber.}
To avoid a $40^b$ blow-up in the number of options, we construct a
\emph{fixed-target} absorber. Greedily choose $r_d/b$ provisional phases
on distinct positions spending a set $X_0 \subset V \setminus X_1$ of
$r_d$ resources, and set aside $2 r_d$ further resources $Y_0$ disjoint
from $X_0 \cup X_1$. Take the bipartite Hall graph $G_{r_d}$ of
\cref{lem:hall} on $3 r_d$ left vertices (degree $\le 40$) and right
part $(X_0 \cup X_1) \sqcup Y_0$.

Assign to \emph{each individual left vertex} $v \in L$ its own
designated $358$-position $j_v$ and its own set of $b - 1 = 177$ fresh
\emph{fixed} resource targets $F_v \subset V$ (pairwise disjoint across
left vertices and disjoint from $X_0, X_1, Y_0$). For each right
neighbour $y \in N_{G_{r_d}}(v)$, form one \emph{option} whose $b$
targets are $F_v \cup \{y\}$. The total number of options across all
left vertices is at most
\[
  H \le 3 r_d \cdot 40 = 120 r_d
\]
(linear in $r_d$, avoiding any $40^b$ factor). For each option, greedily
choose:
\begin{itemize}
  \item one anchor phase at $j_v$ spending $b$ fresh \emph{option
  anchors} that form good pairs with their designated $b$ targets in
  $F_v \cup \{y\}$;
  \item $b$ dedicated switches at $b$ exclusive positions, switching
  each option anchor to its designated target, keeping all option
  anchors and private entries disjoint across all options and disjoint
  from all targets and $X_0, X_1, Y_0$.
\end{itemize}
When idle, the option runs the anchor phases on its $b$ exclusive
positions; when active, it switches them to its $b$ targets and places
the freed anchor phase at $j_v$. Exactly one option activates per left
vertex $v$, so the shared fixed targets $F_v$ are spent exactly once.
Setting aside all provisional positions, designated positions, exclusive
option positions, $X_0, X_1, Y_0$, all $F_v$, and all private option
resources removes $bH + 3r_d + r_d/b$ positions and
$b^2 H + 3r_d(b-1) + 4r_d$ resources---in exact $1 : b$
balance---totalling at most $\kappa_d n$ vertices.

\medskip\noindent\textbf{Two-hop degree balancing and exact fill.}
On the surviving remainder (at least $n/400$ positions and $M' > n/3$
resources), every degree differs from $D$ by at most $\tau_d n^u$. Scale
both phase weights at each surviving position by a common factor so
every position degree equals $D$; the surviving resource degrees $D_i$
then have mean $D$ and deviations $O(\tau_d n^u)$. For every unordered
pair $\{i,j\}$ of surviving resources, prescribe a signed transfer
$(D_j - D_i)/M'$ from $j$ to $i$; route any non-good pair equally
through all its at least $M' - 2000$ common good neighbours in two hops.
Dividing each good pair's net load equally across its $\Omega(n^{u-1})$
surviving switches shifts every edge weight by less than $1/100$, making
all weighted degrees exactly $D$ while keeping codegrees at most
$n^{-9/10}$ after dividing by $D$.

Applying \cref{lem:nibble} (with $h = 179$ and tolerance $\eta_d$; in
\cref{sec:explicit}, bulk dense assignment is carried out by $96$-vertex
chains of six-steps via \cref{prop:dense-32}) leaves
$t \le \eta_d n$ unfilled positions and $bt$ unused resources $O$
outside $X_1$. Release $(b-1)t \le r_d/b$ provisional phases, leaving
$bt$ unassigned positions. Pair each with a distinct prescribed
resource $[a] \in O$, and fill its $358$ unary vertices sequentially
without using a two-terminal switch:
\begin{enumerate}
  \item lay out $4$ marker vertices, each preceded by a $12$-vertex
  link, followed by $49$ free six-vertex steps and one final $12$-vertex
  link to the terminal anchor $Q$ (total length
  $4 \cdot 13 + 49 \cdot 6 + 12 = 358$);
  \item choose three fresh marker inputs $d, f, g$ in $X_1$ so that
  $[d-a], [g-f] \in X_1$ are also fresh and $[d-a] \ne [d]$,
  $[g-f] \ne [g]$, and assign marker outputs $d-a, a-d, g-f, f-g$
  (swapping vertex sums in two transpositions);
  \item fill the four links into $a, d, f, g$, the $49$ free six-steps
  (ending at a label with opposite pair distinct from $[Q]$), and the
  final link to $Q$ in physical order using fresh entries in $X_1$.
\end{enumerate}
The links into the markers pay $[a]$ (the prescribed element of $O$)
together with $[d],[f],[g] \in X_1$, the two transpositions pay
$[d-a],[g-f] \in X_1$, the five $12$-vertex links pay $25$ private
pairs in $X_1$, and the $49$ free six-steps pay $147$ pairs in $X_1$:
exactly $3 + 2 + 25 + 147 = 177$ fresh opposite pairs in $X_1$ per
position (in addition to $[a]$ and the separately accounted anchor
$[Q]$). Across all $bt$ positions, prior choices and reservations
exclude at most $10(b(b-1)t + 200) < \xi_d^5 n / 2 \le p_1^5 n / 2$
values at every single-variable step, so all greedy choices succeed.
The retained provisional phases use $r_d - b(b-1)t$ elements of $X_0$
and the new assignments use $b(b-1)t$ elements of $X_1$, leaving
exactly $r_d$ unused elements in $X_0 \cup X_1$. Matching those $r_d$
elements together with $Y_0$ via $G_{r_d}$ and activating the selected
option at each left vertex completes the dense-unary case, finishing the
conceptual proof for sufficiently large odd orders.

\subsection{Even-order antimagic reduction}\label{subsec:even-antimagic}

\begin{proposition}[Even-order antimagic transfer]\label{prop:even-transfer}
Let $N_0 \ge 10^5$ be odd. Suppose every non-path tree of odd order
$n \ge N_0$ with at least $0.0031 n$ vertices of degree $2$ admits an
edge-graceful labelling placing vertex sum $0 \pmod n$ at any prescribed
branch vertex. Then every tree of even order $N \ge N_0 + 1$ is
antimagic.
\end{proposition}

\begin{proof}
Let $T$ be a tree of even order $N \ge N_0 + 1$ with $K$ vertices of
degree $2$.
\begin{itemize}
  \item If $T$ is a path of even order $N = 2b \ge 4$, assigning edge
  labels in alternating order
  \[
    1,\, b+1,\, 2,\, b+2,\, \dots,\, b-1,\, 2b-1,\, b
  \]
  produces leaf sums $1$ and $b$ and internal vertex sums
  $b+2, b+3, \dots, 3b-1$, all pairwise distinct.
  \item If $K \le 1$, then $T$ is antimagic by~\citep{KLR09,LWZ14}.
  \item If $K \ge 2$ and $N \ge 320(K+1) + 1$, then $T$ is antimagic by
  \cref{prop:small-k}(ii).
\end{itemize}
Otherwise $T$ is not a path and $K > (N - 1)/320 - 1$. Delete a leaf
adjacent to some vertex $w$ so that at least one branch vertex $u$
survives: if $T$ has at least two branch vertices or a unique branch
vertex of degree at least $4$, any leaf works; if $T$ has a unique branch
vertex $u$ of degree $3$, choose a leaf at the end of a branch arm of
length at least $2$ (which exists because $N \ge 6$). The resulting
odd-order non-path tree $T'$ of order $q = N - 1 \ge N_0$ has degree-$2$
vertex count $k' \in \{K - 1, K, K + 1\}$ satisfying
\[
  k' \ge K - 1 > \frac{q}{320} - 2 > 0.0031 q.
\]
By hypothesis, $T'$ admits an edge-graceful labelling with edge labels in
$\{1,\dots,q-1\}$ placing residue $0 \pmod q$ at $u$; let $S_u$ be the
integer vertex sum at $u$. If $u \ne w$ and $S_u = q$, reflect every edge
label $a \mapsto q - a$ first, preserving modular distinctness and
residue $0 \pmod q$ at $u$ while raising $S_u$ to
$(\deg_{T'}(u) - 1) q \ge 2q > q$. Restoring the deleted leaf at $w$ with
label $q$ increases only the sum at $w$ by $q$, leaves all residues
modulo $q$ on $V(T')$ pairwise distinct, and ensures that the unique old
carrier $u$ of residue $0 \pmod q$ has integer sum strictly larger than
$q$ (including when $u = w$). Since the new leaf has integer sum $q$, all
$N$ integer vertex sums are pairwise distinct.
\end{proof}

In particular, the conceptual arguments of
Sections~\ref{sec:small-k}--\ref{sec:dense-even} together with
\cref{prop:even-transfer} already establish
\cref{thm:edge-graceful,thm:antimagic} for all sufficiently large orders,
and establishing the quantitative refinements at $n \ge 10^{32} + 1$ in
\cref{sec:explicit} and across $10^{28} \le n < 10^{32}$ in
\cref{sec:explicit-28} yields both \cref{thm:edge-graceful} for all odd
$n \ge 10^{28} + 1$ and \cref{thm:antimagic} for all $N \ge 10^{28} + 1$.

\section{Explicit threshold \texorpdfstring{$10^{32}$}{10\textasciicircum 32}: tools and upper range}\label{sec:explicit}

We first prove the intermediate and dense branch-zero results for every
odd order $n \ge 10^{32} + 1$, establishing \cref{thm:edge-graceful} and
\cref{thm:antimagic} in the upper range $n \ge 10^{32} + 1$
(\cref{cor:threshold-32}) while assembling the quantitative tools reused
in \cref{sec:explicit-28} to reach $10^{28}$. Throughout
this section we write $L = \log_{10} n$ while all other logarithms are
natural. In the comparisons below, $n^a/L^b$ increases from
$n=10^{32}$ when $a>0$ and $b<32a\log 10$, by logarithmic
differentiation. Seven quantitative refinements drive the reduction to
$10^{32}$:
\begin{enumerate}
  \item a deterministic $72$-vertex path switch (\cref{lem:switch72})
  with read-$r$ H\"older concentration, adaptive exponential bounds, and
  pair-event induction (\cref{lem:conc-tools});
  \item geometric-window $3$-uniform matching (\cref{lem:geom-matching})
  and two-step co-degree square reweighting in oscillation, sup-norm, and
  spectral forms (\cref{lem:codegree-square});
  \item six-neighbour Hall templates (\cref{lem:hall6}), twelve-step
  exchanges with component-local and raw moments (\cref{lem:twelve-step}),
  and sparse-neighbour mean tracking proving the Exact Layer Lemma at
  $n \ge 10^{32}$ (\cref{prop:e16});
  \item five-shift simultaneous link repair (\cref{lem:five-shift}),
  three-regime ordinary $24$-vertex near-matchings on up to four
  boundary sublists (\cref{prop:jr32}), and adaptive affine thinning of
  an enlarged link bank (\cref{lem:thinning});
  \item links-first intermediate pooling with $192$-buffers,
  seven-vertex donor cells, broken pairs, thinned marker packets, and
  spectral reweighting (\cref{prop:inter-32});
  \item Markov interior balancing for $96$-vertex chains
  (\cref{lem:markov32}), one-trial weighted-miss near-matching
  (\cref{lem:hazard32}), and random-order depletion for disjoint
  five-sets (\cref{lem:depletion});
  \item dense $96$-vertex chain completion with cell blocks and
  eight-by-twelve depletion repairs (\cref{prop:dense-32}).
\end{enumerate}

\subsection{Deterministic \texorpdfstring{$72$}{72}-vertex switch and concentration tools}

\begin{lemma}[Deterministic $72$-vertex path switch]\label{lem:switch72}
Let $n$ be odd, let $P, Q, x, z \in \Z_n \setminus \{0\}$ lie on four
distinct opposite pairs, and let $F \subset \cI$ contain
$[P], [Q], [x], [z]$. If $n > 30\,000 + 200 |F|$, there exist two valid
$72$-vertex unary segments from $P$ to $Q$, each spending $[Q]$, the
same $34$ private opposite pairs outside $F$, and respectively $[x]$ or
$[z]$. Moreover, for $n\ge10^{32}$ and $w=2|F|/n\le0.02423$,
independent uniform choices of the internal free variables and
outer link centres succeed with probability at least
\[
  C(w) = \bigl[(1 - 14w)^2 - 8w - 30\,000/n\bigr]\,(1 - 5w - 100/n)^2,
\]
which exceeds $0.187$ on $w \le 0.02423$ (for $n \ge 10^{32}$).
\end{lemma}

\begin{proof}
Recall from \cref{sec:framework} that a six-step from $A$ to $B$ appends
$a, -B, b, -a, -b, B$ with $a = (B - A)/2$ and $b = (B + A)/2$, permuting
its six incoming labels, and a $12$-vertex link from $A$ to $B$ through
$H$ composes two six-steps and spends the opposite pairs of
$B, H, (H \pm A)/2, (H \pm B)/2$. For two terminals $u, v \in \Z_n$, set
\begin{gather*}
  A = \frac{5u - v}{4},\qquad
  B = \frac{5v - u}{4},\\
  H = \frac{3u + v}{4},\qquad
  K = \frac{u + 3v}{4},\qquad
  D = \frac{u - v}{4}.
\end{gather*}
Direct substitution verifies
\begin{align*}
  (H + A)/2 &= u, & (H - A)/2 &= -D,\\
  (H + B)/2 &= K, & (H - B)/2 &= 2D,\\
  (K + A)/2 &= H, & (K - A)/2 &= -2D,\\
  (K + B)/2 &= v, & (K - B)/2 &= D.
\end{align*}
Thus the two $12$-vertex links $A \to B$ through $H$ and $K$ share the
five opposite pairs of $B, H, K, D, 2D$ and spend $[u]$ and $[v]$,
respectively.

Apply three copies of this core to the successive pairs $(x, y)$,
$(y, t)$, and $(t, z)$ with free residues $y, t \in \Z_n$, joining
$B_1 \to A_2$ and $B_2 \to A_3$ by single six-steps, and attaching two
ordinary $12$-vertex links $P \to A_1$ and $B_3 \to Q$. The total length
is $3 \cdot 12 + 2 \cdot 6 + 2 \cdot 12 = 72$. Choosing all first
alternatives spends $[x], [y], [t]$, while choosing all second
alternatives spends $[y], [t], [z]$; both use the same $24$ inner pairs
and $10$ outer private pairs.

Let $\mathcal{R}$ be the list of $24$ inner residues: $A_j, B_j, H_j,
K_j, D_j, 2D_j$ ($j = 1, 2, 3$), $y, t$, and the four internal connectors
$(B_j \pm A_{j+1})/2$ ($j = 1, 2$); note that each $A_j$ is paid by the
connector to its left. Multiplying every row by $8$ yields integer linear
combinations of $(x, z, y, t)$. Every row has a nonzero $(y, t)$
coefficient vector, and the $24$ greatest common divisors of the $(y, t)$
coefficients sum to $86$; specifically, the odd parts of those $24$
greatest common divisors sum to $14$ on rows depending only on $y$, $14$
on rows depending only on $t$, and $8$ on rows depending on both $y$ and
$t$. Among all $576$ zero and signed pairwise difference tests on
$\mathcal{R}$, every $(y, t)$ coefficient has magnitude at most $20$,
and precisely $6$ tests are constant in $(y, t)$, namely
$\pm 8x, \pm 8x, \pm 16x, \pm 8z, \pm 8z, \pm 16z$, none of which
vanishes modulo odd $n$.

Fixing one of $y, t$ bounds the solutions of any nonconstant test by
$20n$, so at most $576 \cdot 20 n$ pairs $(y, t)$ fail an internal zero
or equality test. A single forbidden pair $[f] \in F$ hits a row whose
$(y, t)$ greatest common divisor is $g$ for at most $2gn$ pairs $(y, t)$,
since the image of the homomorphism $(y, t) \mapsto \alpha y + \beta t$
modulo $n$ has index $\gcd(\alpha, \beta, n) \le g$. Consequently fewer
than $(576 \cdot 20 + 2 \cdot 86 |F|) n < n^2$ pairs $(y, t)$ fail, so a
valid pair $(y, t)$ exists. Separating the $y$-only, $t$-only, and mixed
rows gives an inner success probability at least
$I=(1-14w)^2-8w-11\,520/n$ by independence of $y$ and $t$
and a union bound on the mixed rows and internal tests.

Finally, select the centres $R$ of the two outer $12$-vertex links
$P \to A_1$ and $B_3 \to Q$ in turn. For fixed distinct boundary pairs
$[C], [E]$, the doubled private forms $2R, R \pm C, R \pm E$ have four
distinct offsets, so no constant signed equality holds; zeros and
internal equalities exclude at most $25 \cdot 4 = 100$ values of $R$, and
each forbidden pair excludes at most $10$ values. Even at the second
outer link at most $|F| + 29$ pairs are forbidden, leaving
$n - 10(|F| + 29) - 100 > 0$ valid choices. Thus with
$u=1-5w-100/n$ the joint success probability is at least
$I(u-290/n)^2$. This is at least $C(w)$ since $I\le1$,
$u^2>0.77$ and $18\,480u^2>580$.
\end{proof}

We assemble four elementary probabilistic inequalities used throughout
this section.

\begin{lemma}[Concentration and avoidance tools]\label{lem:conc-tools}
\leavevmode
\begin{enumerate}
  \item \textup{(Read-$r$ H\"older concentration.)} Let
  $Y_1, \dots, Y_N \in [0, 1]$ be random variables defined on a product
  space of independent atoms such that each atom affects at most $r$ of
  the variables $Y_j$, and set $M \ge \sum_{j=1}^N \E[Y_j]$. Then
  for every $u \in \R$ with $|ru| \le 1$,
  \[
    \E\exp\!\Bigl(u \sum_{j=1}^N (Y_j - \E[Y_j])\Bigr)
      \le \exp(0.75\, r M u^2),
  \]
  and hence for every $t \in [0, M]$,
  \[
    \Pr\!\Bigl(\Bigl|\sum_{j=1}^N (Y_j - \E[Y_j])\Bigr|
      \ge t\Bigr) \le 2 \exp\!\Bigl(-\frac{t^2}{3 r M}\Bigr).
  \]
  \item \textup{($51$-colour affine concentration.)} Over an odd modulus
  $n$, assign each opposite pair $[x] \in \cI$ independently to one of
  $c + 1$ categories (and optionally an independent fair sign per pair),
  then condition on the exact category sizes. Conditioning costs at most
  $n^c$ in probability via successive binomial modes. Before
  conditioning, for any list of at most $5$ linear forms in $z \in \Z_n$
  with slopes in $\{\pm 1, \pm 2, \pm 1/2, \pm 1/4\}$ that are pairwise
  non-identical up to sign, the indicators $Y_z \in [0, 1]$ of prescribed
  category memberships on distinct nonzero opposite pairs have dependency
  graph of maximum degree at most $50$, hence admit a $51$-colouring into
  independent classes; for $M \ge \sum_z \E[Y_z]$ and
  $t \in [0, M]$, the pre-conditioning deviation probability is at most
  $2 \exp(-t^2 / (153 M))$.
  \item \textup{(Stopped adaptive exponential bound.)} Let
  $Z_1, \dots, Z_N$ be adapted random variables taking values in $[0, h]$
  whose conditional means satisfy
  $\sum_{i=1}^N \E[Z_i \mid \mathcal{F}_{i-1}] \le M$ on every
  history (padded by zeros after any stopping time). Then for every
  $z \in (0, 0.30]$ and $v > 0$,
  \begin{equation}\label{eq:adaptive-exp}
    \Pr\!\Bigl(\sum_{i=1}^N Z_i \ge v\Bigr)
      \le \exp\!\Bigl(-\frac{zv - (z + 0.6 z^2)M}{h}\Bigr).
  \end{equation}
  In particular, taking $z = 0.01$ gives
  $\Pr(\sum_{i=1}^N Z_i \ge 1.1 M + y) \le \exp(-y / (100 h))$ for every
  $y > 0$.
  \item \textup{(Pair-event induction.)} Let $(X_v)_{v \in S}$ be
  independent random variables indexed by a finite set $S$, and for each
  unordered pair $\{u, v\} \subset S$ let $E_{uv}$ be a conflict event
  depending only on $(X_u, X_v)$. Write
  $P(A) = \Pr\bigl(\bigcap_{\{a,b\} \subset A} \overline{E_{ab}}\bigr)$
  for $A \subseteq S$. If there exists $\theta \in (0, 1)$ such that
  $\sum_{u \in S \setminus \{v\}} \Pr(E_{uv}) \le \theta(1 - \theta)$ for
  every $v \in S$, then $P(A) \ge \theta\, P(A \setminus \{v\}) > 0$ for
  every $v \in A \subseteq S$. Moreover, for every subset $J \subseteq S$
  of size $j$ and every nonnegative function $f$ of $(X_v)_{v \in J}$,
  \[
    \E\!\Bigl[f \;\Big|\; \bigcap_{\{a,b\} \subset S}
      \overline{E_{ab}}\Bigr] \le \theta^{-j}\,\E[f].
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), integrate out the independent atoms one at a time, applying
H\"older's inequality with exponent $r$ at each atom (padding by factors
of $1$ when fewer than $r$ indicators depend on that atom); this yields
\[
  \E\exp\!\Bigl(u \sum_j (Y_j - \E[Y_j])\Bigr)
    \le \prod_j \bigl(\E\,e^{ru(Y_j - \E[Y_j])}\bigr)^{1/r}.
\]
Using $e^x - 1 - x \le 0.75 x^2$ on $|x| \le 1$ and the variance bound
$\Var(Y_j) \le \E[Y_j]$, each factor is at most
$\exp(0.75 r u^2 \E[Y_j])$, and setting $u = \pm t / (1.5 r M)$
(which satisfies $|ru| \le 1$ for $t \le M$) yields the tail bound.

For (ii), each unit-slope form maps at most two residues $z$ to a given
opposite pair $[x]$, so each pair $[x]$ appears in at most $10$
indicators $Y_z$, and each $z$ shares an index with at most
$5 \cdot 10 = 50$ other arguments $z'$. Greedy $51$-colouring partitions
the sum into $51$ sums of independent $[0, 1]$ variables; applying
H\"older's inequality over the $51$ colour classes and the Chernoff bound
$e^x - 1 - x \le 0.75 x^2$ on $|x| \le 1$ yields the bound
$2 \exp(-t^2 / (153 M))$.

For (iii), convexity of $x \mapsto e^{zx}$ on $[0, 1]$ gives
$e^{z Z_i / h} \le 1 + (e^z - 1) Z_i / h \le \exp((z + 0.6 z^2) Z_i / h)$
for $z \in (0, 0.30]$. Multiplying conditional expectations step by step
yields
$\E\exp((z \sum Z_i - (z + 0.6 z^2) M)/h) \le 1$, and Markov's
inequality gives~\eqref{eq:adaptive-exp}. At $z = 0.01$ and
$v = 1.1 M + y$, we have
$zv - (z + 0.6 z^2)M = 0.00094 M + 0.01 y \ge 0.01 y$.

For (iv), we induct on $|A|$. The base $|A| \le 1$ is immediate since
$P(A) = 1$. For $v \in A$, dropping all conflict events involving $v$
except one at a time and using independence between $(X_u, X_v)$ and
$(X_a)_{a \in A \setminus \{u, v\}}$ gives
\[
  P(A) \ge P(A \setminus \{v\})
    - \sum_{u \in A \setminus \{v\}} \Pr(E_{uv})\,
      P(A \setminus \{u, v\}).
\]
By the induction hypothesis on $A \setminus \{v\}$,
$P(A \setminus \{u, v\}) \le \theta^{-1} P(A \setminus \{v\})$ for every
$u \in A \setminus \{v\}$. Substituting this yields
$P(A) \ge \bigl(1 - \theta^{-1}\theta(1 - \theta)\bigr)
P(A \setminus \{v\}) = \theta\, P(A \setminus \{v\})$. Finally, for a
nonnegative function $f$ of $(X_v)_{v \in J}$, dropping all conflicts
touching $J$ in the numerator gives
$\E[f \mathbf{1}_{\bigcap \overline{E_{ab}}}] \le
\E[f]\, P(S \setminus J)$, while iterating the step bound $j$
times gives $P(S) \ge \theta^j P(S \setminus J)$.
\end{proof}

\subsection{Geometric-window \texorpdfstring{$3$}{3}-uniform matching and co-degree square reweighting}

We replace the single-scale matching lemma (\cref{lem:nibble}) on
$3$-uniform hypergraphs by geometric stopping windows, eliminating the
logarithmic factor lost when bounding the entire horizon at maximum
variance, and we add an edge-subfamily tracking bound for inactive
packings.

\begin{lemma}[Geometric-window $3$-uniform matching]\label{lem:geom-matching}
Let $n \ge 10^{32}$ and $L = \log_{10} n$, and let $\cH$ be a
nonnegative weighted $3$-uniform multihypergraph on at most $n$ vertices
with weighted degrees $d(v)$ and pair codegrees $d(v, w)$.
\begin{enumerate}
  \item \textup{(Main exact-degree run.)} Suppose $d(v) = 1$ for every
  $v$, and $d(v, w) \le R_0 = \eta^2 / (B L)$ for all $v \ne w$, where
  either
  \begin{itemize}
    \item \textup{(a)} $n \ge 10^{36}$, $\eta = 2.2 \cdot 10^{-6}$,
    $B = 40\,000$, $Q_0 = 95\,000 L / \eta$; or
    \item \textup{(b)} $10^{-24} < \eta < 10^{-8}$, $B = 1.4 \cdot 10^6$,
    $Q_0 = 3 \cdot 10^5 L / \eta$.
  \end{itemize}
  Then for any collection of at most $2n$ vertex subsets $U$ with
  prescribed upper bounds $Q \ge \max(|U|, Q_0)$, $\cH$ admits a matching
  missing at most $\eta Q$ vertices in each $U$.
  \item \textup{(Protected approximate-degree run.)}
  \begin{itemize}
    \item \textup{(a)} If $n \ge 10^{36}$, $d(v) = 1 \pm 0.008$, and
    $d(v, w) \le 4.2 \cdot 10^{-9}(36 / L)$, then $\cH$ admits a matching
    covering at least $0.904$ of its vertices.
    \item \textup{(b)} If $d(v) = 1 \pm 0.0037$ and
    $d(v, w) \le 3 \cdot 10^{-11}(60 / L)$, then $\cH$ admits a matching
    covering at least $0.78$ of its vertices.
  \end{itemize}
  \item \textup{(Inactive packing with edge-subfamily bounds.)} Let
  $10^{-28} \le \eta \le 0.02$, $d(v) = 1 \pm 10^{-4}\eta$, and
  $d(v, w) \le \eta^2 / (2 \cdot 10^{10} L)$. Given at most $2n$ vertex
  subsets $U$ with $Q \ge \max(|U|, 10^5 L / \eta)$ and at most $3n$
  edge subfamilies $\mathcal{B}$ of initial total weight at most $B$
  satisfying $10^{-6} B > 30 \log n$, $\cH$ admits a matching missing at
  most $2\eta Q$ vertices in each $U$ and using at most $2B$ edges from
  each $\mathcal{B}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In every case run the equalised-deletion nibble of \cref{lem:nibble} at
step size $a = n^{-3}$ with deterministic schedule $b_0 = 1$,
$\delta_i = \epsilon + \sigma b_i$, $H_i = 1 + \delta_i$,
$b_{i+1} = b_i e^{a H_i}$, and $q_i = e^{-2 a H_i} > 0.999$ up to a
horizon $s_*$: in round $i$, independently mark each surviving edge of
weight $w$ with probability $1 - e^{-a w}$ and each surviving vertex $v$
with probability $1 - e^{-a(H_i - d_i(v))}$, delete all touched vertices,
keep isolated marked edges, and rescale surviving weights by $1/q_i$.
Stop immediately if any live vertex has $|d_i(v) - 1| > \delta_i$ or if
any tracked set or subfamily check fails, padding subsequent martingale
increments by zero. On non-stopped histories, current pair codegrees are
bounded deterministically by $C_i = b_i^2 R_0$; for a live vertex $v$,
the round-$i$ conditional drift of its would-be next degree lies in
$[0, 2 a H_i C_i]$, each mark-by-mark centred exposure is bounded by
$3 C_i / q_i$, and the round-$i$ conditional variance sum is at most
$6 a H_i^2 C_i / q_i^2$. From the recurrence $b_{i+1} = b_i e^{a H_i}$
we have the exact summation inequalities
\[
  \sum_{i < t} a H_i b_i^2 \le \frac{b_t^2}{2}, \qquad
  \sum_{i < t} a H_i b_i \le b_t - 1.
\]
When $1/b_{i+1} \ge (1 - (1 + \epsilon)a)/b_i - a\sigma$, the reciprocal
recurrence gives $1/b_t \ge (1 - (1 + \epsilon)a)^t - \sigma/(1 + \epsilon)$.

For (i), set $\epsilon = 0$ and use geometric windows
$R \le b_t < 1.01 R$ with $R = 1.01^j$: for each window, sum the centred
degree innovations from round $0$ up to the last round $t \le s_*$ with
$b_t < 1.01 R$, normalised by $\sigma R$. The whole-window variance is at
most $3(\max H_i) \cdot 1.01^2 R_0 / (0.999^2 \sigma^2)$, and the
cumulative drift in units of $\sigma b_t$ is at most
$2 (\max H_i) R_0 b_{s_*} / \sigma$. Stop each tracked subset $U$ if
$b_i |U_i| > 1.06 Q$; the martingale $b_i |U_i|$ has single-exposure
bound $3 b_{i+1}$ and total variance at most
$3 \cdot 1.06 (\max H_i) (b_{s_*} / 0.999^2) Q$.
\begin{itemize}
  \item In profile~(a), take $\sigma = \eta / 40$ and
  $s_* = \lceil \log(6/\eta)/a \rceil$. Then $a s_* < 15$,
  $6/\eta \le b_{s_*} < 7.1/\eta$, $H_i < 1.18$, and $2000$ windows cover
  the horizon ($1.01^{2000} > 7.1/\eta$). The normalised drift is below
  $0.01$, exposures scaled by $5.8 L$ have magnitude below $0.13$, and
  window variance is below $0.145 / L$. Using
  $e^x \le 1 + x + 0.53 x^2$ on $|x| \le 0.13$, each signed prefix
  crossing of $0.98$ has probability below $e^{-3 L}$
  ($5.8 \cdot 0.98 - 0.53 \cdot 5.8^2 \cdot 0.145 > 3$). For each set
  $U$, variance is at most $27 Q / \eta$; parameter $\eta / 1200$ bounds
  a $0.06 Q$ crossing by $\exp(-0.000031 \eta Q) < e^{-2.9 L}$ via
  $e^x \le 1 + x + x^2$ on $|x| \le 1$. Singleton conditional means sum
  to at most $2 \cdot 1.06 \cdot 15 \eta Q / 40 < 0.796 \eta Q$; at
  parameter $0.02$ ($e^{0.02} - 1 < 0.02021$), exceeding $0.81 \eta Q$
  costs below $\exp(-0.0001 \eta Q)$. Intersecting marked edge pairs have
  expectation below $40 / n^2$. Summing over $4000 n$ degree windows,
  $2n$ sets, and edge pairs gives failure probability below $1$, and
  $(1.06 / 6 + 0.81)\eta Q < \eta Q$.
  \item In profile~(b), take $\sigma = \eta / 180$ and
  $s_* = \lceil \log(8/\eta)/a \rceil$. Then $a s_* < 58$,
  $8/\eta \le b_{s_*} < 10/\eta$, $H_i \le 1.125$, and $6400$ windows
  cover the horizon ($1.01^{6400} > 10^{25}$). Indeed,
  $\log(1-a)\ge-a-a^2$ gives
  $1/b_{s_*}\ge(1-a)^{s_*}-\sigma
  \ge(1/8-10^{-8}-1/180)\eta>\eta/10$.
  The factors of $\eta$ cancel in the window variance bound and
  in the exposure bound $3(1.01 R)^2R_0/(0.999\sigma R)$
  with $R\le10/\eta$. Normalised drift is below
  $0.01$, exposures scaled by $8 L$ have magnitude below $0.1$, and
  window variance is below $0.104 / L$; signed prefix crossings of $0.90$
  cost below $e^{-3.6 L}$. Set variance is at most $40 Q / \eta$
  (parameter $\eta / 2000$ gives tail $e^{-2 \cdot 10^{-5} \eta Q}$),
  singleton means total at most
  $2 \cdot 1.06 \cdot 58 \eta Q / 180 < 0.75 \eta Q$ (parameter $0.1$
  gives exceeding $0.85 \eta Q$ probability $< e^{-0.001 \eta Q}$), and
  expected intersecting edge pairs are below $116 / n^2$. Since
  $(1.06 / 8 + 0.85)\eta Q < \eta Q$, the matching exists.
\end{itemize}

For (ii)(a), take $\epsilon = 0.008$, $\sigma = 0.0075$,
$s_* = \lceil 4/a \rceil$, and $500$ windows with no set checks. The
reciprocal recurrence gives $e^4 \le b_{s_*} < 100$ and $H_i < 1.8$;
drift is below $0.001$, exposures scaled by $10 L$ are below $0.1$, and
window variance is below $0.015 / L$, so signed prefix crossings of
$0.95$ cost below $e^{-8 L}$, yielding success probability above $0.99$.
On non-stopped histories, expected surviving fraction at round $i$ is at
most $1/b_i \le e^{-a i}$, so the expected miss fraction multiplied by
the success indicator is at most
$e^{-4} + 2(0.008 \cdot 1.00001 + 0.0075 \cdot 4.001) + 10^{-20} <
0.99 \cdot 0.096$, giving a matching covering at least $0.904$ of the
vertices. For (ii)(b), take $\epsilon = 0$, $\sigma = 1/100$,
$s_* = \lceil \log(8)/a \rceil$ ($a s_* < 3$, $8 \le b_{s_*} < 9$,
$H_i \le 1.125$), and normalise each round by $\delta_i$ directly:
drift is below $0.001$, exposures scaled by $15 L$ are below $0.01$, and
total normalised variance is below $0.001 / L$, so signed prefix
crossings of $0.28$ cost below $e^{-3 L}$ (summation by parts absorbs
$0.37 + 2 \cdot 0.28 + 0.001 < 1$, giving success probability $> 0.9$).
Writing $M$ for the number of vertices (the empty case is immediate),
the expected miss count times the success indicator is at most
$(1/8 + 6/100) M + 36 / n^2 < 0.9 \cdot 0.22 M$, yielding coverage at
least $0.78$.

For (iii), set $\epsilon = 0$, $\sigma = \eta / 400$, and
$s_* = \lceil \log(10/\eta)/a \rceil$ ($a s_* < 68$,
$10/\eta \le b_{s_*} < 11/\eta$, $H_i < 1.055$). Normalising each round
by $\delta_i$ gives drift below $5 \cdot 10^{-6} a / L$, exposures below
$10^{-6} / L$, and total normalised variance below $0.004 / L$; at
parameters $\pm 35 L$, signed prefix crossings of $0.30$ cost below
$e^{-5 L}$, absorbing initial error $0.04$ via summation by parts.
For $b_i|U_i|$ the same variance bound as in (i) is below $40Q/\eta$.
At parameter $\eta/1000$ each scaled exposure is at most $0.033$,
so a $0.06Q$ crossing costs at most
$\exp[-(60-0.53\cdot40)10^{-6}\eta Q]\le e^{-3.88L}$.
Singleton means sum to at most $2\cdot1.06\cdot68\eta Q/400$.
Parameter $0.1$ bounds the probability of more than $0.5\eta Q$
singletons by $e^{-0.01\eta Q}$. Survivors add at most
$1.06\eta Q/10$ misses. The expected number of intersecting
marked edge pairs is below $136/n^2$. For each edge
subfamily $\mathcal{B}$, let $W_i$ be its surviving total weight, and
stop if $W_i > 2B$. Each surviving edge of $\mathcal{B}$ survives round
$i$ with probability at most $\exp(-a(3 H_i - 3 C_i))$, so after
rescaling by $1/q_i$ the conditional drift of $W_i$ is at most
$-0.9 a W_i \le 0$. Exposing marks one at a time, each centred increment
has magnitude at most $3 H_i / q_i < 4$ and total predictable variance
over the stopped history is at most $32 \cdot 68 B$. At exponential
parameter $10^{-5}$, a positive prefix crossing of $0.2 B$ costs at most
$\exp((-10^{-5} \cdot 0.2 + 10^{-10} \cdot 32 \cdot 68) B) <
e^{-10^{-6} B}$. Because drift is at most $-0.9 a W_i$, avoiding a
$0.2 B$ positive crossing precludes $W_i > 2B$ and also enforces
$\sum_{i < s_*} a W_i \le 1.2 B / 0.9 < 1.34 B$. By conditional
independence of edge marks and $e^{0.1} - 1 < 0.11$, the probability of
more than $2B$ marked edges in $\mathcal{B}$ while
$\sum a W_i < 1.34 B$ is at most
$\exp((0.11 \cdot 1.34 - 0.2) B) < e^{-0.05 B}$. Since
$10^{-6} B > 30 \log n$, summing over all $3n$ subfamilies keeps total
failure probability below $1$.
\end{proof}

Next, we establish the unified two-step co-degree square reweighting
lemma that replaces switch-routing degree equalisation in both
undisturbed layers and disturbed terminal layers.

\begin{lemma}[Two-step co-degree square reweighting]\label{lem:codegree-square}
Work modulo an odd integer $n$ in one of two unweighted $3$-uniform
hypergraphs of original pair codegrees $d_0(v, w) \le 2$:
\begin{itemize}
  \item \textup{(Form~1)} three disjoint parts $I_1, I_2, I_3 \subset \cI$
  whose edges are orientable zero-sum triples;
  \item \textup{(Form~2)} a set $T \subset \Z_n \setminus \{0\}$ of
  signed positions (possibly containing both signs at some opposite pairs
  and one sign at others) and a set $W \subset \cI$ disjoint from the
  opposite pairs of $T$, whose edges are triples $\{x, y, [x-y]\}$ with
  $[x] \ne [y]$.
\end{itemize}
Let $D = \alpha^2 n$ with $0 < \alpha \le 1$ and
$\alpha^3 n \ge 10^8$. Give each original part $J$ a parameter
$q_J \le \hat{u} \alpha$ with $\hat{u}\le1.025$ such that $|J| \le q_J n / 2$ for an
opposite-pair part or $|J| \le q_J n$ for $T$. Suppose every original
degree is at most $\hat{u} D$ and every three-translate test (three
affine forms $z+b_j$ with distinct offsets in $\Z_n$ assigned to original
parts $J_1, J_2, J_3$, counted over distinct nonzero opposite pairs) lies
in $(1 \pm \varepsilon_{\mathrm{tr}}) n \prod_{i=1}^3 q_{J_i}$. Let $A_0$
be the normalised original off-diagonal pair-codegree matrix with entries
$d_0(v, w) / D$. Then there exists a block-constant matrix $K_0$
(constant on each ordered pair of parts) satisfying
\begin{equation}\label{eq:codegree-sq}
  \|A_0^2 - K_0\|_{\infty \to \infty}
    \le 4 \hat{u}^4\,\varepsilon_{\mathrm{tr}}
        + \frac{310}{\alpha^3 n} + \frac{20}{D}
    =: \varepsilon_{\mathrm{sq}}.
\end{equation}
Restrict to a balanced subsystem by deleting vertices and, optionally,
further triples (nonempty equal-sized parts in
Form~1, or $|T'| = 2|W'| > 0$ in Form~2) with normalised retained degree
vector $d / D$ (entries in $[m_*, u_*]$ and within-part spread at most
$\Delta$) and maximum retained vertex degree loss at most $\Delta D$.
Then the retained triples admit strictly positive weights giving every
retained vertex exact degree $1$ and every pair codegree at most
$R_{\mathrm{pair}}$ in each of the following regimes:
\begin{enumerate}
  \item \textup{(Oscillation inversion.)} $\varepsilon_{\mathrm{sq}} \le
  0.016$, $\hat{u} \le 1.000003$, $m_* \ge 0.96799$, $u_* \le 1.000003$,
  $\Delta \le 0.0321$: gives $R_{\mathrm{pair}} = 3.2 / D$.
  \item \textup{(Centred sup-norm inversion.)}
  $\varepsilon_{\mathrm{sq}} \le 0.006$, $\hat{u} \le 1.01$,
  $m_* \ge 0.968$, $u_* \le 1.01$, $\Delta \le 0.032$: gives
  $R_{\mathrm{pair}} = 7 / D$.
  \item \textup{(Spectral and pointwise inversion in Form~2.)}
  $\varepsilon_{\mathrm{sq}} \le 0.006$, $\varepsilon_{\mathrm{tr}} \le
  0.001$, $\hat{u} = u_* \le 1.025$, $m_* \ge 0.936$, $\Delta \le 0.064$,
  retained vertex count $N' \le 1.5\alpha n$, and common retained part
  mean $\bar{d} \le 1.000001$: gives $R_{\mathrm{pair}} = 7 / D$.
  \item \textup{(Spectral and pointwise inversion in Forms~1 and~2.)}
  $\varepsilon_{\mathrm{sq}} \le 0.019$, $\varepsilon_{\mathrm{tr}} \le
  0.0045$, $\hat{u} = u_* \le 1.00001$, $m_* \ge 0.93$,
  $\Delta = u_* - m_*$, retained vertex count $N' \le 1.5\alpha n$, and
  original part parameters at most $(1 + 10^{-12})\alpha$: gives positive
  edge weights below $2.1 / D$ (hence $R_{\mathrm{pair}} = 4.2 / D$, or
  $2.1 / D$ whenever all double-completion triples have been removed).
\end{enumerate}
\end{lemma}

\begin{proof}
To establish~\eqref{eq:codegree-sq}, count two-step walks in $D^2 A_0^2$
between two vertices on distinct opposite pairs. In Form~2, writing
$p = q_T$ and $q = q_W$, the block values of $D^2 K_0$ are:
\begin{itemize}
  \item $(T, T)$: $n(p q^2 + 2 q p^2)$ (a middle position $z \in T$ with
  $[z - x], [z - y] \in W$, or a middle resource $[z] \in W$ with
  $x + z, y \pm z \in T$, summing the two signs);
  \item $(T, W)$ and $(W, T)$: $2 n p^2 q$ (a middle position $z \in T$
  with $[z - x] \in W$ and $z \pm y \in T$);
  \item $(W, W)$: $4 n p^3$ (a middle position $z \in T$ with
  $z \pm x, z \pm y \in T$).
\end{itemize}
In Form~1, for $[x] \in I_i$ and $[y] \in I_j$, each middle part $I_l$
($l \notin \{i, j\}$) contributes $2 n q_{I_l} q_{I_u} q_{I_v}$ (half the
sum of the four signed patterns $[z] \in I_l$, $[z \pm x] \in I_u$,
$[z \pm y] \in I_v$, where $I_u$ completes $\{i, l\}$ and $I_v$ completes
$\{j, l\}$). When $[x] \ne [y]$ are nonzero, all three normalised forms
in each pattern have distinct offsets; discrepancies from repeated
nonzero pairs or collisions with $[x], [y]$ cost at most $100$ per entry
before dividing by $D^2$ (summing to at most $310 / (\alpha^3 n)$ across
all parts in a row). Equal-pair entries occur at most twice per row
(actual entry at most $2 \cdot 2 \hat{u} / D$, block entry at most
$4 \hat{u}^3 / (\alpha n)$), contributing at most $20 / D$, and the block
matrix $K_0$ has row sums at most $4 \hat{u}^4$, giving~\eqref{eq:codegree-sq}.

Write $M$ for the retained edge--vertex incidence matrix, $A$ for the
normalised retained off-diagonal pair-codegree matrix, and
$E = \operatorname{diag}(d / D - \mathbf{1})$, so
$M^{\mathsf T} M / D = I + O$ with $O = A + E$. Let $\mathcal{H}_0$ be
the subspace of vectors with unweighted mean zero on each part, and let
$Q$ subtract the grand mean. By balance of the retained parts,
$M^{\mathsf T}$ maps into vectors whose part means agree, so
$B_0 = Q O|_{\mathcal{H}_0}$ preserves $\mathcal{H}_0$ and
$Q(d / D) \in \mathcal{H}_0$. Extending any $h \in \mathcal{H}_0$ by zero
on deleted vertices preserves zero part sums, so $K_0 h = 0$, while
$0 \le A^2 \le A_0^2$ entrywise with missing row sum at most
$4(\hat{u}^2 - m_*^2)$, by comparing the original and retained
two-step row sums at a retained vertex. This uses only entrywise
domination and so allows the further triple deletions.

For (i), use the oscillation norm $X(h) = \max h - \min h$ on
$\mathcal{H}_0$, which satisfies $\|h\|_\infty \le X(h)$ and is invariant
under $Q$. A nonnegative matrix with row sums at most $c$ contracts $X$
by at most $c$ (and likewise after negation). Splitting $A_0^2 - K_0$
into positive and negative parts gives
$X(A^2 h) \le (2\varepsilon_{\mathrm{sq}} + 4(\hat{u}^2 - m_*^2)) X(h)$.
With $v = 0.0321$, the positive and negative row bounds of $E$ sum to at
most $v$, those of $A E + E A$ to at most $4.004 v$, and $E^2$ costs
$v^2$. Since $O \mathbf{1} = 2\mathbf{1} + 3 E \mathbf{1}$ and $O$ is
symmetric, the grand mean of $O h$ has magnitude at most $3 v X(h)$, and
$X(O \mathbf{1}) \le 3v$. Hence $\|B_0\|_X \le 2.001 + v$ and
\[
  \|B_0^2\|_X \le 0.032 + 4(1.000003^2 - 0.96799^2)
    + 4.004 v + 10 v^2 < 0.425.
\]
Setting $h = -(I + B_0)^{-1} Q(d/D)$ gives
$\|h\|_\infty \le X(h) \le v(1 + 2.001 + v)/(1 - 0.425) < 0.17$. Giving
each retained edge $e$ weight $1 + \sum_{u \in e} h_u > 0$ makes all
degrees equal to a common value exceeding
$(0.96799 - 3v \cdot 0.17) D > 0.95 D$; normalising by this common degree
yields pair codegrees below $2(1 + 3 \cdot 0.17) / (0.95 D) < 3.2 / D$.

For (ii) take the common upper bound $\Delta=0.032$, so
$\|E\|_\infty\le\Delta$. On $\mathcal{H}_0$ the sup norm gives
\[
  \|O^2|_{\mathcal{H}_0}\|_\infty \le 0.006 + 4(1.01^2 - 0.968^2)
    + 4 \cdot 1.01 \Delta + \Delta^2 < 0.469.
\]
For $x \in \mathcal{H}_0$, the grand mean $c(x) = \operatorname{avg}(O x)
= 3 \operatorname{avg}(E x)$ satisfies $|c(x)| \le 1.5 \Delta \|x\|_\infty$
(subtracting each part's midpoint of $E$), so $\|B_0\|_\infty \le 2.1$
and, from $B_0^2 x = O^2 x - c(x) O \mathbf{1} - c(B_0 x) \mathbf{1}$,
\[
  \|B_0^2\|_\infty \le 0.469 + 1.5 \Delta (2 + 3\Delta + 2.1) < 0.671.
\]
Thus $x = -(I + B_0)^{-1} Q(d/D)$ has
$\|x\|_\infty \le 0.032(1 + 2.1)/(1 - 0.671) < 0.31 < 1/3$, so weights
$1 + \sum_{u \in e} x_u \in (0, 2)$ equalise degrees to at least
$(1 - \Delta - 3\Delta \cdot 0.31) D > 0.93 D$, giving normalised pair
codegrees at most $4 / (0.93 D) < 7 / D$.

For (iii), write $d_i$ for the normalised retained degree (in
$[m_*, u_*]$) and set $P = \operatorname{diag}(1/d) A$ (row sums $2$).
Then $P$ is self-adjoint in the probability measure
$\pi_i = d_i / (N' \bar{d})$, which assigns mass $2/3$ to $T'$ and $1/3$
to $W'$. The subspace $\mathcal{H}$ of vectors with $\pi$-mean zero on
each part is $P$-invariant, since the part row-mass matrix is
$\bigl(\begin{smallmatrix} 1 & 1 \\ 2 & 0 \end{smallmatrix}\bigr)$.
Extending $x \in \mathcal{H}$ by zero to deleted vertices, its unweighted
Euclidean projection onto the original part constants has norm at most
$\Delta \|x\|_2 / (2 m_*)$ (by subtracting each part's degree midpoint in
the $\pi$-mean identity and applying Cauchy--Schwarz), so
\[
  \|A_0 x\|_2^2 \le \bigl(0.006 + 4 \hat{u}^4 (\Delta / (2 m_*))^2\bigr)
    \|x\|_2^2 < 0.106^2 \|x\|_2^2.
\]
On retained rows and columns, $A_0 - A$ is symmetric nonnegative with row
sums at most $2 \Delta$, so $\|A x\|_2 \le (0.106 + 2\Delta) \|x\|_2$ and
hence $\|P|_{\mathcal{H}}\|_{2,\pi} \le (0.106 + 2\Delta)/m_* \le 0.25$.

Next write $r_{ij} = (P^2)_{ij} / \pi_j$, whose $\pi$-mean over the block
of $(i, j)$ is given by
$\bigl(\begin{smallmatrix} 9/2 & 3 \\ 3 & 6 \end{smallmatrix}\bigr)$
(call these block constants $b_{ij}$). For distinct opposite pairs,
$(P^2)_{ij} \le (A_0^2)_{ij} / m_*^2$,
$1/\pi_j \le 1.5\alpha n \bar{d} / m_*$, and the walk counts give
$r_{ij} \le C b_{ij}$ with
$C = 1.002 \hat{u}^3 \bar{d} / m_*^3 < 1.316$. At most two equal-pair
exceptions per row satisfy $(P^2)_{ij} \le 4 \hat{u} / (D m_*^2) < 5 / D$,
contributing at most $81 / (\alpha^3 n)$ to $\sum_j \pi_j r_{ij}^2$.
Since $\sum_j \pi_j b_{ij}^2 \le 18$,
\[
  \sum_j \pi_j (r_{ij} - b_{ij})^2
    = \sum_j \pi_j r_{ij}^2 - \sum_j \pi_j b_{ij}^2
    \le 18(C - 1) + \frac{81}{\alpha^3 n} < 2.39^2,
\]
and subtracting $b_{ij}$ against $x \in \mathcal{H}$ gives
$\|P^2 x\|_\infty \le 2.39 \|x\|_{2,\pi}$. Now
$g_i = \bar{d} / d_i - 1 \in \mathcal{H}$ satisfies
$\|g\|_\infty \le \Delta / m_*$ and $\|g\|_{2,\pi} \le \Delta / (2 m_*)$.
Solving $(I + P) x = g$ in $\mathcal{H}$ gives
$\|x\|_{2,\pi} \le \|g\|_{2,\pi} / 0.75$, and therefore from
$x = g - P g + P^2 x$,
\[
  \|x\|_\infty \le \frac{3 \Delta}{m_*}
    + \frac{2.39 \Delta}{2 m_* \cdot 0.75} < 0.315 < \frac{1}{3}.
\]
Assigning each retained edge $e$ weight $(1 + \sum_{i \in e} x_i) /
(\bar{d} D) > 0$ yields exact unit degrees $d_i(1 + x_i + (P x)_i) /
\bar{d} = 1$ and pair codegrees at most $4 / (\bar{d} D) < 7 / D$.

For~(iv), apply the identical $\pi$-weighted operator $P =
\operatorname{diag}(1/d) A$ on the invariant subspace $\mathcal{H}$ of
vectors with $\pi$-mean zero on each part (in Form~1, the three parts
each carry $\pi$-mass $1/3$, the part row-mass matrix has $0$ on the
diagonal and $1$ off the diagonal, and the block constants $b_{ij}$ of
$(P^2)_{ij}/\pi_j$ equal $6$ on the diagonal and $3$ off the diagonal,
still satisfying $\sum_j \pi_j b_{ij}^2 \le 18$). With $m_* = 0.93$,
$u_* = 1.00001$, and $\Delta = u_* - m_*$, the block approximation
$K_0$ has operator norm at most $4 u_*^2$, yielding
$\|P|_{\mathcal{H}}\|_{2,\pi} \le
(\sqrt{0.019 + u_*^2(\Delta/m_*)^2} + 2\Delta)/m_* < 0.35$. On distinct
opposite pairs, $r_{ij} \le C b_{ij}$ with
$C = 1.006 u_*^3 / m_*^3$ (using $\bar{d} \le u_*$ and tolerance
$0.0045$), while equal-pair entries contribute at most
$100 / (\alpha^3 n)$ to $\sum_j \pi_j r_{ij}^2$, so
$\|P^2 x\|_\infty \le \sqrt{18(C - 1) + 100/(\alpha^3 n)}\,\|x\|_{2,\pi}
< 2.2 \|x\|_{2,\pi}$. Because $g_i = \bar{d}/d_i - 1$ has range
containing $0$ of width at most $u_* \Delta / m_*^2$ and $P$ has row sum
$2$, we have $\|g - P g\|_\infty \le 2 u_* \Delta / m_*^2$ and
$\|x\|_\infty \le 2 u_* \Delta / m_*^2 + 2.2 \Delta / (2 m_* \cdot 0.65)
< 0.30 < 1/3$. Thus every edge weight $(1 + \sum_{i \in e} x_i) /
(\bar{d} D)$ is positive and below $(1 + 3 \cdot 0.30)/(m_* D) < 2.1 / D$.
\end{proof}

\subsection{Six-neighbour Hall template, twelve-step exchanges, and exact layers at \texorpdfstring{$10^{32}$}{10\textasciicircum 32}}

\begin{lemma}[Six-neighbour bipartite Hall template]\label{lem:hall6}
For every integer $s \ge 10^6$, consider three left groups of size $s$
and four right groups of size $s$ partitioned into $X$ (two groups) and
$Y$ (two groups). Draw independent uniform perfect matchings between each
left--right group pair: one matching into each $X$-group and two
matchings into each $Y$-group, giving each left vertex a list of $6$
right neighbours (with repetitions permitted). With positive probability,
every subset $X' \subset X$ of size $s$ admits a perfect matching from
all $3s$ left vertices onto $Y \cup X'$. The same holds at scale $2s$.
\end{lemma}

\begin{proof}
For a left subset of size $1 \le j \le s$, demand at least $j$ neighbours
in $Y$ alone. Confining $a$ vertices in one left group to $b$ vertices in
one right group under a uniform matching has probability at most
$(b/s)^a \exp\bigl(-\tfrac{1}{2} a(a-1)(1/b - 1/s)\bigr)$, and
$\binom{M}{j} \le (e M / j)^j e^{-j^2 / (2M)}$. Multiplying the two
matchings per group pair and applying AM--GM on the destination
proportions gives failure probability at most
\[
  \binom{3s}{j}\binom{2s}{j}\Bigl(\frac{x}{2}\Bigr)^{4j}
    e^{-j(1/3 - 1/j)(4 - 2x)}
  \le \Bigl[\frac{6 e^2}{16} x^2
    e^{-5x/12 - (1/3 - 1/j)(4 - 2x)}\Bigr]^j
\]
for $x = j/s$ ($j \ge 3$); dropping the exponential improvements for
$x \le 1/8$ gives base below $0.05$, and monotonicity on $[1/8, 1]$ gives
base below $0.96$ (accounting for $e^{4/1250} < 1.01$).

For left subsets of size $3s - u$ with $1 \le u < 2s$ ($u = 0$ cannot
fail), a Hall failure forces at least $u$ right vertices whose every
neighbour lies in the left complement $U$ of size $u$. Each tested right
group has size at most $u/3$ (confined into each left group), so the
fraction $\rho$ of tested vertices in $Y$ satisfies
$\rho \in [1/3, 2/3]$, and at least $4u$ matched images are confined. For
$u \le s/8$, AM--GM gives failure probability at most
$\binom{3s}{u}\binom{4s}{u} (u/(3s))^{4u} < 0.02^u$. For $s/8 < u < 2s$,
write $q = u/(3s)$, let $q_i$ be the three left proportions and $t_j$ the
four right proportions, and let $H(p) = -p\log p - (1-p)\log(1-p)$.
Confining $t_j s$ right vertices into $q_i s$ left vertices costs at most
$(s+1)\exp(s[q_i H(t_j/q_i) - H(t_j)])$. Averaging over $q_i$ by
concavity of the entropy perspective and over each like pair of $t_j$ by
concavity of $3 m q H(t/q) - (3m - 1) H(t)$ ($m = 1, 2$) bounds the total
failure probability at size $u$ by $(s+1)^{25} \exp(s \max_\rho F(q,\rho))$,
where
\begin{multline*}
  F(q, \rho) = 3 H(q) - 10 H(3\rho q / 2) - 4 H(3(1-\rho)q / 2)\\
    + 12 q H(3\rho / 2) + 6 q H(3(1-\rho) / 2).
\end{multline*}
Differentiating $F/q$ in $q$ gives
$q^2 \partial_q(F/q) = 3\log(1 - q) - 10\log(1 - 3\rho q/2) -
4\log(1 - 3(1-\rho)q/2) > -5q + 7q > 0$ on $0 < q \le 2/3$. At $q = 2/3$,
the concave function $\rho \mapsto F(2/3, \rho)$ has value in
$(-0.797, -0.796)$ and derivative in $(-0.331, -0.330)$ at $\rho = 3/7$,
so its tangent stays everywhere below $-0.69$; hence $s F < -u/3$. Since
$s \ge 10^6$, summing over all four ranges yields total failure
probability strictly below $1$.
\end{proof}

We also record the twelve-step exchanges and their component-local and
raw moment estimates, which supply both the undisturbed layer lemma
(\cref{prop:e16}) and the early terminal selectors in
\cref{prop:inter-32}.

\begin{lemma}[Twelve-step exchanges and linked moments]\label{lem:twelve-step}
Over an odd modulus $n$, use the $12$-step increment word
\[
  0, 2, 1, 3, 2, 4, 3, 5, 4, 0, 5, 1
\]
(in which each symbol occurs once in an odd position and once in an even
position) to define clean $17$-private-vertex switches:
\begin{itemize}
  \item \textup{(Position path)} between signed positions $a, b$ on
  distinct pairs, start at $a$ and add increments $x_0, \dots, x_5$
  summing to $(b - a)/2$; the alternating matchings pay the $11$ internal
  positions, $6$ private resources, and either $a$ or $b$;
  \item \textup{(Resource cycle)} between resource representatives
  $x, y$ on distinct pairs, let the first $0$ give $x$ and the second
  $-y$, let the other five increments sum to $(y - x)/2$, and start at a
  free position $w$; the alternating matchings pay all $12$ positions,
  $5$ private resources, and either $[x]$ or $[y]$.
\end{itemize}
For fixed terminals, eliminating one constrained increment leaves $5$
free coordinates and at least $n^5 - 10^4 n^4$ clean assignments.
Under the uniform permutation of $\cI$ with parts of density $\alpha \ge a_*$,
every projection in Table~\hyperlink{gp:tab:e15-proj}{1} has integer coefficients of
magnitude at most $2$, at most one rank-$1$ direction spanning $3$ moving
rows, and a full basis of power-of-$2$ absolute determinant. Set
$C_j = \binom{17}{j} d_j$ ($d_1 = 1$, $d_j = 2^j j!$ for $j \ge 2$),
define $C'_j = 1 + C_j a_*$ when $j = k$ (full dimension) or when
$j = 1$ and $u_1 = 3$, and $C'_j = C_j$ otherwise, and write
$\Lambda_i = \sum_{j=1}^k C'_j (34 i)^j / (n^j a_*^{u_j})$.
\begin{enumerate}
  \item \textup{(Undisturbed layer, $n \ge 10^{36}$, $a_* = 10^{-9}$.)}
  The pre-conditioning tail for relative deviation $v$ via the $t$-th
  centred moment is at most
  \begin{equation}\label{eq:e15-moment}
    \frac{t!\, 2^t (1.0001)^{17 t}}{v^t}
    \sum_{c=1}^{t/2} \binom{t - c - 1}{c - 1}
      \frac{\Lambda_1^{c-1}}{c!}
      \prod_{i=1}^{t - 2c + 1} \Lambda_i < n^{-8}
  \end{equation}
  for all three rows of the first block of Table~\hyperlink{gp:tab:e15-proj}{1}.
  Consequently, with failure probability below $n^{-1}$ across up to
  $10^{12}$ requests (conditioning costs at most $n^3$), every eligible
  ordered terminal pair has between $0.998 S$ and $1.002 S$ clean
  assignments ($S = \alpha^{17} n^5$), and the one-pin and joint-pin
  upper factors are at most $1.03$ and $1.8 \cdot 10^8$, respectively.
  \item \textup{(Undisturbed layer, $10^{32} \le n < 10^{36}$,
  $a_* = 2 \cdot 10^{-8}$.)}
  Equation~\eqref{eq:e15-moment} holds for the fixed-pair and one-pin
  rows of the second block of Table~\hyperlink{gp:tab:e15-proj}{1}, while for the
  joint-pin projection ($15$ moving rows, $t = 200$) the raw $t$-th
  moment bounds the probability of exceeding $1100$ times the natural
  count by
  \[
    (1.0001)^{17 t}\, 1100^{-t} \prod_{i=1}^{t-1} (1 + \Lambda_i)
      < 10^{-288} \le n^{-8}.
  \]
  Hence every eligible ordered terminal pair has between $0.998 S$ and
  $1.002 S$ clean assignments, and the one-pin and joint-pin upper
  factors are at most $1.03$ and $1110$, respectively.
  \item \textup{(Early terminal sublayer, $n \ge 10^{32}$,
  $a_* = 0.000134$.)}
  With $\Lambda = \sum_{j=1}^k C'_j (34 t)^j / (n^j a_*^{u_j})$, the
  pre-conditioning tail
  \[
    \frac{t!\, 2^t (1.0001)^{17 t}}{v^t}
    \frac{\Lambda^{t/2}}{(t/2)!} \exp\!\bigl(\sqrt{\Lambda t^3 / 2}\bigr)
      < n^{-8}
  \]
  holds for all three rows of the third block of Table~\hyperlink{gp:tab:e15-proj}{1},
  yielding supply in $[0.93 S, 1.07 S]$, one-pin upper factor at most
  $1.30$, and loss at most $0.005 S$ from up to $100$ temporary pair
  exclusions.
\end{enumerate}
\end{lemma}

\begin{table}[tb]
\hypertarget{gp:tab:e15-proj}{}%
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Projection (tested rows) & Rank spans $(u_1, \dots, u_k)$
  & $t$ & $v$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Undisturbed layer ($n \ge 10^{36}$, $a_* = 10^{-9}$)}} \\
Two terminals ($17$) & $(2, 4, 7, 11, 17)$ & $200$ & $0.0002$ \\
First terminal and pin ($16$--$17$) & $(3, 6, 9, 12, 17)$
  & $600$ & $0.026$ \\
Two terminals and pin ($15$) & $(3, 6, 10, 15)$
  & $130$ & $1.7 \cdot 10^8$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Undisturbed layer ($10^{32} \le n < 10^{36}$, $a_* = 2 \cdot 10^{-8}$)}} \\
Two terminals ($17$) & $(2, 4, 7, 11, 17)$ & $200$ & $0.0002$ \\
First terminal and pin ($16$--$17$) & $(3, 6, 9, 12, 17)$
  & $600$ & $0.026$ \\
Two terminals and pin ($15$, raw) & $(3, 6, 10, 15)$
  & $200$ & $1100$ \\
\midrule
\multicolumn{4}{@{}l}{\emph{Early terminal sublayer ($n \ge 10^{32}$, $a_* = 0.000134$)}} \\
Two terminals ($17$) & $(2, 4, 7, 11, 17)$ & $280$ & $0.060$ \\
First terminal and pin ($16$--$17$) & $(3, 6, 9, 12, 17)$
  & $640$ & $0.27$ \\
Two terminals and pin ($14$) & $(3, 6, 10, 14)$
  & $100$ & $10^4$ \\
\bottomrule
\end{tabular}
\caption{\raggedright Projection rank profiles and moment parameters
for twelve-step exchanges (\cref{lem:twelve-step}).}\label{tab:e15-proj}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:e15-proj}{}\fi

\begin{proof}
In the position path, the only repeated row directions are $(x_0, a+x_0)$
and $(-x_1, b-x_1)$; in the resource cycle, the only repeated directions
are pairs of positions separated by the $x, -y$ steps. Thus all $17$
private rows move and no two agree identically up to sign; every
nonconstant zero or signed-equality test rules out at most $4 n^4$
assignments, leaving at least $n^5 - 10^4 n^4$ clean assignments.
Here are explicit instructions for reproducing the finite rank
calculation. A pin fixes one signed private row. In a path list the
increments in symbol order, then the eleven internal positions in
traversal order. With the final terminal free use all six increments
as variables and append $a+2\sum x_i$ to the tested list. With both
terminals fixed eliminate $x_5$. In a cycle list the twelve positions
starting with $w$, then the five private increments. Use coordinates
$c=(y-x)/2$, increments $1$ through $4$, and $w$, eliminating increment
$5$ by the sum constraint. Append $-x-2c$ when the final terminal is
free and delete the column of $c$ otherwise. For each private pin
row $r$ choose its first coefficient $r_h=\pm1$. Replace each row
$q$ by $q-q_h r_h r$, delete column $h$ and discard constant rows.
With two terminals and a pin take just the first $15$ moving rows
($14$ in (iii)). Require distinct nonzero indices throughout the
assignment, including the untested rows. With $l$ tested rows in $k$
free coordinates the natural count is $\alpha^l n^k$.

For each resulting list $U$, take every $j$-row independent sublist
$B$ and count the rows $q\in U$ with
$\operatorname{rank}(B\cup\{q\})=j$ over the rationals, including
multiplicities. The maxima are bounded by the profiles in
Table~\hyperlink{gp:tab:e15-proj}{1}. Equivalently, quotient by each possible first
basis row in turn, adding the number of rows that vanish to the
recursive counts. The maximum absolute coefficient is $2$. Grouping
the original moving rows by primitive direction up to sign gives at
most one class of size three. Among the full minors at least one
absolute value is a power of two. These checks use only the two
unpinned lists and the $17$ choices of pin in each of the two
terminal conventions per list.

In expanding the $t$-th centred moment of the indicator sum before size
conditioning, each term is a $t$-tuple of clean assignments whose
incidence graph of shared tested opposite pairs has $c \le t/2$ connected
components, all of size at least $2$ (singletons vanish by centring).
Order each component so that every non-initial assignment shares at least
one tested pair with the $i$ earlier assignments \emph{in that component};
since distinct components have disjoint tested pairs, classifying by
rank $j$ of the shared rows bounds the linked factor by $\Lambda_i$.
Indeed choose $j$ basis rows in at most $\binom{17}j$ ways, each on
one of at most $34i$ earlier signed values. After fixing the other
coordinates a nonsingular minor $A$ gives at most $|\det A|$ solutions
even at composite modulus. On the kernel, $z\mapsto Az/n$ on lifts
injects into $\mathbb Z^j/A\mathbb Z^j$. Thus $d_j$ suffices, using
that every nonzero rank-one coefficient is a unit. At most $u_j$
membership factors are lost. Use $1+C_ja_*$ when the unique triple
ray or the full power-of-$2$
basis attains maximum span count, because fixing that basis yields kernel
multiplicity $1$ modulo odd $n$, while smaller counts save one factor of
$a_*$. In the full-dimensional case equality in the span bound
requires sharing every tested row. Expanding the centred indicators
costs at most $2^t$ terms. For each, unshared indices contribute
independent membership probabilities at most $1.0001\alpha$.
Counting the $\binom{t-c-1}{c-1}$ positive compositions of
$t - c$ into $c$ component sizes, dividing by $c!$ for component order,
and maximising the monotone product $\prod \Lambda_i$ by putting $c - 1$
components of size $2$ and one of size $t - 2c + 2$ yields
\eqref{eq:e15-moment}. Every summand is below $2 n^{-8} / t$ at the lower
threshold ($n = 10^{36}$ in~(i), $n = 10^{32}$ in~(ii)), and decays at
least as $(n_0/n)^{t/2}$ thereafter. For the raw $t$-th moment in~(ii),
order the $t$ assignments sequentially: an assignment disjoint from all
$i$ earlier assignments contributes at most the natural count, while
positive intersection rank $j$ contributes at most the linked factor
$\Lambda_i$; multiplying over $i = 1, \dots, t - 1$ and applying Markov's
inequality yields $(1.0001)^{17 t} 1100^{-t} \prod_{i=1}^{t-1}
(1 + \Lambda_i) < 10^{-288} \le n^{-8}$ on $10^{32} \le n < 10^{36}$.
Finally, bounding $\Lambda_i \le \Lambda$ and using
$\binom{t-c-1}{c-1} (t/2)! / c! \le t^{2k} (t/2)^k / (2k)!$ for
$k = t/2 - c$ yields~(iii) directly at $n \ge 10^{32}$,
$a_* = 0.000134$.
\end{proof}

\begin{proposition}[Exact Layer Lemma at $n \ge 10^{32}$]\label{prop:e16}
Let $n \ge 10^{32}$ be odd and $\alpha = 2r / n \ge 2 \cdot 10^{-8}$.
Under a uniform permutation of $\cI$, outside an event of probability
below $10^{-4}$, up to $10^{12}$ prescribed instances of Form~1 or Form~2
of \cref{thm:layer} each individually admit an exact solution.
\end{proposition}

\begin{proof}
We give separate arguments for $n \ge 10^{36}$, where the proof
allows $\alpha \ge 10^{-9}$, and $10^{32} \le n < 10^{36}$.

\emph{Case~1: $n \ge 10^{36}$.}
Set $D = \alpha^2 n$, $S = \alpha^{17} n^5$, $\theta = 5.5 \cdot 10^{-6}$,
$s = \lfloor \theta \alpha n \rfloor > 10^6$,
$p = 4s/n \ge 3.99 \theta \alpha$, $P = p^2 n > 4.8 \cdot 10^8$, and
$\eta = 0.4 \theta = 2.2 \cdot 10^{-6}$. For each request, prescribe
disjoint right sets $X, Y$ of size $2s$ per opposite-pair part (or $4s$
signed positions in a signed part, taking both signs together in the
two-sign convention), with $X$ protected.

Apply \cref{lem:twelve-step}(i) for the exchange projections. Let
$N_{xy}(u)$ be the number of clean twelve-step assignments between
terminals $x, y$ using actual vertex $u$ privately, divided by $S$
(averaging over the four signs of opposite-pair terminals, and using
actual signs for signed positions). Writing $g_x(u) \in \{0, 1, 2\}$ for
the original pair codegree (zero on the diagonal), we obtain
\[
  \sum_u N_{xy}(u) \le 17.1, \qquad
  N_{xy}(u) \le \frac{12 \cdot 1.8 \cdot 10^8}{\alpha^2 n}
    \le \lambda := 2.2 \cdot 10^{-9}\,\frac{10^{36}}{n},
\]
and
\begin{equation}\label{eq:e15-pin-row}
  \sum_y N_{xy}(u) \le 1.03\bigl(a_x + g_x(u)/\alpha\bigr),
\end{equation}
where $a_x = 5$ for opposite-pair vertices and $a_x = 10$ for signed
positions (only first-step private pins lose a factor of $\alpha$,
contributing at most $g_x(u)$). Indeed, a first-step pin fixes
the other private member of that edge. For all remaining pins in
Form~1 there are at most five roles in each part, with the signs
of the initial and pinned indices cancelling the divisor four.
A resource cycle has five resource roles or ten remaining signed
position roles, giving at most five after sign averaging. A position
path has ten remaining position roles or five resource roles with
two signs each. For a joint pin there are at most twelve placements
including signs in any one part. By \cref{lem:conc-tools}(i) with read
$r = 4$ (deviations $10^{-6} M, 0.0038 M, 0.0004 M$ at
$M = 2D, 2P, 2\alpha p n$), all full, protected, and mixed degrees have
relative errors below $3 \cdot 10^{-6}$, $0.008$, and $0.001$ (exponents
above $12 \log n$); with read $r = 6$ (deviation $0.00368 R$ at
$R = n \prod q_i \ge \alpha^3 n$), all three-translate tests of
\cref{lem:codegree-square} hold with tolerance
$\varepsilon_{\mathrm{tr}} = 0.00375$ (exponent above $9 \log n$).
Conditioning costs at most $n^3$ per test across fewer than $n^4$ tests.

Equip the $9s$ left lists (at scale $s$ for opposite-pair parts, $2s$ for
signed parts) with the six-neighbour Hall template of \cref{lem:hall6}.
For each six-list $t_1, \dots, t_6$, place six fresh anchor triples
$(A_j, B_j, C_j)$ with $A_j$ in the list's part, and request the $16$
direct twelve-step exchanges $t_j \to A_j$ ($1 \le j \le 6$) and
$B_{j-1} \to B_j$, $C_{j-1} \to C_j$ ($2 \le j \le 6$). To activate
$t_i$, spend $t_i$ and $A_j$ ($j \ne i$), orient both paths away from $i$
to spend all anchors except $B_i, C_i$, and pay triple $i$. Across all
$9s$ lists there are $54s$ anchors and $144s$ exchanges; disjointness
across purchases is required only on actual vertices.

Reveal the unordered full parts and draw right targets uniformly at the
prescribed locations, then draw anchors sequentially on fresh pairs
(at least $0.4975 \alpha n D$ choices remain, giving vertex marginal at
most $2.02 / (\alpha n)$, halved for each signed role by a fair order
coin). Applying \cref{lem:conc-tools}(iii) with the five parameter rows
in Table~\hyperlink{gp:tab:e15-adapt}{2} (stopping after any anchor $g_v$-crossing, so
demand sources have total $g_x(u)$-charge at most
$(6 \cdot 17 + 224)\theta D = 326\theta D$, and using~\eqref{eq:e15-pin-row})
fixes right targets and anchors whose demand totals satisfy
$\sum_{x \to y} N_{xy}(u) \le A := 2250\theta$ for every $u$.

\begin{table}[tb]
\hypertarget{gp:tab:e15-adapt}{}%
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Adaptive test & Mean bound $M$ & Step $h$ & $z$ & Threshold $v$ \\
\midrule
Right $g_v$ & $8\theta \cdot 2.01 D / (1 - 8\theta)$ & $4$ & $0.03$
  & $17\theta D$ \\
Right $N_{xy}$ & $12\theta \cdot 17.1 / (0.5 - 4\theta)$ & $2\lambda$
  & $0.10$ & $0.0026$ \\
Anchor $g_v$ & $54 \cdot 2.02 \cdot 2.01 \theta D$ & $6$ & $0.015$
  & $224\theta D$ \\
Anchor $N_{xy}$ & $54 \theta \cdot 17.1 \cdot 2.02$ & $3\lambda$
  & $0.05$ & $0.0109$ \\
Demands at $u$ & $2.02 \cdot 1.03 (144 \cdot 5 + 326)\theta$ & $3\lambda$
  & $0.02$ & $2250\theta$ \\
\bottomrule
\end{tabular}
\caption{\raggedright Adaptive exponential bounds in Case~1 of
\cref{prop:e16}; every exponent exceeds $3 \log n$ except the last,
which exceeds $2 \log n$. In Case~2 the right and anchor $N_{xy}$
thresholds are $0.0045$ and $0.020$.}\label{tab:e15-adapt}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to tab:e15-adapt}{}\fi

Label the $144s$ demands independently into $50$ uniform stages. By
\eqref{eq:adaptive-exp} ($h = \lambda$, $z = 0.008$, $e = 0.00014$,
exponent $> 2 \log n$), fix a stage labelling in which every interval of
$l$ stages has total $N_{xy}(u)$ at most $A l / 50 + e$ for every $u$.
Process stages $j = 1, \dots, 50$ in order, drawing each exchange
uniformly (with orientation multiplicity) among assignments whose
private vertices avoid all targets, anchors, and previously spent
privates. Define positive decreasing multiples $c_j$ of $10^{-6}$
recursively as the largest satisfying $c_j \le 0.9805 - 17.1 P_j$, where
$P_j = (A / 50)\sum_{i \le j} c_i^{-1} + e / c_j$; exact bisection gives
$c_{50} = 0.728491$ and $P_{50} < 0.014738$. Stop if any added private
charge exceeds $17.1 P_j + 0.004$ in an $N_{xy}$ test or
$(2.02 P_{50} + 0.0002) D$ in a $g_v$ test. Before stopping, supply at
stage $j$ is at least $(0.998 - 0.0026 - 0.0109 - 0.004 - 17.1 P_j) S
\ge c_j S$, and summation by parts over stage suffixes bounds cumulative
conditional inclusion probabilities at any vertex through stage $j$ by
$P_j$. Applying~\eqref{eq:adaptive-exp} ($M = 17.1 P_j$, $h = 17\lambda$,
$z = 0.006$ for $N_{xy}$; $M = 2.01 P_{50} D$, $h = 34$, $z = 0.005$ for
$g_v$; all exponents $> 3 \log n$) completes all purchases with total
$g_v$-charge below $(241\theta + 2.02 P_{50} + 0.0002) D < 0.032 D$.

Deleting targets, anchors, and private vertices leaves a nonempty
balanced main layer with degrees in $[0.96799 D, 1.000003 D]$. Here
$\varepsilon_{\mathrm{sq}} \le 0.00375 \cdot 4(1.000003)^4 + 310/(\alpha^3 n)
+ 20/D < 0.016$, so \cref{lem:codegree-square}(i) supplies unit-degree
weights with pair codegrees below $3.2 / D < \eta^2 / (40\,000 L)$.
Apply \cref{lem:geom-matching}(ii)(a) to $X$ (weights $1/P$,
$2/P < 4.2 \cdot 10^{-9}(36/L)$) to obtain a preliminary protected
matching covering at least $0.904$ of $X$. Apply
\cref{lem:geom-matching}(i)(a) to the main layer, requesting the whole
main set ($Q = 1.5\alpha n$) and, for each protected vertex $v$, the two
sets of main vertices lying in at least $1$ or at least $2$ filling
triples with $v$ and another protected vertex, each padded by
$95\,000 L / \eta$; the two bounds for $v$ sum to at most
$2.002 \alpha p n + 190\,000 L / \eta < 2.15 \alpha p n$. Thus each
protected vertex lies in at most $2.15 \eta \alpha p n$ filling options
(with multiplicity) across all missed main vertices, while each missed
main vertex $x$ has $D_x \ge 0.992 P$ filling options.

For distinct misses $x, y$, the sum $B_{xy}$ of intersection sizes over
all $D_x D_y$ pairs of filling options satisfies
$B_{xy} / (D_x P) \le 4 / P$ and
$\sum_{y \ne x} B_{xy} / (D_x P) \le \kappa := 4.3 \cdot 0.4 / 3.99$.
Partition the misses into $50$ uniform stages so that every $l$-stage
interval has normalised row sum at most $\kappa l / 50 + e'$ ($e' = 0.006$;
exponent $> 2 \log n$ at $z = 0.006$, $h = 4/P$). Selecting options
uniformly in stage order excluding previously used protected vertices,
define decreasing multiples $c'_j$ of $10^{-6}$ by
$c'_j \le 0.992(1 - P'_j - 0.006)$ with
$P'_j = (\kappa / 50)\sum_{i \le j} (c'_i)^{-1} + e' / c'_j$; exact
bisection gives $c'_{50} = 0.281687$ and $P'_{50} < 0.711$, and
\eqref{eq:adaptive-exp} ($z = 0.006$, $h = 4/(0.992 P)$, exponent
$> 2 \log n$) yields pairwise disjoint fills. If $t'$ main triples were
missed, then $3 t' \le 1.5\eta \alpha n$, so $t' < 0.201 s$. At least
$2 \cdot 0.904 s - 6 t' > s - 2 t'$ preliminary protected edges remain
intact; keeping $s - 2 t'$ of them and applying \cref{lem:hall6} to the
remaining balanced protected halves and $Y$ finishes Case~1.

\emph{Case~2: $10^{32} \le n < 10^{36}$ (sparse-neighbour mean tracking).}
Put $d = 10^{32}/n$, $D = \alpha^2 n$, $S = \alpha^{17} n^5$,
$\theta = 10^{-5}$, $s = \lfloor \theta \alpha n \rfloor$,
$p = 4s/n \ge 3.99\theta \alpha$, $P = p^2 n > 6.368 \cdot 10^7$, and
$\eta = 3.82 \cdot 10^{-6}$. Apply \cref{lem:twelve-step}(ii), giving
the same supply and pin-row bounds with
$\lambda = 3.4 \cdot 10^{-13} d > 12 \cdot 1110 / (\alpha^2 n)$. By
\cref{lem:conc-tools}(i), full, protected, and mixed degrees have
relative errors below $3 \cdot 10^{-6}$, $0.019$, and $0.001$ (read~$4$,
deviations $10^{-6} M$, $0.00925 M$, $0.0004 M$, exponents $> 12 \log n$),
three-translate tests hold within $\varepsilon_{\mathrm{tr}} = 0.0045$
(read~$6$, deviation $0.0044$, exponent $> 9 \log n$), and read-$6$ upper
tests with slopes $\pm 1, \pm 2$ bound any three-form count of two full
and one protected membership by $2.1\alpha^2 p n$ and three full
memberships by $2.1\alpha^3 n$ (exponent $> 9 \log n$).

Run the selector purchases of Case~1 with right and anchor $N_{xy}$
thresholds $0.0045$ and $0.020$ (anchor supply at least
$0.496 \alpha n D$), $100$ private stages with interval excess
$e = 10^{-5}$ ($z = 0.0003$), added-hit tolerance $0.001$ ($z = 0.001$),
and supply constant $0.998 - 0.0045 - 0.020 - 0.001 = 0.9725$. Exact
bisection gives $c_{100} = 0.415126$ and $P_{100} < 0.032595$, keeping
total $g_v$-charge below $(241\theta + 2.02 P_{100} + 0.0002) D < 0.069 D$
and retained minimum degree above $0.93099 D$.

When $\alpha \le 2 \cdot 10^{-6}$, discard from the main layer every
triple containing a pair that admits two original completions. Fixing a
vertex $v$ and ordered roles, at most $24$ three-form patterns with
slopes $\pm 1, \pm 2$ capture every double completion through $v$ or
away from $v$, so the full read-$6$ upper tests bound the degree loss at
$v$ by $24 \cdot 2.1 \alpha^3 n < 60\alpha^3 n \le 0.00012 D$. Thus all
retained normalised degrees lie in $[0.93, 1.00001]$, and
$\varepsilon_{\mathrm{sq}} \le 0.0045 \cdot 4(1.00001)^4 + 310/(\alpha^3 n)
+ 20/D < 0.019$. Applying \cref{lem:codegree-square}(iv) yields exact
unit-degree edge weights below $2.1 / D$ and hence pair codegrees at most
$R = 5.25 \cdot 10^{-17} d$ (for $\alpha > 2 \cdot 10^{-6}$, the original
multiplicity $2$ already gives $4.2 / D \le 0.0002 R$).

Replace the multi-mark nibble by a \emph{one-trial categorical matching
process}: at step size $a = n^{-3}$ with deterministic schedule $b_0 = 1$,
$\delta_i = \epsilon + \sigma b_i$, $H_i = 1 + \delta_i$,
$b_{i+1} = b_i / (1 - a H_i)$, $q_i = (1 - a H_i)^2 > 0.999999$, and
$s_* = \lceil A / a \rceil$, each round makes a single categorical draw
picking a surviving edge $e$ with probability $a w_e$, a live vertex $v$
as a singleton with probability $a(H_i - d_i(v))$, or nothing (total
nonempty probability at most $a n H_i < 1$). Deleting touched vertices,
keeping chosen edges, and rescaling surviving weights by $1/q_i$ yields a
matching whose misses are precisely singletons plus final survivors, with
exact one-step vertex survival $1 - a H_i$ and exact reciprocal recurrence
$b_i^{-1} = (1 + \sigma/(1+\epsilon))(1 - a(1+\epsilon))^i -
\sigma/(1+\epsilon)$, giving $\sum_{i < t} a H_i b_i^k \le b_t^k / k$
($k \ge 1$). Take:
\begin{itemize}
  \item \emph{Main run:} $\epsilon = 0$, $\sigma = 2.05 \cdot 10^{-7}$,
  $A = 14.15$, $b_{s_*} \in (1.95 \cdot 10^6, 2 \cdot 10^6)$,
  $R_0 = R$;
  \item \emph{Protected run on $X$ (weights $1/P$):} $\epsilon = 0.019$,
  $\sigma = 0.0078$, $A = 3.6$, $b_{s_*} \in (50, 60)$,
  $R_0 = 3.15 \cdot 10^{-8} d > 2 / P$.
\end{itemize}
Set $C_i = b_i^2 R_0$. At a live vertex $v$, one-step degree drift lies
in $[-a^2 H_i^3/q_i, a H_i C_i / q_i]$, centred innovations have
magnitude at most $3 C_i / q_i$, and conditional variance is at most
$6 a H_i^2 C_i / q_i^2$. Over $1500$ geometric windows
$B' \le b_t < 1.01 B'$ ($B' = 1.01^j$), normalising from round~$0$ by
$\sigma B'$ gives drift below $0.001$, jumps scaled by $5.5 L$ below
$0.30$, and variance below
$3(1 + \epsilon + 2\sigma b_{s_*}/3) R_0 \cdot 1.01^2 /
(0.999999\sigma)^2 < 0.157 / L$; using $e^x \le 1 + x + 0.56 x^2$ on
$|x| \le 0.30$, each signed $0.99$-crossing costs below $e^{-2.78 L}$.

In the main run, track at most $2n$ weight functions $f \colon V \to
[0, 1]$ with $\sum f \le Q$: the all-ones function ($Q = 1.5\alpha n$)
and, for each protected $x$, half the multiplicity of main vertex $v$ in
filling triples with $x$ and another protected vertex
($Q = 1.002 \alpha p n \ge 1.595 \cdot 10^{12} / d$). Write
$S_i(z) = \sum_{v\text{ live},\,v \ne z} f(v) d_i(v, z)$ and
\[
  Y_i = b_i \sum_{v\text{ live}} f(v), \qquad
  Z_i = b_i \sum_{v\text{ live}} f(v)(d_i(v) - 1),
\]
stopping if $Y_i > 1.04 Q$, $Z_i < -0.05 \sigma b_i Q$, or
$S_i(z) > 0.0005 R b_i Q$. For $\alpha > 2 \cdot 10^{-6}$, $Y_i \le
1.04 Q$ and $d_i(v, z) \le 0.0002 R b_i^2$ imply the $S_i(z)$ bound
automatically. For $\alpha \le 2 \cdot 10^{-6}$, the read-$6$ mixed
upper tests give $\sum_{v \in \mathcal{N}_z} f(v) \le 0.00002 Q$ on the
original co-neighbourhood $\mathcal{N}_z$ of $z$; requiring the stronger
cap $\sum_{v \in \mathcal{N}_z\text{ live}} f(v) \le 0.0005 Q / b_i$,
the joint survival probability of any $100$ distinct vertices through
round $i$ is at most $b_i^{-100} \exp(2\binom{100}{2} R b_i^2 /
0.999999) < e^3 b_i^{-100}$, so at the start of any geometric window
exceeding $0.0005 Q / (1.01 b_i)$ forces the ordered $100$-tuple product
sum to exceed $(0.00035 Q / b_i)^{100}$ against expectation at most
$e^3(0.00002 Q / b_i)^{100}$, costing below $10^{-96}$ per test (beating
$3000 n^2$ since $n < 10^{36}$).

The martingale $Y_i$ has increments at most $3 b_{i+1}$ and total
variance below $6.3 \cdot 10^6 Q$; at parameter $6 \cdot 10^{-9}$
($e^x \le 1 + x + 0.53 x^2$ on $|x| \le 0.14$), a $0.04 Q$ crossing
costs below $e^{-4 L}$. For $Z_i$, edge survival bounds give drift at
least $-100 a^2 Q$, a draw touching $e$ shifts next $Z$ by at most
$b_{i+1} \sum_{z \in e}[f(z)(\delta_i + 10 a) + S_i(z)/q_i]$ (centred
jumps at most $12 b_i$), and in any geometric window normalised by
$\sigma B' Q$ the variance sum is at most
$6.1 \cdot 1.01^2(1.04 b_{s_*}/(3Q) + 3 \cdot 0.0005 R / (2\sigma^2)) <
10^{-5} d$; at parameter $-3500$, a $-0.049$ crossing costs below
$e^{-3.2 L}$ (using $d \le 1$ on $L \le 33$ and $d \le 0.1$ on
$33 < L < 36$). Thus the total conditional singleton weight is at most
$\sum_{i < s_*} a(\delta_i Y_i - Z_i)/b_i \le 1.09 a s_* \sigma Q <
3.162 \cdot 10^{-6} Q$, so at parameter $0.01$ exceeding
$3.23 \cdot 10^{-6} Q$ costs below $e^{-3 L}$, and adding final
survivors $1.04 Q / b_{s_*}$ gives missed weight below $\eta Q$.

On the protected run ($Q = 6s > 10^{19}$, all-ones only), tracking
$Y_i \le 1.01 Q$ and $Z_i \ge -0.021 Q$ (from $Z_0 \ge -0.019 Q$,
centred jumps $< 800$, total variance $< 13\,000 Q$, parameter $10^{-8}$)
bounds singleton mean by $[1.01(\epsilon + \sigma a s_*) + 0.021] Q$ and
total misses by $(0.073 + 1.01/50) Q < 0.096 Q$, giving protected
coverage at least $0.904$. Finally, each missed main vertex has at least
$0.981 P$ filling options and each protected vertex appears in at most
$2.004 \eta \alpha p n$ options, yielding normalised row sum
$\kappa = 0.384 > 4 \cdot 1.002\eta / (3.99\theta)$. Running the
$100$-stage fill procedure with allowances $0.014$, parameter $0.014$,
and supply constant $0.981$ gives $c'_{100} = 0.351157$ and
$P'_{100} < 0.629$, leaving $t' < 0.192 s$ missed main triples and at
least $1.808 s - 6 t' > s - 2 t'$ intact protected edges, which
\cref{lem:hall6} completes.
\end{proof}

\subsection{Ordinary \texorpdfstring{$24$}{24}-vertex links, five-shift repair, and adaptive affine thinning}

\begin{lemma}[Five-shift simultaneous $24$-vertex link repair]\label{lem:five-shift}
Let $n \ge 10^{32}$ be odd, and let $D_0 \subset \cI$ be a uniformly
sampled bank of density $p = |D_0|/K$ satisfying $n p^5 > 10^8 \log n$.
Outside an event of probability below $10^{-5}$, for every list of $J$
fixed-end $24$-vertex link positions whose boundary labels lie outside
$D_0$ on distinct opposite pairs per position with total boundary
multiplicity at most $2$ per opposite pair, independent uniform valid
assignments in $D_0$ have pairwise conflict probability at most
$272 / (p n)$ for disjoint boundary pairs and at most $272 / (p^3 n)$
when sharing a boundary pair (at most two exceptional neighbours per
position). Consequently:
\begin{enumerate}
  \item if $272 J / (p n) + 544 / (p^3 n) < 1/4$, there exists a pairwise
  disjoint filling of all $J$ positions in $D_0$;
  \item if $272 J / (p n) + 544 / (p^3 n) < 0.17$, then conditioning the
  independent uniform draws on pairwise disjointness inflates the
  expectation of any nonnegative function of $j$ positions by at most
  $1.32^j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Recall from \cref{sec:links} that a $24$-vertex link from $P$ to $Q$ via
internal anchors $H_1, H_2, H_3$ uses $11$ private opposite pairs: the
three singletons $H_1, H_2, H_3$, the boundary half-rows
$(H_1 \pm P)/2$ and $(H_3 \pm Q)/2$, and the inner half-rows
$(H_2 \pm H_1)/2$ and $(H_3 \pm H_2)/2$. On $D_0$, apply
\cref{lem:conc-tools}(ii) to every list of $1 \le k \le 5$ distinct
affine forms, distinct up to sign, with slopes in
$\{\pm1,\pm2,\pm1/2\}$ and relative deviation $0.009$ (tail below
$n^{-25}$, conditioning cost at most $n$, fewer than $n^6$ lists).
The resulting bounds $(1\pm0.01)p^k n$ allow up to $20$ excluded
pairs in the lower bound and accidental repetitions in the upper
bound. Indeed at most $200$ arguments are exceptional for internal
comparisons and at most $200$ more hit those exclusions. Choose
$H_1,H_3$ on their three end forms each, then $H_2$ on the five
remaining forms. There are at least $0.99^3p^{11}n^3$ assignments.

Pin a signed row to $i$. An end row forces $c=3$ indices. Besides
$[i]$ the forced representatives for $H,(H+R)/2,(H-R)/2$ respectively
are
\[
 ((i+R)/2,(i-R)/2),\quad (2i-R,i-R),\quad (2i+R,i+R).
\]
Otherwise $c=1$. Given these memberships there are at most
$1.01^2p^{11-c}n^2$ completions. For an end pin choose the other
end and then the centre. For $H_2=i$ choose each end on five forms.
For $(H_2\pm H_1)/2=i$ set $H_2=2i\mp H_1$ and test $H_1,H_2$,
both boundary halves and $i\mp H_1$ before choosing $H_3$ on five
forms. Reversal covers the opposite end. Identical forms up to sign
within a group preclude a legal completion.

For disjoint boundary pairs, a prescribed signed coincidence between
two rows requires $c+c'-1$ memberships as $i$ varies. By the displayed
lists, an identity across the two lists beyond the common pin would
force equal boundary pairs. Thus at most $1.01p^{c+c'-1}n$ values
of $i$ qualify. Multiplying the two completion bounds gives at most
$1.01^5p^{21}n^5$ joint assignments. Summing the $2\cdot11^2$ choices
gives probability at most $242\cdot1.01^5/(0.99^6pn)<272/(pn)$.
For shared boundaries first expose one assignment and use the
single-pin bound on the other. The probability is at most
$242 \cdot 1.01^2 / (0.99^3 p^3 n) < 272/(p^3 n)$ when a boundary pair is
shared (at most two neighbours per position by multiplicity at most $2$).
Applying \cref{lem:conc-tools}(iv) with $\theta = 1/2$ and
$\theta = 0.76$ ($0.76 \cdot 0.24 = 0.1824 > 0.17$, $\theta^{-1} < 1.32$)
establishes~(i) and~(ii).
\end{proof}

\begin{proposition}[Ordinary $24$-vertex links at $n \ge 10^{32}$]\label{prop:jr32}
Let $n \ge 10^{32}$ be odd, and consider a bank $V \subset \cI$ of size
$11 m$ together with two boundary lists of length $m$ outside $V$
(arbitrary signs, total multiplicity at most $2$ per opposite pair across
all lists). The case $m=0$ is immediate. For $m>0$ set
\[
  \gamma = \begin{cases}
    4.5 \cdot 10^{-6} & \text{if } m \ge 0.001 n,\\
    5 \cdot 10^{-5}   & \text{if } m < 0.001 n,
  \end{cases}
  \qquad p = \frac{22 m}{n - 1}, \qquad \eta = \frac{\gamma}{p}.
\]
\begin{enumerate}
  \item \textup{(Four-sublist sampling form.)} Suppose each boundary list
  is the union of at most $4$ sublists such that the opposite-pair
  multiplicities of each individual sublist jointly with $V$ follow the
  uniform-permutation marginal law on $\cI$ (with no joint-law assumption
  across sublists). Outside a sampling event of probability below
  $10^{-4}$, every pairing of the two boundary lists into $m$ positions
  with distinct boundary opposite pairs per position admits a pairwise
  disjoint $24$-vertex link filling from $V$ missing at most
  $\gamma n / 20$ positions.
  \item \textup{(Deterministic high-density form.)} If $m \ge 0.0384 n$
  (so $p \ge 0.84$) and $V$ satisfies the affine and boundary occurrence
  tests below with tolerance $\rho_0 \le 0.00035 \eta^{3/2}$, then every
  legal pairing admits a pairwise disjoint $24$-vertex link filling from
  $V$ missing at most $0.76 m \eta \le 1.6 \cdot 10^{-7} n$ positions.
\end{enumerate}
\end{proposition}

\begin{proof}
If $m < \gamma n / 20$, leave all positions unfilled. Otherwise
$p > 1.1\gamma$. Take $\rho = 0.006\eta$ when $p < 0.0005$ (short
schedule, $p_{\min} = 5.5 \cdot 10^{-5}$), and
$\rho = 0.00035\eta^{3/2}$ when $p \ge 0.0005$ (geometric-window
schedule, with $p_{\min} = 0.022$ for $m \ge 0.001 n$ and
$p_{\min} = 0.0005$ for $m < 0.001 n$).

\emph{Step~1: Initial sampling and boundary occurrence tests.}
On $V$ alone, \cref{lem:conc-tools}(ii) with deviation $0.95 \rho n p^j$
($1 \le j \le 5$) holds in all three regimes because
$0.95^2 n p^5 \rho^2 > 153 \cdot 25 \log n$, $0.05 \rho n p^5 > 400$,
and $n p^5 > 10^8 \log n$. For a boundary pin $i$ in one of the three
roles of an end triple $(H, (H \pm R)/2)$, the two required companions in
$V$ are $((i+R)/2, (i-R)/2)$, $(2i - R, i - R)$, and $(2i + R, i + R)$;
reversing the sign of $R$ preserves the first and swaps the other two, so
the sum over all three roles depends only on $[R]$. Within each of the at
most $4$ sublists on one side, sample independent per-pair categories
($V$, boundary once, boundary twice, neither; conditioning costs at most
$n^3$), and apply \cref{lem:conc-tools}(ii) to the half-multiplicity
indicator sum with expectation bound $M = m p^2 / 2$ and deviation
$\rho m p^2 / 16$: since
$n p^3 \rho^2 > 16 \cdot 23 \cdot 8 \cdot 153 \cdot 25 \log n$, every
tail is below $n^{-25}$ before conditioning. Summing over the at most $4$
sublists and $3$ roles gives total count $3(1 \pm \rho) m p^2$ per side.
For an end pin the remaining count is
$(1\pm3\rho)p^8 n^2$ when its companions qualify, and zero otherwise.
For an internal pin it is $(1\pm3\rho)p^{10}n^2$ by the two groups
of five in \cref{lem:five-shift}. Their lower tests apply as well:
the two neighbours of an end variable have distinct indices since
one lies in $V$ and one outside, and the cross-pin list has no
identical forms up to sign since $i\ne0$. Thus for a resource the
two ends contribute $2\cdot 2\cdot 3mp^2 p^8 n^2$ to the central
count, the five other roles $2\cdot5mp^{10}n^2$, with relative
error at most $5\rho$. A position has count $(1\pm4\rho)n^3p^{11}$
by the three successive groups. Multiplying by $1/(n^3p^{11})$
and using $22m=(n-1)p$ gives degrees $1\pm6\rho$. Only the
deterministic affine and whole-list occurrence bounds are used below.

\emph{Step~2: Closed signed-row tags and end-localisation of $U_2$.}
Fix a good bank $V$ and any legal pairing. Define a \emph{tag} by
prescribing signed values on a subset of the $11$ private rows
(optionally fixing the position), closing under affine forcing (and
splitting into at most $2$ positions if a boundary label becomes forced).
Use $L_r$ for a localised tag, of conditional rank $r$ in the three
interior variables, and $U_r$ for an unlocalised tag, of rank $r$
in all five variables. Single-vertex families are handled by degrees.
Let $j$ count the fixed private rows and the position if localised.
The following table gives depth $d$ and an initial weight bound
$c n^{-u}p^{-v}$ per tag.
\[
\begin{array}{c|ccc}
  \text{Tag} & \text{Depth } d & j - 1 \text{ at most} & (u, v, c) \\
  \hline
  L_1 & 1 & 3 & (1, 3, 2) \\
  U_2 & 1 & 3 & (1, 3, 8) \\
  L_2 & 2 & 6 & (2, 6, 2) \\
  U_3 & 2 & 6 & (2, 9, 4) \\
  U_4 & 3 & 6 & (2, 6, 4) \\
  L_3 & 4 & 11 & (3, 11, 1)
\end{array}
\]
To check the table, use columns $P,H_1,H_2,H_3,Q$. For every subset
of the eleven rows take its span, also adjoining both endpoint rows
in the localised case. Retain a subset exactly when it contains all
private rows in that span, excluding endpoint-forcing subsets in the
unlocalised case. This gives $136$ closed types including the degree and empty cases. The test is valid modulo every odd
$n$. Each relation fixes a variable or expresses adjacent variables
as signed translates. Two opposite relations fix both variables
because $2$ is invertible. Every free component has one parameter.
For $L_1$ use the single-pin bound. For $L_2$ at least five rows
move along the remaining line, so the affine test gives at most
$2p^5 n$ assignments. For $L_3$ there is at most one.
For $U_3$ the two ends lie in distinct free components, and fixing a
position leaves at most one solution. Some end row must be pinned,
or the interior equations alone would fix all three singletons.
Thus the occurrence test below bounds the number of positions.
For $U_4$ the two ends are joined by the only free component. One
half-row is fixed per adjacency and all other rows move. Testing
five gives at most $2\cdot1.01p^5 n$ assignments by boundary
multiplicity. For $U_2$ fixing a position leaves rank two in the
interior variables, since linking both ends takes four relations.

The bound $8 n^{-1} p^{-3}$ for unlocalised $U_2$ follows from the
boundary occurrence test: if an end triple has a fixed row, the
occurrence bound gives at most $3(1 + \rho) m p^2 < 0.14 n p^3$ eligible
boundary occurrences (including multiplicity), each admitting at most
$2 p^5 n$ completions; if no end triple has a fixed row, then exactly one
half-row between $H_1, H_2$ and one between $H_2, H_3$ are fixed, giving
at most $1.01 p^5 n$ choices for $(H_1, H_2, H_3)$, each fixing $H_1$ and
hence at most $0.14 n p^3$ left boundary occurrences. Multiplying by
$1 / (n^3 p^{11})$ gives $8 n^{-1} p^{-3}$. Every consistent one-vertex
extension of a tag yields a union of at most $44$ tags of strictly
greater depth. Indeed, pin the new resource in at most $22$ signed
ways and split at most twice, or specify the new position. In the
latter case $U_r$ becomes $L_{\min(r,3)}$. An additional independent
row increases rank, or forces localisation and then increases
conditional rank or preserves it. The depths in the table strictly
increase in each possible transition.

\emph{Step~3: Integrated hazard matching.}
Run the $12$-uniform equalised-deletion nibble at step size $a = n^{-3}$,
$b_0 = 1$, $H_i = 1 + \delta_i$, $b_{i+1} = b_i e^{a H_i}$,
$q_{j,i} = e^{-a H_i (12 - j)} > 0.999$, with caps
$C_{d, i} = z_i^{r_d} / A_d$, $(r_1, r_2, r_3, r_4) = (3, 6, 6, 11)$,
stopping on any live degree error above $\delta_i$ or surviving tag
exceeding $C_{d,i}$. For clarity, for a fixed tag of current weight
$D_i$ let $Y$ sum its assignment weights times survival indicators
outside its $j$ fixed vertices. Use the same rule for a degree with
$j=1$. Write $C=C_{d,i}$ for a tag and $C=\delta_i$ for a degree.
If the fixed vertices survive, the new weight is $Y/q_{1,i}$.
For the normalised innovation $(Y-\E_iY)/(q_{j,i}C)$ the
mark-by-mark exposure bound and sum of conditional variances are
\[
 \frac{12U}{q_{j,i}C},\qquad
 \frac{12(12-j)aH_i D_i U}{q_{j,i}^2 C^2},
\]
where $U=44C_{d+1,i}$ for tags ($C_{5,i}=0$) and $U=R_i$ for
degrees. Indeed a mark touches at most twelve possible extensions,
and their weights sum over all vertices to $(12-j)D_i$.
The drift $(\E_i Y-q_{j,i}D_i)/(q_{j,i} C)$ lies between zero
and $2\cdot12^2 aR_i D_i/C$ by the pair intersection bound on
the total hazard. For tags the update multiplies the sum of the
old normalised value, drift and innovation by
$(b_i/b_{i+1})^{r_d-j+1}\le1$. Thus prefix estimates bound the
accumulated errors by summation by parts. Stop exposures on loss
of a fixed vertex after processing its current round.
\begin{itemize}
  \item \emph{Short schedule ($p < 0.0005$).} Take
  $s = \lceil \log(2/\eta)/a \rceil$, $z_i = \eta b_i / 3$,
  $\delta_i = \eta b_i / 16$, and
  $A_d = 5 \cdot 10^{10} L (1.4 \cdot 10^6 L)^{d-1}$ times $1$ ($d \le 2$)
  or $20$ ($d \ge 3$). Then $\eta > 0.1$, $a s < 3$,
  $2/\eta \le b_s < 3/\eta$, $H_i \le 19/16$, and every initial tag
  satisfies $4 c \cdot 3^{r_d} A_d < n^u \gamma^{r_d}
  p_{\min}^{\max(0, v - r_d)}$ (initial tag fractions below $1/4$).
  Pair codegrees obey $R_i = 968 C_{1,i}$. Normalising per round by
  $q_{j,i} \delta_i$ and $q_{j,i} C_{d,i}$ gives drift below
  $0.0003 a / L$, total variances below $0.00372 / L$ (degrees) and
  $0.00046 / L$ (tags), and at parameters $\pm 25 L$ and $\pm 300 L$,
  signed prefix tails at $0.2$ and $0.3$ are below $e^{-2.65 L}$ and
  $e^{-48 L}$. Summation by parts gives
  $6\rho \cdot 16 / \eta + 0.40 + 0.0009 / L < 1$ and
  $0.25 + 0.60 + 0.0009 / L < 1$, preventing stops outside failure
  below $1/10$; expected missed positions are at most
  $m \eta (0.5 + 6/16 + 0.01) < 0.9 m \eta$, yielding at most
  $m \eta < \gamma n / 20$ misses.
  \item \emph{Geometric-window schedule ($p \ge 0.0005$).} Take
  $s_* = \lceil \log(1.8/\eta)/a \rceil$, $z_i = \eta b_i / 2$,
  $\delta_i = z_i^{3/2} / 10$, and
  $A_d = 6 \cdot 10^7 L (700\,000 L)^{d-1}$ times $1$ ($d \le 2$) or
  $20$ ($d \ge 3$). Then $a s_* < 17$, $1.8/\eta \le b_{s_*} < 2/\eta$,
  $H_i < 1.1$, $6\rho < 0.06 \delta_0$, and every initial tag satisfies
  $4 c \cdot 2^{r_d} A_d < n^u \gamma^{r_d} p_{\min}^{\max(0, v - r_d)}$
  (initial tag fractions below $1/4$). Pair codegrees obey
  $R_i \le R_* z_i^3 / L$ with $R_* = 580 / (6 \cdot 10^7)$ (at most $22$
  signed $L_1$ tags for a position--resource pair; for two distinct
  resources, at most $96$ localised rank-$1$ tags in the same end triple
  and $22^2$ unlocalised $U_2$ tags otherwise). Using $1600$ geometric
  degree windows $D' \le b_t < 1.01 D'$ ($D' = 1.01^l$, normalised from
  round~$0$ by $(\eta D'/2)^{3/2}/10$) and per-round tag normalisation
  gives drift below $0.017$ and variances below $0.058 / L$ (degrees) and
  $0.00136 / L$ (tags). At parameters $\pm 10 L$ and $\pm 190 L$, signed
  prefix tails at $0.9$ and $0.35$ are below $e^{-5 L}$ and $e^{-37 L}$,
  covering $1600 n$ windows and $n^{13}$ tags with failure below
  $3200 (0.08)^L + 2(0.001)^L < 0.001$. Since $0.06 + 0.9 + 0.017 < 1$
  and $0.25 + 2 \cdot 0.35 + 0.017 < 1$, no stop occurs on good
  histories, and expected missed vertex count on non-failed histories is
  at most $12 m \eta(1/1.8 + 0.2 + 4 \cdot 12 \cdot 17 n^{-3}/\eta) <
  0.999 \cdot 0.76 \cdot 12 m \eta$. Because every chosen edge touches
  $1$ position and $11$ resources, some good matching misses at most
  $0.76 m \eta$ positions, which is below $\gamma n / 20$ in general and
  at most $0.76 \cdot 4.5 \cdot 10^{-6} n / 22 < 1.6 \cdot 10^{-7} n$ in
  part~(ii). \qedhere
\end{itemize}
\end{proof}

To absorb all rare material inside an enlarged ordinary-link bank without
disturbing the deterministic inputs of \cref{prop:jr32}(ii), we prove the
following adaptive thinning lemma.

\begin{lemma}[Adaptive affine thinning]\label{lem:thinning}
Let $n \ge 10^{32}$ be odd, $K = (n - 1)/2$, $m \ge 0.038 n$,
$p = 11 m / K \ge 0.84$, and $0 \le B \le 0.000085 n$. Consider an
enlarged bank $V^+ \subset \cI$ of size $11 m + B$ together with two
boundary lists of length $m$ outside $V^+$ obeying the four-sublist
marginal law of \cref{prop:jr32}(i) with $V^+$ in place of $V$ and total
multiplicity at most $2$ per opposite pair. Perform successive adaptive
purchases totalling $B$ opposite pairs: each purchase specifies
$1 \le j \le 5$ affine forms $G_l(x) = a_l x + b_l$ with
$a_l \in \{\pm 1, \pm 1/2\}$ pairwise non-identical up to sign, optionally
forbids up to $1000$ arguments $x$, and draws $x \in \Z_n$ uniformly
among all remaining arguments placing $[G_1(x)], \dots, [G_j(x)]$ on $j$
distinct nonzero pairs still in the bank. Call $b_l - a_l b_i / a_i$
($l \ne i$) a \emph{relative intercept} (including $0$), and stop if any
value occurs as a relative intercept in more than $200 L$ purchases.
Then, outside a sampling event of probability below $10^{-4}$ and a
conditional draw failure of probability below $10^{-4}$, either the
intercept cap stops the process or all purchases succeed and the
remaining bank $V$ of size $11 m$ satisfies the deterministic hypotheses
of \cref{prop:jr32}(ii).
\end{lemma}

\begin{proof}
For each depth $d \in \{0, \dots, 5\}$, consider all lists of $h$
pairwise non-identical-up-to-sign affine forms $F_i(y)$ of slopes
$\pm 2^r$ ($|r| \le 1 + d$) with arbitrary intercepts, and form the
counts
\[
  X = \sum_{y \in \Z_n} \omega(y)\,
    \ind_{\{[F_1(y)], \dots, [F_h(y)]\text{ distinct, all in current bank}\}}
\]
with total weight $M = \sum_y \omega(y)$ in two conventions:
(a)~unweighted ($\omega \equiv 1$, $M = n$, $h \le 5 + 4d$); and
(b)~boundary-weighted ($\omega(y)$ equal to half the occurrence
multiplicity of $[y]$ in one full boundary list, $\omega(0) = 0$,
$M = m$, $h \le 2 + 4d$, with every $F_i(y)$ non-identical up to sign to
$y$). When the current bank has relative density $v \ge p$, write
$X_* = X / (M v^h)$ and maintain $|X_* - 1| \le E_d$, where
\[
  (E_0, E_1, E_2, E_3, E_4, E_5)
    = (2 \cdot 10^{-12},\, 10^{-9},\, 3 \cdot 10^{-7},\, 0.00008,\, 0.015,\, 1.2).
\]
At depth $d = 0$, the unweighted counts ($h \le 5$) and the three
weighted end-triple companion tests $((i+y)/2, (i-y)/2)$,
$(2i - y, i - y)$, and $(2i + y, i + y)$ supply precisely the
deterministic inputs of \cref{prop:jr32}(ii), since
$E_0 = 2 \cdot 10^{-12} < 3.3 \cdot 10^{-12} < 0.00035 \eta^{3/2}$.

\emph{Initial event.} Require $|X_* - 1| \le 0.25 E_0$ at $d = 0$ and
$|X_* - 1| \le 0.10 E_d$ for $d \ge 1$. On each sublist of a weighted
statistic, use independent per-pair categories ($V^+$, boundary once,
boundary twice, neither; conditioning costs at most $n^3$). Clearing
powers of $2$, nonzero slope differences have magnitude at most $2^{13}$,
so zeros and accidental coincidences exclude at most $2 \cdot 10^7$
arguments (affecting normalised expectation by less than $0.001 E_d$).
Each pair atom enters at most $r = 2(h + 1)$ summands; by
\cref{lem:conc-tools}(i) at deviation $t M v^h$ ($t = 0.245 E_0$ or
$0.095 E_d$, divided by $4$ per sublist in weighted tests), the exponent
$t^2 M v^h / (3 r)$ exceeds $20 \log n$ at $d = 0$ (fewer than $n^6$
tests) and $45 \log n$ overall (fewer than $n^{28}$ tests), bounding
initial failure below $10^{-4}$.

\emph{Adaptive dynamics.} Stop on any failed test or before crossing the
intercept cap; prior to stopping, each draw has
$(1 \pm E_0) n v^j - 1000 \ge 0.41 n$ valid arguments $x$. For a fixed
statistic at depth $d$, an identification $G_i(x) = \pm F_t(y)$ expresses
$x$ in terms of $y$ and appends the other $j - 1$ purchase forms. Call a
step \emph{exceptional} for this statistic if some appended form becomes
identical up to sign to another test form (or to $y$ in the weighted
case); this constrains the relative intercept to one of at most
$2 \cdot 26^2 \cdot 6$ fixed values, yielding fewer than $2 \cdot 10^7 L$
exceptional steps per statistic. On a non-exceptional step, the extended
test has $h + j - 1$ forms of depth-$d+1$ slopes, so its count lies
within $E_{d+1}$ of $M v^{h+j-1}$ (taking $E_6 = 0.84^{-29}$ at $d = 5$).
Over all $2 h j$ identifications, multiple hits incur at most
$2 \cdot 10^{10}$ accidental collisions, yielding
\begin{align*}
  \Bigl|\E[X - X' \mid \text{past}] - \frac{2 h j}{n v} M v^h\Bigr|
    &\le \frac{2 h j}{n v} M v^h\,
      \frac{E_{d+1} + E_0 + 1000 / (n v^j)}{1 - E_0 - 1000 / (n v^j)}\\
    &\quad + \frac{2 \cdot 10^{10}}{0.41 n}.
\end{align*}
Rescaling by $(v / v')^h = 1 + 2 h j / (n v) + O(10^6 / n^2)$
($v' = v - j / K \ge 0.84$), the cumulative non-exceptional normalised
drift is at most
$1.01 (2 h B / (0.84 n)) (E_d + E_{d+1} + 3 \cdot 10^{-12})$, which is
below $0.52 E_0$ at $d = 0$ and below $0.72 E_d$ for $d \ge 1$.
Exceptional steps (each shifting $X_*$ by at most
$600 / (0.038 n \cdot 0.84^{25})$), collision allowances, and Taylor
remainders together contribute less than $10^{-15}$. Each draw changes
$X_*$ within a predictable range of length at most $2 h j / (M (v')^h)$,
so by Hoeffding's bounded-differences martingale inequality (using
$\sum j^2 \le 5 B$), crossing $0.10 E_d$ has exponent at least
\[
  \frac{2 (0.10 E_d)^2 (0.038 n \cdot 0.84^h)^2}{2.01^2 h^2 \cdot 5 B}
    > 45 \log n,
\]
covering all statistics and prefixes with conditional failure below
$10^{-4}$.
\end{proof}

\subsection{Intermediate branch-zero theorem at \texorpdfstring{$10^{32}$}{10\textasciicircum 32}}

\begin{proposition}[Intermediate branch-zero theorem at $n \ge 10^{32}$]\label{prop:inter-32}
Let $T$ be a tree of odd order $n \ge 10^{32} + 1$ with $k \ge 0.0031 n$
vertices of degree $2$ inducing $c'$ nonempty connected components. If
\[
  c' \ge 0.0004 n \qquad\text{or}\qquad n - k \ge 0.005 n,
\]
then $T$ is not a path, and for every prescribed branch vertex $r$, $T$
admits an edge-graceful labelling with vertex sum $0 \pmod n$ at $r$.
\end{proposition}

\begin{proof}
Root $T$ at the prescribed branch $r$; then the degree-$2$ components
coincide with the $c'$ nonempty unary chains, and $\sigma = k \bmod 2$.
Set $\delta = 2 \cdot 10^{-8}$, write $d$ for the least even integer at
least $\delta n$, and partition the domain into two zones:
\begin{itemize}
  \item \emph{Zone~A:} $c' \ge 0.002 n$ or $n - k \ge 0.029 n$;
  \item \emph{Zone~B:} $k > 0.971 n$ and $c' < 0.002 n$, with
  $c' \ge 0.0004 n$ or $n - k \ge 0.005 n$.
\end{itemize}

\emph{Step~1: Links-first layout, $145$ pools, and initial grouping.}
Use the pairs and triples of \cref{sec:framework}. If $\sigma=1$
reserve one triple for the three-marker cycle. In inactive mode
defer every remaining group without a positive chain, returning
one triple if needed to make the deferred triple count even.
Make these decisions before twinning. Their mode criteria below
depend only on the tree. Counts for unused constructions are zero.
Write each positive unary chain length as $h = 24 q + \ell$ with
$1 \le \ell \le 24$, calling the chain \emph{tagged} if $q \ge 1$. For
initial twinning only, distinguish exact lengths $0, \dots, 31$ and
represent lengths above $31$ by their residue modulo $24$ in
$\{32, \dots, 55\}$ ($56$ representatives, giving at most
$\binom{57}{2} + \binom{58}{3} = 32\,452$ complete child-group types).
Sort each child group with actual length-$1$ chains first (breaking ties
by the refined representative), pair identical complete tuples into
physical twins, and group remaining twinned triples by their number of
length-$1$ entries ($4$ initial groups). Declare a whole child group
\emph{rare} only if it is the special triple (for $\sigma = 1$), the
parity adjustment, an untwinned group, or belongs to one of the four
initial triple groups with size below $\delta n$. Form positive
coordinate pools on all remaining child groups by recording:
\begin{itemize}
  \item for untagged positive lengths ($1 \le \ell \le 24$), arity,
  coordinate index, and $\ell$, with an extra split at the first
  coordinate of a length-$1$ pair according as the sibling also has
  length $1$ or not;
  \item for tagged positive lengths ($q \ge 1$), only $\ell$.
\end{itemize}
This yields at most $5 \cdot 24 + 1 + 24 = 145$ pools. Declare only
chains in nonempty pools of size below $\delta n$ rare, leaving all
initial child-group assignments unchanged. Write $a_0$ for initial
positions in whole rare groups, $s_0$ for retained lengths $\ell$ on all
rare chains, $u_0$ for the sum of their residues in $\{0, \dots, 5\}$
modulo $6$, and $Q_0 = (s_0 - u_0)/6$. Then $a_0, s_0, u_0$ all have
parity $\sigma$ and satisfy
\begin{gather*}
  a_0 < 13\delta n,\qquad s_0 < 2114\delta n,\qquad u_0 < 427\delta n,\\
  Q_0 < 293\delta n,\qquad \#\{\text{rare chains}\} < 158\delta n.
\end{gather*}
Indeed $a_0\le12\delta n+3\cdot32\,452+6$. For the other bounds use
the sums $300,60,40$ of $\ell,\ell\bmod6,\lfloor\ell/6\rfloor$
over $1,\ldots,24$ six times, then add the extra split and the
whole rare groups. All regular pools contain whole twin pairs.
An actual one in a regular triple belongs to a whole initial
coordinate part by sorting. The two coordinates of a $(1,1)$ pair
are simultaneously regular or rare.

\emph{Step~2: Zone~A ($c' \ge 0.002 n$ or $n - k \ge 0.029 n$).}
Use \emph{terminal mode} when $c' \ge 0.009 n$ or ($c' \ge 0.002 n$ and
$k - 24 c' \ge 0.025 n$); use \emph{inactive mode} otherwise.
In inactive mode, defer all wholly inactive child pairs and triples,
giving $2 R \ge n - k - 3 c' - 7$; thus $2 R > 0.0229 n$ when
$k - 24 c' \ge 0.025 n$ (where $c' < 0.002 n$), and $2 R > 0.7319 n$
otherwise (where $c' < 0.009 n$ and $k < 0.241 n$). Choose submodes
before sampling:
\begin{itemize}
  \item \emph{Terminal mode:} expose the last vertex of every regular
  positive chain, supplying $\alpha n$ terminal positions with
  $\alpha > 0.001996$ (and $\alpha > 0.008996$ whenever $c' \ge 0.009 n$);
  set $R = \alpha n / 2$.
  \item \emph{Inactive $192$-buffers:} set
  $H = \lceil (u_0 + 3\sigma)/6 \rceil \le 72\delta n$. If
  $\sum \max(0, \lfloor (q - 1)/8 \rfloor) \ge H$, place $H$ end buffers
  of length $192$ (each replacing eight $24$-units while leaving at least
  one $24$-link ahead of every stack) and expose no terminals.
  \item \emph{Inactive seven-vertex donor cells:} if $192$-buffer capacity
  fails ($k \le 216 c' + 192 H$) and $k \ge 6 c' + 0.0027 n$, select an
  even number $b_7$ of regular chains with
  $u_0 + 3\sigma \le b_7 < 429\delta n$ to donate their final $7$
  vertices (one free six-step feeding one marker). Group eligible regular
  chains by actual length $7, \dots, 31$, arity, and coordinate index, or
  for lengths at least $32$ solely by the old residue $\ell$; these are
  unions of physical twin pairs. Discard groups of size below $2d$ and
  take an even count from $d$ up to size minus $d$ in whole twin pairs
  (preserving at least $d$ chains in every touched original pool).
  Weighting each chain by $(\min(h, 216) - 6)_+ \le 210$, total weight is
  at least $k - 6 c' - 192 H$; subtracting at most
  $(24 \cdot 120 + 24 + 216(24 + 13))\delta n$ for rare chains and
  $2 d(5 \cdot 18 \cdot 24 + 5 \cdot 7 \cdot 31 + 24 \cdot 216)$ for
  group margins leaves more than $210 \cdot 429\delta n$, so selecting
  successive capacities (rounding the final positive group up to $d$)
  achieves $u_0 + 3\sigma \le b_7 < 429\delta n$. Shortening a donor by
  $7$ leaves $0, \dots, 24$ untagged vertices (for $h \in \{7, \dots, 31\}$)
  or a tagged positive prefix determined by $\ell$, each nonempty donor
  group receiving its own undisturbed layers of size at least $\delta n$.
  \item \emph{Inactive broken pairs:} if $k \le 216 c' + 192 H$ and
  $k < 6 c' + 0.0027 n$ (whence $c' > 0.00006 n$ from $k \ge 0.0031 n$,
  and $c' < 0.009 n$), expose each of the two homogeneous terminal sign
  conventions (single-sign locations vs.\ two-sign locations) that has
  size at least $\delta n$, pairing each exposed convention separately
  against a disjoint difference part $W_T$ outside $W^0$. Their union of
  $M$ signed positions uses disjoint opposite pairs between conventions
  and satisfies $0.0000568 n < M < 0.009 n$ (omitting fewer than
  $160\delta n$ positions).
\end{itemize}
Place all retained $24$-links \emph{before} the $\ell$-vertex remainder
on regular tagged chains (and on tagged rare coordinates of regular
groups outside $192$-buffer mode); on tagged chains of whole rare groups
(and tagged rare coordinates in $192$-buffer mode), place the rare
remainder first and defer the interior of the first $24$-link for repair
($z \le 13\delta n$, or $z \le 37\delta n$ in $192$-buffer mode). Draw a
uniform permutation of $\cI$ to allocate $m + z$ prescribed anchors, the
ordinary link bank $V$ of size $11 m$, all regular layer parts (including
donor prefixes and any $W_T$), and $W^0$ of size $R + B_0$, where
$B_0 = (a_0 + s_0 + 7 b_7)/2 + 96 H + 11 z < 8400\delta n$ (with
$B_0 < 2.42 \cdot 10^{-5} n$ in terminal mode). Solving initial regular
triples and all regular/donor/broken-pair layers individually by
\cref{prop:e16} requires at most
$4 + 145 \cdot 24 + (5 \cdot 25 + 24) \cdot 24 + 2 < 7200$ tests (total
failure below $0.72$). Use a fair signed index and its negative
for each regular pair. In each regular triple group use Form~1
and a uniform bijection from the resulting triples to the physical
twins, using opposite orientations. Extend on failure by an arbitrary
partition before randomising the bijection, so we may bound failure
probabilities without conditioning on earlier successes. An untagged
first layer uses independently signed pair locations or both signs
of a uniform subset of a triple coordinate part. A tagged layer
starts on independently signed final anchors. Each subsequent
layer uses both signs of the entire preceding difference part.
Thus Form~2 applies separately to each layer. At exposure the
single signs come from tagged remainders of length one and pairs
with exactly one actual one. Both signs occur for triple ones,
$(1,1)$ pairs and later levels. These conventions occupy disjoint
index sets. Denote their signed union in terminal mode by $T^0$.

For ordinary links take preceding anchors and initial pair starts
as one sublist, and the starts from each of the three initial triple
coordinates separately. Conditional on a triple solution each
specified subset of physical twins receives a uniform subset of
its coordinate part by the bijection. This gives the four required
marginals jointly with $V$, one at a time. Endpoints are prescribed
anchors. Each boundary index occurs at most twice and consecutive
anchors have distinct indices. The same facts hold for the donor
prefixes and for the prescribed boundaries of the deferred repairs:
after a rare exchange use its newly paid child label as next input.
Since $k \le 24 c' + 24(m + z) + 192 H + 7 b_7$, terminal mode with
$m < 0.001 n$ forces $c' \ge 0.009 n$ ($\alpha > 0.008996$). Applying
\cref{prop:jr32}(i) leaves $t \le \gamma n / 20$ missed ordinary links
($11 t \le \mu n$, $\mu = 11\gamma/20$).

Prescribe $D_0 \subset W^0$ of size $\lfloor p_0 n / 2 \rfloor$, setting
$A_0 = W^0 \setminus D_0$, $p = |D_0|/K > 0.99 p_0$, $v = |A_0|/K$,
$w = |W^0|/K$, with $p_0 = 0.0132$ in inactive mode, $p_0 = 0.001$ in
terminal mode with $m \ge 0.001 n$, and $p_0 = 0.0045$ in terminal mode
with $m < 0.001 n$. Always $n p^5 > 10^8 \log n$, and for the
$J = z + 6H + t$ link repairs, \cref{lem:five-shift} gives
$272 J / (pn) + 544 / (p^3 n) < 1/4$ in inactive mode and $< 0.17$
(inflation $1.32^j$) in terminal mode.

\emph{Zone~A inactive completion ($w > 0.0229$, $v > 0.0097$).}
\begin{itemize}
  \item In $192$-buffer mode, each buffer consists of six
  $24$-links each followed by a marker and then, after all six
  markers, seven free six-steps. Reserve fresh marker inputs in
  $A_0$ and defer the links to $D_0$. Use the first $3\sigma$
  markers for the special cycle, buy the other rare initial groups,
  execute the $Q_0$ rare free six-steps, and use $u_0$ markers
  for the remaining requests in forward order. Pair surplus markers,
  and fill the trailing free steps from their known inputs. The
  total number of entries bought in
  $A_0$ number at most $G n = (a_0 + s_0)/2 + 30 H + 100 < 3230\delta n$.
  Tracking multiplicity charges in valid $2$- and $3$-tuples in $A_0$
  up to $0.08 v^q n$ leaves at least $0.89 v^j n$ choices for a
  $j$-entry draw. Charge each lost argument once per touched role.
  A draw and test admit at most $2jq$ signed identifications.
  Outside coincidences of affine forms, the joint upper count per
  identification is $1.01 v^{j+q-1}n$ by the five-form test.
  For a fixed test a second identity requires the input of the
  draw to lie at one of $[i],[2i],[i/2]$ for test offset $i$.
  Indeed the relative intercepts in the free-step triple are
  $\pm i$ or $\pm i/2$, and the two-entry tests have offsets
  $\pm i$. There are at most two physical uses per input index
  and one first fresh entry per triple. Even allowing $100$
  exceptional steps at charge at most $18$ these costs and fixed
  initial exclusions fit in $10\,000$.
  Thus the stopped mean per draw off these exceptions is at most
  $6j\cdot1.01 v^{q-1}/0.89$. Summing $j\le3$ over draws with
  total at most $Gn$, the estimate
  succeeds by \cref{lem:conc-tools}(ii)--(iii), since
  $n v^5 > 10^8 \log n$, $10^{-17} n / 1800 > 25 \log n$, $2 G < 0.09 v$,
  and $7.5 v^{q-1} G n + 10^{-17} n + 10\,000 < 0.08 v^q n$.
  \item In seven-vertex cell mode, failure of $192$-buffer capacity gives
  $v > 0.54$ (using $2 R \ge n - 219 c' - 192 \cdot 72\delta n - 7$ for
  $c' < 0.002 n$, and $2 R > 0.7319 n$ otherwise). Each cell has known
  input $P \notin W^0$ and pays $[y], [(y \pm P)/2]$ together with at
  most two differences $y - A$ (for the $3\sigma$ special-cycle markers,
  $u_0$ rare requests in forward order, and paired surplus markers),
  after buying ordinary rare initial groups and $Q_0$ free six-steps. By
  \cref{lem:conc-tools}(ii) on up to $5$ affine forms in $A_0$, at least
  $0.99 v^5 n$ valid arguments exist initially, while prior purchases and
  temporary exclusions forbid at most $10 B_0 + 1000 < 0.99 v^5 n$.
  \item In broken-pair mode, $v > 0.901$. Combining the \cref{prop:e16}
  pairings of the exposed homogeneous conventions yields $M$ ordered
  pairs $(x, y)$ whose differences $y - x$ cover both signs of the
  combined $W_T$. By \cref{lem:conc-tools}(ii), every nonzero translate
  of the exposed positions or signed $W_T$ lands in $A_0$ for more than
  $0.90 M$ entries, and each affine self-collision test hits at most
  $0.01 M$ entries (use the forms $h-x,2x+h$ at nonzero offsets
  $h$, with mean at most $M^2/(n-1)$). Buy ordinary rare initial
  groups and do exchanges before free steps. Each orientation lists
  $x,y,y-x$ bijectively in its respective signed population as the
  option varies. If $\sigma=1$, break $(x,y)$ and then $(u,v_1)$.
  Cycle $x,y,u$, using $y-x,u-y,x-u$ and their negatives on the
  special triple. If that triple has a request, take it first with
  input $A=x-y$, otherwise use any first request with known input
  $A$. Thus $A$ is fixed before choosing the second pair. Buying
  $[u-y],[x-u],[v_1-A]$ and reusing $[y-x]$ for the
  special cycle leaves at least
  $(1 - 3 \cdot 0.10 - 3 \cdot 0.01) M - 6(13\delta n + 1000) - 4 > 0$
  options. Thereafter break one pair for two requests with inputs
  $A,B$, buying $[x-A],[y-B]$. For consecutive requests
  $B=x-A$, so the second test is on $A+(y-x)$, and collision
  requires $y=2(x-A)$ or $y=0$. For fixed inputs only a fixed
  sum or difference is excluded. A zero sum is already impossible.
  Each forbidden index removes at most two choices per role.
  Thus every subsequent break retains at least
  $(1 - 2 \cdot 0.10 - 0.01) M - 4((13/2 + 427)\delta n + 1000) -
  427\delta n - 4 > 0$ options; initial ordinary groups and $Q_0$ final
  free six-steps succeed since
  $3 \cdot 0.10 + 6(13 + 427 + 3 \cdot 293)\delta + 6000/n < 1$. This
  displaces $b = (u_0 + \sigma)/2$ pairs from $W_T$ (set $b = 0$ in the
  other submodes).
\end{itemize}
Pre-pack ordered signed zero-sum triples on distinct indices of
$W^0$, giving each realisation weight $1/(6w^2n)$. At each index
there are three positions and two signs, followed by a two-form
test for the other entries. With deviation $10^{-11}w^2n$ these
degrees are $1\pm10^{-10}$, and even counting all orders the
pair degrees are at most $100/(w^2 n)$. Use
\cref{lem:geom-matching}(iii) at $\eta = 10^{-6}$
($10^{-22} w^2 n > 153 \cdot 25 \log n$,
$100/(w^2 n) < \eta^2 / (2 \cdot 10^{10} L)$) and $3n$ translated edge
subfamilies of initial weight at most $B = 0.2 w^3 n$
($10^{-6} B > 30 \log n$). Specifically, for each signed $x\ne0$
and each cyclic starting position, read the triple as $(d,e,f)$
and require $[x+d],[x-f]\in W^0$. Test $d,x+d$ and then
$f,-d-f,x-f$. The latter forms are distinct up to sign since
$d\ne -x$ and $x,d\ne0$. Allowing accidental coincidences in the
upper count gives at most $1.01^2 w^5 n^2$ realisations, proving
the claimed weight bound. Keep the sampled orders and orientations.
Each family contains at most $2B$ packed triples. Spending
$B_0+11t+b$ indices hits at most that many triples, freeing at
most two unspent indices apiece. Adjoining the $11t+b$ outliers
therefore leaves at most
$h_* = 2\eta n + 2 B_0 + 3(\mu n + b)$ ungrouped pairs ($< 0.00035 n$
when $k - 24 c' \ge 0.025 n$, $< 0.00044 n$ otherwise). With
$m_0 \le h_*/6 + 1$ and $F_* = h_* + 12 m_0 + B_0 + \mu n + b$, both
regimes satisfy $2 R / 3 - 7 - 3 c' > 4 h_* + 24$,
$(w K - F_*)/3 > w n / 7$, and $17 F_* w^2 + 48 < 0.99 w^3 n$.

Here is why these inequalities suffice in place of the uniform
shift condition of \cref{lem:shift-absorber}. Write $R=R_0+3T'$
for $R_0$ deferred pairs and $2T'$ deferred triples. If $h\le R_0$
fill directly. Otherwise $m_0=\lceil(h-R_0)/6\rceil$. Of the
$2T'$ owners of a deferred triple, at most one is the root, at
most $2R_0$ enter from deferred pairs and at most $3c'+6$ enter
through active groups, the special and adjustment groups or unary
chains. Indeed in an active group each positive chain contributes
its final child in place of its initial unary vertex. Thus there
are at least $2(R-R_0)/3-7-2R_0-3c'>24m_0$ eligible edges,
also implying $T'\ge12m_0$ since each owner has at most one
incoming edge.

At each step at most $F_*$ indices of $W^0$ lie outside the
surviving intact triples, so more than $wn/7$ targets remain.
Each has at least $0.99w^3n$ shifts on $W^0$ by the three-form
test. An outside signed value at one cyclic position fixes the
shift and requires the target to belong to its translated family.
Averaged over targets the cost is at most
$2F_*\cdot3\cdot2B/(wn/7)=16.8F_*w^2$. Hitting the target
itself costs at most $18$ more, and hitting one source twice costs
at most $30$ on average by the ordered differences in the proof of
\cref{lem:shift-absorber}. The last displayed inequality thus gives
a target and a shift together. Apply exactly the six-edge operation
of that proof, repeating until direct completion is possible.

\emph{Zone~A terminal completion.}
Set $D = \alpha^2 n$, $\xi = 5.3 \cdot 10^{-11}$, $s = \lfloor \xi n \rfloor$,
$p_X = 4 s / n \ge 3.9 \xi$, and take the larger homogeneous terminal
convention to form a clean sublayer of density
$a = 2\lfloor 0.40 \alpha n / 2 \rfloor / n > 0.00079$
($a > 0.399\alpha$, $\theta_s = \xi/a < \theta_* := 6.7 \cdot 10^{-8}$).
Here $0.49\alpha \le q_T, q_A = v \le q_W = w \le 1.025\alpha$. By
\cref{lem:conc-tools}(ii) (tolerance $0.001$, $n(0.48\alpha)^5(0.0005)^2
> 153 \cdot 25 \log n$), all full, protected, mixed, and $5$-entry affine
tests hold (original full degree centres within $10^{-6} D$, protected
error below $0.0037$, mixed counts at most $1.027\alpha p_X n$, $D_0$
mixed factor $1.05$). Here a single-sign location contributes a fair
sign at its index, and a double location contributes both. For mixed
tests use independent index categories followed by conditioning on
their sizes (at most ten counts, hence cost $\le n^{10}$).
The full centres are $D$ on resources and
$\alpha(\alpha+2B_0/n)n$ on positions. For full, protected and
mixed degree tests use deviations $10^{-7},0.0018,0.0004$ times
twice the respective scales $D,p_X^2 n,\alpha p_X n$. Even the
protected exponent $2p_X^2 n(0.0018)^2/153$ exceeds $18\log n$.
The remaining tests on the original parts concern at most five
forms. There are fewer than $n^6$ such tests, leaving total extra
failure below $0.1$ by the union bound.

Track four nonnegative charges for each hypothetical nonzero
residue $P$ and pair $[i]$:
\begin{itemize}
  \item $C_T(P)$: $+1$ per spent signed position $y$ with
  $[P - y] \in W^0$, and $+1$ per spent resource $[z]$ for each
  $P \pm z \in T^0$;
  \item $C_W(i)$: $+1$ per spent signed position $y$ for each
  $y \pm i \in T^0$;
  \item $C_A(i)$ (initial rare groups): $+2$ per spent resource $[z]$
  for each $[i \pm z] \in A_0$;
  \item $C_3(i)$ (free six-steps): total role-and-argument occurrences of
  each spent resource $[z]$ in valid triples $[x], [(x \pm i)/2] \in A_0$.
\end{itemize}
\emph{Building the terminal selectors.}
Use a homogeneous Form~2 sublayer of density $a$, taking resources
from $A_0$ and keeping both signs together in the double convention.
Set $D_s=a^2 n$, $S_s=a^{17}n^5$, and use the sublayer pair
codegrees $g_x(u)$, with row sums at most $2.01D_s$. Take $X,Y$
of $4s$ positions and $2s$ resources each. Use the six-list
construction of \cref{prop:e16}, adding a second matching to
each $X$-group. The Hall conclusion persists, and the right degree
is at most six. There are $9s$ lists, each with eight anchor
triples and $8+2\cdot7$ binary choices, hence $72s$ anchors and
$198s$ binary choices. Implement each choice between $x,x'$ by
two exchanges to a common fresh vertex $y$ in their part. Select
one external vertex in its exchange and select $y$ in the other.
All $35$ private vertices, including $y$, are thus paid either
way. As before, order the two other coordinates of each anchor
consistently along its list.

For the four external tests above let $S_{\mathrm{ext}}=D$ for
$C_T,C_W,C_A$ and $S_{\mathrm{ext}}=v^3 n$ for $C_3$. Charge
whole indices during early exclusions, counting both signs when
present. Each test has weights at most six and sum at most
$5S_{\mathrm{ext}}$ on the sublayer. For the first three use
the two-form counts, bounded in total by
$4\cdot1.001(1.025)^2 D+100$. For the fourth count three
occurrences per valid triple, at most $3\cdot1.001v^3n$ in total.
Expose the unordered parts before the rights, so these weights
are fixed. Uniform draws of rights without replacement give
external mean at most $12s\cdot5S_{\mathrm{ext}}/(an/2-4s)
<130\theta_*S_{\mathrm{ext}}$. For the internal $g$-tests the
corresponding mean is below $49\theta_*D_s$. Fix rights with
internal charge at most $60\theta_*D_s$ by
\cref{lem:conc-tools}(iii), using slack $5\theta_*D_s$.
If necessary buy the special cycle now, excluding rights. Choose
three terminal inputs successively, requiring the differences to
earlier inputs in $A_0$ and avoiding repeats. At most three forms
are tested at once. Forbid its indices, adding at most $100$ to
each test. Uniform fresh anchor draws have at least $0.49anD_s$
options since $0.495-2.02\cdot229\theta_*>0.49$. Their vertex
marginals are at most $2.07/(an)$, giving external mean at most
$750\theta_*S_{\mathrm{ext}}$ and internal charge at most
$340\theta_*D_s$ after concentration. Therefore, counting all
external endpoints of the binary choices with multiplicity, the
$g_u$-sum is at most $(6\cdot60+2\cdot340)\theta_*D_s$.

Let $F_s$ consist of the rights, anchors, special exclusions and
all actual vertices already purchased. It has size at most
$(12+216+198\cdot35)s+12<7200\theta_* an$.
Stop just after a purchase crosses $0.017D_s$ in any $g$-test.
For a resource part put $(f,h)=(1/2,7.8)$, and for positions
$(f,h)=(1,15.6)$. By the placement count in
\eqref{eq:e15-pin-row} with \cref{lem:twelve-step}(iii), the
number of exchanges from $x$ using $u$ privately, summed over $y$
and divided by $S_s$, is at most $h+1.30g_x(u)/a$. Average over
terminal representatives for indices. Use the actual sign for
a position. Draw $y$ and both exchanges jointly, excluding the
indices of $F_s$ and the endpoints for $y$, avoiding $F_s$
privately and avoiding the other endpoint and the first exchange's
private indices within the purchase. For fixed $y$ let $A_y,B_y$
be the losses to $F_s$ on the two sides in units of $S_s$.
Each sum over $y$ is at most
$(7200h\theta_*+1.30\cdot0.017)an$. The temporary exclusions
cost at most $0.005$ per side. Summing
$(0.925-A_y)_+(0.925-B_y)_+$, the joint supply divided by
$an S_s^2$ is at least
\[
 0.925^2\bigl(f-2\cdot7200\theta_*-4/(an)\bigr)
    -1.85(7200h\theta_*+1.30\cdot0.017).
\]
This exceeds $0.33$ and $0.71$ respectively. Using $1.07S_s$
on the unrestricted side and $(1.07S_s)^2$ for a specified
intermediate, the conditional inclusion probability of $u$ is
at most
\[
 \frac{55}{an}+\frac{4.3(g_x(u)+g_{x'}(u))}{D_s}.
\]
Its sum is at most $(198\cdot55+1040\cdot4.3)\theta_*
=15362\theta_*$. Thus the stopped internal charge is below
$[(400+1.1\cdot2.01\cdot15362)\theta_*+2\cdot10^{-8}]D_s
<0.017D_s$, using increments at most $70$. The external mean
is below $77\,000\theta_*S_{\mathrm{ext}}$. Use increments at
most $210$ and slack $10^{-7}S_{\mathrm{ext}}$ at each of the
three stages. The exponents $10^{-8}D_s/7000$ and
$10^{-7}S_{\mathrm{ext}}/21000$ exceed $15\log n$ throughout.
Thus simultaneously all early selector charges stay
below $1.1(130 + 750 + 77\,000)\theta_* S_{\mathrm{ext}} +
3 \cdot 10^{-7} S_{\mathrm{ext}} + 100 < 0.0058 S_{\mathrm{ext}}$ by
\cref{lem:conc-tools}(iii). Now execute ordinary rare initial groups,
$Q_0$ free six-steps, $u_0$ rare exchanges, ordinary $24$-links and
joint $D_0$ repairs ($J = z + t$ via \cref{lem:five-shift}(ii)), and
absorption of the $11 t$ outliers by pairs in $T^0$, stopping if
$(C_A/D, C_3/(v^3 n), C_T/D, C_W/D)$ exceeds $(0.007, 0.16, 0.064, 0.064)$.
Before stopping, count arguments in the original sets. A one-entry
draw has at most $2fn+1000$ forbidden arguments, with
\[
 f=(13/2+2\cdot427+3\cdot293+11\cdot13)\delta+
          3\mu+7200\xi+100/n<0.025\alpha .
\]
For a rare triple choose one entry then complete it by two others.
The two-entry losses for a completion, an exchange or an outlier
are bounded respectively by $C_A,C_T,C_W$ at the relevant offset.
For a free six-step use $C_3$. Thus the available fraction exceeds
\[
 0.999-\max\{0.05/0.49,0.00701/0.49^2,0.16001,0.06401/0.49\}
 >0.83.
\]
Use actual remaining signs for the exchanges. Each outlier $[i]$
is paid by two available terminals $x,x+i$ on distinct indices.
At distinct translates an extra membership costs a factor at
most $1.027\alpha$ in the original count. For $C_3$, identifying
a signed test role with the draw requires two extra memberships,
at cost $1.001v^2$, with six identifications per index. Thus
$1.1\cdot1.027/0.83<1.37$ suffices after concentration. A second
identity between forms requires the draw offset at $[i],[2i]$
or $[i/2]$ by comparing intercepts. Physical inputs occur at most
twice per index, and first fresh entries and outliers at most
once. The fewer than $100$ exceptional draws per test and the
bounded temporary exclusions fit the additive allowance below.

For a repaired link, pin a private row to $z$ as in
\cref{lem:five-shift} and impose $P\pm z\in T^0$. The mixed
upper count on the forced list of $c$ indices is
$1.05p^c\alpha n$ per sign, hence the mean charge per row is
at most $2\cdot1.05\cdot1.01^2\alpha/0.99^3<2.22\alpha$.
An identity with a forced companion can occur only at a matching
boundary index, affecting at most two links and costing at most
$44$. To condition on disjointness expand the exponential as
a product of $1+(\exp(\lambda Z)-1)$ over links. Each nonnegative
term on $j$ links incurs at most $1.32^j$, so the mean bound in
the exponential estimate is multiplied by $1.32$. Consequently
$1.1\cdot1.32\cdot11\cdot2.22<36$ suffices. Use increments at
most $22$, slack $10^{-6}S_{\mathrm{ext}}$ per phase and
\cref{lem:conc-tools}(iii). Including initial errors, write
$E(S_{\mathrm{ext}}) = 0.00581 S_{\mathrm{ext}} + 10\,000$,
\begin{align*}
  C_A &\le E(D) + 1.37\alpha \cdot 4 \cdot 13\delta n < 0.0069 D,\\
  C_3 &\le E(v^3 n) + 1.37 v^2 \cdot 6(13 + 3 \cdot 293)\delta n
    < 0.159 v^3 n,\\
  C_T &\le E(D) + 1.37\alpha\bigl((2 \cdot 13 + 3 \cdot 427 + 6 \cdot 293)\delta
    + 2\mu\bigr) n\\
    &\quad + 36\alpha(13\delta + \gamma/20) n < 0.061 D,\\
  C_W &\le E(D) + 1.37\alpha(2 \cdot 427\delta + 4\mu) n < 0.026 D,
\end{align*}
using $\alpha > 0.001996$ for $m \ge 0.001 n$ and $\alpha > 0.008996$
for $m < 0.001 n$. Thus the stop is avoided. To see balance,
charge a position $+1$ and a resource $-2$. Rights and the private
selector material together are balanced, since the selectors can
cover their private vertices with all $Y$ and a balanced half of
$X$. Outside this balanced material, $u_0+3\sigma+22t$
terminal positions have been used. The number of spent resources is
\[
 (a_0-3\sigma)/2+3Q_0+3\sigma+u_0+11(z+t)
       = B_0+(u_0+3\sigma+22t)/2 .
\]
Here $s_0=6Q_0+u_0$. Subtracting these counts from $\alpha n$
and $\alpha n/2+B_0$ proves the required ratio. The original
within-part errors are at most $10^{-6}D$, so the loss bounds
give retained degrees in $[0.936D,1.025D]$ and within-part spread
at most $0.064D$. The common normalised mean is at most $1.000001$
by the original resource degrees. The retained population is at
most $1.5\alpha n$, and $4(1.025)^4\cdot0.001+310/(\alpha^3n)+20/D
<0.006$. Applying
\cref{lem:codegree-square}(iii) gives exact unit-degree weights with pair
codegrees below $7 / D$; applying \cref{lem:geom-matching}(ii)(b) to $X$
($2/(p_X^2 n) < 3 \cdot 10^{-11}(60/L)$, coverage $\ge 0.78$) and
\cref{lem:geom-matching}(i)(b) to the main layer at
$\eta = \xi / (24\alpha) \in (10^{-24}, 1.2 \cdot 10^{-9})$
($10/D < \eta^2 / (1.4 \cdot 10^6 L)$,
$2.1\eta\alpha p_X n > 3 \cdot 10^5 L$,
$4 \cdot 2.01 \cdot 2.1\eta\alpha/p_X < 1/4$, $2\eta\alpha n < 0.09 s$),
we finish as follows. Track all main vertices with $Q=1.5\alpha n$
and for each protected vertex the main vertices in at least one
or at least two filling triples through it and a second protected
vertex. Their two size bounds, padded to the minimum allowed $Q$,
sum to at most $2.1\alpha p_X n$ by the mixed counts and
$6\cdot10^5 L/\eta <0.04\alpha p_X n$. Each miss has at least
$0.9963 p_X^2 n$ filling options. For independent uniform options
the sum of conflict probabilities at a miss is at most
$2\cdot2.1\eta\alpha/(0.9963p_X)<1/4$, so
\cref{lem:conc-tools}(iv) gives disjoint fills.
For $3t'$ missed vertices, at most $6t'$ protected triples are
destroyed. Since $3t'<0.09s$, at least $1.56s-6t'>s-2t'$
remain. Keep $s-2t'$ of them. The fills spent $4t'$ positions
and $2t'$ resources in $X$, so exactly half of each part of $X$
remains for the Hall assignment together with $Y$.

\emph{Step~3: Zone~B ($k > 0.971 n$, $c' < 0.002 n$, and
$c' \ge 0.0004 n$ or $n - k \ge 0.005 n$).}
Expose all regular terminal positions if $c' \ge 0.0004 n$ (terminal
mode, $\alpha > 0.000396$, $R = \alpha n / 2$), or defer wholly inactive
child groups if $c' < 0.0004 n$ (inactive mode,
$2 R \ge n - k - 3 c' - 7 > 0.00379 n$). Put all links before the
retained $\ell$ vertices on every tagged chain, marking the first link of
every tagged chain in a whole rare group as \emph{special} ($z \le
13\delta n$, ending at a prescribed anchor). Set
$H = \lceil (u_0 + 3\sigma)/24 \rceil \le 18\delta n$. When $H > 0$,
allocate marker packets on stacks along long chains (at most one stack
per chain, placed after the first link and followed by a \emph{closing}
$24$-link to a prescribed anchor): the first packet uses $24$ seven-vertex
cells (one free six-step and one marker). Put the $3\sigma$
special-cycle markers and the surplus markers first, inserting a
$24$-link to a prescribed anchor immediately after each of these
$r\le7$ markers, so that their successors have known inputs. Each
further packet uses $24$ thirteen-vertex cells (two free six-steps and
one marker), converting trailing six-cell blocks of the last packet into
plain free six-steps so only $0, 2$, or $4$ surplus markers remain.
Because $k > 384 c' + 312(H + 4)$, some chain has $q \ge 16$ and the
total $13$-unit packet capacity $\sum \max(0, \lfloor (q - 2)/13 \rfloor)$
exceeds $H + 4$, accommodating all $a \le H$ stacks.

Let $m$ count the ordinary links (excluding $z$ special, $a$ closing,
$r$ inserted links, and the $T \le 312 H$ packet vertices), and set
$B = (a_0 + s_0 + T)/2 + 11(z + a + r) < 0.000085 n$. Allocate $m + z +
a + r$ prescribed anchors, an enlarged ordinary bank $V^+$ of size
$11 m + B$, and an untouched reserve bank $W^0$ of size $R$; then
$k \le 24 c' + 24(m + z + a + r) + 312 H$ gives
\[
 m/n\ge (0.971-24\cdot0.002-312\cdot18\delta)/24
             -31\delta-7/n>0.0384.
\]
Thus $p_V = 11 m / K \ge 0.84$. Pay all $B$ preparatory indices inside $V^+$
using \cref{lem:thinning} in forward order: (1)~cycle and surplus markers
plus ordinary rare initial groups; (2)~all $Q_0$ rare free six-steps,
then rare exchanges in forward order (for a $13$-vertex cell, fixing the
request before the first of its two free six-steps, and at the final step
from $P$ to $x$ against request input $A$ drawing
$x, (x \pm P)/2, A - x$); (3)~each special, inserted, and closing link by
two free six-steps followed by $x, (x \pm P)/2, (x \pm Q)/2$. Excluding
the at most $24$ final-step draws of the first packet, every relative
intercept is either a signed power/half of a fixed physical input
(contributing fewer than $100$ purchases per value) or a signed
combination/half of $P \pm A$ or $P \pm Q$ whose second term is fixed
before the free draw producing $P$. Each such draw hits a prescribed
target $[z]$ or $[2z]$ with conditional probability at most
$8 / (0.41 n) < 20 / n$, so reaching $\lceil 100 L \rceil$ hits costs at
most $(60 B / (100 L n))^{100 L} < 10^{-4}$ even after a union over all
targets, preventing an intercept stop.

Hence \cref{lem:thinning} leaves $V$ satisfying \cref{prop:jr32}(ii),
producing a disjoint ordinary filling missing at most
$t \le 1.6 \cdot 10^{-7} n$ links ($11 t \le \mu n$,
$\mu = 1.76 \cdot 10^{-6}$). Prescribe $D_0 \subset W^0$ of size
$\lfloor p_0 n / 2 \rfloor$ with $p_0 = 0.00026$; then
$n p^5 > 10^8 \log n$ and $272 t / (p n) + 544 / (p^3 n) < 0.17$, so
\cref{lem:five-shift} repairs all $t$ missed links jointly in $D_0$,
leaving $11 t$ outliers from $V$.
\begin{itemize}
  \item \emph{Zone~B inactive ($c' < 0.0004 n$, $w > 0.00379$).}
  Pre-pack zero-sum triples on $W^0$ via \cref{lem:geom-matching}(iii) at
  $\eta = 2 \cdot 10^{-6}$ ($4 \cdot 10^{-22} w^2 n > 153 \cdot 25 \log n$,
  $100 / (w^2 n) < \eta^2 / (2 \cdot 10^{10} L)$, $B = 0.2 w^3 n$).
  With $h_* = (2\eta + 3\mu) n < 0.0000093 n$, $m_0 \le h_*/6 + 1$, and
  $F_* = h_* + 12 m_0 + \mu n < 0.000030 n$, we have
  $2 R / 3 - 7 - 3 c' > 4 h_* + 24$, $(w K - F_*)/3 > w n / 7$, and
  $17 F_* w^2 + 48 < 0.99 w^3 n$. Use the same averaged choice
  of target and shift as in Zone~A, with no preliminary expenditure
  in $W^0$ and two-form deviation $2\cdot10^{-11}w^2n$.
  \item \emph{Zone~B terminal ($c' \ge 0.0004 n$, $\alpha > 0.000396$).}
  Since all rare material was paid inside $V^+$, only the $11 t$ outliers
  remain to be absorbed by $22 t$ terminal positions. Take
  $\xi = 5.1 \cdot 10^{-11}$, $s = \lfloor \xi n \rfloor$,
  $p_X = 4s/n \ge 3.9 \xi$, and a clean homogeneous sublayer of density
  $a = 2\lfloor 0.34 \alpha n / 2 \rfloor / n > 0.000134$
  ($\theta_s=\xi/a<\theta_*:=3.8\cdot10^{-7}$). Use the larger
  homogeneous convention and $A_0$, since $v>0.34\alpha$. Now
  $q_T=q_W=\alpha n/(n-1)$. Only three moving memberships are
  needed in the ordinary affine tests, and
  $n(0.33\alpha)^3(0.0005)^2>153\cdot25\log n$,
  $np^3\alpha>10^8\log n$. Applying the same joint selector
  argument to $C_T,C_W$ gives early charges below
  $1.1(130 + 750 + 77\,000)\theta_* D + 3 \cdot 10^{-7} D + 100 <
  0.0326 D$, and absorbing the $11 t$ outliers after the $D_0$ repair
  (stopping at $0.064 D$, available fraction $> 0.83$) yields
  $C_T \le 0.0327 D + 10\,000 + 1.37\alpha \cdot 2\mu n + 36\alpha t <
  0.061 D$ and
  $C_W \le 0.0327 D + 10\,000 + 1.37\alpha \cdot 4\mu n < 0.059 D$.
  Applying \cref{lem:codegree-square}(iii) ($m_* = 0.936$,
  $\Delta = 0.064$) and \cref{lem:geom-matching}(i)(b),(ii)(b) at
  $\eta = \xi / (24\alpha) \in (10^{-24}, 5.4 \cdot 10^{-9})$ completes
  the terminal layer by the same disjoint fills and Hall matching
  as in Zone~A. In both zones each completed layer and path step
  permutes its incoming labels by the local sum identities, with
  zero subtotal at the branch root. Every opposite pair supplies
  both signs exactly once. This proves the proposition. \qedhere
\end{itemize}
\end{proof}

\subsection{Markov interior balancing, weighted misses, and random-order depletion}

Before proving the dense-unary theorem at $n \ge 10^{32}$, we isolate its
three probabilistic pillars: fractional degree balancing via a stationary
reversible Markov chain, one-trial weighted-miss near-matching, and
random-order depletion for exact disjoint five-set repairs.

\begin{lemma}[Markov interior balancing for $96$-vertex chains]\label{lem:markov32}
Let $n \ge 10^{32}$ be odd, and let $F \subset \Z_n$ be a symmetric set
containing $0$ of signed density $\omega \in [0.05299, 0.053]$ such that
\[
  |F \cap (\lambda F + b)| \le 0.0056 n
  \qquad (\lambda \in \{\pm 1, \pm 2, \pm 1/2\},\; b \ne 0).
\]
A $96$-vertex position consists of sixteen consecutive six-steps
with boundary sequence $P,H_1,\ldots,H_{15},Q$. Besides the
final index $[Q]$ it spends the $15$ interior indices and the
$32$ half-sums and half-differences on the sixteen adjacencies.
Suppose $m = (1 - \omega) n / 96$ is an integer, choose a uniform set of
$m$ opposite pairs outside $F$ as anchors with signed set $A$, and put
$H = \Z_n \setminus (F \cup A)$ of density $d = |H|/n = (1 - \omega)47/48$
and pair count $R = |H|/2 = 47 m$. Outside an event of probability below
$10^{-6}$, for every assignment of the anchors (with arbitrary signs) as
final boundaries of $m$ ordinary $96$-vertex positions whose initial
boundaries are either predecessor outputs or in $F \setminus \{0\}$ (at
most $0.041 m$ initial inputs, every opposite pair appearing at most
twice across all boundaries, and distinct boundary pairs per position),
there exists a positive probability law on valid $15$-site interior
assignments in $H$ (using $47$ distinct private opposite pairs) at each
position such that every resource $[i] \subset H$ has total incidence sum
$1$ across all $m$ positions, and every consistent signed rank-$t'$
prescription at any single position has probability at most
$1.01 (2.5 / n)^{t'}$.
\end{lemma}

\begin{proof}
Sample opposite pairs outside $F$ independently at probability $1/48$ and
condition on $|A| = 2m$ (cost at most $n$). By McDiarmid's
bounded-differences inequality (Lipschitz constant $6$, error $10^{-8} n$),
outside probability below $10^{-6}$:
(a)~$|(\Z_n \setminus H) \cap (\lambda(\Z_n \setminus H) + b)| \le C n$
with $C = 0.0083$ (from $0.0056 + 2\omega/48 + 1/48^2 + 10^{-5} < C$);
and (b)~for every nonzero $i$, the fractions of $u \in A$ with
$(i \pm u)/2 \in H$ and with $2i - u, i - u \in H$ both lie in
$[\ell, U_0] = [0.851, 0.869]$. For (b), first require all
three arguments to avoid $F$. Inclusion--exclusion and the
hypothesis put their proportion between $1-3\omega$ and
$1-3\omega+3\cdot0.0056$. Multiply by $(47/48)^2/(1-\omega)$
for the two required non-anchors and normalisation by the anchor
count. Both endpoints are inside the stated interval by more than
$10^{-5}$, allowing for at most $30$ repeated-index exceptions.

Taking expectations over a uniform residue $y \in H$, put
$M(y, x) = \ind_{\{(y \pm x)/2 \in H\}}$, $s_x = \E_y[M(y, x)]$, and
$a_{xz} = \E_y[M(y, x) M(y, z)]$. With $e = 2(1 - d)/d \le 0.157$, every
nonzero $i$ satisfies $s_i \in [s_0, t_0]$ and
$s'_i = \Pr_{u \in H}(i \pm u \in H) \in [s_0, t_0]$ for
$[s_0, t_0] = [0.843, 0.871]$, and for distinct opposite pairs
$[x] \ne [z]$,
\[
  s_x + s_z - 1 \le a_{xz} \le s_x + s_z - 1 + \frac{4 C}{d},
  \qquad a_{xz} \ge a_0 := 0.686,
\]
whence $t_0 / (2 t_0 - 1 + 4 C / d) \le s_z / a_{xz} \le s_0 / (2 s_0 - 1)$.

For any even mean-zero function $v \colon H \to \R$ of oscillation
$X(v) = \max v - \min v \le 0.34$, define
\begin{gather*}
  W(x, y) = M(x, y)\bigl(1 + v((x+y)/2) + v((x-y)/2)\bigr),\\
  D_v(x) = \E_y[W(x, y)], \qquad \mu = \E_x[D_v(x)].
\end{gather*}
Take $W=0$ when $M=0$, extending $v$ by zero outside $H$.
Then $D_v(x) = s_x + 2 \E_{u \in H}[\ind_{\{2u - x,\, u - x \in H\}} v(u)]$,
whence $D_v(x) - s_x \in [-2 e \max v, -2 e \min v]$ and
$D_v \ge s_0 - 0.68 e$. For each position $(P, H_1, \dots, H_{15}, Q)$,
draw the inner sites $H_2, \dots, H_{14}$ from the stationary reversible
Markov chain on $H$ with initial density $D_v / \mu$ and transition
density relative to the uniform law $W(x, y) / D_v(x)$, then draw $H_1$ and $H_{15}$ conditionally
independently with laws $M(y, P) M(y, H_2) / (|H| a_{P H_2})$ and
$M(y, Q) M(y, H_{14}) / (|H| a_{Q H_{14}})$. Every single-site
atom conditional on earlier draws is bounded by
$\max(1.68/(s_0 - 0.68 e),\, 1/a_0)/(d n) < 2.5 / n$.

Define intensity at an index as $R$ times its expected multiplicity
averaged over positions. There are thirteen stationary singletons
and twenty-four half-rows between them. To compute the intensity
of a half-row, fix its signed sum-half $i$ and sum over the
difference-half $u$. Evenness gives the same result for either
role and sign. Writing $\beta_i(v) = s'_i(1 + v(i)) +
\E_{u \in H}[\ind_{\{i \pm u \in H\}} v(u)]$, the unconditioned total
intensity at $[i]$ multiplied by $\mu$ is
\[
  I_i(v) = 13 D_v(i) + 24 \beta_i(v) + E_i(D_v),
\]
where $E_i$ is the positive linear functional giving the ten private
intensities of the two end twelve-links from the marginal density of
$(H_2, H_{14})$. Putting $f = 0.041$, $T_+ = 5 t_0(2 U_0 + f)$, and
$T_- = 5 s_0(2 \ell - f)$, the boundary tests give
$E_i(\mathbf{1}) \le J := T_+ / a_0$ and
$T_- t_0 / (2 t_0 - 1 + 4 C / d) \le E_i((s_x)_x) \le T_+ s_0 / (2 s_0 - 1)$.
Indeed, temporarily omit $D_v(z)/a_{xz}$ for boundary $x$ and
adjacent inner site $z$. Pinning the centre at $i$ gives
$M(i,x)s_i$. Pinning a boundary half-row gives centre $2i-x$
and companion $i-x$ after averaging signs, with remaining factor
$s_{2i-x}$. Pinning an inner half-row gives centre $2i-z$ and
companion $i-z$. Average $M(2i-z,x)$ over boundaries in this last
case. In each role the boundary test lies between $\ell$ and $U_0$
at the final end, with additive error at most $f$ at the other
end because at most $fm$ anchors are replaced. Summing the five
roles at each end and restoring the omitted factor gives the
bounds above.

Let $V v = I(v) - I(0)$ and let $Q_0$ subtract the uniform mean. Then
\begin{align*}
  X(V v - 24 s_0 v) &\le \bigl[(50 + 2 J) e + 24(t_0 - s_0)\bigr] X(v),\\
  X(I(0)) &\le 37(t_0 - s_0) + T_+ \frac{s_0}{2 s_0 - 1}
    - T_- \frac{t_0}{2 t_0 - 1 + 4 C / d},
\end{align*}
so $Q_0 V$ is invertible on mean-zero even functions with oscillation
inverse norm at most $[24 s_0 - (50 + 2 J) e - 24(t_0 - s_0)]^{-1}$.

Now condition each position locally on all $47$ private opposite pairs
being distinct. Exposing the two end centres $H_1, H_{15}$ last and
propagating signed adjacent relations left-to-right along
$H_2,\dots,H_{14}$ costs one conditional factor $2.5/n$ per
independent constraint. Eliminate a touched end centre using
one pivot, passing remaining equations to the adjacent site.
Each pinned component is determined, while each unpinned one
has one free initial value. Opposite relations determine both
sites since two is invertible. Thus
any consistent rank-$t'$ signed prescription has unconditioned probability
at most $(2.5 / n)^{t'}$. Nonconstant collision tests cost at most
$4(2.5)^{15}/n$ (or $16(2.5)^{15}/n^2$ jointly with a signed pin), while
constant post-pin collisions occur at at most two positions per
fixed pin and comparison. To verify this last assertion take the
$47$ rows above and test each against zero and each pair against
both signed equalities. For each of the $47$ pins subtract the
multiple of the pin row cancelling its first interior coefficient.
If no interior coefficient remains, the resulting equation either
forces zero for a nonzero pin or boundary, or prescribes a
boundary up to sign from the pin. Indeed a comparison uses at
most two adjacent bonds, so it cannot connect the two boundaries.
Use boundary multiplicity two in the last case. There are $47^2$
tests before pinning,
hence distinctness fails with probability below $10^{-10}$, the
conditioned rank-$t'$ bound $1.01(2.5/n)^{t'}$ follows, and the
continuous conditioning shift $\varepsilon(v)$ in $\mu$-scaled intensity
satisfies $\|\varepsilon(v)\|_\infty < 10^{18}/n$. Since
\[
  X(I(0)) + \frac{2 \cdot 10^{18}}{n}
    < 0.34\bigl[24 s_0 - (50 + 2 J) e - 24(t_0 - s_0)\bigr],
\]
the continuous map $v \mapsto -(Q_0 V)^{-1} Q_0(I(0) + \varepsilon(v))$
preserves the closed oscillation ball $X(v) \le 0.34$ and admits a fixed
point by Brouwer's theorem. At this fixed point every resource in $H$ has
constant intensity $47$, hence total incidence sum $47 m / R = 1$.
\end{proof}

\begin{lemma}[Weighted misses of a $96$-chain near-matching]\label{lem:hazard32}
Under the hypotheses and conditioned laws of \cref{lem:markov32}
($n \ge 10^{32}$ odd, $h = 48$, $R = 47 m$), set $\zeta = 6.6 \cdot 10^{-8}$
and $p \ge 6.79 \cdot 10^{-6}$. Given at most $10 n$ weight functions
$f \colon V \to [0, 1]$ with $\sum f \le Q$, each supported either on
positions ($Q \ge p^2 m$) or on resources ($Q \ge p^2 R$), there exists a
disjoint assignment of all but $t$ positions such that
\[
  1.18\zeta m \le t \le 1.28\zeta m,
\]
the missed weight of every test $f$ is at most $1.28\zeta Q$, and the
numbers of missed positions and missed resources stand in the exact ratio
$1 : 47$.
\end{lemma}

\begin{proof}
Write $D = n / 10^{32}$ and include the all-positions weight test
$f \equiv 1$ ($Q = m > 0.00986 n$). Form the $48$-uniform weighted
hypergraph whose edges are the valid assignments weighted by their
conditioned probabilities (every vertex has weighted degree $1$).
Classify closed signed private-row tags by localised interior rank $r$
($1 \le r \le 15$) or unlocalised $17$-site rank $r$ ($2 \le r \le 16$):
\begin{itemize}
  \item $L_r$ ($1 \le r \le 14$): depth $r$, initial mass
  $\le 1.01(2.5/n)^r$, $j - 1 \le 3 r$;
  \item $L_{15}$: depth $16$, initial mass $\le 1.01(2.5/n)^{15}$,
  $j - 1 \le 47$;
  \item $U_r$ ($2 \le r \le 15$): depth $r - 1$, initial mass
  $\le 1.01 m (2.5/n)^r$, $j - 1 \le 3 r - 3$;
  \item $U_{16}$: depth $15$, initial mass $\le 1.01 m (2.5/n)^{15}$,
  $j - 1 \le 15$.
\end{itemize}
Use the same closure as for the $24$-links. With fixed ends and
$p<15$ pinned interior sites, at most $p$ adjacencies have both
sites pinned. Each such adjacency gives two constant half-rows.
Each independent relation among free sites contributes only one,
giving at most $3p+(r-p)$ fixed rows. With free ends the pinned
sites are internal, so at most $p-1$ adjacencies join them when
$p>0$, giving $j\le3r-2$ (also true when $p=0$, $r\ge2$).
Conditional rank drops only for the free component joining both
ends, giving $U_{16}$. A new resource has $47$ possible rows, two signs
and at most two localisations, hence at most $188$ greater-depth
tags. Prescribing the position also increases depth. Choosing at
most $16$ basis rows with signed values and possibly one position
gives at most $18(47n)^{16}n<n^{18}$ tags. At depth one use at
most two basis rows, giving fewer than $n^4$ tags.

Run the one-trial categorical matching process at step size
$\tau = 1/(2n)$ with deterministic schedule $b_0 = 1$, $z_i = \zeta b_i$,
$\delta_i = 0.11 z_i^{3/2}$, $H_i = 1 + \delta_i$,
$b_{i+1} = b_i / (1 - \tau H_i)$, $q_{j,i} = (1 - \tau H_i)^{h-j} > 0.99999$,
halting at the largest $s \le 36 n$ with $z_s \le 1$ (so
$z_s > 1 - 2\tau$ and $\sum_{i < t} \tau H_i z_i^a \le z_t^a / a$ for
$a > 0$). Each round picks a surviving edge $e$ with probability
$\tau w_e$, a live singleton vertex $v$ with probability
$\tau(H_i-d_i(v))$, or nothing. The total nonempty probability
is at most $n\tau H_i<1$. Keep a chosen edge and delete all
touched vertices. The process rescales surviving weights by
$q_{1,i}^{-1}$, and stops early if $|d_i(v) - 1| > \delta_i$ or any live
tag exceeds
\[
  C_{d',i} = \frac{z_i^{e_{d'}}}{\lambda B L (A L)^{d'-1}},
  \qquad B = 1.75 \cdot 10^8,\quad A = 5.5 \cdot 10^6,
\]
with $(e_1, \dots, e_{16}) = (3, 6, \dots, 42, 43, 47)$ and $\lambda = 1$
on $L_1$, $\lambda = 34$ otherwise. Initial depth-$1$ tag fractions lie
below $0.50$, higher depths below $0.26$, and pair codegrees obey
$R_i = R_* z_i^3 / L$ with $R_* = (96 + 94^2/34)/B$.

\emph{Individual degree and tag histories.}
For any live tag fixing $j$ vertices (or degree $j = 1$), the fractional
drift of its temporary post-round weight has absolute value at most
$h^2(\tau R_i + 2\tau^2)/0.99999$ by comparing survival outside
the fixed vertices with $q_{j,i}$, using one- and two-vertex
touch probabilities $\tau H_i$ and at most $\tau R_i$.
Cumulative drift is below $0.001$ in cap or $\delta_t$ units.
For degrees the loss before rescaling is at most $hR_i$ and its
mean at most $\tau H_i h d_i(v)$. For tags, write $w_x$ for
the extension mass through an additional vertex $x$. Then
$\max w_x\le188 z_i C_{d',i}/(AL)$ and $\sum w_x\le hC_{d',i}$.
The second moment of loss is bounded by
$\tau H_i\sum w_x^2+\tau R_i(\sum w_x)^2$ by expanding the
square over touched vertices. Over $1800$ geometric degree windows
$B' \le b_t < 1.01 B'$ ($B' = 1.01^l$, normalised from round~$0$ by
$0.11(\zeta B')^{3/2}$), total variance is at most
$1.11 h^2 \cdot 1.01^3 R_* / (3(0.11 \cdot 0.99999)^2 L) < 0.148 / L$;
scaling by $6 L$ keeps jumps below $0.01$, so $e^x \le 1 + x + 0.51 x^2$
bounds each signed $0.99$-crossing by $e^{-3.1 L}$. For a tag, normalising
each innovation by $C_{d',i}$ gives integrated variance below
$(h \cdot 188 / A + h^2 R_* / 3)/(0.99999^2 L) < 0.0033 / L$; weighting
round-$i$ innovations for each fixed horizon $t$ by
$(b_i / b_t)^{e_{d'} - (j-1)} \le 1$ (positive jumps below $100\tau$),
parameters $120 L$ and $170 L$ bound depth-$1$ crossings of $0.48$ by
$e^{-32 L}$ and higher-depth crossings of $0.70$ by $e^{-68 L}$, giving
total individual failure below $0.01$ across all $37 n$ times, tags, and
degree windows.

\emph{Aggregate martingales and exact misses.}
For every test $f$ (with $l = 1$ on positions, $l = 47$ on resources,
so $\zeta Q > 2.99 \cdot 10^{12} l D$), track
\[
  Y_i = b_i \sum_{v\text{ live}} f(v), \qquad
  Z_i = b_i \sum_{v\text{ live}} f(v)(d_i(v) - 1),
\]
stopping if $|Y_i - Y_0| > 0.001 Q$, $Z_i < -0.001\sqrt{z_i}\, Q$, or
(on the all-positions test only) $Z_i > 0.0002\sqrt{z_i}\, Q$. The
martingale $Y_i$ has increments at most $h b_{i+1}$ and total variance
below $49 Q / \zeta$; parameters $\pm 10^{-5}\zeta$ bound $0.001 Q$
crossings by $e^{-2000 D}$. For $Z_i$, edge survival bounds give drift in
$[-10^6 Q/n, (2 h^2 R_* z_t^3/(3 L) + 10^6/n) Q] \subset
[-10^6 Q/n, 0.00011\sqrt{z_t}\, Q]$; with
$S_i(x) = \sum_{v \ne x} f(v) d_i(v, x) \le l H_i$ and
$\sum_x S_i(x) \le 47 H_i Y_i / b_i$, the change in $Z$ relative
to a null draw when the touched set is $e'$ is bounded by
\[
  b_{i+1}\sum_{x\in e'} (0.111 f(x)+S_i(x)/q_{1,i}).
\]
Indeed $|d_i(x)/q_{1,i}-1|\le0.111$ for a directly lost term,
and the indirect losses have one sign. The range thus gives
centred jumps below $70l b_i$. Square about the null draw, use
Cauchy--Schwarz with $|e'|\le h$, and charge each squared summand
at probability $\tau H_i$, bounding it by its maximum times
the summand. Summing via $\sum_{i<t}\tau H_i b_i\le b_t$
gives cumulative variance through $b_t < 1.01 B'$ below
$3200 l Q B'$. Normalising by $\sqrt{\zeta B'}\, Q$ over the $1800$
geometric windows, parameter $-420\,000 D$ bounds $-0.0009$ crossings by
$e^{-170 D}$, and on all-positions ($Q = m$) parameter $3\,000\,000 D$
bounds $0.00008$ crossings by $e^{-170 D}$.

Up to stopping, the conditional mean of total singleton weight in any
test is at most
\begin{align*}
  \sum_{i < s} \tau \frac{\delta_i Y_i - Z_i}{b_i}
    &\le \zeta Q \sum_{i < s} \tau\bigl[1.001 \cdot 0.11\sqrt{z_i}\\
    &\qquad + \min\bigl(0.111\sqrt{z_i},\, 0.001/\sqrt{z_i}\bigr)\bigr]
     < 0.264\zeta Q
\end{align*}
(integrating $\min(a e^{u/2}, b e^{-u/2})$ in $u = \log z$ gives
$4\sqrt{ab}$), while on a complete history the all-positions singleton
mean is at least
$(0.999(0.11 \cdot 1.998 - 0.11^2/2) - 4\sqrt{0.111 \cdot 0.0002})\zeta m
> 0.193\zeta m$. At parameters $\pm 0.01$, singleton deviations above
$0.008\zeta Q$ cost below $e^{-2000 D}$. Adding final survivors (at most
$1.001\zeta Q / z_s$, and at least $0.999\zeta m$ on positions) yields a
valid matching missing $t$ positions with $1.18\zeta m \le t \le 1.28\zeta m$
and at most $1.28\zeta Q$ weight in every test.
\end{proof}

\begin{lemma}[Random-order depletion for disjoint five-sets]\label{lem:depletion}
Let $n \ge 10^{32}$, $10^{18} \le M \le n$, and
$S \ge 1.44 \cdot 10^6 (n / 10^{32})$. Suppose each of $M$ requests
possesses a finite list of at least $0.90 S$ options, each option being a
$5$-element subset of a common bank of at most $n$ items (repetitions
permitted), and write $N_i(a)$ for the number of options at request $a$
containing item $i$. If
\[
  N_i(a) \le 10 \qquad\text{and}\qquad \sum_{a} N_i(a) \le 0.108 S
  \qquad (\text{for every item } i),
\]
then one can select one option per request so that all $M$ selected
$5$-sets are pairwise disjoint.
\end{lemma}

\begin{proof}
Process the requests in a uniform random order: at each step $t$ of
Phase~1, select a uniform remaining request and a uniform live option
(disjoint from all previously selected sets), halting Phase~1 at
$J = M - \lceil 0.004 M \rceil$. Write $\tau_t = 1 - t / M$ and define
\[
  W(\tau) = 0.108\tau + 0.012\sqrt{\tau} + 0.0007.
\]

\emph{Step~1: Residual incidence envelope.}
Put $b = 10 / S$. For any fixed $t$ and item $i$, the residual incidence
sum divided by $S$ is a uniform subset sum of entries in $[0, b]$
totalling at most $0.108$, whose exponential moment at parameter $u / b$
is at most $\exp(0.108\tau_t (e^u - 1)/b)$ (expanding the product into
ordered $k$-tuples, each with joint survival at most $\tau_t^k$). Using
$e^u - 1 - u \le u^2 / (2(1 - u/3))$ at $u = x / (0.108\tau_t + x/3)$
with $x = 0.012\sqrt{\tau_t} + 0.0006$, the tail probability for
exceeding $0.108\tau_t + x$ is below $n^{-1.25}$. Checking at the
subset of the $10\,001$ grid points $t = \lfloor j M / 10\,000 \rfloor$
up to $J$ and using
monotonicity between grid points (envelope slope $< 0.21$, grid spacing
$< 0.00011$) guarantees that all residual incidences divided by $S$ stay
at most $W(\tau_t)$ throughout $t \le J$, outside probability below
$0.01$.

\emph{Step~2: Multiplicative survival prediction.}
Set $d_0 = 0.90$, $\epsilon = 0.100$, $P_0 = 1$, and for $t < J$ put
\[
  c_t = d_0 P_t - \epsilon\sqrt{P_t}, \qquad
  r_t = \frac{5 W(\tau_t)}{M \tau_t c_t}, \qquad
  P_{t+1} = P_t(1 - r_t).
\]
Convexity of $F(P) = d_0 P - 2\epsilon\sqrt{P}$ yields
$F(P_{t+1}) \ge F(P_t) - c_t r_t$, and since
$\sum_{t < J} c_t r_t \le 5 \int_{0.004}^{1} (W(u)/u)\,du < 0.671$, we
obtain $F(P_t) > 0.029 > F(0.09)$, so $P_t > 0.09$ and $c_t > 0.05$ for
all $t \le J$.

Stop Phase~1 early if the envelope fails or any remaining list drops
below $c_t S$ live options. For a fixed request, let $X_t$ be its number
of live options divided by $S$ (frozen upon stopping or selection of that
request). Before stopping, each live option is hit at step $t$ with
conditional probability at most $r_t$ (summing conflicts over its $5$
items and dividing by $M \tau_t c_t S$), and one draw removes at most
$50$ options, so with $h_0 = 50 / S$,
\[
  0 \le X_t - X_{t+1} \le h_0, \qquad
  \E[X_t - X_{t+1} \mid \mathcal{F}_t] \le r_t X_t.
\]
For any horizon $j \le J$, define backward parameters
$\lambda_j = \epsilon / (d_0 \sqrt{P_j})$ and
$\lambda_t = \lambda_{t+1} - r_t(e^{\lambda_{t+1}} - 1) \in [0, 0.38]$
for $t < j$. Convexity gives
$\E[\exp(-\lambda_{t+1} X_{t+1}/h_0) \mid \mathcal{F}_t] \le
\exp(-\lambda_t X_t / h_0)$. Putting $v_t = 1 - e^{-\lambda_t}$ gives
$v_t \ge (1 - r_t - r_t^2) v_{t+1}$, and since $\sum r_t^2 \le 10^4 / M$,
$\lambda_0 \ge v_0 \ge (1 - 10^{-10}) P_j(\lambda_j - \lambda_j^2 / 2)$.
Hence from $X_0 \ge d_0$,
\[
  \Pr(X_j < c_j) \le \exp\!\Bigl(\frac{\lambda_j c_j - d_0 \lambda_0}{h_0}\Bigr)
    \le \exp\!\Bigl(-\frac{\epsilon^2 / (2 d_0) - 10^{-9}}{h_0}\Bigr)
    < n^{-2.1},
\]
beating the union over all at most $n^2$ request--horizon pairs.

\emph{Step~3: Phase~2 completion.}
At step $J$, each of the $\lceil 0.004 M \rceil$ remaining requests has
at least $0.05 S$ live options and $\tau_J < 0.0041$. Drawing a uniform
live option independently per remaining request gives pairwise conflict
sum at most $5 W(0.0041) / 0.05 < 1/4$ at every remaining request, so
\cref{lem:conc-tools}(iv) ($\theta = 1/2$) produces pairwise disjoint
live choices completing all $M$ requests.
\end{proof}

\subsection{Dense \texorpdfstring{$96$}{96}-vertex chains and the \texorpdfstring{$10^{32}$}{10\textasciicircum 32} threshold}

\begin{proposition}[Dense-unary theorem at $n \ge 10^{32}$]\label{prop:dense-32}
Let $T$ be a tree of odd order $n \ge 10^{32} + 1$ with $k$ vertices of
degree $2$. Root $T$ at any prescribed branch vertex if $T$ is not a
path, or at a degree-$2$ vertex if $T$ is a path, and let $c'$ be the
number of nonempty unary chains. If
\[
  n - k < 0.005 n \qquad\text{and}\qquad c' < 0.0004 n,
\]
then $T$ admits an edge-graceful labelling with vertex sum $0 \pmod n$
at the root.
\end{proposition}

\begin{proof}
Set $h = 48$, $q = 47$, and let $r$ be the smallest multiple of $q^2$ at
least $3.4 \cdot 10^{-6} n$. Write $U = k$ on a non-path and $U = n - 3$
on a path (so $n - U < 0.005 n$), with $\sigma = U \bmod 2$.

\emph{Step~1: Six-neighbour layout, preferential switch placement, and
cell blocks.}
Equip $3r$ left hubs and right sets $X = X_0 \sqcup X_1$ and $Y$ of size
$2r$ each with the six-neighbour Hall template of \cref{lem:hall6}
(retaining repeated incidences), giving $18 r$ alternatives and
$a_0 = 18 r + 4 \cdot 15 r = 78 r$ deterministic $72$-switches
(\cref{lem:switch72}). Allocate $3r$ hubs of length $12$, $a_0$ switches
of length $72$, and $r / q$ provisional $96$-vertex positions, of total
length $M_{\mathrm{fix}} = 36 r + 72 a_0 + 96 r / q < 0.019224 n$ (with
reserve identity $4 r + 5 \cdot 18 r + 34 a_0 = r + 15 r + 35 a_0$).
Each hub is a twelve-link with six candidate private five-tuples,
one per incidence. Join the first entry of each tuple to its
corresponding right vertex by a switch. For each of the other
four coordinates join consecutive tuples by five switches in a
path. To activate choice $j$, use its tuple in the hub, select
its right vertex and every other first entry by the first set of
switches, and direct the four paths away from $j$ to use all
other entries once. This accounts for both sides of the identity.
Assign hubs and provisionals to chains greedily, then assign the $a_0$
switches while preferring any chain whose remaining length modulo $96$ is
at least $72$ (fitting since $U > M_{\mathrm{fix}} + 96 c'$).

Write each remaining length modulo $96$ as $i = 6 a_i + d_i$
($0 \le d_i < 6$) and set $u_i = \min(d_i, \lfloor a_i / 2 \rfloor)$,
giving a short prefix of $d_i - u_i$ vertices, $u_i$ conventional
($13$-vertex) markers with leading $12$-links, and $a_i - 2 u_i$ free
six-steps. Put $D_0 = \sum (d_i - u_i)$, $E_0 = \sum u_i$, and
$b_0 = \lfloor (D_0 - E_0)_+ / 12 \rfloor$. Convert $b_0$ whole
$96$-positions into \emph{cell blocks} (a leading $12$-link to a fresh
anchor followed by $12$ seven-vertex cells, each a free six-step feeding
one marker) and $3$ whole $96$-positions into $18$ conventional markers
and $9$ free six-steps, six markers and three steps per position
(possible since
$U > M_{\mathrm{fix}} + 96 c' + 40 c' + 384$). Assign the first $12 b_0$
prefix vertices in forward order to cell markers and the remaining at
most $E_0 + 11$ prefix vertices (plus $3\sigma$ special-cycle markers) to
conventional markers. The spare count is even since
$D_0+E_0\equiv U\pmod2$. Pair the spare markers. The summand
$i+8(d_i-2u_i)_+$ has respective maxima $51,71,95$ for
$i<24,72,96$, by substituting the six possible remainders.
Once preferred chains run out, a subtraction can create only
one residue at least $72$, used next if another switch remains.
If every switch was preferred, they went to distinct chains,
each left below $24$, so the sum is at most $95c'-44a_0<71c'$.
In either case, counting once per chain,
$\sum_i(i + 8(d_i - 2 u_i)_+) \le 71 c' + 24$. Thus before padding,
$(n - U) + M_{\mathrm{fix}} + 71 c' + 312 < 0.05299 n$; replacing extra
ordinary $96$-positions by $16$ free six-steps apiece yields an ordinary
count $m$ with
\[
  0.05299 \le \omega := \frac{n - 96 m}{n} \le 0.053, \quad
  m > 0.00986 n, \quad c' < 0.041 m.
\]
Order each chain as: (1)~all fixed units (hubs, switches, provisionals);
(2)~its prefix, conventional markers with leading links, cell blocks, and
free six-steps; (3)~its ordinary $96$-positions in a chain.

\emph{Step~2: Exterior payments and two-interval dispersion.}
Pay non-unary child groups (with the special cycle of $3\sigma$
conventional markers when $\sigma = 1$) and reserve one fresh final
anchor per fixed unit, forming a preliminary set $F_0$ of signed
density $2 |F_0| / n \le 0.005 + 2(3 r + a_0 + r/q)/n + 10/n < 0.0056$
(containing every provisional boundary). Draw $X_1 \subset \cI \setminus
F_0$ of size $r$ uniformly, taking its first $r - 6$ pairs as the repair
bank $D'$ of density $p = (r - 6)/(K - |F_0|) \in (6.79 \cdot 10^{-6},
7 \cdot 10^{-6})$, and put $S = n p^5 \ge 1.44 \cdot 10^6 (n / 10^{32})$.
Fill each provisional by fourteen free six-steps and a twelve-link
to its reserved final anchor (putting all $r$ private indices in $X_0$,
$X = X_0 \sqcup X_1$), draw $Y$, hub five-tuples, and all $34$ private
pairs per switch; at this stage the total reserved signed fraction is at
most $(n - U + M_{\mathrm{fix}} + 10)/n < 0.02423$. Next reserve fresh
final anchors for the leading links of cell blocks, execute the $12 b_0$
cell-block prefix exchanges in order (each cell with known input $P$ and
prefix input $A$ drawing $y, (y \pm P)/2, y - A$), execute the remaining
prefix exchanges and spare marker pairs, fill all outstanding leading
links, and finish remaining free six-steps. In a cell the
marker child receives $A-y$ and the prefix child $y-A$, so the
next two inputs are opposite if the prefix continues. All prefix
starts were paid earlier, and the leading anchor of each block
is known independently of filling the link. Thus a block may serve
its own chain. By the reserve identity the symmetric exterior set
$F$, including zero, has exact size $\omega n$.

Sampling every exterior batch uniformly conditioned on valid fresh
payments, \cref{lem:switch72} gives switch clearance $C(w) > 0.187$ on
$w \le 0.02423$ (odd pivot sum $46$ across $34$ rows), while all later
batches have at most $6$ unit-pivot rows and clearance at least
$1 - 6 w - 1000 / n$. Integrating different-batch conditional hit means
for any $\lambda \in \{\pm 1, \pm 2, \pm 1/2\}$ and $v \ne 0$ gives
\[
  \int_0^{0.02423} \frac{2 w (46/34)}{C(w)}\,dw
    + \int_{0.02423}^{0.053} \frac{2 w}{1 - 6 w - 1000/n}\,dw
    < 0.00534,
\]
using thirty equal upper rectangles per interval. Indeed at a
batch of $b$ indices the conditional expected number of ordered
hits against earlier batches is at most $4wb$ times the average
pivot factor divided by clearance, and the increment of $w$ is
$2b/n$. The first integrand dominates the ordinary bound before
the split. Only an ordinary batch can straddle the split.

For comparisons inside a batch, clear powers of two. A moving
test costs at most $64/(0.187n)$ in conditional probability.
A zero constant misses $v$. A nonzero multiple of one previous
row can hit at most $64$ signed values per coefficient, with
fewer than $100$ uses per index and $5000$ comparisons per batch,
giving deterministic cost below $10^{12}$. For two previous
rows charge the comparison to the later moving draw: switch
terminals have a fresh menu entry, and link endpoints come from
separate draws unless from a common marker batch. In that case
substitution of the cyclic differences, spare pair or $y,y-A$
leaves a moving test, zero, or a multiple of one earlier row.
For the cell expressions $\pm P\pm A$, the inputs come from
distinct draws unless $A=-P$ for consecutive requests.
Roles are fixed before sampling. With at most
$34\cdot100\cdot5000+5000$ tests charged to one draw, their
conditional means sum to less than $10^{12}$. Martingale
concentration (increments in $[0, 10^8]$, deviation $0.00005 n$, tail
$< n^{-25}$) yields simultaneously
\[
  |F \cap (\lambda F + v)| \le 0.0056 n
  \qquad (\lambda \in \{\pm 1, \pm 2, \pm 1/2\},\; v \ne 0).
\]

\emph{Step~3: Repair-bank and boundary-list statistics.}
In membership tests below identify $D'$ with its signed union,
and in sums $f(A)$ and $f(H)$ count each opposite pair once.
Define for every nonzero $i$ the bank functions
\[
  C_i(u) = \ind_{\{(i+u)/2,\,(i-u)/2 \in D'\}}, \qquad
  E_i(u) = \tfrac{1}{2}\sum_{\epsilon = \pm 1}
    \ind_{\{2i + \epsilon u,\, i + \epsilon u \in D'\}},
\]
writing $f(B)$ for the multiplicity sum over a list $B$ for
$f \in \{C_i, E_i\}$. Put $\zeta = 6.6 \cdot 10^{-8}$, $T = 1.28\zeta$,
and $b_{\max} = \lceil (40/7) T m \rceil < r / q$. At the draw of $D'$
(size conditioning costs at most $n$), \cref{lem:conc-tools}(i) ensures:
\begin{enumerate}
  \item for every distinct pair of nonzero boundaries outside $D'$, at
  least $0.90 S$ signed centres $y$ place all five $12$-link private
  entries on distinct pairs in $D'$ (read~$10$, mean at least
  $(1 - 5 \cdot 0.0056 - 1000/n) S$, deviation $0.07 S$, tail
  $< 2 n^{-3.1}$);
  \item for every $f \in \{C_i, E_i\}$, $f(\cI) \le 1.002 p^2 n / 2$,
  $f \le 1.01 p^2 b_{\max}$ on each boundary list of the first $b_{\max}$
  provisionals, and $f \le 1.01 p^2 \cdot 0.041 m$ on initial ordinary
  inputs drawn in $F_0$ (read~$16$, tail $< 2 n^{-10}$).
\end{enumerate}
For inputs to first ordinary positions paid after the switches, each
draw has a unit pivot with clearance at least $1 - 6 \cdot 0.053 -
1000/n$, giving conditional mean $f$-contribution at most
$1.002 p^2 / (1 - 6 \cdot 0.053 - 1000/n) < 1.48 p^2$; by
\cref{lem:conc-tools}(iii) (increments in $[0, 12]$, parameter $0.005$,
tail $< n^{-20}$), their sum is at most $1.50 p^2 \cdot 0.041 m$.
Drawing the $m$ uniform ordinary anchors $A$ outside $F$ (putting
$H = \Z_n \setminus (F \cup A)$, $R = 47 m$) also ensures
$f(A) \le 1.07 p^2 m$ (tail $< 2 n^{-15}$). Assigning anchors as final
boundaries and predecessor outputs for non-initial inputs gives boundary
lists $(P_j), (Q_j)$ and resource set $H$ satisfying
\[
  f((P_j)),\, f((Q_j)) \le 1.18 p^2 m, \qquad f(H) \le 1.09 p^2 R
\]
(since $1.07 + 0.041(1.01 + 1.50) < 1.18$).

\emph{Step~4: Markov matching, sharp permutation moments, and depletion
repair.}
Apply \cref{lem:markov32} and \cref{lem:hazard32} to the fewer than
$10 n$ weight tests $f(P_j), f(Q_j)$ on positions and $f$ on resources,
obtaining a disjoint ordinary filling missing $t$ positions
($1.18\zeta m \le t \le T m$) and $47 t$ unused resources, with missed
weight at most $T Q$ per test. Put $w_* = \lceil 47 t / 7 \rceil$ and
release the first $w_* - t \le b_{\max}$ provisionals, creating $w_*$
vacant $96$-positions with boundary lists $B_1, B_2$, and form $U_*$ of
size $N = 7 w_*$ from the $47 t$ unused resources plus $N - 47 t \le 6$
pairs of $X_1 \setminus D'$. With $(g, u, v) = (1.18, 1.41, 0.195)$,
\[
  N \ge g \zeta R, \qquad
  f(U_*) \le u \zeta R p^2, \qquad
  f(B_1),\, f(B_2) \le v \zeta R p^2.
\]

Assign $U_*$ uniformly in a random permutation to the $7$ intermediate
positions inside each vacancy, yielding $8 w_*$ twelve-link requests
(each with at least $0.90 S$ bank options). For each $[i] \in D'$, the
number $N_i(P,Q)$ of valid centres $y$ using $[i]$ is at most
ten since each of five signed roles determines $y$ for either
sign. Taking $C_0=0$ for invalid pins, substitution gives
\begin{align*}
  N_i(P, Q) &\le 2 C_i(P) C_i(Q)
    + 2 \sum_{\epsilon = \pm 1}
      \ind_{\{2i + \epsilon P,\, i + \epsilon P \in D'\}}
      C_{2i + \epsilon P}(Q)\\
    &\quad + 2 \sum_{\epsilon = \pm 1}
      \ind_{\{2i + \epsilon Q,\, i + \epsilon Q \in D'\}}
      C_{2i + \epsilon Q}(P).
\end{align*}
Partition the $8 w_*$ requests into $3$ classes whose random positions
are disjoint within each class: end links ($2 w_*$), odd internal links
($3 w_*$), and even internal links ($3 w_*$). Under independent
with-replacement sampling, the sums of means of $Z_a = N_i(a)/10$ are
bounded by $M_1 = c_1 \zeta R p^4$ ($c_1 = 3 u^2 / (7 g)$) on each
internal class and $M_2 = c_2 \zeta R p^4$ ($c_2 = 2 v u / g$) on the
end class. Under the genuine permutation, take $\epsilon = 0.21$
internally and $\epsilon = 0.27$ at the ends, and put
$k_0 = \lfloor \epsilon M_j \rfloor$. The expected ordered $k_0$-tuple
product over distinct links is at most $\exp(4 k_0^2 / N) M_j^{k_0}$,
whereas exceeding $(1 + \epsilon) M_j$ forces the product sum to be at
least $M_j^{k_0} \prod_{l=0}^{k_0 - 1}(1 + \epsilon - l/M_j) \ge
M_j^{k_0} \exp(M_j(\epsilon^2/2 - \epsilon^3/6) - 1)$; since
$4 M_j / N < 10^{-15}$, each failure probability is below $n^{-1.20}$.
A union bound over all $3$ classes and $[i] \in D'$ fixes a permutation
such that every $[i] \in D'$ satisfies
\[
  \sum_{a} N_i(a) \le 10(2 \cdot 1.21 c_1 + 1.27 c_2) \zeta R p^4
    < 0.108 S,
\]
since $R < 0.464 n$.

Since $10^{18} \le 8 w_* \le n$ and $S \ge 1.44 \cdot 10^6 (n / 10^{32})$,
\cref{lem:depletion} produces pairwise disjoint $12$-link fillings for
all $8 w_*$ requests. These repairs consume $40 w_*$ pairs of $D'$ and
$7 w_* - 47 t$ pairs of $X_1 \setminus D'$, totalling
$40 w_* + (7 w_* - 47 t) = 47(w_* - t)$, which matches the exact count of
$X_0$ pairs released from the provisional positions. Hence precisely $r$
pairs of $X = X_0 \sqcup X_1$ remain unused; matching them together with
$Y$ via \cref{lem:hall6} and activating the selected hub alternatives
consumes every opposite pair once with both signs while preserving all
boundary labels and keeping root sum $0 \pmod n$.
\end{proof}

\begin{corollary}[Threshold $10^{32}$]\label{cor:threshold-32}
Every tree of odd order $n \ge 10^{32} + 1$ is edge-graceful, and every
tree of order $N \ge 10^{32} + 1$ (odd or even) is antimagic.
\end{corollary}

\begin{proof}
Let $T$ be a tree of odd order $n \ge 10^{32} + 1$ with $k$ vertices of
degree $2$.
\begin{itemize}
  \item If $k \le 1$ or $2 \le k < 0.0031 n$, then $320 k < 0.992 n < n$
  in the second case, so $T$ is edge-graceful by \cref{prop:small-k}(i).
  \item If $k \ge 0.0031 n$ and $T$ is not a path, root $T$ at any
  prescribed branch vertex $r$, and let $c'$ count the nonempty connected
  components induced by degree-$2$ vertices. When $c' \ge 0.0004 n$ or
  $n - k \ge 0.005 n$, \cref{prop:inter-32} gives an edge-graceful
  labelling with vertex sum $0 \pmod n$ at $r$; when both inequalities
  reverse strictly, \cref{prop:dense-32} gives the same conclusion.
  \item If $T$ is a path ($k = n - 2$), rooting at a degree-$2$ vertex
  gives $n - k = 2 < 0.005 n$ and $c' \le 2 < 0.0004 n$, so
  \cref{prop:dense-32} applies.
\end{itemize}
Thus every odd-order tree of order $n \ge 10^{32} + 1$ is edge-graceful
and hence antimagic. Moreover, the second bullet verifies the prescribed
branch-zero hypothesis of \cref{prop:even-transfer} for
$N_0 = 10^{32} + 1$, whence every even-order tree of order
$N \ge 10^{32} + 2$ is antimagic.
\end{proof}

\section{Lowering the explicit threshold to \texorpdfstring{$10^{28}$}{10\textasciicircum 28}}\label{sec:explicit-28}

By \cref{cor:threshold-32}, both \cref{thm:edge-graceful,thm:antimagic}
already hold for all orders above $10^{32}$. To extend both theorems
across the remaining interval $10^{28} \le n < 10^{32}$, we establish five quantitative
refinements of the tools in \cref{sec:explicit}:
\begin{enumerate}
  \item a deterministic modulo-six antimagic construction for trees with
  long unary chains (\cref{prop:six-runs}) and a capped sparse reduction
  that shortens unary chains modulo $6$ before placing free-triple
  absorbers (\cref{lem:capped-320});
  \item an equalised pair-fill lemma replacing separate protected
  matchings (\cref{lem:pair-fill}), together with a live two-step walk
  estimate that lowers undisturbed mixed exact layers to density
  $5 \cdot 10^{-7}$ (\cref{prop:e19}) and a stream-based marginal layout
  for actual signed rows (\cref{lem:streams});
  \item sharpened ordinary $24$-vertex links using read-$10$ H\"older
  concentration and a rank-sized closed-tag union (\cref{prop:jr28}),
  depth-eight adaptive affine thinning with top-depth monotonicity
  (\cref{prop:th28}), and stratified consecutive two-marker layers
  (\cref{prop:strata28});
  \item the intermediate branch-zero theorem on
  $10^{28} \le n < 10^{32}$ (\cref{prop:inter-28});
  \item an arbitrary-even-width rearrangeable switch network
  (\cref{lem:benes-even}) driving the dense-unary theorem on
  $10^{28} \le n < 10^{32}$ (\cref{prop:dense-28}).
\end{enumerate}
Throughout this section we again write $L = \log_{10} n$ while all other
logarithms are natural, and set $d = 10^{28}/n$ (so $d \in (10^{-4}, 1]$
on $10^{28} \le n < 10^{32}$). For $a>0$ and $b<28a\log 10$, the ratio $n^a/L^b$ increases on this
interval since its logarithmic derivative is $(a-b/\log n)/n>0$.
For upper bounds on $L$ we use $L \le 32$.

\subsection{Deterministic modulo-six long-run theorem and capped sparse reduction}

\begin{proposition}[Modulo-six long-run antimagicness]\label{prop:six-runs}
Let $T$ be a tree of arbitrary parity with $m$ edges, $s$ vertices of
degree different from $2$, and $c$ nonempty connected components induced
by its degree-$2$ vertices. If
\[
  m \ge 12 s + 324 c,
\]
then $T$ admits an antimagic labelling. More generally, let a
\emph{link} be a maximal path whose internal vertices all have degree
$2$ in $T$, let $b$ be the number of \emph{long links} (of edge length
$\ell \ge 29$), and set $e = \sum_{\ell < 29} \ell + 4 b$. Then $T$ is
antimagic whenever $b \ge 1$ and $m \ge 12 e + 12 b + 5$.
\end{proposition}

\begin{proof}
Because $T$ has $s - 1$ links in total, of which $c$ have length at
least $2$ and $b$ have length at least $29$, we have
$e \le (s - 1) + 27 c - 23 b$. If $b = 0$ then $m = e \le s - 1 + 27 c$,
contradicting $m \ge 12 s + 324 c$. Otherwise $b \ge 1$ and
$12 e + 12 b + 5 \le 12 s - 7 + 324 c - 264 b < 12 s + 324 c \le m$.
It therefore suffices to assume $b \ge 1$ and $m \ge 12 e + 12 b + 5$.

\emph{Step~1: Retained forest and multiples of $6$.}
Retain every edge of every short link ($\ell < 29$), and on each long
link retain the two edges at each end, deleting the remaining middle
\emph{run} of edge length $L_r = \ell - 4 \ge 25$. Call the two
end-vertices of each deleted run \emph{interfaces}: each interface has
degree $2$ in $T$ and meets one retained \emph{border} edge and one run
edge. There are precisely $e \ge 4 b$ retained edges, forming a retained
forest of $b + 1$ components joined as a tree by the $b$ omitted runs.

Pick one initial run and direct the other $b - 1$ runs away from it in
the component tree. Root the two components incident with the initial
run at their respective interfaces, and for every other run root its
farther component at its incident interface. Direct all retained edges
in each component away from its root and assign distinct sibling numbers
arbitrarily to the children of each vertex. Every retained vertex other
than an interface is \emph{ordinary} and keeps its full degree in $T$.
Assign lexicographic keys recursively as follows: the two initial roots
receive keys $(0, 0)$ and $(0, 1)$; in any rooted component a retained
edge receives key $(\text{parent key},\, \text{sibling number})$ and an
ordinary vertex receives key
$(\text{original degree},\, \text{incoming edge key})$; for each
non-initial run whose nearer (non-root) interface has border edge key
$D$, assign its farther root key $(0, 2, D)$. All edge keys are pairwise
distinct, and all ordinary vertex keys are pairwise distinct.

Assign the $e$ largest multiples of $6$ not exceeding $m$ to the $e$
retained edges in increasing lexicographic order of edge key. Every
assigned label exceeds $m - 6 e \ge 6 e$, strictly larger than the width
of the band. Every ordinary vertex sum is a multiple of $6$, and
ordinary vertices have pairwise distinct sums: within a fixed degree,
both incoming and corresponding outgoing edge labels strictly increase
in key order, while increasing the degree adds an extra outgoing label
exceeding $6 e$, which dominates any decrease in the incoming label.

Order the $b$ runs by reading the initial run from the root keyed
$(0, 0)$ to the root keyed $(0, 1)$, and then reading the remaining
$b - 1$ runs in increasing order of their nearer-border key $D$, each
from its root interface to its non-root interface. Because every root
border has key beginning with $(0, \cdot)$ while non-root borders have
larger keys in increasing order of $D$, the first borders of the runs
strictly increase in reading order, the last borders strictly increase
in reading order, every root border precedes every non-root border, and
the final border of the last run exceeds all other borders.

\emph{Step~2: Splitting the even and odd streams.}
List all unused even labels in $\{1, \dots, m\}$ in increasing order
(there are $m_E = \lfloor m / 2 \rfloor - e$ of them) and all odd labels
$2 i - 1 \le m$ in increasing order. Every run will start and finish on
even labels with no two consecutive even labels inside a run, consuming
both streams strictly in increasing order across the reading of the runs
and requiring that every non-final run finishes on an even label
congruent to $2 \pmod 6$.

For a run of length $L_r \ge 25$, let $a$ be its count of even labels;
then its $o = L_r - a$ odd labels induce $z = L_r + 1 - 2 a$ odd--odd
adjacencies (\emph{contacts}). Constrain $0 \le z \le L_r / 5$, so that
$a$ ranges over all integers in
$[\lceil (4 L_r + 5) / 10 \rceil,\, \lfloor (L_r + 1) / 2 \rfloor]$, an
interval of at least three consecutive integers, each at least $11$.
In the even stream, the \emph{allowed ranks} (positions carrying labels
congruent to $2 \pmod 6$) start at rank $1$ and recur every $2$ or $3$
ranks (since all multiples of $6$ above $m - 6 e$ were removed in
Step~1; extend this pattern conceptually past $m$ for counting). By
induction over non-final prefixes of runs, adding an interval of at
least three consecutive integers to a set whose consecutive gaps are at
most $3$ fills every integer between the new extremes, so intersecting
with the allowed ranks yields a nonempty interval of allowed ranks.
After the last run (with no congruence constraint on its finish), the
reachable total even counts form a consecutive integer interval.

To use all $m_E$ even labels across all $b$ runs requires total contact
count $Z = m - e + b - 2 m_E = e + b + (m \bmod 2)$. Greedily
maximising $a$ at each run loses at most $2$ units from the upper bound
per run, giving total $\sum z \le 5 b \le Z$ (since $e \ge 4 b$).
Greedily minimising $a$ at each run adds at most $2$ units above the
lower bound per run, giving
\[
  \sum z > \frac{m - e - 30 b}{5} \ge Z
\]
because $m \ge 12 e + 12 b + 5 \ge 6 e + 36 b + 5$. Hence $m_E$ lies in
the reachable interval; choose a realisation using every even and odd
label once.

\emph{Step~3: Interface sums and forbidden contacts.}
Each run's two interface sums are the sum of its first or last even
label with its incident border (a multiple of $6$). The very first even
label is $2$, every subsequent first even label is $4 \pmod 6$
(immediately following a $2 \pmod 6$ finish with multiples of $6$ either
present or absent), every non-final last even label is $2 \pmod 6$, and
the very last even label is not divisible by $6$ (since the largest
multiple of $6$ not exceeding $m$ was used in Step~1). Hence no
interface sum is divisible by $6$, so none collides with any ordinary
vertex sum. Moreover, the first-interface sums strictly increase, the
last-interface sums strictly increase, the very first and very last
interface sums are the strict global minimum and maximum among all
interface sums, and all other first- and last-interface sums lie in
distinct residue classes ($4$ versus $2 \pmod 6$). Therefore all $2 b$
interface sums are pairwise distinct. Furthermore, within either residue
class $2$ or $4 \pmod 6$, any two interface sums differ by at least $26$:
consecutive first-end or last-end even labels are separated by at least
$11$ even labels ($\ge 22$) plus a border gap of at least $6$, while
comparing an extremal end with an opposite-type end spans at least $10$
even labels ($\ge 20$) plus a border gap of at least $6$.

An odd--odd contact between $2 i - 1$ and $2 i + 1$ gives vertex sum
$4 i$. Restrict to indices $i \not\equiv 0 \pmod 3$ whose sum $4 i$
avoids all interface sums. Within either allowed residue class of $i$
modulo $3$, any two forbidden indices are separated by at least $9$
(their sums $4 i$ differ by a multiple of $12$ that is at least $26$,
hence at least $36 = 4 \cdot 9$). Thus any $j$ consecutive candidates in
a single residue class contain at least $\lfloor 2 j / 3 \rfloor$
available indices. In a run with $o$ odd labels there are
$R_r = o - 1 = (L_r + z - 3) / 2$ consecutive odd--odd gaps:
\begin{itemize}
  \item if $z \le 4$, then $R_r \ge 11$, so both allowed residue classes
  have at least $3$ candidates, giving at least $4 \ge z$ available
  gaps;
  \item if $z = 5$, then $L_r$ is even and at least $26$, so
  $R_r \ge 14$, giving at least $4$ candidates per class and $9$ in
  total, hence at least $2 + 3 = 5$ available gaps;
  \item if $z \ge 6$, then $L_r \ge 5 z$ and $R_r \ge 3 z - 1$, so both
  allowed residue classes yield at least $\lfloor 2(z - 1) / 3 \rfloor$
  available gaps, summing to at least $z$ (checking $z = 6, 7$ directly
  and using $(4 z - 8) / 3 \ge z$ for $z \ge 8$).
\end{itemize}
Place no even label in $z$ chosen available gaps and place one even
label at each end and in each of the remaining $o - 1 - z = a - 2$ gaps.
Then the odd--odd contact sums are distinct, non-zero modulo $6$, and
disjoint from all interface sums, while all remaining internal run sums
are odd and strictly increasing along the reading. Every vertex sum is
distinct, completing the proof.
\end{proof}

\begin{lemma}[Capped sparse degree-two reduction]\label{lem:capped-320}
Let $T$ be a tree of odd order $n \ge 10^7$ having $k$ vertices of
degree $2$ inducing $c'$ nonempty connected components, with
\[
  1 \le k \le 0.020 n \qquad\text{and}\qquad c' \le 0.00030 n.
\]
Then $T$ is edge-graceful. Moreover, if $T$ arises from an even-order
tree $\widetilde{T}$ of order $n + 1$ by deleting one leaf neighbour of
a branch vertex $w$ having the maximum number of leaf neighbours in
$\widetilde{T}$ (or any branch-retaining leaf when $T$ falls into the
many-branch case below), then $\widetilde{T}$ is antimagic.
\end{lemma}

\begin{proof}
Because $k \le 0.020 n$, $T$ is not a path. Shorten each of the $c'$
nonempty unary chains of length $h > 0$ to its unique representative in
$\{1, \dots, 6\}$ modulo $6$, letting $t$ be the surviving unary count
and $B$ the number of branch vertices. Then
\[
  1 \le t \le 6 c' \le 0.0018 n, \qquad t \equiv k \pmod 2,
\]
and all branch degrees and unary incidences are unchanged. Throughout we
work in the original modulus $\Z_n$.

\emph{Case~1: Many branches ($B \ge 40 t$).}
Execute the auxiliary selection and exceptional labelling of
\cref{sec:small-k} (many-branch case) on the shortened unary count $t$
alone: the $8 t - 4$ conflict-free auxiliary candidates suffice (when
$t = 1$, a single class of size at least $4$ suffices), the explicit
start labels $2 j, 4 t - j, -4 t - j$ remain disjoint since $n > 10 t$,
and the exceptional labelling spends at most
$(3 t + 3)/2 + 3 t + t + \lfloor t / 2 \rfloor + 2 \ind_{\{t\text{ odd}\}}
\le 7 t + 5$ opposite pairs.

Before placing free triples and six-pair absorbers, restore all omitted
lengths in multiples of $6$: replacing a chain bottom edge carrying
label $A$ by the seven edges
\[
  A,\; a,\; -Y,\; b,\; -a,\; -b,\; Y
  \qquad (b = a + A,\; Y = 2 a + A)
\]
inserts $6$ unary vertices whose sums $b, -b, -a, A, -Y, a$ permute the
first six edge labels and shifts the downstream incoming label from $A$
to $Y$. Because no auxiliary vertex has a unary parent, the downstream
non-unary vertex is neither an auxiliary nor a cycling child of a future
absorber, so its required vertex sum remains its actual incoming label
$Y$. Each six-step insertion consumes $3$ fresh opposite pairs, bringing
the total exceptional count on the restored tree $T$ to
\[
  r \le 7 t + 5 + \frac{k - t}{2} \le 0.0217 n + 5 < 0.022 n.
\]
Every insertion succeeds since $6(2 r + 1) + 60 < n$. On the restored
tree, applying the six-pair absorber of \cref{sec:small-k} succeeds
because $32 r + 64 < n$ and $3(14 r + 7) + 30 < n$, yielding an
edge-graceful labelling of $T$ with residue $0 \pmod n$ at the unaltered
branch root.

\emph{Case~2: Few branches ($B < 40 t$).}
Here $B < 0.072 n$, so at least $n - B - 3 k > 0.868 n$ leaves are
adjacent to branches, giving a branch hub $H$ with at least $6$ leaf
neighbours. For the even-order tree $\widetilde{T}$, there are at most
$B + 1$ branches and at most $k + 1$ degree-$2$ vertices, leaving at
least $n + 1 - (B + 1) - 3(k + 1) > 7(B + 1)$ branch-adjacent leaves, so
the maximum-leaf-neighbour branch $w$ had more than $7$ leaf neighbours
and serves as $H = w$ in $T$.

Apply the few-branch carry templates of \cref{sec:small-k} to the
shortened chains in $\Z_n$ (rooting at $H$ if $H$ has a unary neighbour
and fixing edge label $1$ with reserved leaf pair $(n - 1)/2, (n + 1)/2$
at $H$ for the even-order application; rooting at a branch neighbour of
$H$ otherwise). The freshness bounds cost at most $282 t + 200 < n$.
Restoring all omitted chain lengths by six-step insertions adds $k - t$
labels in intact opposite pairs (valid since
$6(4 t + 6 + k - t) + 60 < n$, and no downstream vertex is $H$). Filling
the remaining ordinary triples in opposite twins (apart from at most one
unmatched triple) leaves at most
\[
  s_0 \le 4 t + 5 + (k - t) + 3 B < 0.242 n, \qquad
  j \le 4 t + 6 < 0.0073 n
\]
assigned labels and unpaired negatives, respectively. Hence
$2(s_0 + 3 j + 1) + 1 < n$ and $n - 1 - s_0 - 4 B > j$, so the two-pair
carry-transfer proof of \cref{sec:small-k} completes the edge-graceful
labelling with residue $0 \pmod n$ either at the branch root (when $H$
is not root) or at the chosen unary neighbour of $H$ (when $H$ is root).

\emph{Even-order restoration.}
If residue $0 \pmod n$ lies at a branch vertex $u$, restore the deleted
leaf at $w$ with label $n$, reflecting all old labels $a \mapsto n - a$
first if $u \ne w$ and the integer sum at $u$ equals $n$ (raising it to
$(\deg_T(u) - 1) n \ge 2 n$). If residue $0 \pmod n$ lies at the first
unary neighbour $v$ of $H = w$, restore the deleted leaf with label $n$
and swap label $1$ on $w v$ with the reserved leaf-edge label
$(n + 1)/2$ at $w$, exactly as in the even-order completion of
\cref{sec:small-k}. In every case all $n + 1$ integer vertex sums are
pairwise distinct.
\end{proof}

\subsection{Equalised pair-fill, mixed exact layers at density \texorpdfstring{$5 \cdot 10^{-7}$}{5e-7}, and unary streams}

To eliminate the separate protected matching stage of \cref{prop:e16}
and absorb both main misses and new anchor requests in one joint pass,
we prove an equalised pair-fill lemma under two explicit schedules.

\begin{lemma}[Equalised pair-fill]\label{lem:pair-fill}
Let $n \ge 10^{28}$ be odd. Consider at most $n$ requests, each supplied
with a list of distinct unordered pairs of distinct resources drawn from
a set of at most $n$ resources, such that each list has size at least
$G P$, each resource occurs in at most $B P$ pairs across all lists,
each resource occurs at most twice within any single list, and each pair
occurs in at most two lists. Suppose either:
\begin{enumerate}
  \item \textup{(Schedule~(a))} $G = 0.81$, $B = 0.52$, $e = 0.01$, and
  $P \ge 1.592 \cdot 10^7 (n / 10^{28})$; or
  \item \textup{(Schedule~(b))} $G = 0.85$, $B = 0.58$, $e = 0.023$, and
  $P \ge 3.98 \cdot 10^6 (n / 10^{28})$.
\end{enumerate}
Then one pair can be selected from each list so that all selected pairs
are pairwise disjoint.
\end{lemma}

\begin{proof}
Set $\tau = 1 / (200 n)$ and run a discrete equalised deletion process
starting from $u = v = 1$, subtracting $\tau$ from $u$ and $c \tau$ from
$v$ at each step over piecewise-constant slope stages:
\begin{itemize}
  \item under Schedule~(a), run $197 n$ steps with $c = 0.74, 0.83, 1$
  down to $u = 0.17, 0.05, 0.015$, reaching $v = 0.2512$ (with
  $G v^2 - e v > 0.047$ and $2 c u / v < 1/4$);
  \item under Schedule~(b), run $196 n$ steps with $1000 c$ equal to
  \[
    740, 745, 760, 780, 805, 830, 865, 905, 945, 1015, 1095, 1160, 1275
  \]
  down to $100 u$ equal to
  \[
    85, 70, 55, 40, 30, 22, 16, 12, 9, 6, 4, 3, 2,
  \]
  reaching $v = 0.2062$ (with $G v^2 - e v > 0.031$ and
  $2 c u / v < 1/4$).
\end{itemize}
All requests and resources start live. For a live request let $D$ count
its live resource pairs, and for a live resource let $W$ count live
(request, partner) pairs containing it. Maintain the invariant
\begin{equation}\label{eq:pair-fill-inv}
  \frac{D}{P} \ge G v^2 - e v, \qquad
  \frac{W}{P} \le B u v + e \sqrt{u v},
\end{equation}
stopping upon failure. At each step make a single categorical draw: each
live request is chosen with probability $\tau / u$ and paid by a
uniformly random live pair from its list (deleting the request and both
resources). At every stage limit, $B + e / \sqrt{u v} < c(G - e / v)$,
so each live resource is consumed with probability at most
$(\tau / u)(B u v + e \sqrt{u v}) / (G v^2 - e v) \le c \tau / v$; pad
each live resource with a dummy singleton deletion bringing its deletion
probability to exactly $c \tau / v$. Total step probability stays below
$1$ (at most $n \tau (1/0.015 + 1/0.25) < 1$ in~(a) and $57 n \tau < 1$
in~(b)). For any live request and live resource, the probability of
deleting both in one step is at most $2 \tau / (u (G v^2 - e v) P)$,
which is at most $\varepsilon_0 \tau / u$ with $\varepsilon_0 = 3 \cdot 10^{-6}$
in~(a) and $\varepsilon_0 = 2 \cdot 10^{-5}$ in~(b).

Fix a horizon $j$ with parameters $(u, v)$. For any fixed request,
track $D_i$ across all steps (freezing upon request deletion or stop);
each step reduces $D_i$ by at most $4$ with conditional mean loss at
most $r_i D_i$, where $r_i = 2 c_i \tau / v_i$. Setting
$\lambda_j = e / (G v)$ and
$\lambda_i = \lambda_{i+1} - r_i (e^{\lambda_{i+1}} - 1)$, we have
$\lambda_j < 0.05$ in~(a) and $\lambda_j < 0.14$ in~(b), so
$\E[\exp(-\lambda_j D_j / 4)] \le \exp(-\lambda_0 D_0 / 4)$ by the chord
inequality on $[0, 1]$. Applying $1 - e^{-\lambda}$ to the backward
recurrence gives
\[
  \lambda_0 \ge \prod_{i < j} (1 - r_i - r_i^2)(\lambda_j - \lambda_j^2 / 2)
    \ge (1 - 10^{-10}) v^2 (\lambda_j - \lambda_j^2 / 2),
\]
since $1 - r_i - r_i^2$ differs from $(v_{i+1}/v_i)^2$ by at most
$2 r_i^2$ and $2 \sum r_i^2 \le 128 \tau < 10^{-10}$. Thus a lower
crossing at horizon $j$ has probability at most
$\exp(-(e^2 / (2 G) - 10^{-9}) P / 4) < n^{-2.5}$.

For any fixed resource, track $W_i$ (zeroing $W_i$ upon resource
deletion or after a prior stop); each step reduces $W_i$ by at most $6$
(at most $2$ from a deleted request and $2$ per deleted partner) with
conditional mean loss at least $r'_i W_i$, where
$r'_i = (1 - \varepsilon_0) \tau / u_i + c_i \tau / v_i$. Setting
$\lambda_j = e / (B \sqrt{u v})$ and
$\lambda_i = \lambda_{i+1} - r'_i (1 - e^{-\lambda_{i+1}})$, the chord
inequality gives $\E[\exp(\lambda_j W_j / 6)] \le \exp(\lambda_0 W_0 / 6)$
with $\lambda_j < 0.32$ in~(a) and $\lambda_j < 0.62$ in~(b). Using
$e^{\lambda_i} - 1 \le (1 - r'_i + (r'_i)^2)(e^{\lambda_{i+1}} - 1)$
and bounding the log-excess of $\prod (1 - r'_i + (r'_i)^2)$ over
$u v = \prod (1 - \tau / u_i)(1 - c_i \tau / v_i)$ by
$1.01 \sum (\varepsilon_0 \tau / u_i + (r'_i)^2)$ (below $0.00029$
in~(a) and $0.00009$ in~(b)), we obtain
$\lambda_0 \le (1 + \kappa_0) u v (\lambda_j + \gamma_0 \lambda_j^2)$
with $(\kappa_0, \gamma_0) = (0.0003, 0.56)$ in~(a) and $(0.0001, 0.63)$
in~(b). The resulting upper crossing probability is at most
$\exp(-((1 - \gamma_0) e^2 / B - \kappa_0 \beta_0) P / 6) < n^{-2.5}$,
where $\beta_0 = 0.0102$ in~(a) and $0.024$ in~(b). Summing both tails
over at most $n$ requests, $n$ resources, and $200 n$ horizons gives
total failure probability at most $400 n^{-1/2} < 1$.

At the final horizon, select one remaining live pair independently and
uniformly for each surviving request. For each surviving request, the
sum of pair-conflict probabilities with all other surviving requests is
at most $2(B u v + e \sqrt{u v}) / (G v^2 - e v) \le 2 c u / v < 1/4$.
By the pair-event induction (\cref{lem:conc-tools}(iv)), there exists a
conflict-free choice of pairs for all remaining requests, disjoint from
all previously selected pairs.
\end{proof}

\begin{proposition}[Mixed exact layers from density $5 \cdot 10^{-7}$]\label{prop:e19}
Let $10^{28} \le n < 10^{32}$ be odd, and permute the $K = (n - 1)/2$
opposite pairs of $\cI$ uniformly. Outside an event of probability below
$10^{-4}$, each of up to $10^{12}$ prescribed requests of density
$\alpha = 2 r / n \ge 5 \cdot 10^{-7}$ is individually solvable:
\begin{enumerate}
  \item \textup{(Form~1)} Three disjoint prescribed parts of $r$
  opposite pairs admit a partition into $r$ triples (one per part)
  orientable to sum to $0 \pmod n$.
  \item \textup{(Form~2, mixed signed positions)} Any prescribed set of
  $2 r$ signed positions---comprising both signs at each of $b$ prescribed
  opposite pairs together with one independently fair sign at each of
  $2 r - 2 b$ further prescribed opposite pairs---and a disjoint
  prescribed $r$-pair resource part can be paired on distinct
  underlying opposite pairs within every pair, spending every resource
  pair once as the opposite pair of the difference.
\end{enumerate}
The same conclusion holds for a uniform $2 r$-subset of signed positions
chosen independently of the permutation on a larger prescribed part
(exposing only the double, single, and unused statuses first).
\end{proposition}

\begin{proof}
We refine \cref{prop:e16} in three ways: allowing mixed signed positions
in the right-set grouping and conditioning, replacing the
Cauchy--Schwarz factor $3$ in the individual degree variance by $1.15$
via a live two-step walk bound, and closing the main run via
\cref{lem:pair-fill} (Schedule~(b)).

\emph{Step~1: Mixed right sets, count-conditioning, and initial tests.}
Treat actual signed positions as distinct vertices and resource pairs as
single vertices. In Form~2, group the two signs of each double pair into
one two-position unit and pair the remaining $2 r - 2 b$ single
locations in fixed order into further two-position units, forming $r$
units in total. For the six-neighbour selectors (\cref{lem:hall6}),
select $2 s$ uniform units as $X$ and $2 s$ disjoint units as $Y$
simultaneously with the right sets in the resource part, so both signs
of any double pair enter or avoid $X$ together. In the direct right-set
estimates of \cref{prop:e16}, condition only on unordered full parts,
signs, and unit groupings (not on protected or mixed tests): each
selected unit contributes at most $4$ to $g_v$ and at most $2 \lambda$
to $N_{x y}$, with denominator $r - 4 s$.

For translate, degree, and projection tests, condition only on the
counts of double and single pairs inside and outside $X$ (at most six
categories for combined full/protected tests, costing at most $n^6$; at
most three categories for full projections, costing at most $n^3$).
Conditional on these counts, the categories are uniform disjoint
underlying pair parts and singleton signs remain independent, with
membership probabilities $2 r / (n - 1)$ in the full signed part and
$4 s / (n - 1)$ in the protected part. Every clean assignment uses
distinct moving opposite pairs, preserving the read-$4$, read-$6$,
projection-moment, and co-degree square (\cref{lem:codegree-square})
estimates. Put $\theta = 10^{-5}$, $s = \lfloor \theta \alpha n \rfloor$,
$p = 4 s / n \ge 3.99 \theta \alpha$, so
$D = \alpha^2 n \ge 2.5 \cdot 10^{15} / d$ and
$P = p^2 n > 3.98 \cdot 10^6 / d$. With $a_* = 5 \cdot 10^{-7}$ in
\cref{lem:twelve-step}, the fixed ($t = 200, v = 0.0002$) and one-pin
($t = 600, v = 0.026$) central moments satisfy \eqref{eq:e15-moment},
and the joint raw moment ($t = 200, v = 1100$) is below
$10^{-607} < 10^{-256} \le n^{-8}$ on $10^{28} \le n < 10^{32}$. Use
read-$4$ deviations $1.45 \cdot 10^{-6}, 0.035, 0.0004$ (relative errors
$3 \cdot 10^{-6}, 0.072, 0.001$ on full, protected, and mixed degrees)
and $\lambda = 5.36 \cdot 10^{-12} d > 12 \cdot 1110 / D$. All
six-neighbour selector purchases succeed with loss at most $0.069$,
removing $2622 s = (12 + 162 + 144 \cdot 17) s$ actual vertices and
leaving $U = 1.5 \alpha n - 2622 s \ge 1.47 \alpha n$ balanced main
vertices. Pruning at $\alpha \le 6.6 \cdot 10^{-6}$ and applying
\cref{lem:codegree-square} yields exact unit degrees with edge weights
at most $2.1 / D$ and pair weights at most $R = 8.40 \cdot 10^{-16} d$.
Over up to $10^{12}$ requests, the union of initial sample tests (fewer
than $10^4 n^2$ translate tests at preconditioning cost $n^{-9}$ and
fewer than $10^4 n^3$ projection tests at $n^{-8}$) and right-set tests
has total failure probability below $10^{-4}$.

\emph{Step~2: Live two-step walk bound and individual degree variance.}
Run the categorical process of \cref{lem:geom-matching} with
$a = n^{-3}$, $\epsilon = 0$, $\sigma = 5.3 \cdot 10^{-7}$, $A = 13.14$,
and $s_* = \lceil A / a \rceil$, giving $695\,000 < b_{s_*} < 700\,000$,
$H_i = 1 + \sigma b_i < 1.38$, $C_i = R b_i^2$, $q_i = (1 - a H_i)^2 > 0.999999$,
and $1500$ geometric windows of ratio $r_0 = 1.01$.

For $\alpha \le 10^{-6}$, require at every live check and every pair
$v, z$ sharing a retained edge that
\begin{equation}\label{eq:e19-twostep}
  \sum_{y} d_i(v, y)\, d_i(z, y) \le 0.14 C_i.
\end{equation}
Because the system was pruned to at most one edge per pair, any
candidate $y$ determines unique triples $\{v, y, x\}$ and $\{z, y, w\}$
in which $y, x, w$ are pairwise distinct (even when both triples
coincide, giving $x = z, w = v$); each vertex appears in at most $3$
candidate sets $\{y, x, w\}$ (one per role). By the full upper
three-translate tests, the number of original candidate $y$'s is at most
$K_0 = 9 \cdot 10^{-18} n$. Each live candidate contributes at most
$C_i^2$ and requires all three vertices of $\{y, x, w\}$ to survive.
At the start $j$ of any geometric window, require at most
$0.14 / (r_0^2 C_j)$ live candidate sets (which implies
\eqref{eq:e19-twostep} throughout the window by monotonicity). Violating
this bound yields at least $(0.05 / C_j)^{30}$ ordered $30$-tuples of
pairwise disjoint live candidate sets, since each selected set blocks at
most $1 + 3 \cdot 2 = 7$ candidates and
$0.14 / r_0^2 - 7 \cdot 29 R \cdot 700\,000^2 > 0.05$. Any specified $90$
vertices survive to $j$ with probability at most $e^4 b_j^{-90}$, so the
per-check failure probability is at most
$e^4 (K_0 R / (0.05 b_j))^{30} < 1.4 \cdot 10^{-83}$, which sums to below
$10^{-15}$ over all at most $1500 n^2$ checks on $n < 10^{32}$.

Under \eqref{eq:e19-twostep}, the conditional innovation variance of the
proxy degree of a live vertex $v$ is at most
\[
  \frac{a}{q_i^2} \sum_z d_i(v, z)
    \Bigl(H_i d_i(v, z) + \sum_y d_i(v, y) d_i(z, y)\Bigr)
    \le \frac{2 \cdot 1.15\, a H_i^2 C_i}{q_i^2}.
\]
For $\alpha > 10^{-6}$, the standard Cauchy--Schwarz factor $3$ already
satisfies $3 \cdot 2.1 / D \le 1.15 R$ up to $6.6 \cdot 10^{-6}$ and
$3 \cdot 4.2 / D \le 1.15 R$ above it. Hence in all cases the
accumulated normalised drift is below $0.002 \sigma b_t$, scaled jumps
at parameter $4.8 L$ are at most $0.50$ (quadratic coefficient $0.60$),
and the normalised variance times $L$ is bounded by
$1.15(1 + 2 \sigma b_{s_*} / 3) R r_0^2 L / (0.999999 \sigma)^2 < 0.13$
(sharpest at $n = 10^{28}$ since $R L \propto L / n$), giving both
individual degree tails below $\exp(-2.78 L)$.

\emph{Step~3: Mixed tests, two-sided misses, and equalised pair-fill.}
For the aggregate martingales $Y_i, Z_i$ with $Q = U$ (all-ones test) or
$Q = 1.002 \alpha p n$ (protected half-multiplicity tests), we have
$Q > 9.95 \cdot 10^{10} / d$. Require $Y_i \le 1.07 Q$,
$Z_i \ge -0.11 \sigma b_i Q$, and $S_i(z) \le 0.0006 R b_i Q$. For the
last bound, use three density bands with pair-weight multipliers
$(1,\, 0.25,\, 0.012)$ and live-weight caps $(0.0006,\, 0.0024,\, 0.050)$
in units of $Q / b_i$ on $\alpha \le 10^{-6}$,
$10^{-6} < \alpha \le 6.6 \cdot 10^{-6}$, and
$6.6 \cdot 10^{-6} < \alpha \le 3.3 \cdot 10^{-5}$, respectively (above
$3.3 \cdot 10^{-5}$, $1.07 \cdot 4.2 / D < 0.0006 R$ holds directly).
Since initial neighbour weight is at most $8 \alpha Q$, an ordered
$50$-tuple survival test at each window start costs at most
$e^2 (8 \alpha / (h / r_0 - 50 b_{s_*} / Q))^{50} < 10^{-73}$, which
vanishes under a union bound over all checks on $n < 10^{32}$.

The $Y_i$ variance is at most $2.25 \cdot 10^6 Q$ (parameter
$28 \cdot 10^{-9}$, crossing $0.07$), and the normalised $Z_i$ variance
is below $6.1 r_0^2 (1.07 b_{s_*} / (3 Q) + 3 \cdot 0.0006 R / (2 \sigma^2))
< 0.000033 d$; at parameter $1220$ and crossing $0.109$, the exponent is
at least $1220 \cdot 0.109 - 0.56 \cdot 1220^2 \cdot 0.000033 > 105 > 3.2 L$
across $10^{28} \le n < 10^{32}$. The singleton mean is at most
$1.18 a s_* \sigma Q < 8.22 \cdot 10^{-6} Q$ (threshold
$8.35 \cdot 10^{-6} Q$, parameter $0.015$, exponent $> 3 L$), bounding
total missed weight including survivors by $\eta Q$ with
$\eta = 9.90 \cdot 10^{-6}$.

On the all-ones test, impose also $Y_i \ge 0.999 U$ (parameter
$-10^{-10}$) and $Z_i \le 0.006 \sigma b_i U$: the upper drift is at
most $2.25 R b_i^2 U < 0.0026 \sigma b_i U$ and the normalised variance
is below $1.5 \cdot 10^{-8} d$, so parameter $70\,000$ at crossing
$0.003$ yields exponent $> 171 > 4 L$ across $10^{28} \le n < 10^{32}$.
The singleton lower mean exceeds $0.993 A \sigma U > 6.91 \cdot 10^{-6} U$,
giving lower threshold $6.84 \cdot 10^{-6} U$ (parameter $-0.01$,
exponent $> 3 L$). Hence some matching misses $3 t$ vertices balanced by
part with $0.40 s < t < 0.496 s$.

Select $h = s - 2 t$ new anchor vertices uniformly without replacement
from the $6 s$ protected vertices of $X$ (proportion below $0.0334$);
their incidence in completing pairs of any vertex stays at most
$0.076 P$ (mean at most $0.0334 \cdot 2.144 P$, increment $2$, parameter
$0.05 / 2$, exponent $> 2 \log n$). Thus every miss or new anchor
request has at least $(0.928 - 0.076) P \ge 0.85 P$ completing pairs in
the remaining protected set, and every remaining protected vertex has
load at most $0.076 P + 2.004 \eta \alpha p n < 0.58 P$, with
within-list and pair multiplicities at most $2$. Applying
\cref{lem:pair-fill} (Schedule~(b)) pays all $3 t + h$ requests
disjointly, leaving exactly half of each protected part for the
six-neighbour Hall template (\cref{lem:hall6}).
\end{proof}

\begin{lemma}[Unary streams and actual signed-row marginals]\label{lem:streams}
Let $10^{28} \le n < 10^{32}$ be odd, $\delta = 5 \cdot 10^{-7}$, and
$d_0$ be the least even integer at least $\delta n$. Root an $n$-vertex
non-path tree $T$ with $k$ degree-$2$ vertices and $c'$ nonempty unary
chains at a prescribed branch vertex, set $\sigma = k \bmod 2$, and
partition non-unary child slots into pairs and triples (with one special
triple if $\sigma = 1$, and optional inactive deferral of length-$0$
groups). Write each positive chain length as $h = 24 q + \ell$ with
$1 \le \ell \le 24$ (tagged if $q \ge 1$), distinguishing exact lengths
$0, \dots, 37$ and residues modulo $24$ above $37$ ($62$
representatives). Pair identical complete slot types into physical twins
(putting at most one untwinned slot per type into whole rare slots) and
partition remaining triple slots into two groups: group $A$ ($0$ or $1$
length-$1$ coordinates) and group $B$ ($2$ or $3$ length-$1$
coordinates), declaring a group whole rare if its size is below $d_0$.
Assign signed zero-sum rows and their negatives from \cref{prop:e19}
(Form~1) to \emph{individual slots} by an independent uniform bijection
(using a dummy bijection on failure), assign pair slots via uniform
permutations with independent fair signs, and assign tagged last anchors
with independent fair signs.

Then:
\begin{enumerate}
  \item Any deterministic set of donor prefixes removed in whole
  physical twin pairs (without touching length-$1$ chains), grouped by
  initial group, coordinate, and exact positive length up to $24$ (or by
  retained length for tagged prefixes) with every nonempty group of size
  at least $d_0$, can be paid independently as undisturbed streams via
  \cref{prop:e19} (Form~2).
  \item Grouping the remaining regular untagged positive chains by
  initial group and coordinate and all regular tagged retained chains
  into one further stream, each stream has even length multiplicities
  and admits either a \emph{no-exposure} thinning policy (exchanging
  active rows level by level via \cref{prop:e19} Form~2 until fewer than
  $d_0$ remain, truncating the remaining tails as rare suffixes) or an
  \emph{exposure} policy (exposing length-$1$ rows directly, exchanging
  rows of length at least $j + 2$ at levels $j = 1, \dots, b - 2$ where
  $b \in \{2, \dots, 24\}$ is largest with at least $d_0$ rows of length
  at least $b$, pooling all penultimate inputs of lengths in $[2, b]$
  into one final Form~2 exchange that exposes their last inputs, and
  truncating rows longer than $b$; if fewer than $d_0$ rows lie in
  $[2, b]$, applying no-exposure to all lengths at least $2$). Every
  stream step obeys the exact marginal law of \cref{prop:e19} (Form~2)
  without conditioning on earlier successes.
  \item Under exposure, the pooled penultimate exchanges contribute
  whole signed parts, group $A$ contributes at most one partial signed
  part (its first coordinate), and group $B$ contributes whole signed
  parts on its first two coordinates and at most one partial part on its
  third. All exposed terminal inputs together satisfy the mixed signed
  location law of \cref{prop:e19}.
  \item Ordinary $24$-vertex links (excluding the first link on each
  tagged chain in a whole rare slot) have prescribed anchors as ends and
  at most four start sublists (pair positions and preceding anchors,
  plus the three initial triple coordinates), with total pair
  multiplicity at most $2$ and distinct end pairs per link, each sublist
  obeying the marginal law of \cref{prop:jr28}.
  \item Writing $a_0$ for whole rare initial positions, $s_0$ for total
  rare retention and suffix length, $u_0$ for the sum of their residues
  in $\{0, \dots, 5\}$ modulo $6$, $Q_0 = (s_0 - u_0)/6$, and $z$ for
  tagged chains in whole rare slots (excluding extra donor removals),
  \begin{gather*}
    (a_0, s_0, u_0, Q_0, z) < (6.01,\, 171,\, 38,\, 29,\, 4.01)\delta n, \\
    a_0 \equiv s_0 \equiv u_0 \equiv \sigma \pmod 2,
  \end{gather*}
  and under exposure at most $16 \delta n$ positive rows remain
  unexposed outside designated donors.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $62$ representatives yield at most
$\binom{63}{2} + \binom{64}{3} = 43\,617$ complete slot types, untwinned
slots plus the special and parity slots contribute at most
$3 \cdot 43\,617 + 6$ initial positions. Assigning signed zero-sum rows
and their negatives by an independent uniform bijection to individual
slots (with dummy lists on failure) ensures that conditional on the
original permutation and chosen partitions, each single triple
coordinate receives a uniform permutation of both signs of its whole
coordinate part; no independence across the three coordinate orders is
needed.

Within any single stream (or donor-prefix group), expose first only the
unordered signed input population; conditional on it, the assignment to
physical rows is uniform. At each exchange level, choose a pairing
depending solely on the unordered input set and fresh resource part
(using a dummy bijection on failure); the output set consists of both
signs of the fresh part, still assigned uniformly to active physical
rows. Revealing any subsequent length-based split of active rows
therefore draws a uniform signed subset of that part independently of
earlier unordered sets, which is a mixture of \cref{prop:e19} Form~2
inputs (exposing double/single/unused statuses first). This proves~(i)
and~(ii).

For~(iii), only the first coordinate of group $A$ and the third
coordinate of group $B$ can yield proper subsets of length-$1$ inputs
(the first two coordinates of regular group $B$ consist entirely of
length-$1$ chains and supply whole signed parts); combining these with
pair slots, tagged last anchors, and whole penultimate parts gives
disjoint underlying pair sets obeying the mixed signed location law
conditional on their double/single counts. For~(iv), every triple
coordinate's starting entries form a uniform signed subset of its
coordinate part, giving a mixture of prescribed-location laws jointly
with the ordinary link bank; multiplicity is at most $2$ since each
initial sign is used once and ordered anchors are distinct.

For~(v), outside whole rare slots there are at most seven streams
producing rare suffixes: two pair coordinates, three group-$A$
coordinates, at most one group-$B$ coordinate, and one tagged stream.
Each truncated stream loses fewer than $d_0$ rows (each of length at
most $24$, residue at most $5$, and at most $4$ six-steps), while a rare
group $A$ replaces three streams by at most $d_0 - 1$ triple slots
(contributing at most $3$ tagged first-link exceptions per slot) and a
rare group $B$ replaces one stream by at most $d_0 - 1$ slots with two
length-$1$ entries and one further chain (at most $26$ length, $7$
residue, $4$ six-steps, and $1$ tagged exception per slot). Summing
these bounds with the $3 \cdot 43\,617 + 6$ twinning exceptions yields
$(a_0, s_0, u_0, Q_0, z) < (6.01, 171, 38, 29, 4.01)\delta n$. Under
exposure each of the at most seven streams leaves fewer than $2 d_0$
unexposed positive rows (at most $3 d_0$ if group $B$ is rare),
totalling fewer than $16 \delta n$. Since all regular groups have even
counts, $a_0 \equiv s_0 \equiv u_0 \equiv \sigma \pmod 2$.
\end{proof}

\subsection{Ordinary links, depth-eight thinning, and stratified two-marker layers}

\begin{proposition}[Ordinary $24$-vertex links at $n \ge 10^{28}$]\label{prop:jr28}
Let $n \ge 10^{28}$ be odd, and consider a bank $V \subset \cI$ of size
$11 m$ together with two boundary lists of length $m$ outside $V$, each
decomposed into at most four sublists whose locations and multiplicities
are jointly distributed with $V$ as random mixtures of uniform
permutation laws (with total pair multiplicity at most $2$ overall and
arbitrary signs). Put $p = 22 m / (n - 1)$ and
\[
  \gamma =
  \begin{cases}
    2.3 \cdot 10^{-5} & \text{if } m \ge 0.001 n, \\
    2.1 \cdot 10^{-4} & \text{if } m < 0.001 n.
  \end{cases}
\]
Outside an event of probability below $10^{-4}$, \emph{every} pairing of
the boundary lists whose linked ends lie on distinct opposite pairs can
be filled disjointly in $V$ missing at most $t$ links, where
$t \le \gamma n / 20$ (and $t \le 0.76 m \gamma / p \le 7.95 \cdot 10^{-7} n$
when $m \ge 0.001 n$; $t \le 1.05 \cdot 10^{-5} n$ when $m < 0.001 n$).
The same deterministic conclusion holds for any fixed bank $V$ meeting
the initial affine tests below.
\end{proposition}

\begin{proof}
Leave all links uncovered if $m < \gamma n / 20$; otherwise put
$\eta = \gamma / p$. Then $p > 1.1 \gamma$. For $m < 0.001 n$ we
distinguish $0.000231 \le p < 0.0021$ and $p \ge 0.0021$.
For $m \ge 0.001 n$ we have $p \ge 0.022$. Set
\[
  \rho =
  \begin{cases}
    0.006 \eta         & \text{if } p < 0.0021, \\
    0.0018 \eta^{3/2}  & \text{if } p \ge 0.0021.
  \end{cases}
\]
We modify \cref{prop:jr32} in three respects.

First, in the one-variable affine sampling tests of \cref{prop:jr32},
each opposite pair enters at most $10$ contributing summands (at most
$5$ unit-slope forms, two signs each) and at most $6$ summands in the
occurrence tests. Applying read-$10$ H\"older (\cref{lem:conc-tools}(i))
replaces the factor $153$ by $30$, so the required sampling inequalities
\[
  0.95^2 n p^5 \rho^2 > 750 \log n, \qquad
  0.05 n p^5 \rho > 400,
\]
\[
  n p^3 \rho^2 > 16 \cdot 23 \cdot 8 \cdot 750 \log n, \qquad
  n p^5 > 10^8 \log n
\]
all hold for $n \ge 10^{28}$ across all three $p$-bands (the tightest
being $10^{28} (0.000231)^5 > 10^8 \cdot 2.303 \cdot 28$), establishing
initial degrees $1 \pm 6 \rho$.

Second, in the closed-tag table for $U_3$ pins, some row of an end
triple must be fixed (otherwise the internal equations would fix an end
singleton); its two companions lie in $V$, restricting the possible
positions to at most $3(1 + \rho) m p^2 < 0.14 n p^3$ by the occurrence
test, with at most one assignment per position by conditional rank $3$.
This sharpens the $U_3$ cost from $4 n^{-2} p^{-9}$ to $n^{-2} p^{-8}$.
When $p < 0.0021$, $\eta > 0.1$ and the short schedule ($f = 16, T = 3$)
of \cref{prop:jr32} applies directly since all six initial costs pass at
$p \ge 0.000231$.

Third, for $p \ge 0.0021$, retain the integrated cap scheme of
\cref{prop:jr32} with $A = 220\,000 L$, $A_1 = 6 \cdot 10^7 L$,
$A_2 = A_1 A / 3$, $A_3 = 13 A_2 A$, $A_4 = A_3 A / 5$, pair cap
$580 C_{1, i}$, and $44$-tag extension bound. For a fixed pairing, every
nonempty closed signed tag (among the $136$ closed types) is determined
by its type together with one position and at most $3$ signed residues
(if localised) or at most $4$ signed residues (if unlocalised): choosing
a row basis of the tag's signed incidence matrix (putting both ends
first when localised), every maximal-path minor is a power of $2$, so
the basis uniquely determines all dependent values modulo odd $n$. Hence
there are at most $136 n^4$ closed tags. The initial degree error is
below $0.307 \delta_0$ (since $60 \cdot 2^{3/2} \cdot 0.0018 < 0.307$),
the degree tail at parameter $10 L$ and crossing $0.66$ costs below
$e^{-3.5 L}$, and the normalised tag variance is at most
$(1.11 / L)(12 \cdot 44 / 220\,000 + 144 \cdot 580 / (3 \cdot 6 \cdot 10^7))
< 0.00318 / L$. At parameter $66 L$ (scaled jumps below $0.80$,
quadratic coefficient $0.68$) and crossing $0.35$, each tag prefix tail
is below $e^{-13 L}$. Since $10 / e^{3.5} < 0.31$ and
$10^4 / e^{13} < 0.03$, the union over all vertices, tags, and windows
costs at most $3200 (0.31)^L + 272 (0.03)^L < 0.001$, while
$0.307 + 0.66 + 0.019 < 1$ and $0.25 + 2 \cdot 0.35 + 0.019 < 1$. The
resulting uncovered expectation gives $t \le 0.76 m \gamma / p$.
\end{proof}

\begin{proposition}[Depth-eight adaptive thinning and inactive bank at $n \ge 10^{28}$]\label{prop:th28}
Let $n \ge 10^{28}$ be odd and $K = (n - 1)/2$.
\begin{enumerate}
  \item \textup{(Ordinary bank)} Let $m \ge 0.025 n$,
  $p = 11 m / K \ge 0.55$, and $0 \le B \le 0.000425 n$. Under the
  enlarged bank $V^+$ of size $11 m + B$, the adaptive affine purchases
  of \cref{lem:thinning}, and the relative-intercept cap $200 L$,
  outside a sampling event of probability below $10^{-4}$ and a draw
  failure of probability below $10^{-4}$, either the cap is hit or all
  $B$ purchases succeed and the remaining bank $V$ satisfies the
  deterministic hypotheses of \cref{prop:jr28} (yielding
  $\gamma = 2.3 \cdot 10^{-5}$ and $t \le 7.95 \cdot 10^{-7} n$).
  \item \textup{(Inactive bank)} Suppose instead that an initial uniform
  bank has density $v \ge 0.10$, purchases total at most $0.000425 n$
  opposite pairs, and the relative-intercept cap is $2000 L$. Outside a
  sampling event of probability below $10^{-4}$ and draw failure below
  $10^{-4}$, either the cap is hit or all purchases succeed.
  \item \textup{(Double-cell intercept cap)} In the packet, closing-link,
  and $13$-vertex donor purchase rules (where a future request input $A$
  or prescribed anchor $Q$ is fixed before the first free six-step, and
  for special-cycle or spare-pair markers the differences to at most two
  earlier known marker inputs are bought jointly at the second step),
  the cap violation probability in~(i) and~(ii) is below $10^{-4}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), extend the affine hierarchy of \cref{lem:thinning} through
depth $d \in \{0, \dots, 8\}$ (slopes $\pm 2^r$ with $|r| \le 1 + d$,
and $h \le 5 + 4 d$ unweighted or $h \le 2 + 4 d$ weighted), with error
bounds
\begin{align*}
  (E_0, \dots, E_4)
    &= (1.9 \cdot 10^{-10},\, 6.5 \cdot 10^{-9},\, 2 \cdot 10^{-7},\,
       4.2 \cdot 10^{-6},\, 7 \cdot 10^{-5}), \\
  (E_5, \dots, E_8)
    &= (9.4 \cdot 10^{-4},\, 0.012,\, 0.13,\, 1).
\end{align*}
Depth $0$ covers \cref{prop:jr28} since
$0.0018 (\gamma / p)^{3/2} > 1.95 \cdot 10^{-10}$. Require initial
errors at most $0.52 E_0$ at $d = 0$ (using $0.51$ in the read test) and
$0.10 E_d$ at $d \ge 1$ ($0.095$ in the read test); the exponents exceed
$20 \log n$ at $d = 0$ (fewer than $n^6$ tests) and $50 \log n$ at
$d \ge 1$ (fewer than $n^{40}$ tests), with at most $10^9$ discarded
coincidences among up to $38$ affine rows. At depth $d = 8$, raw counts
are non-increasing under deletions, so $X_* \in [0, 1.10 (v_0 / v)^{37}]
\subset [0, 1.10 (1 + 3 B / (0.55 n))^{37}] \subset [0, 2]$, giving
$|X_* - 1| \le E_8 = 1$ deterministically without dynamic tracking.

At depths $0 \le d \le 7$, each draw has at least $0.05 n$ valid
arguments before stopping, and each statistic experiences at most
$2 \cdot 38^2 \cdot 6 \cdot 200 L < 2 \cdot 10^7 L$ exceptional steps
(each changing $X_*$ by at most $3000 / (0.025 n \cdot 0.55^h)$). The
total predictable normalised drift is bounded by
\[
  1.01\,\frac{2 h B}{0.55 n}(E_d + E_{d+1} + 2 E_0)
    + \frac{(B / n) 10^{12} / 0.05 + 2 \cdot 10^7 L \cdot 3000}
           {0.025 n \cdot 0.55^h}
    + \frac{10^8}{n},
\]
which stays below $0.33 E_0$ at $d = 0$ and below $0.77 E_d$ at
$1 \le d \le 7$. The Hoeffding martingale tail for deviation $0.10 E_d$
(squared range sum at most $(2.01 h)^2 \cdot 5 B / (M \cdot 0.55^h)^2$)
exceeds $50 \log n$, proving~(i).

For~(ii), require only unweighted tests of depths $0$ and $1$ within
relative error $0.001$ initially, stopping if any depth-$0$ test loses
more than $0.09 n v^h$ (leaving denominator at least $0.90 n v^j$).
Upper-bounding extended tests by their initial counts, the expected loss
per non-exceptional step is at most
$(2 h j \cdot 1.001 n v^{h+j-1} + 10^{12}) / (0.90 n v^j)$, and at most
$2 \cdot 10^7 L$ exceptional steps cost at most $50$ each, totalling
below $0.05 n v^h$; bounded-differences martingale concentration for
deviation $0.03 n v^h$ has exponent above $30 \log n$.

For~(iii), in each double cell or extra link, the future target $A$ or
$Q$ (and at most two earlier marker inputs in special-cycle/spare-pair
donors) is fixed before the free step producing the intermediate input
$P$, so any fixed mixed intercept $P \pm A$ or $P \pm Q$ (or their
halves) is hit with conditional probability at most $400 / n$ in~(i) and
$2 \cdot 10^6 / n$ in~(ii). Over at most $B$ steps, the probability that
any prescribed intercept is hit $\lceil 100 L \rceil$ times in~(i) or
$\lceil 1000 L \rceil$ times in~(ii) is at most
$(3 \cdot 400 B / (100 L n))^{100 L}$ or
$(3 \cdot 2 \cdot 10^6 B / (1000 L n))^{1000 L}$, both summing below
$10^{-4}$ over all intercepts.
\end{proof}

\begin{proposition}[Stratified consecutive two-marker layers]\label{prop:strata28}
Let $10^{28} \le n < 10^{32}$ be odd and $K = (n - 1)/2$. Take
prescribed positive integers $r_i$ with
\[
  u_i = \frac{2 r_i}{n} \ge 2 \cdot 10^{-5}, \qquad
  0.0032 \le \alpha = \sum_i u_i \le 0.0033, \qquad
  q_i = \frac{u_i}{\alpha}.
\]
In a uniform permutation of $\cI$, choose mutually disjoint prescribed
parts $P_i, D_i, W_i$ of sizes $2 r_i, r_i, r_i$, give each element of
$P_i$ an independent fair sign, and prescribe $D_{0 i} \subset D_i$ of
size $\lfloor 0.00106 q_i n / 2 \rfloor$; set $D_0 = \bigcup_i D_{0 i}$.
Outside an event of probability below $0.1$, for \emph{every} list of
$t \le 7.95 \cdot 10^{-7} n$ ordinary $24$-vertex link repairs with
distinct end pairs per link outside $D_0$ and total multiplicity at most
$2$ per opposite pair:
\begin{enumerate}
  \item there exists a joint disjoint repair of all $t$ links in $D_0$,
  spending subsets $Z_i \subset D_{0 i}$ with $\sum_i |Z_i| = 11 t$ and
  $|Z_i| < 0.0047 u_i n$ for every $i$;
  \item for \emph{any} mutually disjoint fresh sets $U_i \subset \cI$ of
  sizes $|Z_i|$ disjoint from $\bigcup_j (P_j \cup D_j \cup W_j)$,
  setting $D'_i = (D_i \setminus Z_i) \cup U_i$, simultaneously in every
  stratum $i$ one can pair the signed positions $P_i$ on distinct
  underlying pairs using exactly the difference pairs $D'_i$, and pair
  both signs of $D'_i$ on distinct underlying pairs using exactly the
  difference pairs $W_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
There are at most $165$ strata (fewer than $330$ layers). For each
stratum $i$, write $u = u_i$, $h = u / (2 \cdot 10^{-5}) \ge 1$,
$S = u^2 n$, and consider the two original populations $(P_i, D_i)$
(layer~$1$) and $(\pm D_i, W_i)$ (layer~$2$). Define the external degree
charges $C_T(p)$ and $C_W(i)$ on each original layer by counting
incidences with removed old positions $y$ (costing $[p - y]$ for $C_T$
and $y \pm i$ for $C_W$) and removed old resources $[z]$ (costing
$p \pm z$ for $C_T$ and $0$ for $C_W$).

\emph{Step~1: Single-stage six-neighbour selectors and regional tests.}
Set $\theta = 1.435 \cdot 10^{-6}$, $s = \lfloor \theta u n \rfloor$,
$p_X = 4 s / n \ge 3.99 \theta u$, and
$B_X = p_X^2 n > 1.592 \cdot 10^7 / d$. Choose homogeneous selector
sublayers of density $a = 2 \lfloor 0.60 u n / 2 \rfloor / n > 0.599 u$
avoiding $D_0$ (possible since $0.00106 / \alpha < 0.35$; selector
sublayers of layers~$1$ and~$2$ may overlap on $D_i \setminus D_{0 i}$
because each difference pair of layer~$1$ supplies both signs for
layer~$2$). Apply \cref{lem:hall6} and the single-stage direct
six-neighbour purchases of \cref{prop:e16} with $D_1 = a^2 n$,
$\theta_* = 2.40 \cdot 10^{-6} > \theta u / a$,
$\lambda = 1.34 \cdot 10^{-12} d$, thresholds $g_v \le 17 \theta_* D_1$
(rights) and $224 \theta_* D_1$ (anchors), $N_{x y} \le 0.0045, 0.020$,
and demand cap $A = 2250 \theta_*$. Stopping private purchases if added
$N_{x y}$ exceeds $17.1 P_* + 0.001$ ($P_* = A / 0.86$) keeps supply at
least $0.9725 - 17.1 P_* \ge 0.86$, and removes $2622 s$ actual vertices
per layer. Since each external charge total on the sublayer is at most
$4 \cdot 1.001 \cdot 1.025 a u n + 100 < 2.47 S$, the three successive
conditional mean budgets sum to at most
$2.47 S (12 \theta_* / (0.5 - 4 \theta_*) + 2.02 \cdot 54 \theta_* + P_*)$;
using $1.1$ times each budget plus $10^{-7} S$ (increments at most $68$,
parameter $0.01$, exponent $> 25 \log n$) bounds all early charges
simultaneously below $0.0181 S$.

Impose ambient two- and three-translate tests (protected and mixed
relative errors $0.040$ and $0.001$, mixed three-translate upper bound
$2.1 u^2 p_X n$) together with regional five-shift pinned-row tests for
$D_{0 i}$ inside $D_0$: with $p_0 = |D_0| / K > 0.999 \cdot 0.00106$ and
$q_i > 0.006$, we have $n p_0^5 > 10^8 \log n$ and
$n q_i u p_0^3 (0.0005)^2 > 153 \cdot 25 \log n$, bounding pinned-row
counts in $D_{0 i}$ (alone or with one non-identical translated
membership in stratum $i$) by $1.05 \cdot 1.0001 q_i p_0^c n$ and
$1.05 \cdot 1.0001 q_i p_0^c u n$ ($c \in \{1, 3\}$). Conditioning only
on the few relevant categories per test, all initial sampling failures
across all strata sum below $0.1$.

\emph{Step~2: Joint repair and replacement draws.}
Apply \cref{lem:five-shift} globally to the $t$ links in $D_0$: since
$272 t / (p_0 n) + 544 / (p_0^3 n) < 0.207 < 0.7(1 - 0.7)$, the
pair-event conditioning factor on $j$ positions is at most $1.429^j$.
An individual private row lands in $D_{0 i}$ with unconditioned
probability at most $1.05 \cdot 1.0001 \cdot 1.01^2 / 0.99^3 q_i < 1.12 q_i$,
and non-exceptional per-row expected charges are bounded by
$(2.22 q_i u, 0)$ in layer~$1$ and $(2.22 q_i u, 4.44 q_i u)$ in
layer~$2$. By the conditioned exponential bound (increments at most
$44$, parameter $0.01 / 44$, tolerances $10^{-7} u n$ and $10^{-6} S$),
some joint repair satisfies simultaneously
$|Z_i| \le 1.01 \cdot 1.429 \cdot 1.12 \cdot 11 t q_i + 10^{-7} u n < 0.0047 u n$
and repair charges at most $(36 q_i u t, 0)$ in layer~$1$ and
$(36 q_i u t, 72 q_i u t)$ in layer~$2$ (apart from tolerances and at
most $88$ exceptional incidences per offset).

Given arbitrary fresh replacement sets $U_i$ ($|U_i| = z = |Z_i|$),
absorb each $[x] \in U_i$ in layer~$1$ by drawing a fresh old position
pair $y, y + x$ (costing $2$ extra translates for $C_T$, $4$ for $C_W$),
and in layer~$2$ absorb each signed $x \in \pm U_i$ successively by
pairing it with a fresh old position $y$ and spending $[y - x] \in W_i$
(costing $3$ extra translates for $C_T$, $2$ for $C_W$). Stopping if any
charge crosses $0.064 S$ keeps availability above $0.93 S$ before
stopping, yielding adaptive coefficient $1.01 \cdot 1.002 / 0.93 < 1.10$
per extra translate (increments at most $6$, at most $2$ exceptional
steps per offset). With $E = 0.0182 S + 10\,000$, the four resulting
charge ratios to $S$ satisfy:
\begin{align*}
  \text{layer 1:}\quad
    &(E + 36 q_i u t + 2.2 u z) / S < 0.039, \\
    &(E + 4.4 u z) / S < 0.040, \\
  \text{layer 2:}\quad
    &(E + 36 q_i u t + 6.6 u z) / S < 0.060, \\
    &(E + 72 q_i u t + 4.4 u z) / S < 0.060.
\end{align*}
Thus no $0.064 S$ stop occurs. Removing selectors, repairs, and
replacements leaves balanced main systems of actual vertex count
$U \in [(1.5 - 2622 \theta - 6 \cdot 0.0047) u n,\, 1.5 u n]$, hence
$U > 1.467 u n$. Applying \cref{lem:codegree-square} (without pruning)
gives exact unit degrees and pair weights at most $7 / S = R / h^2$,
where $R = 1.75 \cdot 10^{-18} d$.

\emph{Step~3: Retuned main matching and equalised finish.}
Run \cref{lem:geom-matching} on each layer with $a_{\mathrm{step}} = n^{-3}$,
$\epsilon = 0$, $\sigma = 5 \cdot 10^{-8}$, $A = 15.55$ (giving
$7.8 \cdot 10^6 < b_{\mathrm{last}} < 8 \cdot 10^6$, $H_j \le 1.4$, and
$2000$ windows of ratio $1.01$). Individual degrees have drift below
$0.001$, scaled jumps below $0.30$, and normalised variance times $L$
below $0.157$ (since $R L \propto L / n$), giving tails below
$e^{-2.78 L}$.

For the aggregate tests ($Q = U$ or $Q = 1.002 u p_X n$, so
$Q > 2.28 \cdot 10^{13} / d$), initial co-neighbour weight is at most
$0.000172 h Q$; requiring live weight at most $0.0009 h^2 Q / b_j$ at
window starts gives an ordered $130$-tuple test (each falling factor
above $0.00082 h^2$) of cost at most
$e^3 (0.000172 / 0.00082)^{130} < 10^{-86}$, which vanishes over all
at most $3000 n^2$ checks on $n < 10^{32}$. The $Y_j$ variance is at
most $2.54 \cdot 10^7 Q$ (parameter $2 \cdot 10^{-9}$, crossing $0.05$),
the normalised $Z_j$ variance is below
$6.1 \cdot 1.01^2 (1.05 b_{\mathrm{last}} / (3 Q) + 3 \cdot 0.0009 R / (2 \sigma^2))
< 0.000012 d$ (parameter $1700$, crossing $0.079$, exponent $> 3.2 \cdot 32$),
and singletons stay below $9 \cdot 10^{-7} Q$ (mean below
$8.80 \cdot 10^{-7} Q$, parameter $0.01$), giving total missed weight at
most $\eta Q$ with $\eta = 1.04 \cdot 10^{-6}$.

On the all-ones test, require $Y_j \ge 0.999 U$ (parameter $-10^{-12}$)
and $Z_j \le 0.005 \sigma b_j U$ (drift at most $0.0013$, normalised
variance $V_1 \le 4 \cdot 10^{-8} d$, parameter $50\,000$ at crossing
$0.0035$). Its crossing exponent satisfies
$50\,000 \cdot 0.0035 - 0.53 \cdot 50\,000^2 \cdot 4 \cdot 10^{-8} d
= 175 - 53 d$, which is at least $122 > 4 \cdot 30 \ge 4 L$ for
$10^{28} \le n < 10^{30}$ and exceeds $174.4 > 4 \cdot 32 \ge 4 L$ for
$10^{30} \le n < 10^{32}$. Singletons exceed $7.6 \cdot 10^{-7} U$ (mean
above $7.72 \cdot 10^{-7} U$, parameter $-0.01$). Hence each layer
admits a matching missing $3 w$ vertices balanced by part with
$0.30 s < w < 0.366 s$. Choosing $s - 2 w$ new anchors in $X$ (incidence
below $0.15 B_X$) yields request supplies at least $0.81 B_X$ and
resource loads at most $0.15 B_X + 2.004 \eta u p_X n < 0.52 B_X$;
applying \cref{lem:pair-fill} (Schedule~(a)) and \cref{lem:hall6}
completes every stratum.
\end{proof}

\subsection{Intermediate branch-zero theorem on \texorpdfstring{$10^{28} \le n < 10^{32}$}{10\textasciicircum 28 <= n < 10\textasciicircum 32}}

\begin{proposition}[Intermediate branch-zero theorem]\label{prop:inter-28}
Let $T$ be a tree of odd order $10^{28} \le n < 10^{32}$ having $k$
vertices of degree $2$ inducing $c'$ nonempty connected components, and
assume
\begin{gather*}
  k \ge 0.0031 n, \qquad
  (k > 0.020 n \text{ or } c' > 0.00030 n), \\
  (c' \ge 0.002 n \text{ or } n - k \ge 0.029 n).
\end{gather*}
Then $T$ is not a path, and for every prescribed branch vertex $r$, $T$
admits an edge-graceful labelling with vertex sum $0 \pmod n$ at $r$.
\end{proposition}

\begin{proof}
Root $T$ at the prescribed branch $r$, set $\delta = 5 \cdot 10^{-7}$,
let $d_0$ be the least even integer at least $\delta n$, and set
$\sigma = k \bmod 2$. Dispatch according to the first applicable regime:
\begin{itemize}
  \item \emph{Broad terminal:} $c' \ge 0.0255 n$, or both
  $c' \ge 0.010 n$ and $k - 24 c' \ge 0.026 n$;
  \item \emph{Broad inactive:} $n - k \ge 3 c' + 0.12 n$;
  \item \emph{Central:} otherwise (which implies $c' < 0.010 n$ and
  $k > 0.85 n$), terminal when $c' \ge 0.002 n$ and inactive when
  $c' < 0.002 n$.
\end{itemize}
In inactive regimes defer length-$0$ child groups with
$2 R \ge n - k - 3 c' - 7$; in terminal regimes write $\alpha n$ for the
exposed terminal population and $R = \alpha n / 2$. Apply
\cref{lem:streams} throughout, placing all $24$-vertex links before the
retained suffix on every chain (ordinary and whole rare alike) and using
the exposure policy only in terminal regimes or the broken-pair option
below.

\emph{Step~1: Buffers, packets, donors, and broken pairs.}
\begin{itemize}
  \item \emph{Broad inactive.} Start with no-donor, no-exposure streams
  and set $H = \lceil (u_0 + 3 \sigma) / 6 \rceil \le 6.34 \delta n$.
  If $\sum \max(0, \lfloor (q - 2) / 8 \rfloor) \ge H$, use stacks of
  $192$-vertex buffers (\cref{prop:inter-32}), placing each nonempty
  stack after the first link of its chain and before a \emph{closing
  link} ($a_b \le H$ closing links in total) whose output anchor is
  independently prescribed so that any regular retained suffix begins at
  a known anchor. If the $192$-buffer capacity fails, then
  $k \le \sum \min(h, 240) + 192 H$: take $13$-vertex donors if
  $k \ge 12 c' + 0.016 n$, otherwise $7$-vertex donors if
  $k \ge 6 c' + 0.016 n$, and otherwise use \emph{broken pairs} by
  rerunning \cref{lem:streams} with exposure (then $k < 6 c' + 0.016 n$
  and the hypothesis $k > 0.020 n$ or $c' > 0.00030 n$ force
  $c' > 0.00030 n$, so the exposed population $M$ satisfies
  $c' - 16 \delta n < M \le c' < 0.0255 n$, paid by a single mixed
  \cref{prop:e19} Form~2 pairing on $M / 2$ prescribed pairs $W_T$
  outside the inactive bank).
  \item \emph{Central.} Set
  $H_c = \lceil (u_0 + 3 \sigma) / 24 \rceil \le 1.59 \delta n$. If
  $H_c > 0$, test $\max q \ge 16$ and
  $\sum \max(0, \lfloor (q - 2) / 13 \rfloor) \ge H_c + 4$; on success
  use the thinned marker packets of \cref{prop:inter-32} ($a_c \le H_c$
  closing links, $r_c \le 7$ inserted links), and on failure use
  $13$-vertex donors (since $k \le \sum \min(h, 384) + 312(H_c + 4)$).
\end{itemize}
Whenever $b_*$-vertex donors ($b_* \in \{7, 13\}$) are selected, choose
them in whole physical twin pairs before running the final stream
assignments: group candidate chains of length $h \ge b_*$ in regular
initial slots by exact length and coordinate for $b_* \le h \le b_* + 24$
($6$ possible coordinates: two pair, three group~$A$, one group~$B$) and
by old residue $\ell$ alone for $h > b_* + 24$ ($174$ groups in total).
Discard groups of size below $d_0$; weighting by
$(\min(h, 240) - b_* + 1)_+$ in broad inactive mode (total weight at
least $0.016 n - 192 H$, losing at most $240 \cdot 6.01 \delta n$ on
whole rare slots and at most
$d_0(6(25 - b_*) 24 + 6 b_* (24 + b_*) + 24 \cdot 240)$ on discarded
groups) or by $(\min(h, 384) - 12)_+$ in central mode (total exceeding
$0.72 n$), select full groups up to the least even target at least
$38 \delta n + 4$ (rounding the last contributor up to at least $d_0$).
The resulting donor count $b$ satisfies $u_0 + 3 \sigma \le b < 39.01 \delta n$
even after recomputing the remaining streams, and each chosen group's
shortened prefixes are paid independently via \cref{lem:streams}(i).
Write $T_{\mathrm{don}}$ for the withheld donor or packet sites
($b_* b$ in donor cases, at most $312 H_c$ for central packets, $0$
otherwise).

\emph{Step~2: Sampling, ordinary links, and repair banks.}
Apply \cref{prop:e19} to all undisturbed initial groups, stream levels,
donor-prefix layers, and (if used) the broken-pair layer: fewer than
$2 + 9 \cdot 24 + 1 + 24(6 \cdot 25 + 24) + 2 < 5000$ tests are invoked,
each with marginal failure below $10^{-4}$ (using dummy assignments on
failure so no test conditions on earlier successes). By
\cref{lem:streams}(iv), the $m$ ordinary $24$-vertex links obey
\cref{prop:jr28}, yielding misses
$t \le t_{\max} \in \{7.95 \cdot 10^{-7} n,\, 1.05 \cdot 10^{-5} n\}$ for
large ($m \ge 0.001 n$) and small ($m < 0.001 n$) link counts
respectively; set $\mu = 11 t_{\max} / n$.
\begin{itemize}
  \item In \emph{broad} regimes, reserve $m + z + a_b$ ordered anchors,
  $11 m$ ordinary bank pairs, and $|W^0| = R + B_0$ reserve pairs where
  $B_0 = (a_0 + s_0 + T_{\mathrm{don}})/2 + 96 H + 11(z + a_b) < 0.000425 n$
  (in broad terminal mode $B_0 < 0.000067 n$, $\alpha > 0.00999$, and for
  small $m$ we have $k \le 24 c' + 24(m + z) < 24 c' + 0.026 n$, forcing
  $c' \ge 0.0255 n$ and $\alpha > 0.02549$).
  \item In \emph{central} regimes, reserve $m + z + a_c + r_c$ ordered
  anchors, $R$ pairs in $W^0$ ($B_0 = 0$), and $11 m + B$ pairs in $V^+$
  where
  $B = (a_0 + s_0 + T_{\mathrm{don}})/2 + 11(z + a_c + r_c) < 0.000425 n$;
  here $k \le 24 c' + 24(m + z + a_c + r_c) + T_{\mathrm{don}}$ forces
  $m > 0.025 n$ and $p_V = 11 m / K > 0.5588$ (and $\alpha > 0.00197$ in
  terminal mode). Pay the $B$ preparatory pairs in $V^+$ via
  \cref{prop:th28}(i) and~(iii) (special and surplus markers first,
  ordinary rare initial slots next, free six-steps of rare suffixes
  before exchanges, double cells with future requests fixed before the
  first step, and special/closing/inserted link interiors last), leaving
  the deterministic \cref{prop:jr28} bank $V$.
\end{itemize}
Inside $W^0$, prescribe a repair bank $D_0$ of size
$\lfloor p_0 n / 2 \rfloor$, putting $A_0 = W^0 \setminus D_0$,
$p = |D_0| / K > 0.999 p_0$, $w = |W^0| / K$, and $v = |A_0| / K$,
according to Table~\hyperlink{gp:tab:rep28}{3}. In every row,
$272 J / (p n) + 544 / (p^3 n)$ lies strictly below the listed overlap
limit and $n p^5 > 10^8 \log n$, so \cref{lem:five-shift} produces a
disjoint repair of all $J$ links in $D_0$ (with pair-event conditioning
factor at most $1.352^j$ at overlap $0.19$ and $1.563^j$ at overlap
$0.23$).

\begin{table}[tb]
\hypertarget{gp:tab:rep28}{}%
\centering
\small
\caption{Repair-bank densities $p_0$, link counts $J$, and overlap
  upper bounds for \cref{prop:inter-28}.}
\label{tab:rep28}
\begin{tabular}{@{}lccc@{}}
\toprule
Regime & $p_0$ & $J$ & Overlap bound \\
\midrule
Broad inactive ($192$-buffers) & $0.045$ & $z + 6 H + a_b + t$ & $0.25$ \\
Other broad inactive           & $0.014$ & $z + t$             & $0.25$ \\
Broad terminal ($m \ge 0.001 n$) & $0.0044$ & $z + t$          & $0.19$ \\
Broad terminal ($m < 0.001 n$) & $0.01555$ & $z + t$           & $0.23$ \\
Central                        & $0.00097$ & $t$               & $0.23$ \\
\bottomrule
\end{tabular}
\end{table}
\ifnum\value{table}=3\relax\else
  \PackageError{graph-puzzles}{Check references to tab:rep28}{}\fi

\emph{Step~3: Inactive payments and packing.}
In broad $192$-buffer mode ($w > 0.1199, v > 0.074$), the greedy entry
budget satisfies $G n = (a_0 + s_0)/2 + 30 H + 100 < 0.00014 n$,
meeting $n v^5 > 10^8 \log n$, $10^{-17} n / 1800 > 25 \log n$,
$2 G < 0.09 v$, and
$7.5 v^{j-1} G n + 10^{-17} n + 10\,000 < 0.08 v^j n$ ($j = 2, 3$).
With broad $13$-vertex donors ($v > 0.10$), pay double cells in $A_0$
via \cref{prop:th28}(ii)--(iii) (budget $< 0.000425 n$); with $7$-vertex
donors ($k < 12 c' + 0.016 n \implies v > 0.58$), the direct single-step
argument holds since $0.99 v^5 n > 10 B_0 + 1000$.

For broken pairs ($k < 6 c' + 0.016 n$), we have $v > 0.731$ in general
and $v > 0.951$ when $c' < 0.001 n$; take translation lower limits
$v_* M$ ($v_* = 0.73$ or $0.95$) and self-test upper bound $0.027 M$.
Execute the broken-pair exchanges before rare free six-steps: when
paying a special cycle, assign $A = x - y$ from the first oriented break
to the first request \emph{only} if that request begins directly at an
untagged initial child of the special triple (selecting such a request
first if one exists); otherwise the request's incoming label $A$ is
already fixed (at a tagged anchor or regular prefix output) before
choosing the second broken pair. Both special and ordinary break option
counts remain positive because
$(1 - 3(1 - v_*) - 3 \cdot 0.027) M - 6(6.01 \delta n + 1000) - 4 > 0$
and
$(1 - 2(1 - v_*) - 0.027) M - 4((6.01/2 + 38)\delta n + 1000) - 38 \delta n - 4 > 0$,
and initial/free choices satisfy
$3(1 - v_*) + 6(6.01 + 38 + 3 \cdot 29)\delta + 6000 / n < 1$. Put
$b' = (u_0 + \sigma) / 2$ for displaced broken-pair resources ($b' = 0$
otherwise).

For inactive packing in $W^0$, take $\eta = 3 \cdot 10^{-5}$ and degree
error $3 \cdot 10^{-9}$ from deviation $3 \cdot 10^{-10}$ (satisfying
$9 \cdot 10^{-20} w^2 n > 153 \cdot 25 \log n$ and
$100 / (w^2 n) < \eta^2 / (2 \cdot 10^{10} L)$), with translated
subfamily parameter $10^{-5}$ at $B' = 0.2 w^3 n$ (giving
$(0.2 \cdot 10^{-5} - 32 \cdot 68 \cdot 10^{-10}) B' > 30 \log n$).
Setting $h_* = 2 \eta n + 2 B_0 + 3(\mu n + b')$,
$m_0 \le h_* / 6 + 1$, and $F_* = h_* + 12 m_0 + B_0 + \mu n + b'$, we
have $(2 R,\, h_*)$ satisfying $(> 0.0229 n,\, < 0.000087 n)$ in central
inactive mode, and $h_* < 0.0013 n$ with either
$(c' < 0.010 n,\, 2 R > 0.1199 n)$ or $(c' < 0.0255 n,\, 2 R > 0.285 n)$
in broad inactive mode. In all three cases,
$2 R / 3 - 7 - 3 c' > 4 h_* + 24$, $(w K - F_*) / 3 > w n / 7$, and
$17 F_* w^2 + 48 < 0.99 w^3 n$, completing all inactive shifts.

\emph{Step~4: Terminal selectors, charges, main matching, and finish.}
In terminal regimes, let $T^0$ be the actual signed terminal inputs
($|T^0| = \alpha n$) and $W^0$ the reserve ($q_T = \alpha n / (n - 1)
\le w \le 1.0135 \alpha$, $v > 0.385 \alpha$). Put $D = \alpha^2 n$,
$\theta = 2.53 \cdot 10^{-7}$, $\xi = \theta \alpha$,
$s = \lfloor \xi n \rfloor$, $p_X = 4 s / n \ge 3.99 \xi$, and
$P = p_X^2 n > 1.592 \cdot 10^7$. Select homogeneous selector sublayers
of size $a n$ positions ($a = 2 \lfloor 0.34 \alpha n / 2 \rfloor / n
> 0.339 \alpha$, taking whole pairs when both signs occur) and $a n / 2$
resources from $A_0$. Impose the original, protected, and mixed degree
and translate tests (protected error $0.040$, mixed error $0.001$, upper
mixed count $1.015 \alpha p_X n$, $D_0$ factor $1.05$, and broad
three-form tests for the broad special cycle outside the selector
sublayer, valid since $n (0.04 \alpha)^3 (0.0005)^2 > 153 \cdot 25 \log n$).
Run single-stage six-neighbour direct purchases (\cref{lem:hall6},
\cref{prop:e16}) with $D_1 = a^2 n$, $\theta_* = 7.5 \cdot 10^{-7} > \xi / a$,
$\lambda = 1.34 \cdot 10^{-12} d$, $A = 2250 \theta_*$, and
$P_* = A / 0.86$, removing $2622 s$ vertices and keeping all four early
charges ($C_T, C_W, C_A$ at scale $S = D$, and $C_3$ at scale
$S = v^3 n$ in broad mode) simultaneously below $0.0115 S$ (since each
sublayer weight total is below $5 S$ and $10^{-7} S / 10\,200 > 25 \log n$).

Executing the remaining broad rare purchases, link repairs, and $11 t$
outlier pairs in order (with stops $0.064 D$ for $C_T, C_W$, $0.021 D$
for $C_A$, and $0.16 v^3 n$ for $C_3$), availability stays above $0.83$,
giving adaptive coefficient $1.1 \cdot 1.015 / 0.83 < 1.37$, while
repair coefficients satisfy $b_J = 37$ (broad large $m$) and $b_J = 43$
otherwise. With $x = \delta$ (broad) or $x = 0$ (central),
$(A_0', U_0', Q_0', Z_0') = (6.01, 38, 29, 4.01)$, and
$E(S) = 0.0116 S + 10\,000$, we obtain
\begin{align*}
  C_T &\le E(D) + 1.37 \alpha((2 A_0' + 3 U_0' + 6 Q_0') x + 2 \mu) n \\
      &\quad + b_J \alpha (Z_0' x n + t_{\max}) < 0.062 D, \\
  C_W &\le E(D) + 1.37 \alpha (2 U_0' x + 4 \mu) n < 0.062 D, \\
  C_A &\le E(D) + 1.37 \alpha \cdot 4 A_0' x n < 0.021 D, \\
  C_3 &\le E(v^3 n) + 1.37 v^2 \cdot 6(A_0' + 3 Q_0') x n < 0.16 v^3 n,
\end{align*}
so no stop occurs. Removing selectors and spent vertices leaves a
balanced main system of size $U \in [1.47 \alpha n,\, 1.5 \alpha n]$;
\cref{lem:codegree-square} yields exact unit degrees with pair weights
at most $7 / D \le R_* / h^2$, where $h = \alpha / 10^{-4} > 19$ and
$R_* = 7 \cdot 10^{-20}$.

Run \cref{lem:geom-matching} with $a_{\mathrm{step}} = n^{-3}$,
$\epsilon = 0$, $\sigma_{\mathrm{mark}} = 8 \cdot 10^{-9}$,
$A_{\mathrm{time}} = 17.38$ ($49 \cdot 10^6 < b_{\mathrm{last}} < 50 \cdot 10^6$,
$2000$ geometric windows of ratio $1.01$). Across $10^{28} \le n < 10^{32}$
(even at $L = 32$ with constant $R_*$), individual degrees have drift
below $0.001$, scaled jumps below $0.24 < 0.30$, normalised variance
times $L$ below $0.136 < 0.157$, and tails below $e^{-2.78 L}$. For the
aggregate tests ($Q = U$ or $Q = 1.015 \alpha p_X n$, always
$Q > 9.96 \cdot 10^{13}$), initial co-neighbour weight is at most
$0.00090 h Q$; requiring live weight at most $0.00051 h^2 Q / b_j$ at
window starts gives an ordered $100$-tuple survival test (falling
factors above $0.00045 h^2$) of cost at most
$e^3 (0.00090 / (19 \cdot 0.00045))^{100} < 10^{-96}$, which vanishes
over all at most $3000 n^2$ checks on $n < 10^{32}$. The $Y, Z$,
singleton, and all-ones controls (with $Y$ variance $1.6 \cdot 10^8 Q$
at parameter $2.8 \cdot 10^{-10}$, $Z$ variance $0.000012$ at parameter
$1700$ with exponent $> 3.2 \cdot 32$, and all-ones $Z$ variance
$3 \cdot 10^{-8}$ at parameter $10^5$ and crossing $0.0035$ with
exponent at least $350 - 0.53 \cdot 300 = 191 > 4 \cdot 32$)
bound missed weight by $\eta Q$ ($\eta = 1.82 \cdot 10^{-7}$) and
all-ones singletons from below by $1.36 \cdot 10^{-7} U$, giving $3 w'$
misses balanced by part with $0.30 s < w' < 0.366 s$. Choosing
$s - 2 w'$ new anchors in $X$ (incidence below $0.15 P$) leaves supplies
at least $0.81 P$ and resource loads at most
$0.15 P + 2.030 \eta \alpha p_X n < 0.52 P$; \cref{lem:pair-fill}
(Schedule~(a)) and \cref{lem:hall6} complete all terminal payments.
Every non-zero opposite pair is spent once with both signs, and the root
$r$ receives sum $0 \pmod n$.
\end{proof}

\subsection{Dense unary trees via arbitrary-even-width routing and proof of \texorpdfstring{\cref{thm:edge-graceful,thm:antimagic}}{Theorems 1.1 and 1.2}}

\begin{lemma}[Arbitrary-even-width rearrangeable switch network]\label{lem:benes-even}
For every even integer $R \ge 2$, there exists a fixed network of
$D_0 \le 2 \lceil \log_2 R \rceil - 1$ columns on $R$ wires, each column
partitioning all $R$ wires into $R / 2$ disjoint $2$-switches.
Fixed wiring joins successive columns. Each switch passes its inputs
straight through or swaps them. Every permutation of $\{1, \dots, R\}$ is realised by some setting of the switches.
\end{lemma}

\begin{proof}
Construct the network recursively on arbitrary widths $r \ge 1$ (using
$0$ columns for $r = 1$ and $1$ switch column for $r = 2$, and padding
shorter parallel subnetworks with idle columns). For width $r \ge 3$,
pair wires $(1, 2), (3, 4), \dots$ at both the input and the output; if
$r$ is odd, one wire on each side remains an unpaired singleton. Given a
target permutation $\pi$ of $\{1, \dots, r\}$, form the bipartite
multigraph whose vertices are the input groups and output groups, with
one edge for each wire $i$ joining the input group of $i$ to the output
group of $\pi(i)$. Every vertex has degree $2$ except (when $r$ is odd)
the two singleton groups, which have degree $1$. Hence every connected
component is either an even cycle or a single path of odd length joining
the two degree-$1$ vertices. Properly $2$-colour the edges in two
colours, starting and ending the odd path (if present) with the first
colour. The first colour assigns $\lceil r / 2 \rceil$ items to the
upper recursive subnetwork and the second colour assigns
$\lfloor r / 2 \rfloor$ items to the lower recursive subnetwork,
respecting every input and output pair via one input column and one
output column of $2$-switches (leaving any unpaired singleton wire
idle). By induction the depth is at most $2 \lceil \log_2 r \rceil - 1$.
For even $R$, each column has an even number of idle wires. Pair them
in advance and set their switches to pass straight through. All pairings
are then complete and independent of $\pi$.
\end{proof}

\begin{proposition}[Dense-unary theorem at $10^{28} \le n < 10^{32}$]\label{prop:dense-28}
Let $10^{28} \le n < 10^{32}$ be odd. Root an $n$-vertex non-path tree
$T$ at any prescribed branch vertex, or a path at an internal vertex,
and let $U$ be the number of unary vertices and $c$ the number of
nonempty unary chains. If
\[
  U > 0.97099 n \qquad\text{and}\qquad c < 0.002 n,
\]
then $T$ admits an edge-graceful labelling with vertex sum $0 \pmod n$
at the root.
\end{proposition}

\begin{proof}
Set $K = (n - 1)/2$, $\delta = 5 \cdot 10^{-7}$, let $d_0$ be the least
even integer at least $\delta n$, and set $\sigma = U \bmod 2$. A
\emph{double stage} consists of an ordinary $24$-vertex link followed by
two consecutive marker vertices ($26$ unary sites), and a \emph{routing
column} consists of an ordinary $24$-vertex link followed by one marker
vertex ($25$ unary sites). We first reserve compartments in one of two
modes:
\begin{itemize}
  \item \emph{Distributed mode.} If for some $j \in \{1, \dots, 160\}$
  at least $(0.0032 / j + 0.0000121) n$ unary chains have length
  $h \ge 26 j + 25$, group those eligible chains by their shortened
  class $h - 26 j \bmod 24$ ($24$ classes). In each class select an even
  count (either $0$ or at least $d_0$) to reach total
  $M = 2 \lceil 0.0032 n / (2 j) \rceil$ (rounding the last positive
  class up to $d_0$ if needed; losing at most $24 d_0$ leaves capacity
  exceeding $0.0032 n / j + 2$). Remove the last $26 j$ unary vertices
  from each selected chain for $j$ double stages. Then
  $M / n \ge 2 \cdot 10^{-5}$, $0.0032 \le j M / n < 0.0033$, and every
  selected prefix retains at least $25$ unary vertices.
  \item \emph{Stack mode.} If all $160$ distributed tests fail, set
  \[
    R = 2 \lceil 10^{-5} n \rceil, \quad
    J = 160, \quad
    D = 184, \quad
    \ell_* = 26 J + 25 D = 8760.
  \]
  Because $n < 10^{32}$, we have $R \le 2 \cdot 10^{27} < 2^{91}$ and
  $2 \cdot 91 - 1 = 181 \le D$, so \cref{lem:benes-even} embeds a
  rearrangeable switch network on $R$ wires in $D = 184$ columns.
  Moreover, $R / n \ge 2 \cdot 10^{-5}$ and
  $0.0032 \le J R / n < 0.0033$. Summing over all $c$ unary chains,
  the failed distributed tests yield
  \begin{align*}
    \frac{1}{n} \sum_h \min(h, \ell_* + 72)
      &\le 50 \cdot 0.002
         + 26 \sum_{j=1}^{159}\Bigl(\frac{0.0032}{j} + 0.0000121\Bigr) \\
      &\quad + (\ell_* + 48 - 26 \cdot 160)
               \Bigl(\frac{0.0032}{160} + 0.0000121\Bigr) \\
      &< 0.770.
  \end{align*}
  With $b_h = \max(0, \lfloor (h - 73) / \ell_* \rfloor)$, every chain
  satisfies $h \le \min(h, \ell_* + 72) + \ell_* b_h$; since
  $0.770 + \ell_* R / n < 0.946 < 0.97099$, we have $\sum_h b_h \ge R$.
  Choose integers $0 \le l_h \le b_h$ with $\sum_h l_h = R$ and remove
  $l_h \ell_*$ unary vertices from each chain with $l_h > 0$ (retaining
  at least $73$ unary vertices, so at least three $24$-link units
  remain; reserve the last two link units as flanking ordinary links
  enclosing the stack of $l_h$ chunks).
\end{itemize}

\emph{Step~1: Shortened layout, six regular streams, and packets.}
Partition non-unary outgoing edges into pairs and triples (separating
one special triple if $\sigma = 1$; a path root has two children and no
triples). Put all remaining triples into one initial group (or declare
all of them whole rare if fewer than $d_0$); the whole rare initial
positions number $a_0 \le 3 d_0 + 3$ with $a_0 \equiv \sigma \pmod 2$.
Write each positive shortened chain length as $24 q + \ell$
($1 \le \ell \le 24$), placing all links before the retention and
treating the first link on any tagged chain in a whole rare slot as a
special preparatory link (with prescribed final anchor).

Pay regular retentions by the no-exposure policy of
\cref{lem:streams}: in distributed mode give each nonempty shortened
class of selected tagged retentions its own stream (even size at least
$d_0$, paid completely to its end, so its final outputs give both signs
of a whole prescribed part); move whole untagged retentions in rare
initial triples to rare suffixes; group remaining untagged retentions by
arity and coordinate (five streams) and remaining tagged retentions into
a sixth stream, moving at most one row per length to rare suffixes to
ensure even multiplicities. Truncating each of these six streams once
fewer than $d_0$ active rows remain leaves at most
$a_0 + 144 + 6 d_0 < 9.01 \delta n$ rare suffixes, with total length
$s_0 \le 24 \cdot 9.01 \delta n$, residue sum
$u_0 \le 5 \cdot 9.01 \delta n$, and
$s_0 \equiv u_0 \equiv \sigma \pmod 2$.

Set $H = \lceil (u_0 + 3 \sigma) / 24 \rceil \le 2 \delta n$. Since
$U - (\ell_* + 48) R > 384 c + 312(H + 4)$ (and in distributed mode
$26 j M < \ell_* R$), the packet capacity exceeds $H + 4$, accommodating
$H$ thinned marker packets (\cref{prop:inter-32}, preceding any stack
flanks) with $a_c \le H$ closing links and $r_c \le 7$ inserted links.
Writing $G_{\mathrm{mark}} = 2 j M$ (distributed) or
$G_{\mathrm{mark}} = (2 J + D) R$ (stack) for the synthetic marker
sites, the enlarged ordinary bank has $11 m + B$ pairs where
\[
  B = \frac{a_0 + s_0 + T_{\mathrm{pkt}}}{2} + 11(z + a_c + r_c)
    < 0.00024 n < 0.000425 n
\]
($T_{\mathrm{pkt}} \le 312 H$, $z \le a_0$) and
\begin{gather*}
  24 m \ge U - 24 c - G_{\mathrm{mark}} - 312 H - 24(a_0 + H + 7), \\
  m > 0.036 n, \qquad p_V = \frac{11 m}{K} > 0.83.
\end{gather*}

\emph{Step~2: Double stages, precommitted routing columns, and finish.}
Write $(M, j) = (R, J)$ in stack mode as well. Sample all prescribed
parts disjointly by a single uniform permutation of $\cI$, assigning
regular initial triple rows to individual slots uniformly as in
\cref{lem:streams}. For the $j$ double stages, prescribe disjoint parts
$P_i, D_i, W_i$ of sizes $M, M/2, M/2$ ($1 \le i \le j$) with
$D_{0 i} \subset D_i$ as in \cref{prop:strata28} ($u_i = M / n \ge 2 \cdot 10^{-5}$,
$0.0032 \le \sum u_i \le 0.0033$). Stage $i \ge 2$ takes the two signs of
$W_{i-1}$ as its prescribed ordinary link starts; stage $1$ starts at
the selected prefix outputs (distributed mode) or at the entering
flanking anchors and prescribed preceding chunk exits (stack mode).

In stack mode, fix a bijection between the $R$ chunks and the $R$ output
wires of the $D = 184$-column switch network of \cref{lem:benes-even}.
Each routing column uses $R$ ordinary links ending on fresh
independently signed anchors followed by one marker per wire; precommit
the pairing of each column's anchors onto a fresh $R / 2$-pair part via
\cref{prop:e19} (Form~2), assigning each matched pair to one required
next-column switch pair (and to the predetermined output wires after
column $D$). Because each column's switch pairs are fixed in advance,
this determines the exact multiset of all ordinary link starts before
choosing any switch settings (each opposite pair appearing at most twice
across all boundary lists combined).

Impose all undisturbed \cref{prop:e19} tests (at most
$1 + 30 \cdot 24 + 184$ tests, failure below $10^{-4}$ each),
\cref{prop:strata28} (failure below $0.1$), and \cref{prop:th28}(i),(iii)
(failure below $0.2$); by a union bound, a good sample exists. Execute
the $B$ preparatory purchases via \cref{prop:th28} and apply
\cref{prop:jr28} to all $m$ ordinary links, missing
$t \le 7.95 \cdot 10^{-7} n$ links and leaving $11 t$ unused pairs in
$V$. Apply \cref{prop:strata28} to repair all $t$ missed links jointly
in $\bigcup_i D_{0 i}$, partition the $11 t$ unused pairs of $V$ into
sets $U_i$ matching the actual regional expenditures $|Z_i|$, and pay
both marker layers of every double stage ($P_i \to \pm D'_i \to \pm W_i$).
Since every ordinary $24$-link accepts either sign at its starting end
without altering its $11$ private pairs, each stage's actual marker
outputs match the next stage's prescribed starts in bijection. In
distributed mode the final stage outputs enter non-unary vertices with
zero outgoing sum, regardless of order. In stack mode, concatenate the
$R$ realised double-stage strands to the input ports of column~$1$ by
their actual outputs, set the switches of the $D = 184$ columns via
\cref{lem:benes-even} to route each strand to its required chunk exit
(again reversing starting signs at ordinary links without changing
private pairs or precommitted marker outputs), and splice consecutive
chunks between their flanks. Every non-zero opposite pair is used once
with both signs and the root receives vertex sum $0 \pmod n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:edge-graceful,thm:antimagic}]
For odd $n \ge 10^{32} + 1$ and arbitrary $N \ge 10^{32} + 1$, both
theorems hold by \cref{cor:threshold-32}.

\emph{Odd orders $10^{28} < n < 10^{32}$.}
Let $T$ be a tree of odd order $n$ with $k$ vertices of degree $2$
inducing $c'$ nonempty connected components.
\begin{itemize}
  \item If $k \le 1$ or $2 \le k < 0.0031 n$, then $320 k < 0.992 n < n$
  in the second case, so $T$ is edge-graceful by \cref{prop:small-k}(i).
  \item If $0.0031 n \le k \le 0.020 n$ and $c' \le 0.00030 n$, then $T$
  is edge-graceful by \cref{lem:capped-320}.
  \item If $T$ is not a path, $k \ge 0.0031 n$, ($k > 0.020 n$ or
  $c' > 0.00030 n$), and ($c' \ge 0.002 n$ or $n - k \ge 0.029 n$), then
  \cref{prop:inter-28} yields an edge-graceful labelling with vertex sum
  $0 \pmod n$ at any prescribed branch vertex.
  \item Otherwise, either $T$ is a non-path with $k > 0.971 n$ and
  $c' < 0.002 n$ (so rooting at any branch gives $U = k > 0.97099 n$ and
  $c = c' < 0.002 n$), or $T$ is a path (so rooting at an internal vertex
  gives $U = n - 3 > 0.97099 n$ and $c \le 2 < 0.002 n$); in both cases
  \cref{prop:dense-28} yields an edge-graceful labelling.
\end{itemize}
This proves \cref{thm:edge-graceful}. Because distinct residues modulo
$n$ are distinct integers, every odd-order tree of order
$n \ge 10^{28} + 1$ is also antimagic.

\emph{Even orders $10^{28} + 2 \le N \le 10^{32}$.}
Let $\widetilde{T}$ be a tree of even order $N = n + 1$ (so
$10^{28} < n < 10^{32}$ is odd) with $K_2$ vertices of degree $2$, $c_*$
nonempty degree-$2$ components, and $s_* = N - K_2$ vertices of degree
different from $2$.
\begin{itemize}
  \item If $n \ge 12 s_* + 324 c_*$ (in particular if $\widetilde{T}$ is
  a path), then $\widetilde{T}$ is antimagic by \cref{prop:six-runs}.
  \item If $K_2 \le 1$, then $\widetilde{T}$ is antimagic by
  Liang, Wong and Zhu~\citep{LWZ14}; if $K_2 \ge 2$ and
  $n \ge 320(K_2 + 1)$, then $\widetilde{T}$ is antimagic by
  \cref{prop:small-k}(ii).
  \item Otherwise, delete one leaf neighbour of a branch vertex $w$
  having the maximum number of leaf neighbours if some branch has at
  least $4$ leaf neighbours; else delete a leaf leaving at least one
  branch (when only one branch exists and has degree $3$, choose a leaf
  on an arm containing at least one degree-$2$ vertex) and call its
  neighbour $w$. The resulting odd-order tree $T$ of order $n$ is not a
  path and satisfies
  \[
    k > \frac{n}{320} - 2 > 0.0031 n, \qquad
    c_* \le c' + 1, \qquad
    s_* \le n - k + 2
  \]
  (only $w$ can change degree among surviving vertices, merging at most
  two degree-$2$ components if it drops to degree $2$). Both
  $c' < 0.002 n$ and $n - k < 0.029 n$ cannot hold simultaneously, as
  that would force
  $12 s_* + 324 c_* \le 12(n - k + 2) + 324(c' + 1) < 0.996 n + 348 < n$,
  contradicting failure of \cref{prop:six-runs}.
  \begin{itemize}
    \item If $k \le 0.020 n$ and $c' \le 0.00030 n$, then
    \cref{lem:capped-320} applies to $T$ and restores the deleted leaf
    to make $\widetilde{T}$ antimagic (in its few-branch case
    $B < 0.072 n$, the original tree $\widetilde{T}$ had a branch with
    more than $7$ leaf neighbours, so the maximum-leaf-neighbour
    deletion was selected).
    \item Otherwise $k > 0.020 n$ or $c' > 0.00030 n$, together with
    $c' \ge 0.002 n$ or $n - k \ge 0.029 n$, so \cref{prop:inter-28}
    gives an edge-graceful labelling of $T$ with residue $0 \pmod n$ at
    a branch vertex $u$. If $u \ne w$ and the integer sum at $u$ equals
    $n$, reflect all labels $a \mapsto n - a$ (raising the integer sum
    at $u$ to $(\deg_T(u) - 1) n \ge 2 n$ while preserving distinct
    residues modulo $n$). Restoring the deleted leaf at $w$ with label
    $n$ gives the new leaf sum $n$ and leaves the unique carrier $u$ of
    residue $0 \pmod n$ with integer sum strictly exceeding $n$ (also
    when $u = w$), yielding pairwise distinct integer vertex sums on
    $\widetilde{T}$.
  \end{itemize}
\end{itemize}
This establishes \cref{thm:antimagic} for every order
$N \ge 10^{28} + 1$.
\end{proof}

\clearpage
\begingroup
\titlespacing*{\section}{0pt}{0.55\baselineskip}{0.2\baselineskip}
\fontsize{9}{10.9}\selectfont
\setlength{\bibsep}{1pt}

\endgroup


\begin{thebibliography}{AKLRY04}
\raggedright
\bibitem[AKLRY04]{AKLRY04}%
  Noga Alon, Gil Kaplan, Arieh Lev, Yehuda Roditty and Raphael Yuster.
  \href{https://doi.org/10.1002/jgt.20027}{%
    \emph{Dense graphs are antimagic}}.
  J.~Graph Theory \textbf{47}(4) (2004), 297--309.
\bibitem[Eli26]{Eli26}%
  Maksim Elisov.
  \href{https://doi.org/10.5281/zenodo.23405718}{%
    \emph{Edge-graceful and antimagic labelings of all trees with
    at most $31$ vertices: code and data}}.
  Zenodo (2026).
\bibitem[Gal23]{Gal23}%
  Joseph~A.~Gallian.
  \href{https://doi.org/10.37236/11668}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.
\bibitem[HR90]{HR90}%
  Nora Hartsfield and Gerhard Ringel.
  \emph{Pearls in Graph Theory}.
  Academic Press, Boston, 1990.
\bibitem[KLR09]{KLR09}%
  Gil Kaplan, Arieh Lev and Yehuda Roditty.
  \href{https://doi.org/10.1016/j.disc.2008.04.012}{%
    \emph{On zero-sum partitions and anti-magic trees}}.
  Discrete Math. \textbf{309}(8) (2009), 2010--2014.
\bibitem[Lee89]{Lee89}%
  Sin-Min Lee.
  \emph{A conjecture on edge-graceful trees}.
  Scientia Ser.~A Math. Sci. \textbf{3} (1989), 45--57.
\bibitem[LWNW05]{LWNW05}%
  Sin-Min Lee, Ling Wang, K.~Nowak and Wandi Wei.
  \href{https://combinatorialpress.com/jcmcc-articles/volume-054/on-the-edge-graceful-trees-conjecture/}{%
    \emph{On the edge-graceful trees conjecture}}.
  J.~Combin. Math. Combin. Comput. \textbf{54} (2005), 83--98.
\bibitem[LWZ14]{LWZ14}%
  Yu-Chang Liang, Teen-Lue Wong and Xuding Zhu.
  \href{https://doi.org/10.1016/j.disc.2014.04.021}{%
    \emph{Anti-magic labeling of trees}}.
  Discrete Math. \textbf{331} (2014), 9--14.
\bibitem[Liu26]{Liu26}%
  Mingchang Liu.
  \href{https://zenodo.org/records/25139908}{%
    \emph{Counting antimagic labelings of large connected graphs}}.
  Preprint, Zenodo (2026).
\bibitem[Lo85]{Lo85}%
  Sheng-Ping Lo.
  \emph{On edge-graceful labelings of graphs}.
  Congr. Numer. \textbf{50} (1985), 231--241.
\bibitem[LMST21]{LMST21}%
  Antoni Lozano, Merc\`e Mora, Carlos Seara and Joaqu\'{\i}n Tey.
  \href{https://doi.org/10.1007/s00009-020-01688-z}{%
    \emph{Caterpillars are antimagic}}.
  Mediterr.~J. Math. \textbf{18} (2021), Art.~39.
\bibitem[Men26a]{Men26a}%
  Lingsen Meng.
  \href{https://arxiv.org/abs/2608.23881}{%
    \emph{Trees of odd order with at most two vertices of degree two are
    edge-graceful}}.
  Preprint arXiv:2608.23881 (2026).
\bibitem[Men26b]{Men26b}%
  Lingsen Meng.
  \href{https://doi.org/10.5281/zenodo.22287388}{%
    \emph{Edge-graceful trees with few vertices of degree two:
    certificates, code and manuscript}}.
  Zenodo (2026).
\bibitem[Mon19]{Mon19}%
  Richard Montgomery.
  \href{https://doi.org/10.1016/j.aim.2019.106793}{%
    \emph{Spanning trees in random graphs}}.
  Adv. Math. \textbf{356} (2019), 106793.
\bibitem[PS89]{PS89}%
  Nicholas Pippenger and Joel Spencer.
  \href{https://doi.org/10.1016/0097-3165(89)90074-5}{%
    \emph{Asymptotic behavior of the chromatic index for hypergraphs}}.
  J.~Combin. Theory Ser.~A \textbf{51}(1) (1989), 24--42.
\bibitem[Sim83]{Sim83}%
  James~E.~Simpson.
  \href{https://doi.org/10.1016/0012-365X(83)90008-0}{%
    \emph{Langford sequences: perfect and hooked}}.
  Discrete Math. \textbf{44}(1) (1983), 97--104.
\bibitem[Uya26]{Uya26}%
  Ali Uyar.
  \href{https://doi.org/10.5281/zenodo.24765090}{%
    \emph{Every tree with at most four degree-two vertices is antimagic,
    and edge-graceful in odd order: a machine-checked proof in Lean~4}}.
  Zenodo (2026).
\end{thebibliography}
\end{document}